\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,verbatim,microtype,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{qink}{RGB}{24,53,83}
\definecolor{qcut}{RGB}{158,55,24}
\tikzset{qvertex/.style={circle,draw=qink,line width=.65pt,fill=white,minimum size=5.6mm,inner sep=0pt,font=\small},
qedge/.style={-{Stealth[length=2.1mm,width=1.6mm]},line width=.67pt,draw=qink,shorten <=.65pt,shorten >=.8pt},
qback/.style={qedge,draw=qcut,dash pattern=on 3.1pt off 1.65pt},
qlab/.style={inner sep=1.1pt,text=black,font=\small}}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The Structure of Critical Cohomological Hall Algebras of Local del Pezzo Surfaces},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{prop}{Proposition}[section]
\newtheorem{main}[prop]{Theorem}
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\dP}{\mathrm{dP}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\HH}{\mathcal H}
\newcommand{\sph}{\mathcal S}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\hilb}{\operatorname{Hilb}}
\newcommand{\cut}{\mathcal C}
\newcommand{\sq}{\mathrm{sf}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\rr}{\mathbf r}
\newcommand{\PPi}{\mathcal P}
\newcommand{\Coh}{\operatorname{Coh}}
\newcommand{\rayalg}{\mathsf B}
\newcommand{\raylie}{\mathfrak g}
\newcommand{\grF}{\operatorname{gr}^F}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\wl}{\mathfrak w^+_0}
\newcommand{\AS}{A_S}
\newcommand{\WW}{\mathcal V}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ad}{\operatorname{ad}}

\title{The Structure of Critical Cohomological Hall Algebras\\
of Local del Pezzo Surfaces}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We describe the critical cohomological Hall algebra associated with a basic directed tilting bundle $T=\bigoplus_{i=1}^n T_i$, $n\ge2$, on a smooth connected projective complex surface $S$ with canonical bundle $K_S$. We assume that $\operatorname{Ext}^{>0}_S(T,T\otimes K_S^{-1})=0$ and form the potential by pairing minimal relations with reverse arrows. The indecomposables are supported precisely at the vertices and the rank vector $\rr=(\rank T_i)_{i=1}^n$ if and only if $-K_S$ is ample. In the ample case we embed the full algebra into the ordinary polynomial shuffle algebra without localization. The quotient by the vertex ideal is the enveloping algebra of positive Poisson symbols with coefficients in $H^*(S,\Q)/(c_1(K_S))$. The quotient map has no algebra section, although the full algebra is free on both sides over its spherical subalgebra. We give defining relations and prove that three is the optimal bound on the number of nonvertex letters per word. For five toric models and their first mutations we recover the shuffle image from the arrows and ranks and determine how the lowest degree of the first cubic correction depends on the chosen lifts.
\end{abstract}

\section{The problem and the main results}\label{sec:intro}

We illustrate the passage from a local surface to a quiver with potential for $S=\PP^2$. Let $p:Y=\operatorname{Tot}(K_S)\to S$ be the projection from the total space of its canonical bundle. The summands of the tilting bundle $T=\mathcal O\oplus\mathcal O(-1)\oplus\mathcal O(-2)$ label vertices $1,2,3$ in order. In $\operatorname{End}_S(T)^{\rm op}$ multiplication by the three homogeneous coordinates gives arrows $a,b,c:1\to2$ and $d,e,f:2\to3$. Reading paths from right to left, we obtain the relations $fb=ec$, $dc=fa$ and $ea=db$.

The pullback $p^*T$ is tilting on $Y$~\cite[Theorem~3.6]{BS}. To obtain the quiver $Q$ of Figure~\ref{fig:cuts}, add one arrow $3\to1$ for each relation. Pairing each new arrow with its relation gives the potential $W$ and the presentation~\cite[Theorem~4.2.1 and Appendix~A]{VdB}
\begin{gather*}
 W=g(fb-ec)+h(dc-fa)+i(ea-db),\qquad g,h,i:3\to1,\\
 \operatorname{End}_Y(p^*T)^{\rm op}\simeq
 \C Q/(\partial_\alpha W:\alpha\text{ an arrow of }Q).
\end{gather*}
Here $\C Q$ is the path algebra. The cyclic derivative $\partial_\alpha$ deletes each occurrence of $\alpha$ in turn and sums the remaining paths with their coefficients. For instance, $\partial_g W=fb-ec$.

With a line at each vertex the dimension vector is $\delta=(1,1,1)$ and the group of basis changes is $G_\delta=(\C^*)^3$. Let $L_i$ be the universal line for the $i$th character and put
\[
 x_i=c_1(L_i),\quad R_\delta=H^*(BG_\delta,\Q)=\Q[x_1,x_2,x_3],
 \quad A=x_2-x_1,\quad D=x_3-x_2.
\]
Take a vertex class $f_i\in\Q[x_i]$ at each vertex. For a permutation $\sigma$ of the three vertices their shuffle product in that order is
\[
 f_{\sigma(1)}\star_Q f_{\sigma(2)}\star_Q f_{\sigma(3)}
 =\Bigl(\prod_{i=1}^3 f_i\Bigr)
 \prod_{\substack{a:i\to j\\ \sigma^{-1}(i)<\sigma^{-1}(j)}}(x_j-x_i).
\]
Each arrow contributes separately. Every order has a forward edge, so these products span a subspace of the ideal $(A^3,D^3,(-A-D)^3)$.

For scalar arrows the coefficients of $g,h,i$ in $W$ are the signed minors of the matrix $M$ with rows $(a,b,c)$ and $(d,e,f)$, of weights $A$ and $D$. Consider the inclusion
\[
 \iota: Z_\delta=\{M:\rank M\le1\}\hookrightarrow
 X_\delta=\operatorname{Mat}_{2\times3}(\C).
\]
The equivariant pushforward of its fundamental class determines a polynomial $q\in R_\delta$ by $\iota_*[Z_\delta]=q\cap[X_\delta]$. We obtain
\[
 q=A^2+AD+D^2\notin (A^3,D^3,(-A-D)^3).
\]
This quadratic comes from the skyscraper sheaves on the plane. In shuffle coordinates, adjoining all polynomial multiples of $q$ to the vertex classes generates the critical Hall algebra in every dimension. We prove this for the plane in Sections~\ref{sec:class} and~\ref{sec:flags}.

For a higher-rank tilting bundle, the same family of sheaves occurs in the dimension vector of the ranks of its summands. When does it account for all generators beyond the vertices? How do its classes multiply?

\begingroup
\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
\subsection{Generators and anticanonical ampleness}\label{sec:algebra}

Unless otherwise specified, $Q$ is a finite loopless quiver with vertex set $Q_0=\{1,\ldots,n\}$ and arrow set $Q_1$. Write $s,t:Q_1\to Q_0$ for the tail and head maps. For $U\subseteq Q_0$, the induced quiver $Q[U]=Q|_U$ has vertices $U$ and arrows $\{a\in Q_1:s(a),t(a)\in U\}$. We use the same convention for directed graphs. Let $\operatorname{Path}(Q)$ consist of all finite paths, including the trivial path $e_i$ at each vertex $i$. The path algebra has these paths as a basis. For $p:i\to j$ and $q:k\to l$ its multiplication is given by
\[
 \C Q=\bigoplus_{p\in\operatorname{Path}(Q)}\C p,\qquad
 qp=\begin{cases}q\circ p&j=k,\\0&j\ne k,\end{cases}
 \qquad e_j p e_i=p,\qquad 1=\sum_{i\in Q_0}e_i .
\]
Thus $qp$ traverses $p$ first when the paths compose. A polynomial potential $W$ is a finite $\C$-linear combination of positive-length cycles modulo cyclic rotation. On a cycle define the cyclic derivative by
\[
 \partial_a(a_l\cdots a_1)=\sum_{\substack{1\le j\le l\\a_j=a}}
 a_{j-1}\cdots a_1\,a_l\cdots a_{j+1}.
\]
An empty segment is a trivial path. Extend $\partial_a$ by linearity.

\paragraph{Representation spaces.}
Fix $\mathbf d=(d_i)_{i\in Q_0}\in\mathbb N^{Q_0}$, where $\mathbb N=\{0,1,\ldots\}$. For a condition $P$, let $\mathbf 1_P$ be $1$ if $P$ holds and $0$ otherwise, with $\mathbf 1_U(i)=\mathbf 1_{i\in U}$. We compare dimension vectors coordinatewise and also use $e_i$ for the unit vector at $i$. Thus
\[
 |\mathbf d|=\sum_{i\in Q_0}d_i,\qquad
 \operatorname{supp}(\mathbf d)=\{i\in Q_0:d_i>0\},\qquad
 (e_i)_j=\delta_{ij}.
\]
The matrix space for an arrow $a$ and the space of all representations of dimension $\mathbf d$ are
\[
 M_a(\mathbf d)=\operatorname{Hom}_{\C}(\C^{d_{s(a)}},\C^{d_{t(a)}}),
 \qquad Y_{\mathbf d}=\operatorname{Rep}_{\mathbf d}(Q)
     =\bigoplus_{a\in Q_1}M_a(\mathbf d).
\]
A point $y=(y_a)_a$ gives a left $\C Q$-module $M=\bigoplus_i M_i$ with $M_i=e_iM=\C^{d_i}$ and $a$ acting by $y_a$ on $M_{s(a)}$ and by zero on the other summands. Subrepresentations are precisely the submodules
\[
 N=\bigoplus_i N_i,\qquad N_i\subseteq M_i,\qquad
 y_a(N_{s(a)})\subseteq N_{t(a)}\quad(a\in Q_1).
\]
We write $\dim N=(\dim_\C N_i)_{i\in Q_0}$. The group $G_{\mathbf d}=\prod_{i\in Q_0}\mathrm{GL}_{d_i}(\C)$ acts by $(g\cdot y)_a=g_{t(a)}y_a g_{s(a)}^{-1}$. We impose no nilpotence condition and use no extra torus action. On $Y_{\mathbf d}$ let $f_{\mathbf d}(y)=\Tr W(y)$, the sum of the traces of the cyclic products with their coefficients. For a unital algebra $A$, a subset $E\subseteq A$ and a left $A$-module $M$, write
\[
 (E)=\langle E\rangle=\sum_{e\in E}AeA,\qquad
 \operatorname{Ann}_A M=\{a\in A:am=0\ \text{for every }m\in M\}.
\]
For $m\in M$ put $\operatorname{Ann}_A(m)=\{a\in A:am=0\}$. The ordinary Jacobi algebra and its representation scheme are
\[
 J=\C Q/(\partial_a W:a\in Q_1),\quad
 \operatorname{Jac}_{\mathbf d}(Q,W)
 =\{y\in Y_{\mathbf d}:(\partial_a W)(y)=0\ \forall a\in Q_1\}.
\]
Differentiating the trace in the arrow matrices identifies this scheme with $\operatorname{Crit}(f_{\mathbf d})=\{df_{\mathbf d}=0\}$. Write $\mathfrak M_{\mathbf d}=[Y_{\mathbf d}/G_{\mathbf d}]$ for the stack of representations. Its Jacobi substack and the open of simple modules in that substack are
\[
 \mathfrak C_{\mathbf d}=[\operatorname{Jac}_{\mathbf d}(Q,W)/G_{\mathbf d}],\qquad
 \mathfrak C_{\mathbf d}^{\rm simp}
 =\{M\in\mathfrak C_{\mathbf d}: M\ne0,\ \nexists\,0\ne N\subsetneq M\}.
\]

\paragraph{Cuts and equations.}\label{def:cuts}
A \emph{cut} $\cut\subseteq Q_1$ meets each monomial of $W$ exactly once, counting multiplicities. Grouping the arrow spaces by this cut gives
\[
 X_{\mathbf d}=\bigoplus_{a\in Q_1\setminus\cut} M_a(\mathbf d),
 \qquad F_{\mathbf d}=\bigoplus_{c\in\cut} M_c(\mathbf d),
 \qquad Y_{\mathbf d}=X_{\mathbf d}\oplus F_{\mathbf d}.
\]
Write $y=(x,z)$ for the noncut and cut matrices, respectively. For $c\in\cut$ the paths in $\partial_c W$ run from $t(c)$ to $s(c)$ and use only noncut arrows. Hence
\[
 f_{\mathbf d}(x,z)=\sum_{c\in\cut}\Tr\bigl(z_c(\partial_c W)(x)\bigr),\qquad
 Z_{\mathbf d}=\{x\in X_{\mathbf d}:(\partial_c W)(x)=0\text{ for all }c\in\cut\}.
\]
We take $Z_{\mathbf d}$ with its zero scheme structure. It is the representation scheme of the cut algebra $B_\cut=\C(Q\setminus\cut)/(\partial_cW:c\in\cut)$, where $Q\setminus\cut$ retains all vertices and exactly the arrows in $Q_1\setminus\cut$.

\paragraph{Hall product and coefficients.}
We use rational coefficients, with $H^q(K[k])=H^{q+k}(K)$ for cohomological shifts. For an algebraic group $G$ acting on $X$ and a $G$-equivariant complex $K$, we use stack compact supports. Our equivariant Borel--Moore homology has the geometric grading. Suppressing Tate twists, we have
\[
 H^q_{c,G}(X,K)=H_c^q([X/G],K),\qquad
 H_j^{\BM,G}(X)=H_{j-2\dim G}^{\BM}([X/G]).
\]
Here $H_i^{\BM}(\mathfrak X)=H_c^i(\mathfrak X,\Q)^\vee$ on underlying vector spaces, with rational duals taken degree by degree. For a function $f$, let $\phi_f$ denote vanishing cycles on the zero fiber, extended by zero. Put $\varphi_f=\phi_f\Q[-1]$, so $\varphi_0=\Q$. The critical cohomological Hall algebra (CoHA) is
\begin{equation}\label{eq:def}
\HH=\bigoplus_{\mathbf d}\HH_{\mathbf d}\,,\qquad
\HH_{\mathbf d}=H^*_{c,G_{\mathbf d}}(Y_{\mathbf d},\varphi_{f_{\mathbf d}})^\vee\,.
\end{equation}
The stack $\mathfrak E_{\mathbf a,\mathbf b}$ parametrizes short exact sequences $0\to A\to M\to B\to0$ with $\dim A=\mathbf a$ and $\dim B=\mathbf b$. We write $*$ for the Hall product of~\cite[Sections 3.1--3.2]{D} with subobject first. Its correspondence is
\[
 \mathfrak M_{\mathbf a}\times\mathfrak M_{\mathbf b}
 \xleftarrow{\ (A,B)\ }\mathfrak E_{\mathbf a,\mathbf b}
 \xrightarrow{\ M\ }\mathfrak M_{\mathbf a+\mathbf b},
 \qquad *\colon\HH_{\mathbf a}\otimes\HH_{\mathbf b}\to\HH_{\mathbf a+\mathbf b}.
\]
The two maps retain the indicated terms. We use complex Thom orientations with no extra sign twist and suppress virtual shifts and Tate twists except in degree and weight comparisons. We retain the dimension grading. The quiver Euler form $\chi_Q(\mathbf a,\mathbf b)=\sum_i a_i b_i-\sum_{\alpha:i\to j} a_i b_j$ need not be symmetric. In equivariant Borel--Moore homology $[L]\in H_{2m}^{\BM,G}(L)$ for a complex $G$-representation $L$ of dimension $m$.

The coefficient ring in dimension $\mathbf d$ is
\[
 R_{\mathbf d}=H^*(BG_{\mathbf d},\Q)
   =\bigotimes_i\Q[x_{i1},\ldots,x_{id_i}]^{\mathfrak S_{d_i}}.
\]
The variables $x_{iu}$, $1\le u\le d_i$, are the Chern roots of the universal bundle at vertex $i$, permuted by the symmetric group $\mathfrak S_{d_i}$. Thus $\deg_{\rm pol}x_{iu}=1$ and $\deg_{\rm coh}x_{iu}=2$. For a rank-$r$ bundle $V$ with roots $z_1,\ldots,z_r$ we use $c_s(V)=\sum_{h=0}^r c_h(V)s^h=\prod_{h=1}^r(1+z_hs)$. Equivariant cap product gives $R_{\mathbf d}\otimes\HH_{\mathbf d}\to\HH_{\mathbf d}$, $u\otimes v\mapsto u\cap v$.

\paragraph{Indecomposables.}\label{def:indecomposables}
For a bilinear map $\beta:V_1\times V_2\to W$ over $\Q$ and subspaces $U_i\subseteq V_i$, we use
\[
 \beta(U_1,U_2)=\operatorname{span}_{\Q}\{\beta(u_1,u_2):u_i\in U_i\}.
\]
This convention applies to products $U_1U_2$, brackets $[U_1,U_2]$ and the Hall product. In an ordinary unital algebra $U^0=\Q 1$ and $U^{j+1}=U^jU$ for a subspace $U$. The empty word is the unit $1\in\HH_{\mathbf0}=\Q$. For subspaces $U,V\subseteq\HH$ and $j\ge0$ put
\[
 U*V=\operatorname{span}_{\Q}\{u*v:(u,v)\in U\times V\},\qquad
 U^{*0}=\Q 1,\qquad U^{*(j+1)}=U^{*j}*U .
\]
Set $\HH_+=\bigoplus_{\mathbf d\ne0}\HH_{\mathbf d}$ and $\HH_+^2=\HH_+*\HH_+$. The graded space of indecomposables and its support are
\[
 \PPi=\HH_+/\HH_+^2=\bigoplus_{\mathbf d\ne0}\PPi_{\mathbf d},
 \qquad \operatorname{Supp}\PPi=\{\mathbf d\in\mathbb N^{Q_0}:\PPi_{\mathbf d}\ne0\}.
\]
Here $\PPi_0=0$ and, for $\mathbf d\ne0$,
\[
 \PPi_{\mathbf d}=\HH_{\mathbf d}\Big/
 \sum_{\substack{\mathbf a+\mathbf b=\mathbf d\\ \mathbf a,\mathbf b\ne0}}
 \HH_{\mathbf a}*\HH_{\mathbf b}.
\]
The coefficient action descends to this quotient. For $\mathbf a+\mathbf b=\mathbf d$ let $\operatorname{res}_{\mathbf a,\mathbf b}:R_{\mathbf d}\to R_{\mathbf a}\otimes R_{\mathbf b}$ be restriction along the block diagonal inclusion of groups. If $\operatorname{res}_{\mathbf a,\mathbf b}(c)=\sum_\nu c'_\nu\otimes c''_\nu$, the projection formula on the flag stack gives, for $u\in\HH_{\mathbf a}$ and $v\in\HH_{\mathbf b}$,
\begin{equation}\label{eq:coeffdesc}
 c\cap(u*v)=\sum_\nu(c'_\nu\cap u)*(c''_\nu\cap v).
\end{equation}
Indeed the middle vertex bundles are extensions of the two outer ones. Thus $(\HH_+^2)_{\mathbf d}$ is an $R_{\mathbf d}$-submodule and $c\cdot[w]=[c\cap w]$ for $w\in\HH_{\mathbf d}$.

For a product $\diamond$ with unit $1$, write $v^{\diamond0}=1$, $v^{\diamond(k+1)}=v^{\diamond k}\diamond v$ and
\[
 \langle E\rangle_\diamond=\operatorname{span}_\Q
 \{v_1\diamond\cdots\diamond v_k:k\ge0,\ v_j\in E\}
\]
for the unital subalgebra generated by $E$. At a vertex put $x_i=x_{i1}$, the first Chern class of the standard character of $\mathrm{GL}_1$. Set
\[
 e_{i,k}=x_i^k\in\HH_{e_i}=\Q[x_i]\quad(k\ge0),\qquad
 \sph=\langle e_{i,k}:i\in Q_0,\ k\ge0\rangle_*,\qquad
 \sph_{\mathbf d}=\sph\cap\HH_{\mathbf d}.
\]
We call the $e_{i,k}$ vertex letters and $\sph$ the spherical subalgebra. For a loopless quiver the potential vanishes on modules supported at a single vertex, so we write $1_{he_i}=1\in R_{he_i}=\HH_{he_i}$ for the constant class in dimension $he_i$, $h\ge1$. A family is a sequence $(u^k\cap v)_{k\ge0}$ for $v\in\HH_{\mathbf d}$ and a specified $u\in R_{\mathbf d}$ of polynomial degree one. We usually write $u^kv$ for this coefficient action. A Hall power $v^{*k}$ belongs to $\HH_{k\mathbf d}$.
\paragraph{The surface and the tilting bundle.}

Let $S$ be a smooth connected projective complex surface with canonical bundle $K_S$ and $T=\bigoplus_{i=1}^n T_i$ a tilting bundle with pairwise nonisomorphic indecomposable summands, $n\ge2$. We call the bundle basic because the summands are pairwise nonisomorphic. Our conventions are
\[
 \operatorname{thick}(T)=D^b(\operatorname{Coh} S),\quad
 \operatorname{Ext}^{>0}_S(T,T)=0,\quad
 E_i=T_i^\vee,\quad \rr=(r_i)_{i\in Q_0},\quad r_i=\rank T_i>0.
\]
Here $\operatorname{thick}(T)$ is the triangulated subcategory generated by $T$ and closed under direct summands. Let $B=\operatorname{End}_S(T)^{\rm op}$. Write $e_i$ also for the idempotent $T\twoheadrightarrow T_i\hookrightarrow T$ corresponding to the trivial path at $i$. Let $\operatorname{rad}B=\bigcap_L L$, where $L$ ranges over the maximal left ideals of $B$. The Gabriel quiver $Q'$ has vertices $Q_0$ and arrows from $i$ to $j$ given by a basis of $e_j(\operatorname{rad}B/(\operatorname{rad}B)^2)e_i$. We assume $B$ is directed, meaning that $Q'$ is acyclic.

\paragraph{Two ways to specify the input.}\label{def:minimal}
Lift these arrow bases to the radical to obtain a presentation $\C Q'\twoheadrightarrow B$. Write
\[
 \mathfrak m=(a\mid a\in Q'_1),\qquad I_B=\ker(\C Q'\to B)\subseteq\mathfrak m^2 .
\]
Choose a list of relations $R_c$ generating $I_B$, each with fixed endpoints. The presentation is \emph{minimal} if their images form a basis of
\[
 I_B/(\mathfrak m I_B+I_B\mathfrak m)
   =\bigoplus_{i,j\in Q_0} e_j\bigl(I_B/(\mathfrak m I_B+I_B\mathfrak m)\bigr)e_i .
\]
We require minimality and the vanishing
\begin{equation}\label{eq:van}
 \operatorname{Ext}^q_S(T,T\otimes K_S^{-1})=0\qquad(q>0).
\end{equation}
Proposition~\ref{prop:test} shows that these two conditions together are equivalent to the matrix test below.

For each $R_c$ from $i$ to $j$ add an arrow $c:j\to i$. Denote the set of new arrows by $\cut_0$. The resulting quiver $Q$ has the same vertices as $Q'$ and satisfies
\[
 B=B_{\cut_0}=\C Q'/(R_c:c\in\cut_0),\qquad Q_1=Q'_1\sqcup\cut_0,\qquad
 W=\sum_{c\in\cut_0}cR_c,\qquad \partial_c W=R_c.
\]
Write $Q'_1(i,j)$ and $\cut_0(j,i)$ for the indicated arrows with the specified endpoints, in source--target order. Define the path, arrow and relation matrices by
\[
 C_{ij}=\dim_{\C}e_jBe_i,\qquad U_{ij}=\#Q'_1(i,j),\qquad
 V_{ij}=\#\cut_0(j,i).
\]
The matrix test, with $1$ denoting the identity, is
\begin{equation}\label{eq:matrix}
 C(1-U+V)=1\,.
\end{equation}

\paragraph{Degrees.} Under dimensional reduction~\cite[Appendix A]{D}, after removing the cut factor by the Thom isomorphism, a class $\xi\in H^{\BM,G_{\mathbf d}}_j(Z_{\mathbf d})$ has two useful degrees. The first is the grading in a fixed component, the second the homological degree on the quotient stack.
\[
 \deg_{\rm pol}\xi=\dim X_{\mathbf d}-j/2,\qquad
 \deg_{\rm st}\xi=j-2\dim G_{\mathbf d}.
\]
For a graded space $L$ with finite-dimensional pieces put $\operatorname{Hilb}_z L=\sum_d(\dim_\Q L_d)z^d$. Unless stated otherwise we use the component grading.

\paragraph{The rank component.}
Let $\pi:K_S^\times=\operatorname{Tot}(K_S)\setminus S\to S$ denote the complement of the zero section with its projection. Write $t=c_1(\mathcal L_{\rm sc})$ for the first Chern class of the universal line on the classifying stack $B\C^*$ of the diagonal scalars. The rank ray in the dimension lattice is $\mathbb N\rr=\{m\rr:m\ge0\}$. For the original cut $\cut_0$ set
\[
 c_\rr=\dim F_\rr=\sum_{c\in\cut_0}r_{s(c)}r_{t(c)},\qquad \HH^{(\rr)}=\bigoplus_{m\ge0}\HH_{m\rr}.
\]

\begin{main}[Minimal generators and ampleness]\label{th:generators}
Let $S$ be a smooth connected projective complex surface and $T=\bigoplus_{i=1}^nT_i$ a basic directed tilting bundle with $n\ge2$ and~\eqref{eq:van}. Form $(Q,W)$ from a minimal presentation of $\operatorname{End}_S(T)^{\rm op}$ as above. Then
\[
 -K_S\ \text{is ample}
 \quad\Longleftrightarrow\quad
 \operatorname{Supp}\PPi=\{e_i:i\in Q_0\}\cup\{\rr\}.
\]
In the ample case the nonzero components are
\[
 \PPi_{e_i}=\Q[x_i],\qquad
 \PPi_\rr\simeq\Q[t]\otimes H^{\rm even}(K_S^\times,\Q),
 \qquad \deg_{\rm pol}(t^j H^{2s})=c_\rr-1+j+s .
\]
The vertex classes $e_{i,k}=x_i^k$ for $i\in Q_0$, $k\ge0$, and homogeneous lifts of $t^j\alpha$, for $j\ge0$ and $\alpha$ in a homogeneous basis of $H^{\rm even}(K_S^\times,\Q)$, form a minimal homogeneous generating set.
\end{main}

Theorems~\ref{th:rank} and~\ref{th:gen} establish the classification in the ample case. Theorem~\ref{th:ample} proves the converse by producing a new family of generators from a curve of anticanonical degree zero. The next three main theorems assume that $S$ is del Pezzo, that is, that $-K_S$ is ample. Its degree is $\deg S=K_S^2=\int_S c_1(K_S)^2$.
\subsection{The polynomial shuffle realization}\label{sec:shstatement}

We use the ordinary shuffle product on $\Sh(Q)=\bigoplus_{\mathbf d}R_{\mathbf d}$ from~\cite[Section 2.4, Theorem~2]{KS}. For $p\in R_{\mathbf a}$ and $q\in R_{\mathbf b}$, $p\star_Q q\in R_{\mathbf a+\mathbf b}$. Sum once over the decompositions into two blocks $X=(X_i)_i$ and $Y=(Y_i)_i$ of labeled roots with
\[
 X_i\sqcup Y_i=\{x_{iu}:1\le u\le a_i+b_i\},\qquad |X_i|=a_i,\quad |Y_i|=b_i.
\]
We use no factorials in the product
\begin{equation}\label{eq:ordinary}
 (p\star_Q q)(X\cup Y)=
 \sum_{X,Y}p(X)q(Y)
 \frac{\displaystyle\prod_{\alpha:i\to j}
                \prod_{x\in X_i,\,y\in Y_j}(y-x)}
      {\displaystyle\prod_i\prod_{x\in X_i,\,y\in Y_i}(y-x)}\,.
\end{equation}
The notation on the left denotes the full set of roots at each vertex. Alternation cancels the denominators. We use $\star_Q$ to distinguish this operation from the product on the surface.

For a cut let $\iota_{\mathbf d}:Z_{\mathbf d}\times F_{\mathbf d}\hookrightarrow Y_{\mathbf d}$ be the closed inclusion. Define $\lambda=\bigoplus_{\mathbf d}\lambda_{\mathbf d}$ by the composites
\begin{equation}\label{eq:ambient}
 \lambda_{\mathbf d}\colon\HH_{\mathbf d}\xrightarrow{\ \sim\ }
 H_*^{\BM,G_{\mathbf d}}(Z_{\mathbf d}\times F_{\mathbf d})
 \xrightarrow{\ (\iota_{\mathbf d})_*\ }H_*^{\BM,G_{\mathbf d}}(Y_{\mathbf d})=R_{\mathbf d}\,.
\end{equation}
The first map is dimensional reduction. The last equality uses cap product with the fundamental class.

\paragraph{The point class.}

Return to the ample case of Theorem~\ref{th:generators}. Choose an order $\prec$ in which the arrows of $Q'$ ascend. A rotation moves the last vertex $k$ to the front and replaces $E_k$ by $E_k\otimes K_S$. At each step the new cut and the new bundles are given by
\[
 \cut_{\prec}=\{a\in Q_1:t(a)\prec s(a)\},\qquad T_i=E_i^\vee.
\]
Here $\prec$ denotes the current order. We keep the vertex labels, $(Q,W)$ and $\rr$ fixed and use $B,Q',\cut_0$ for the data in the current order.

\paragraph{Weights and point modules.}
For $\theta\in\mathbb R^{Q_0}$ we evaluate the weight on all vectors, including zero. We define the slope only for nonzero dimension vectors. Thus
\[
 \theta(\mathbf d)=\sum_i\theta_i d_i,\qquad
 \mathbf d^\perp=\{\eta\in\mathbb R^{Q_0}:\eta(\mathbf d)=0\},\qquad
 \mu_\theta(\mathbf d)=\frac{\theta(\mathbf d)}{|\mathbf d|}\quad(\mathbf d\ne0).
\]
For $M\ne0$ write $\mu_\theta(M)=\mu_\theta(\dim M)$. A nonzero module $M$ is semistable if $\mu_\theta(N)\le\mu_\theta(M)$ for every $0\ne N\subsetneq M$, and stable if all these inequalities are strict. For $\theta\in\mathbf d^\perp$ the semistability inequalities reduce to $\theta(\dim N)\le0$. We use
\[
 \theta\text{ generic in }\mathbf d^\perp
 \ \Longleftrightarrow\
 \ker\theta\cap\mathbb Z^{Q_0}=\Q\mathbf d\cap\mathbb Z^{Q_0}.
\]
A superscript $\theta\text{-}\mathrm{ss}$ denotes the semistable locus for the indicated quiver.

For $p\in S$ let $k(p)$ be the skyscraper sheaf. Precomposition gives the left $B$-module
\[
 P_p=\operatorname{Hom}_S(T,k(p)),\qquad
 e_iP_p=E_i|_p,\qquad \dim P_p=\rr .
\]
Choosing bases gives a point of $Z_\rr$. A cut has stable point modules if some $\theta\in\rr^\perp$ satisfies $\theta(\dim N)<0$ for every $p\in S$ and every $0\ne N\subsetneq P_p$.

By Theorem~\ref{th:rank} there is a rotation with stable point modules. Choose such a rotation. Define the point locus class by
\[
 L_T=\overline{\{x\in Z_\rr:x\simeq P_p\text{ for some }p\in S\}}_{\rm red},
 \qquad q_T=(L_T\hookrightarrow X_\rr)_*[L_T]\in R_\rr .
\]
Here the bar takes the closure inside $Z_\rr$ and $[L_T]$ is its equivariant fundamental class. Proposition~\ref{prop:restrict} and~\eqref{eq:series} give
\[
 \deg_{\rm pol}q_T=\operatorname{codim}_{X_\rr}L_T=c_\rr-1
 =\tfrac12(\dim Y_\rr-\dim G_\rr)-1 .
\]

Within $R_\rr$ the notation $R_\rr q_T=\{u q_T:u\in R_\rr\}$ uses ordinary polynomial multiplication. In~\eqref{eq:realization} the angle brackets generate a unital subalgebra from the indicated subspaces under the shuffle product.

\begin{main}[Shuffle realization]\label{th:full}
Let $S,T,Q,W$ satisfy the hypotheses of Theorem~\ref{th:generators} and assume that $-K_S$ is ample. The maps~\eqref{eq:ambient} are independent of the cut and give an injective homomorphism of dimension-graded algebras. For $q_T$ computed in any rotation with stable point modules, the image is
\begin{equation}\label{eq:realization}
 \lambda(\HH)=\big\langle\,R_{e_i}\ (i\in Q_0),\ R_\rr q_T\,\big\rangle_{\star_Q}
 \ \subseteq\ \Sh(Q)\,.
\end{equation}
Each $\lambda_{\mathbf d}$ is $R_{\mathbf d}$-linear and takes component degree to polynomial degree. The spherical subalgebra maps onto the shuffle subalgebra generated by the $R_{e_i}$.
\end{main}

Thus one equivariant cycle and the vertex classes determine the algebra in all dimensions. For the initial plane cut in Figure~\ref{fig:cuts}, $L_T=Z_\delta$ is the determinantal variety in the opening example (Sections~\ref{sec:class} and~\ref{sec:flags}). The proof in Sections~\ref{sec:push}--\ref{sec:degree} uses Theorems~\ref{th:rank} and~\ref{th:gen}. The main issue is to exclude classes killed by pushforward before inverting any differences of roots.

The image $\mathcal J_{\mathbf d}=\lambda_{\mathbf d}(\HH_{\mathbf d})$ is an ideal of $R_{\mathbf d}$ under ordinary polynomial multiplication. With $\Q=R_{\mathbf d}/(R_{\mathbf d})_{>0}$ and $b$ the internal polynomial degree, its graded Betti numbers
\[
 \beta_{a,b}(\mathcal J_{\mathbf d})
   =\dim_\Q\operatorname{Tor}^{R_{\mathbf d}}_a(\mathcal J_{\mathbf d},\Q)_b
\]
recover the weights of the Borel--Moore homology of $Z_{\mathbf d}$ by Proposition~\ref{prop:weights}. In particular this homology has an odd class exactly when the support of $\mathbf d$ contains a directed cycle (Corollary~\ref{cor:odd}). Proposition~\ref{prop:localideal} gives the local factorization of the ideal at a configuration of Chern roots.
\subsection{The vertex quotient and normal forms}\label{sec:quotientintro}

In the ample case, choose a homogeneous basis $\mathcal B_\rr$ of $\PPi_\rr$ as in Theorem~\ref{th:generators}. A \emph{rank generator} is a chosen lift $v_b$ of a basis element $b$,
\[
 v_b\in\HH_\rr,\qquad v_b+(\HH_+^2)_\rr=b\in\mathcal B_\rr .
\]
We call its occurrence in a word an additional letter. A lift need not be homogeneous in polynomial degree unless specified.

Let $\sph_+$ denote the positive part of the spherical subalgebra. The vertex ideal $\mathfrak v$ and its components are
\[
 \sph_+=\sph\cap\HH_+,\qquad
 \mathfrak v=\HH*\sph_+*\HH=\sum_{i\in Q_0}\HH*\HH_{e_i}*\HH,
 \qquad \mathfrak v_{\mathbf d}=\mathfrak v\cap\HH_{\mathbf d}.
\]
By Theorem~\ref{th:generators}, $\sph_+$ is spanned by nonempty words consisting entirely of vertex letters, and $\mathfrak v$ by words containing at least one vertex letter. In dimension $\rr$ a rank generator leaves no room for a second letter of positive dimension. Since $\rr$ has at least two positive entries,
\[
 \sph_\rr=\mathfrak v_\rr=(\HH_+^2)_\rr,\qquad
 (\HH/\mathfrak v)_\rr=\PPi_\rr .
\]

Put $I=c_1(K_S)H^*(S,\Q)$. Pullback identifies $H^{\rm even}(K_S^\times,\Q)$ with the quotient ring below by the Gysin sequence~\eqref{eq:gysin}. We use the identification of $\PPi_\rr$ by restriction to the simple Jacobi locus in~\eqref{eq:high}. In the formulas below, the mode $n\in\mathbb N$ is independent of the number of vertices.
\[
 \AS=H^*(S,\Q)/I=\Q\oplus H^2(S,\Q)/\Q c_1(K_S),\qquad
 p_n(\alpha)=t^n\pi^*\alpha\in\PPi_\rr
 \quad(n\ge0,\ \alpha\in\AS).
\]
Here $\pi^*\alpha$ denotes the pullback of any representative. In this notation $\lambda_\rr^{-1}(q_T)$ has image $p_0(1)\in\PPi_\rr$, corresponding to $1\otimes 1$ under~\eqref{eq:high}. The degree-two summand of $\AS$ has square zero. 
For any commutative unital $\Q$-algebra $A$ and formal variables $z,\xi$, define the Lie algebra of positive Poisson symbols by
\[
 \wl(A)=\bigoplus_{a\ge1}\wl(A)_a,\qquad
 \wl(A)_a=\bigoplus_{n\ge0} z^a\xi^n A,\qquad
 D_{a,n}(\alpha)=z^a\xi^n\alpha .
\]
Here $a$ is the length, and $n$ is the mode for both $p_n$ and $D_{a,n}$. For $\alpha,\beta\in A$, $a,b\ge1$ and $n,l\ge0$ the bracket is
\begin{equation}\label{eq:liebracket}
 [D_{a,n}(\alpha),D_{b,l}(\beta)]=(nb-al)D_{a+b,n+l-1}(\alpha\beta),
\end{equation}
with zero understood for $n=l=0$. This is the Poisson bracket determined by $\{\xi,z\}=z$ and central coefficients. Write $T_\Q(V)=\bigoplus_{m\ge0}V^{\otimes m}$ for the tensor algebra of a $\Q$-vector space $V$. We write $\Sym^m V=(V^{\otimes m})_{\mathfrak S_m}$ for the quotient identifying tensors that differ by a permutation of the factors, and $\Sym V=\bigoplus_{m\ge0}\Sym^m V$. The universal enveloping algebra of a Lie algebra $\mathfrak l$ is
\[
 U(\mathfrak l)=T_\Q(\mathfrak l)\big/\langle x\otimes y-y\otimes x-[x,y]:x,y\in\mathfrak l\rangle .
\]

For an algebra epimorphism $\Pi:H\to B$, a section is an algebra map $\sigma:B\to H$ satisfying $\Pi\circ\sigma=\operatorname{id}_B$.

Take $A=\AS$. Choose a homogeneous basis $\mathcal B$ of $\AS$ containing $1$ and take $\mathcal B_\rr=\{p_n(\alpha):n\ge0,\ \alpha\in\mathcal B\}$. Totally order the basis $\{D_{a,n}(\alpha):a\ge1,\ n\ge0,\ \alpha\in\mathcal B\}$ of $\wl(\AS)$. Choose homogeneous lifts $X_{D_{1,n}(\alpha)}\in\HH_\rr$ of $p_n(\alpha)$. With $[u,v]=u*v-v*u$ in $\HH$, define the remaining lifts $X_{D_{a,n}(\alpha)}\in\HH_{a\rr}$ recursively by
\begin{equation}\label{eq:liftrec}
 X_{D_{a+1,n}(\alpha)}
 =\frac{[X_{D_{a,n+1}(\alpha)},X_{D_{1,0}(1)}]}{n+1}
 \qquad(a\ge1,\ n\ge0).
\end{equation}

\begin{main}[The vertex quotient and its nonsplitting]\label{th:quotient}
Under the hypotheses of Theorem~\ref{th:full}, there is an algebra isomorphism
\[
 U\bigl(\wl(\AS)\bigr)\ \xrightarrow{\ \sim\ }\ \HH/\mathfrak v,
 \qquad D_{1,n}(\alpha)\longmapsto p_n(\alpha).
\]
The quotient map $\Pi:\HH\to\HH/\mathfrak v$ admits no algebra section, even without a grading or filtration condition. The ordered products
\[
 X_{b_1}*\cdots * X_{b_j},\qquad b_1\le\cdots\le b_j,\quad j\ge0 ,
\]
including the empty product $1$, form a basis of $\HH$ both as a left and as a right $\sph$-module.
\end{main}

The abstract presentation of Section~\ref{sec:abstractsymbols} supplies the relations used in Lemma~\ref{lem:lieupper}. Theorems~\ref{th:powers} and~\ref{th:lie} identify the algebra of symbols arising from the filtration by the number of additional letters. Theorem~\ref{th:normal} lifts its Poincar\'e--Birkhoff--Witt basis to the full algebra, and Theorem~\ref{th:nosplit} rules out a multiplicative section. This leaves the problem of computing the corrections to the symbol relations.
\subsection{Defining relations and the optimal cubic bound}

Keep the basis $\mathcal B$ of $\AS$ fixed. Let $\mathcal F$ be the free associative $\Q$-algebra on vertex letters $u_{i,k}$ and additional letters $y_{n,\alpha}$, where $i\in Q_0$, $k,n\ge0$ and $\alpha\in\mathcal B$. For the quotient $\HH_\rr\twoheadrightarrow\PPi_\rr$ choose any lifts $Y_n(\alpha)\mapsto p_n(\alpha)$. They need not be homogeneous in polynomial degree. Put
\[
 \varepsilon:\mathcal F\longrightarrow\HH,\qquad
 u_{i,k}\longmapsto e_{i,k},\qquad
 y_{n,\alpha}\longmapsto Y_n(\alpha),\qquad
 \mathcal I=\ker\varepsilon .
\]
For a word $\omega=\omega_1\cdots\omega_s$ in these letters set
\[
 \ell_y(\omega)=\#\{h:\omega_h\text{ is an additional letter}\},\quad
 F_j\mathcal F=\operatorname{span}_\Q\{\omega:\ell_y(\omega)\le j\}\quad(j\ge0).
\]
The filtration counts only additional letters. Thus $F_0\mathcal F=\mathcal T=\Q\langle u_{i,k}: i\in Q_0,\ k\ge0\rangle$ is the free algebra on the vertex letters, and $\varepsilon(\mathcal T)=\sph$.

\begin{main}[Defining relations]\label{th:optimal}
Under the hypotheses of Theorem~\ref{th:full}, for every choice of these lifts,
\[
 \mathcal I=(\mathcal I\cap F_3\mathcal F),
 \qquad
 \mathcal I\ne(\mathcal I\cap F_2\mathcal F).
\]
\end{main}

For the lifts in~\eqref{eq:chosenY}, Theorem~\ref{th:finite} gives explicit relations. Besides the vertex relations of Theorem~\ref{th:colon}, they are obtained from mixed commutation rules and quadratic and cubic relations among symbols. In each case the corresponding expression $\mathcal E$ in the free algebra evaluates into $\sph$, so we impose
\[
 \mathcal E-w_{\mathcal E}=0,\qquad
 w_{\mathcal E}\in\mathcal T,\qquad
 \varepsilon(w_{\mathcal E})=\varepsilon(\mathcal E).
\]
The correction $w_{\mathcal E}$ is unique modulo $\ker(\varepsilon|_{\mathcal T})$. For fixed input data finitely many initial values determine all corrections modulo this ideal. The presentation itself has infinitely many relations. Theorem~\ref{th:cubic} identifies the indispensable cubic classes. Changing lifts adds vertex polynomials, a substitution preserving every $F_j\mathcal F$ in both directions.
\par\endgroup
\subsection{Five toric models and their shuffle algebras}

Let~$S$ be a smooth toric del Pezzo surface over~$\C$. Write~$\FF_0=\PP^1\times\PP^1$, let~$\FF_1$ be the blow-up of~$\PP^2$ at one point, and let~$\dP_2,\dP_3$ denote the blow-ups at two distinct points and three noncollinear points, respectively. Figure~\ref{fig:cuts} gives the quivers with potential for~$\operatorname{Tot}(K_S)$ from~\cite[Sections 3--7, equations (3), (5), (6), (11), (15)]{X}. We call $\PP^2$ the plane and $\FF_0$ the square. Throughout, lists of five models follow the order $\PP^2,\FF_0,\FF_1,\dP_2,\dP_3$.

In each initial model the rank vector is $\delta=(1,\ldots,1)$. Mutating the presentation may change this vector. Mutation $\mu_k$ at a vertex $k$ adds an arrow for every path of length two through $k$, reverses the incident arrows and cancels opposite pairs. For these presentations the new rank vector $\rr'$ is given by
\[
 r'_i=r_i\quad(i\ne k),\qquad
 r'_k=\sum_{a\in Q_1:\,t(a)=k}r_{s(a)}-r_k .
\]
Section~\ref{sec:exchange} specifies the operation on the potential and proves this formula in~\eqref{eq:rankchange}.

Figure~\ref{fig:mutation} shows how quickly the first failure of spherical generation moves. A mutation at $2$ creates nine arrows from $1$ to $3$. Three cancel against the old arrows from $3$ to $1$. Mutation at $1$ then leaves $3\cdot6-3=15$ arrows from $2$ to $3$. The successive total dimensions are $3,4,8$, and the least polynomial degrees of the additional generators are $2,5,29$, respectively.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\refstepcounter{figure}\label{fig:mutation}
\begin{tikzpicture}
\foreach \x/\name/\ranklist in {-5.45/a/{1,1,1},0/b/{1,2,1},5.45/c/{5,2,1}}{
 \node[qvertex] (\name1) at (\x-1.33,-.94) {1};
 \node[qvertex] (\name2) at (\x,1.1) {2};
 \node[qvertex] (\name3) at (\x+1.33,-.94) {3};
 \node at (\x,-1.84) {$\rr=(\ranklist)$};
}
\draw[qedge] (a1) -- node[qlab,above left] {$3$} (a2);
\draw[qedge] (a2) -- node[qlab,above right] {$3$} (a3);
\draw[qedge] (a3) -- node[qlab,below] {$3$} (a1);
\draw[qedge] (b2) -- node[qlab,above left] {$3$} (b1);
\draw[qedge] (b3) -- node[qlab,above right] {$3$} (b2);
\draw[qedge] (b1) -- node[qlab,below] {$6$} (b3);
\draw[qedge] (c1) -- node[qlab,above left] {$3$} (c2);
\draw[qedge] (c2) -- node[qlab,above right] {$15$} (c3);
\draw[qedge] (c3) -- node[qlab,below] {$6$} (c1);
\node at (-2.725,0) {$\xrightarrow{\ \mu_2\ }$};
\node at (2.725,0) {$\xrightarrow{\ \mu_1\ }$};
\end{tikzpicture}
\par\smallskip
\small Figure \thefigure. Two mutations of the plane quiver. Edge labels are arrow multiplicities. The ranks below each quiver follow the fixed vertex labels.
\end{minipage}
\end{center}

To read off the shuffle generators from Figure~\ref{fig:cuts}, set $R_{Q_0}=R_\delta=\Q[x_1,\ldots,x_n]$. The weight of an arrow $\alpha:i\to j$ is the first Chern class of the character $g\mapsto g_j g_i^{-1}$ of $G_\delta$. Write
\[
 w_\alpha=x_j-x_i,\qquad A=w_a,\quad B=w_b,\quad\ldots,\quad L=w_l
\]
for each letter present. Here $B$ denotes a linear form. Parallel arrows have the same weight. The dashed arrows specify the cut used to compute the equations $\partial_c W=0$.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\refstepcounter{figure}\label{fig:cuts}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[xshift=-5.05cm]
\node[qvertex] (a1) at (-1.52,-1.14) {1};
\node[qvertex] (a2) at (0,1.30) {2};
\node[qvertex] (a3) at (1.52,-1.14) {3};
\draw[qedge] (a1) -- node[qlab,above left=.2mm] {$a,b,c$} (a2);
\draw[qedge] (a2) -- node[qlab,above right=.2mm] {$d,e,f$} (a3);
\draw[qback] (a3) -- node[qlab,below] {$g,h,i$} (a1);
\node at (0,-2.02) {$\PP^2$};
\node[font=\small,inner sep=0pt] at (0,-2.96) {$\begin{aligned} W&=iea+gfb+hdc\\[-2pt]&\quad -hfa-idb-gec\end{aligned}$};
\end{scope}
\begin{scope}
\node[qvertex] (b1) at (-1.25,1.30) {1};
\node[qvertex] (b2) at (1.25,1.30) {2};
\node[qvertex] (b3) at (1.25,-1.14) {3};
\node[qvertex] (b4) at (-1.25,-1.14) {4};
\draw[qedge] (b1) -- node[qlab,above] {$a,b$} (b2);
\draw[qedge] (b2) -- node[qlab,right] {$c,d$} (b3);
\draw[qedge] (b3) -- node[qlab,below] {$e,f$} (b4);
\draw[qback] (b4) -- node[qlab,left] {$g,h$} (b1);
\node at (0,-2.02) {$\FF_0$};
\node[font=\small,inner sep=0pt] at (0,-2.96) {$\begin{aligned} W&=hfca+gedb\\[-2pt]&\quad -gfda-hecb\end{aligned}$};
\end{scope}
\begin{scope}[xshift=5.05cm]
\node[qvertex] (c1) at (-1.25,1.30) {1};
\node[qvertex] (c2) at (1.25,1.30) {2};
\node[qvertex] (c3) at (1.25,-1.14) {3};
\node[qvertex] (c4) at (-1.25,-1.14) {4};
\draw[qedge] (c1) -- node[qlab,above] {$a$} (c2);
\draw[qedge] (c1) -- node[qlab,pos=.24,right=1.7mm] {$b$} (c3);
\draw[qedge] (c2) -- node[qlab,right] {$c,d$} (c3);
\draw[qedge] (c3) -- node[qlab,below] {$e,f,g$} (c4);
\draw[qback] (c4) -- node[qlab,left=.55mm] {$h,i$} (c1);
\draw[qback] (c4) -- node[qlab,pos=.24,right=1.7mm] {$j$} (c2);
\node at (0,-2.02) {$\FF_1$};
\node[font=\small,inner sep=0pt] at (0,-2.96) {$\begin{aligned} W&=hfda+ieb+jgc\\[-2pt]&\quad -ifca-hgb-jed\end{aligned}$};
\end{scope}
\begin{scope}[xshift=-3.45cm,yshift=-6.18cm]
\node[qvertex] (d1) at (-2.15,.65) {1};
\node[qvertex] (d2) at (0,1.78) {2};
\node[qvertex] (d3) at (2.15,.65) {3};
\node[qvertex] (d4) at (1.38,-1.55) {4};
\node[qvertex] (d5) at (-1.38,-1.55) {5};
\draw[qedge] (d1) -- node[qlab,above left=.1mm] {$a,b$} (d2);
\draw[qedge] (d2) -- node[qlab,above right=.1mm] {$c,d$} (d3);
\draw[qedge] (d3) -- node[qlab,right=1mm] {$e$} (d4);
\draw[qedge] (d3) -- node[qlab,pos=.19,above=1mm] {$f$} (d5);
\draw[qback] (d4) -- node[qlab,pos=.79,above=1mm] {$g$} (d1);
\draw[qedge] (d4) -- node[qlab,below] {$h$} (d5);
\draw[qback] (d5) -- node[qlab,left=.85mm] {$i$} (d1);
\draw[qback] (d5) -- node[qlab,pos=.70,left=1mm] {$j$} (d2);
\draw[qedge] (d2) -- node[qlab,pos=.30,right=1mm] {$k$} (d4);
\node at (0,-2.42) {$\dP_2$};
\node[font=\small,inner sep=0pt] at (0,-3.36) {$\begin{aligned} W&=ifcb+geda+jhk\\[-2pt]&\quad -gkb-jfd-iheca\end{aligned}$};
\end{scope}
\begin{scope}[xshift=3.45cm,yshift=-6.18cm]
\node[qvertex] (e1) at (-1.14,1.65) {1};
\node[qvertex] (e2) at (1.14,1.65) {2};
\node[qvertex] (e3) at (2.4,.05) {3};
\node[qvertex] (e4) at (1.14,-1.55) {4};
\node[qvertex] (e5) at (-1.14,-1.55) {5};
\node[qvertex] (e6) at (-2.4,.05) {6};
\draw[qedge] (e1) -- node[qlab,above] {$a$} (e2);
\draw[qedge] (e2) -- node[qlab,above right=.1mm] {$b$} (e3);
\draw[qedge] (e3) -- node[qlab,below right=.1mm] {$c$} (e4);
\draw[qedge] (e4) -- node[qlab,below] {$d$} (e5);
\draw[qedge] (e5) -- node[qlab,below left=.1mm] {$e$} (e6);
\draw[qback] (e6) -- node[qlab,above left=.1mm] {$f$} (e1);
\draw[qedge] (e1) -- node[qlab,below=1mm] {$g$} (e3);
\draw[qedge] (e2) -- node[qlab,left=1mm] {$h$} (e4);
\draw[qedge] (e3) -- node[qlab,above=1mm] {$i$} (e5);
\draw[qedge] (e4) -- node[qlab,above=1mm] {$j$} (e6);
\draw[qback] (e5) -- node[qlab,right=1mm] {$k$} (e1);
\draw[qback] (e6) -- node[qlab,below=1mm] {$l$} (e2);
\node at (0,-2.42) {$\dP_3$};
\node[font=\small,inner sep=0pt] at (0,-3.36) {$\begin{aligned} W&=fedcba+kig+ljh\\[-2pt]&\quad -leib-fjcg-kdha\end{aligned}$};
\end{scope}
\end{tikzpicture}
\par\smallskip
\small\noindent Figure \thefigure. The five quivers with their potentials. Each letter labels one arrow. Lists indicate parallel arrows and crossings are not vertices. The dashed arrows form the cut $\cut_0$. All solid arrows point from lower to higher vertex labels. The models for $\dP_2$ and $\dP_3$ use phases II and I, respectively.
\end{minipage}
\end{center}

In the order of Figure~\ref{fig:cuts}, the point polynomials $q=q_T$ are
\begin{equation}\label{eq:q}
\begin{array}{c|ccccc}
S & \PP^2 & \FF_0 & \FF_1 & \dP_2 & \dP_3\\ \hline
q & A^2+AD+D^2 & A+E & E^2-BJ & GJ-KD & KL-HI
\end{array}\,.
\end{equation}

For each model, Theorem~\ref{th:full} recovers the whole algebra from this single polynomial and the vertex classes. Sections~\ref{sec:apps}--\ref{sec:finish} verify the presentations and compute the five point classes. After one mutation the point class can have the same degree as a product of vertex classes. In all $3+4+4+5+6=22$ first mutations, the arrows and ranks still determine the line of the point class modulo vertex products (Theorem~\ref{th:fiveexact} and Appendix~\ref{sec:firstchanges}).
\subsection{Ideas of the proofs}

\paragraph{From stability to generators.}
For $\mathbf d\ne0$ and $\theta$ generic in $\mathbf d^\perp$, the ordered product theorem of Davison and Meinhardt describes the kernel of surjective semistable restriction. It is spanned by products of two factors in decreasing slope order (Lemma~\ref{lem:pbw}). For $\mathbf d\notin\Q\rr$ with $|\operatorname{supp}(\mathbf d)|\ge2$, we choose a cut adapted to $\mathbf d$ and seek a weight for which the semistable Jacobi locus is empty. A hypothetical semistable Jacobi module then gives a complex on $S$. The ranks and anticanonical degrees of its two extreme cohomology sheaves force incompatible slope inequalities. A perturbation deals with equality at an endpoint.

On the rank ray choose a cut for which every point module is stable. For $m\ge0$ the stack of length-$m$ sheaves on $S$ assigns to a test scheme $B'$ the groupoid
\[
 \Coh_m(S)(B')=
 \left\{\mathcal E\in\operatorname{Coh}(S\times B')\ \middle|\
 \begin{array}{l}
 \mathcal E\text{ is flat over }B',\\
 \operatorname{length}(\mathcal E_{\bar b})=m\text{ for every geometric }\bar b\to B'
 \end{array}\right\}^{\simeq}
\]
with isomorphisms as arrows. Choose $\theta$ generic in $\rr^\perp$ preserving point stability. With $\mathcal A_0=\Q$, write
\[
 \mathcal A_m=H^*_{c,G_{m\rr}}\bigl(Y_{m\rr}^{\theta\text{-}\mathrm{ss}},
 \varphi_{f_{m\rr}}\bigr)^\vee\quad(m>0),\qquad
 \mathcal B(S)_m=H_*^{\BM}(\Coh_m(S),\Q).
\]
In the composite
\[
 \HH_{m\rr}\xrightarrow{\operatorname{res}}\mathcal A_m
 \xrightarrow[\sim]{\Psi_m}\mathcal B(S)_m,\qquad
 \mathcal R_m=(-1)^{c_\rr\binom{m}{2}}\Psi_m\circ\operatorname{res},
\]
the first map restricts to the semistable open. The second applies dimensional reduction, removes the cut factor by inverse Thom isomorphism and identifies the resulting stack with $\Coh_m(S)$, as in~\eqref{eq:dr}. In length zero both maps are the identity. For the surface Hall product $\star$ the input is the quotient followed by the subobject. The sign in~\eqref{eq:sign} gives
\[
 \mathcal R_{l+m}(u*v)=\mathcal R_m(v)\star\mathcal R_l(u)
 \quad(u\in\HH_{l\rr},\ v\in\HH_{m\rr}).
\]
Thus the maps assemble to an algebra surjection $\HH^{(\rr)}\twoheadrightarrow(\bigoplus_{m\ge0}\mathcal B(S)_m)^{\rm op}$ by Theorem~\ref{th:rank}. In each positive length the kernel is spanned by products in the full algebra whose first factor has positive weight, as in~\eqref{eq:kernel}. The surface algebra is generated in length one by the theorem of Mellit, Minets, Schiffmann and Vasserot~\cite[Theorem~B]{MMSV}. It remains to determine which length-one classes survive modulo vertex products. Restriction to the simple locus gives precisely the even cohomology of $K_S^\times$ with the scalar variable $t$.

\paragraph{Why the comparison is injective.}
A closed embedding into an affine space can send two different cycles to the same class. Section~\ref{sec:push} exhibits this phenomenon for a triangle with two arrows on each side. Suppose instead that the kernel of~\eqref{eq:ambient} is nonzero in our geometric setting, and choose a dimension vector of least total size with this property. Localization on the labeled roots forces the kernel to be supported where all roots coincide. Choose a nonzero kernel class killed by all vertexwise symmetric polynomials in root differences with zero constant term (Lemma~\ref{lem:least}). Independent translations of the slope factors exclude all multislope pieces in the filtration by ordered slope decompositions of Section~\ref{sec:polygon}. Semistable restriction therefore detects the chosen class on the surface.

For the resulting class, the order filtration on the surface Hall algebra (Section~\ref{sec:orderfiltration}) and the number of affine equations give incompatible bounds on the same stack degree $j$,
\[
 \underbrace{j\le -2}_{\text{surface order filtration}}
 \qquad\text{and}\qquad
 \underbrace{j\ge -1}_{\text{purity and successive Gysin boundaries}} .
\]
The contradiction proves injectivity over the original polynomial ring.

\paragraph{Symbols, lifts and corrections.}
Filter words by their number of additional letters. In dimension $m\rr$ the highest possible filtration degree is $m$. Splitting the roots into blocks separates this top layer from the vertex factors. The relations of the surface algebra give a candidate Lie algebra of symbols. To detect its coefficients in every length we evaluate on direct sums of copies of a simple module, varying the point over $K_S^\times$.

Projecting only one block to its top layer shows that the errors in the commutation rules for the lifts lie entirely in $\sph$. The obstruction to a section comes from a different finiteness property. In a fixed dimension vector a shuffle product involves only finitely many decompositions of the roots. A Lie section would violate the resulting finite-rank constraint on commutators. Finally, the minimal cubic relations among the symbols survive modulo the consequences of shorter relations in the full algebra. This is why the cubic bound in Theorem~\ref{th:optimal} is sharp.
\subsection{Relation to earlier work}
\paragraph{Tilting bundles and mutation.} Ballard and Favero relate the global dimension of a tilting endomorphism algebra to an anticanonical twist~\cite[Lemma 2.13 and Theorem 3.4]{BF}. In global dimension two Tomonaga deduces that~$-K_S$ is semiample and big~\cite[Theorem 0.3]{Tom}. Theorem~\ref{th:ample} detects ampleness by restricting Hall classes to simple modules over contracted curves. Qin and Zhang realize del Pezzo surfaces of degree at least three as moduli spaces of stable representations for suitable collections of line bundles~\cite[Theorem 1.3 and Corollary 1.8]{QZ}. Our comparison allows higher ranks and treats sheaves of every finite length.

Bridgeland and Stern relate geometric helices to tilts of Calabi--Yau algebras~\cite[Theorems 1.6 and 1.7]{BS}. De Thanhoffer de Völcsey and Van den Bergh establish nondegeneracy of the associated potentials~\cite[Theorem 4.2.2]{VdB}. We identify the ordinary Jacobi algebra after each graded exchange. Our reflection argument is related to Mou's functors~\cite[Theorem 4.9 and Proposition 4.16]{Mou}. The arithmetic and existence results for three-block collections are due to Karpov and Nogin~\cite[Sections 3--4]{KN}.

\paragraph{Attractor invariants.} Beaujard, Manschot and Pioline study attractor vanishing and the choice of a common cut~\cite[Section 6 and Appendix B]{BMP}. For the predictions of Mozgovoy and Pioline~\cite[Conjectures 6.2--6.5]{MP}, Bousseau, Descombes, Le Floch and Pioline prove the plane formula~\cite[Theorem 1 and Section 5.2]{BDLP}. Le Floch, Pioline and Raj state the square formula and credit Descombes with confirming that the proof extends~\cite[(1.4) and footnote 6]{LPR}. Xing gives a unified statement and proofs for five toric models~\cite[Theorem 1.1, Lemma 2.1 and Sections 3--8]{X}. Our question concerns the quotient by Hall products. For the five initial presentations, $\rr=\delta=(1,\ldots,1)$ and Theorem~\ref{th:generators} gives $\PPi_\delta\ne0$ and $\PPi_{m\delta}=0$ for every $m\ge2$. After mutation the same assertion holds along the new rank ray, which can differ from the diagonal. We prove~\eqref{eq:empty} using rank and degree on the surface, then apply the ordered product theorem of Davison and Meinhardt~\cite[Theorem D]{PBW}.

\paragraph{Comparison of products.} Davison gives dimensional reduction for a cut~\cite[Appendix A]{D}. His comparison of the two reductions of a pairing of rank~$b$ gives the sign~$(-1)^b$~\cite[Lemma 4.1 and Theorem 4.4]{DavSign}. In the preprojective case Yang and Zhao absorb the product sign by a binomial rescaling~\cite[Theorem A(2)]{YZSign}. For general cuts see~\cite[Appendix A, Theorem A.2]{YZ}. On our semistable opens the omitted block has rank~$c_{\rr}lm$ for lengths~$l,m$. Lemma~\ref{lem:gysin} identifies its contribution with a signed Thom pullback with supports, even for excess zeros. This gives the surface product of Mellit, Minets, Schiffmann and Vasserot with the flag order reversed~\cite[Section 1.3]{MMSV}.

\paragraph{Shuffle algebras.} Kontsevich and Soibelman give the zero-potential shuffle formula~\cite[Section 2.4]{KS}. Botta and Davison construct the comparison for symmetric quivers and recall the embedding for tripled quivers with additional weights~\cite[Section 4.4, Propositions 4.4--4.6]{BD}. In the symmetric setting Jindal and Negu\c{t} prove strictness for a perverse filtration assuming injectivity~\cite[Proposition 3.18]{JN}. They also describe the loop-nilpotent algebra for tripled quivers with suitable weights~\cite[Theorem 1.1]{JNNil}. Davison uses the comparison homomorphism for loopless quivers with quasihomogeneous potential~\cite[proof of Proposition 3.5]{DM}.

For our possibly nonsymmetric quivers, the surface order filtration~\cite[Sections 3.3 and 7.6]{MMSV} bounds the degree of a kernel class supported on the small diagonal. Successive Gysin boundaries and the affine fiber of the potential give the opposite bound. Theorem~\ref{th:full} thus identifies the equivariant module in the purity argument of Franz and Weber~\cite[Theorem 1.6]{FW} with the full shuffle ideal. Its graded resolution records weights and homological degrees.

In localized~$K$-theory Negu\c{t} describes the shuffle image for shrubby quivers on a torus~\cite[Corollary 1.18]{Neg}. For Laurent shuffles he tests derivatives on subblocks and constructs relations from kernel zeros~\cite[Theorems 1.8 and 1.10, Section 1.11, Example 3.2 and (3.41)--(3.43)]{NegLoop}. In polynomial cohomology Theorem~\ref{th:jets} bounds the order on each block and determines the optimal order once the proper blocks pass.

\paragraph{Spherical generation.} Following Davison's Markov example~\cite[Proposition 3.2]{DM}, Gaiotto, Grygoryev and Li conjecture that each quiver admits \emph{some} infinitely mutable potential whose CoHA equals the spherical shuffle algebra~\cite[Section 2.1, note added in v3]{GGL}. Failure of spherical generation for our fixed geometric potentials does not decide this existence question. With an extra sign depending on the vertex order, they give quadratic exchanges, explain their sufficiency in the acyclic case and exhibit a cubic for the oriented triangle~\cite[discussion after (2.28), (2.35)--(2.36) and (3.44)]{GGL}. For arbitrary arrow multiplicities and loops, Theorem~\ref{th:colon} recovers all vertex relations from the quadratics by one multiplier and locates the remaining torsion on directed cycles.

Jindal, Kaubrys and Latyntsev obtain a vertex bialgebra for critical CoHAs under a K\"unneth hypothesis~\cite[Section 4.4.16 and Theorem 4.5.5]{JKL}. The ordinary coproduct in Theorem~\ref{th:powers} lives on the quotient by the vertex ideal. Its construction uses the coefficient annihilator to compare the two orders of shuffle factors.

\paragraph{Symbols and relations.} Mellit, Minets, Schiffmann and Vasserot give the symbol bracket, the positive presentation and the enveloping algebra description when~$c_1(TS)$ and~$c_1(TS)^2-c_2(TS)$ vanish~\cite[(3.4), Remark 3.13 and Theorem 3.14]{MMSV}. Here these classes vanish on passing to~$\AS$. The surface relations~\cite[Definitions 3.1, 3.9 and 5.1]{MMSV} give a surjection from the positive symbol Lie algebra onto the Lie subalgebra generated by the rank classes in the vertex quotient. To prove injectivity we compare sums of simple modules with commuting matrices, varying the point of~$S$ to detect divisor coefficients. The diagonal term in~\cite[Definition 3.1(f)]{MMSV} obstructs lifting the quadratic Lie relations. Finiteness of the splittings of a fixed set of roots obstructs an arbitrary algebra section.

Davison writes the scalar quadratic and cubic relations in~\cite[proof of Lemma 3.20, (42)--(43)]{DavAff}. For every commutative unital~$\Q$-algebra, Theorem~\ref{th:abstractsymbols} gives two families forming a rational basis of cubics modulo quadratic consequences. The corrected cubics of Theorem~\ref{th:cubic} involve three additional letters. The triangle relation in~\cite[(3.44)]{GGL} uses only vertex letters.

Davison identifies the small diagonal summands for sheaves on a smooth surface~\cite[Proposition A.4]{DavSurf}. Davison, Hennecart and Schlegel Mejia construct their relative Hall products and determinant powers~\cite[Section 9.1]{DHS}. After pushforward to the symmetric product of the surface, we identify the first perverse piece at slope zero with these summands and trace its image in the vertex quotient.

\subsection{Organization of the paper}\label{sec:guide}

The table locates each main proof and the sections on which it depends.
\begin{center}
\small
\begin{tabular}{@{}clll@{}}
\toprule
Theorem & Result & Proof & Key inputs\\
\midrule
\ref{th:generators} & Minimal generators and ampleness & \ref{sec:surface}--\ref{sec:empty} & \S\S\ref{sec:product}--\ref{sec:global}, \S\ref{sec:boundary}\\
\ref{th:full} & Polynomial shuffle realization & \ref{sec:push}--\ref{sec:degree} & \S\S\ref{sec:product}--\ref{sec:empty}\\
\ref{th:quotient} & Vertex quotient and nonsplitting & \ref{sec:powers}--\ref{sec:extension} & \S\ref{sec:mixed}, \S\ref{sec:abstractsymbols}\\
\ref{th:optimal} & Defining relations and optimality & \ref{sec:vertexrel}--\ref{sec:relations} & \S\ref{sec:abstractsymbols}, \S\S\ref{sec:symbols}--\ref{sec:normal}\\
\bottomrule
\end{tabular}
\end{center}

Part~\ref{part:geometry} also covers mutation and non-toric three-block collections. Part~\ref{part:full} tests membership in the shuffle image. Part~\ref{part:relations} ends with the slope-zero Bogomolny--Prasad--Sommerfield (BPS) Lie algebra. Part~\ref{part:toric} treats the five models, with open questions in Section~\ref{sec:questions} and mutation calculations in Appendix~\ref{sec:firstchanges}.
\clearpage
\part{Geometry, generators and mutation}\label{part:geometry}
\section{Tilting bundles and their quivers}\label{sec:surface}

We relate the grading of the Jacobi algebra by cut arrows to the grading by anticanonical twists. The key step is to resolve~$B$ as a bimodule using the arrows and relations of its presentation. We begin with a basic directed tilting bundle on a smooth connected projective complex surface as in Section~\ref{sec:intro}. To prove the matrix test, we initially allow any list of relations presenting~$B$ on its Gabriel quiver and leave~\eqref{eq:van} open. We impose ampleness only from Section~\ref{sec:stab} onward, and return to the general case in Section~\ref{sec:boundary}.

Write~$B\text{-}\mathrm{mod}$ for finite-dimensional left modules. For a module~$N$ put~$N_i=e_iN$ and~$\dim N=(\dim_\C N_i)_{i\in Q_0}$. In dimension vectors~$e_i$ denotes the corresponding unit vector. For the Jacobson radical $\operatorname{rad} B$, the indecomposable left projective and the vertex simple at $i$ are
\[
 P_i^B=Be_i,\qquad S_i^B=P_i^B/(\operatorname{rad} B)e_i.
\]
The tilting equivalence is
\begin{equation}\label{eq:equiv}
 \Phi=\mathrm R\operatorname{Hom}_S(T,-)\colon
 D^b(\operatorname{Coh} S)\xrightarrow{\sim}D^b(B\text{-}\mathrm{mod})
\end{equation}
with quasi-inverse~$\Xi=T\otimes_B^{\mathbf L}-$, so~$\Xi(Be_i)=T_i$. Indeed~$\Phi$ is fully faithful on the tilting summands in all shifts, hence on their thick span. The directed algebra has finite global dimension by successively resolving the vertex simples, so the projectives generate the target.

Write~$K_0(S)$ and~$K_0(B)$ for the Grothendieck groups of the two categories in~\eqref{eq:equiv}. For $A=B$ or a smooth projective variety $A$ use the Euler pairing
\begin{equation*}
 \chi_A(F,G)=\sum_{q\in\mathbb Z}(-1)^q\dim_\C\operatorname{Ext}^q_A(F,G)\,,\qquad
 \operatorname{Ext}^q_A(F,G)=\operatorname{Hom}_{D^b}(F,G[q])\,.
\end{equation*}
We omit the subscript on the surface. For a coherent sheaf $F$ on a smooth projective variety $X$ write $h^q(X,F)=\dim_\C H^q(X,F)$ and $\chi(F)=\chi_X(\mathcal O_X,F)=\sum_q(-1)^q h^q(X,F)$. The equivalence preserves this pairing. The classes of the vertex simples identify~$K_0(B)$ with~$\mathbb Z^{Q_0}$ via dimension vectors.

\subsection{The bimodule of cut arrows}

Write~$J=\C Q/(\partial_a W\mid a\in Q_1)$ for the Jacobi algebra and~$B^\vee=\operatorname{Hom}_\C(B,\C)$ for the dual bimodule. For a path from~$i$ to~$j$ use the projective bimodule~$[i,j]=Be_j\otimes_\C e_iB$. Since~$R_c$ runs opposite to~$c$, the three terms of the resolution are
\begin{equation*}
 L_0=\bigoplus_{i\in Q_0}[i,i]\,,\qquad
 L_1=\bigoplus_{a\in Q'_1}[s(a),t(a)]\,,\qquad
 L_2=\bigoplus_{c\in\cut_0}[t(c),s(c)]\,.
\end{equation*}
For a bimodule~$M$ let~$T_B M=\bigoplus_{h\ge0}M^{\otimes_B h}$ be its tensor algebra, with~$M^{\otimes_B0}=B$.

\begin{lem}\label{lem:completion}
Assume that the relations~$R_c$ present~$B$ on its Gabriel quiver and that~\eqref{eq:matrix} holds. We assume neither minimality of the list nor~\eqref{eq:van}. Then~$B$ has the following projective bimodule resolution and~$J$ the indicated tensor algebra presentation.
\begin{equation}\label{eq:resolution}
0\longrightarrow L_2\longrightarrow L_1\longrightarrow L_0
\longrightarrow B\longrightarrow0\,,\qquad
 J=T_B M\,,\qquad M=\operatorname{Ext}^2_B(B^\vee,B)\,.
\end{equation}
Write $L_\bullet=(L_2\to L_1\to L_0)$ for the unaugmented complex, with $L_j$ in cohomological degree $-j$. Under~\eqref{eq:equiv}, the functor
$\mathcal F_B=\mathrm R\operatorname{Hom}_B(B^\vee,-)[2]$
corresponds to tensoring by~$K_S^{-1}$. On modules~$N$ one has~$H^0\mathcal F_B(N)=M\otimes_B N$ naturally.
\end{lem}
\begin{proof}
Denote the generator~$e_j\otimes e_i$ of a summand~$[i,j]$ by~$[i]$, $[a]$ or~$[R_c]$ according to its index in~$L_0,L_1,L_2$. The map~$L_0\to B$ is multiplication. For~$R_c=\sum_p\lambda_p p$ the differentials~$d_k\colon L_k\to L_{k-1}$ are given by
\begin{equation*}
 d_1[a]=a[s(a)]-[t(a)]a\,,\qquad
 d_2[R_c]=\sum_p\lambda_p\sum_{p=uav}u[a]v\,,
\end{equation*}
where the inner sum runs over all arrow occurrences in~$p$.

For exactness at~$L_0$ one moves each arrow across the tensor sign. The kernel of multiplication represents derivations vanishing on the vertex idempotents, via the universal derivation~$b\mapsto b\otimes1-1\otimes b$ in~$L_0=B\otimes_{\bigoplus_i\C e_i}B$. Indeed the factorization of a derivation~$\partial$ on this kernel sends~$\sum b_i\otimes b'_i$ to~$\sum\partial(b_i)b'_i$ by the product rule. A derivation is specified by its arrow values subject precisely to the differentiated relations. This proves exactness at~$L_1$ as well. For injectivity we use~\eqref{eq:matrix}, equivalently
\[
 C_{ij}=\mathbf1_{i=j}+\sum_{a\in Q'_1,\ t(a)=j}C_{i,s(a)}
                   -\sum_{c\in\cut_0,\ s(c)=j}C_{i,t(c)}\,.
\]
Thus~$C(1-U+V)C=C$. Entry~$ij$ compares the alternating dimension of~$e_j L_\bullet e_i$ with~$\dim e_j B e_i$, proving injectivity.

Tensor the resolution on the right with~$B^\vee$, then apply~$\operatorname{Hom}_B(-,B)$. The resolution is split on the right, and each summand~$[i,j]$ gives the reversed bimodule~$[j,i]$ after these operations. The cokernel of the last differential has generators~$c$ opposite~$R_c$. The term~$\lambda_p u[a]v$ above contributes~$\lambda_p vcu$ to the relation indexed by~$a$. These are exactly the terms of~$\partial_a W$ for~$a\in Q'_1$, since~$W$ is cyclically~$\sum_c cR_c$. This gives~$J=T_B M$ with no extra relations.

For finite global dimension the Serre functor is~$B^\vee\otimes_B^{\mathbf L}-$, by the Hom-duality formula on finite projectives, extended to bounded complexes. Its inverse is its right adjoint. Thus Serre duality on the smooth projective surface identifies~$\mathcal F_B$ with tensoring by~$K_S^{-1}$. The last cokernel calculation commutes with tensoring on the right by~$N$, since the projectives used to resolve~$B^\vee$ are finite. This proves the last assertion.
\end{proof}

\subsection{A geometric test for the presentation}

We first express the path matrix condition in terms of a single anticanonical twist of the tilting bundle. Recall the \hyperref[def:minimal]{minimality convention} for the Gabriel quiver~$Q'$ of~$B$. A minimal list lifts a basis of the relation space $I_B/(\mathfrak m I_B+I_B\mathfrak m)$ respecting endpoints. These lifts generate~$I_B$ since the arrow ideal~$\mathfrak m$ is nilpotent.

\begin{prop}\label{prop:test}
Let $T$ be a basic directed tilting bundle as in Section~\ref{sec:intro}, without assuming~\eqref{eq:van}. For a minimal presentation the following conditions are equivalent.
\begin{enumerate}
\item The anticanonical vanishing~\eqref{eq:van} holds.
\item The global dimension of~$B$ is two.
\item The path matrix satisfies~\eqref{eq:matrix}.
\end{enumerate}
For any presentation of the specified kind, condition~\eqref{eq:matrix} forces both~\eqref{eq:van} and minimality of the relation list.
\end{prop}
\begin{proof}
By Ballard and Favero~\cite[Theorem 3.4 and Lemma 2.13]{BF}, the global dimension of~$B$ is
\[
 2+\max\{q\mid \operatorname{Ext}^q_S(T,T\otimes K_S^{-1})\ne0\}.
\]
Indeed their Hochschild dimension formula applies to the tilting bundle on the smooth surface. The endomorphism algebra is finite dimensional over the perfect field~$\C$. Passing to the opposite algebra preserves the bimodule projective dimension by interchanging the two actions. The set is nonempty since~$T$ generates and~$T\otimes K_S^{-1}\ne0$. Its minimum is nonnegative since both arguments are bundles. This proves the equivalence of the first two conditions.

For a minimal list of relations and global dimension two, the minimal projective resolution of $S_i^B$ has the form
\[
 0\longrightarrow\bigoplus_j(P_j^B)^{V_{ij}}
 \longrightarrow\bigoplus_j(P_j^B)^{U_{ij}}
 \longrightarrow P_i^B\longrightarrow S_i^B\longrightarrow0\,.
\]
Splitting each path at its first arrow identifies the kernel of the arrow map with~$I_B e_i/I_B\mathfrak m e_i$. Its top is~$(I_B/(\mathfrak m I_B+I_B\mathfrak m))e_i$. The kernel is projective by the dimension bound, so its top determines the indicated multiplicities. Taking dimension vectors gives~$(1-U+V)C=1$ and hence~\eqref{eq:matrix}.

Conversely, Lemma~\ref{lem:completion} constructs a bimodule resolution of length two from~\eqref{eq:matrix} alone. Tensoring it over~$B$ with any left module gives a projective resolution of length at most two, since the bimodule resolution is split on the right. The dimension formula gives equality and~\eqref{eq:van}. To see minimality, let $V_{\min}$ count a minimal list of relations for the same ideal. Applying the minimal case gives
\[
 V_{\min}=C^{-1}-1+U=V.
\]
Thus the given relations span each component of $I_B/(\mathfrak m I_B+I_B\mathfrak m)$ with exactly as many vectors as its dimension, so their images form a basis.
\end{proof}

Recall that an ordered collection of sheaves $(E_1,\ldots,E_n)$ is exceptional if
\[
 \operatorname{Ext}^q_S(E_i,E_i)=
 \begin{cases}\C&q=0,\\0&q\ne0,\end{cases}
 \qquad
 \operatorname{Ext}^q_S(E_j,E_i)=0\quad(j>i,\ q\in\mathbb Z).
\]
It is full if $\operatorname{thick}(\bigoplus_i E_i)=D^b(\Coh S)$ and strong if $\operatorname{Ext}^q_S(E_i,E_j)=0$ for all $i,j$ and $q\ne0$.

For example, start with a full strong exceptional collection of vector bundles~$(E_1,\ldots,E_n)$. Duality gives the directed tilting bundle~$T=\bigoplus_i E_i^\vee$. In this description~\eqref{eq:van} asks for the vanishing of~$\operatorname{Ext}^q(E_i,E_j\otimes K_S^{-1})$ for all~$i,j$ and~$q>0$. It involves just one anticanonical twist. Lemma~\ref{lem:roll} will give all positive twists.

\subsection{The grading and the Euler matrix}

Put~$P=-K_S$ and write~$F(hP)=F\otimes K_S^{-h}$ for~$h\in\mathbb Z$. We use~\eqref{eq:matrix} throughout the rest of this section. Order the vertices so that all arrows in~$Q'$ ascend. The cut arrows descend. The bundles~$E_i=T_i^\vee$ in this order form a full strong exceptional collection. Indeed the algebra is directed with scalar endomorphisms on the diagonal, and duality reverses the order of maps between the tilting summands. Thus~$C_{ij}=\chi(E_i,E_j)$. Extend to all indices by~$E_{i+hn}=E_i(hP)$ for~$1\le i\le n$ and~$h\in\mathbb Z$. A \emph{thread} is a consecutive sequence $(E_{a+1},\ldots,E_{a+n})$, $a\in\mathbb Z$. Following~\cite[Definition 3.1 and Remarks 3.2]{BS}, we call a sequence with $E_{i+n}=E_i(P)$ a \emph{geometric helix} if every thread is a full exceptional collection and
\[
 \operatorname{Ext}^q_S(E_i,E_j)=0\qquad(i,j\in\mathbb Z,\ i\le j,\ q>0).
\]
In~\eqref{eq:roll} the indices~$i,j$ refer to vertices of the chosen thread.

\begin{lem}\label{lem:roll}
The sequence $(E_i)_{i\in\mathbb Z}$ is a geometric helix. If~$J_h$ is the degree~$h$ part of the ordinary Jacobi algebra, graded by the number of descending arrows, then
\begin{equation}\label{eq:roll}
 e_j J_h e_i\simeq\operatorname{Hom}(E_i,E_j(hP))\qquad(h\ge0)
\end{equation}
with multiplication by twisted composition.
\end{lem}
\begin{proof}
We first prove the Ext vanishing and then identify the graded multiplication. By Lemma~\ref{lem:completion}, tensoring the right-split resolution~\eqref{eq:resolution} over $B$ with $B^\vee$ gives a projective left resolution of length two. Thus for any module $N$,
\[
 H^q(\mathcal F_B N)=\operatorname{Ext}^{q+2}_B(B^\vee,N)=0\qquad(q>0).
\]
Applying the functor to the truncation triangles shows that it preserves complexes in degrees $\le0$. Apply~$\mathcal F_B^h$ to the projective corresponding to~$T_i$. This gives
\[
 \operatorname{Ext}^{q}(E_i,E_j(hP))
 =\operatorname{Ext}^{q}(T_j,T_i(hP))=0\qquad(q>0,\ h\ge0).
\]
Serre duality permits moving the last term~$E_n$ to the front as~$E_n(-P)$. Indeed it generates the right orthogonal of the remaining terms since~$E_n$ generates their left orthogonal and the Serre functor is twist by~$-P$ followed by shift by two. Iteration and simultaneous twist give all threads. This proves geometricity.

For a complex~$N$ in degrees~$\le0$, truncation gives
$H^0\mathcal F_B^h(N)=M^{\otimes_B h}\otimes_B H^0(N)$ naturally. Thus~$J_h=H^0\mathcal F_B^h(B)$ by~\eqref{eq:resolution}. Write~$\widehat m:B\to\mathcal F_B^h(B)$ for the map representing~$m\in J_h$ by evaluation at one. For~$u\in J_l$ the product~$m\otimes u$ corresponds to~$\mathcal F_B^h(\widehat u)\circ\widehat m$ by the same truncation formula. Taking corners and dualizing bundles proves~\eqref{eq:roll}, where~$f:E_i\to E_j(hP)$ followed by~$g:E_j\to E_k(lP)$ gives~$g(hP)\circ f$. For the same thread the negative degrees contribute nothing. Indeed, for $h\ge1$ Serre duality and the vanishing above give
\begin{equation}\label{eq:negtwist}
 \operatorname{Hom}_S(E_i,E_j(-hP))
 \simeq \operatorname{Ext}^2_S(E_j,E_i((h-1)P))^\vee=0 .
\end{equation}
\end{proof}

Put $H=C^{-1}$ and write the skew adjacency matrix $B_Q$ in terms of the arrow counts as
\[
 a_{ij}=\#\{a\in Q_1:s(a)=i,\ t(a)=j\},\qquad (B_Q)_{ij}=a_{ij}-a_{ji}.
\]
Condition~\eqref{eq:matrix} gives
\begin{equation}\label{eq:skew}
 B_Q=H^{\mathsf T}-H\,.
\end{equation}
Conversely~\eqref{eq:skew} determines~$H=1-U+V$ for a unit upper triangular~$C$, since the arrows counted by~$V$ are reversed in~$Q$.

Since $Q$ has no loops, we can write $W=\sum_{\ell\ge2}W_\ell$ by path length~$\ell$. A potential is \emph{reduced} if $W_2=0$. Independently, the descending-arrow grading counts the arrows going down in the chosen order, with multiplicity.

\begin{lem}\label{lem:rotate}
Suppose that $W$ is a reduced polynomial potential homogeneous of degree one in the descending-arrow grading. Suppose also that a thread of a geometric helix realizes~\eqref{eq:roll} and~\eqref{eq:skew}. Then every cyclic rotation gives a directed tilting bundle whose cut presentation satisfies~\eqref{eq:matrix}.
\end{lem}
\begin{proof}
Move the last vertex~$k$ to the front. The degrees of the arrows into it increase by one and the degrees of the arrows out of it decrease by one. All other degrees are unchanged. For a path from $i$ to $j$, the old and new degrees satisfy
\[
 h'=h+\mathbf1_{j=k}-\mathbf1_{i=k}.
\]
This agrees with replacing~$E_k$ by~$E_k(-P)$ in~\eqref{eq:roll}. A missing corner with $h=-1$ vanishes by~\eqref{eq:negtwist}, and every path of positive length out of~$k$ already has $h\ge1$. In particular each monomial of~$W$ still has one descending arrow. Degree zero of~$J$ is the endomorphism algebra of the new thread, with relations the derivatives by the descending arrows, since all other derivatives have positive degree. These relations have length at least two term by term because $W_2=0$, so the ascending quiver is the Gabriel quiver.

For the Euler calculation retain the old labels until the last permutation. Serre duality gives~$\chi(E_i,E_k(-P))=\chi(E_k,E_i)=\mathbf1_{i=k}$. Thus the new class has coordinates~$He_k=e_k-B_Q e_k$ in the old basis. The change of basis~$N=1-B_Q e_ke_k^{\mathsf T}$ satisfies
$N^{-1} B_Q N^{-\mathsf T}=B_Q$ by skew symmetry. This is precisely~\eqref{eq:skew} for the new thread. After permutation, upper triangularity gives~\eqref{eq:matrix}. No cut derivative can be zero. Indeed the proof of Lemma~\ref{lem:completion} up to injectivity uses only the given presentation and the matrix identity, even for a list containing zeros. A zero derivative would contradict injectivity at~$L_2$.
\end{proof}
\section{Stable point modules}\label{sec:stab}

Until Section~\ref{sec:boundary} we assume that $S$ is del Pezzo, so $P=-K_S$ is ample. We seek a cut for which semistable modules of slope zero over the cut algebra correspond to sheaves of finite length on~$S$. We first rotate the exceptional collection so that a single weight stabilizes every point module. We then show that forgetting the cut arrows preserves semistability for Jacobi modules on the rank ray and identify the resulting moduli stack.

\subsection{A weight from rank and degree}

In the next proposition index the chosen thread by position from $1$ to $n$ and set $T_i=E_i^\vee$ in that order. For~$F\in D^b(\Coh S)$ we evaluate rank and degree on~$[F]=\sum_q(-1)^q[H^qF]\in K_0(S)$. We use the anticanonical degree and, in positive rank, the slope
\[
 \deg(F)=P\cdot c_1(F),\qquad
 \mu(F)=\frac{\deg(F)}{\rank(F)}\quad(\rank F>0).
\]
We transport the two linear forms to dimension vectors via~$\Xi=\Phi^{-1}$, so for every~$B$-module~$N$
\begin{equation*}
 \rank(\dim N)=\rank(\Xi N)\,,\qquad
 \deg(\dim N)=P\cdot c_1(\Xi N)\,.
\end{equation*}

\begin{prop}\label{prop:width}
For any presentation as in Lemma~\ref{lem:rotate}, a cyclic rotation makes all the point modules stable for a common weight. More precisely, one may choose any thread satisfying
\begin{equation}\label{eq:width}
 \mu(T_1)-\mu(T_n)<P^2
\end{equation}
and take the following weight on module classes
\begin{equation}\label{eq:pointweight}
 \theta_0=(\mu(T_n)-\epsilon)\rank-\deg
\end{equation}
for any~$0<\epsilon<\mu(T_n)-\mu(T_1)+P^2$, using the inverse of~\eqref{eq:equiv} to evaluate rank and degree.
\end{prop}
\begin{proof}
For~$i<j$ in a thread, Riemann--Roch and semiorthogonality give
\[
 r_i r_j\big(\mu(E_j)-\mu(E_i)\big)=\dim\operatorname{Hom}(E_i,E_j)\ge0\,.
\]
The slope increments sum to~$P^2$ in one period. Choose the thread so that the omitted increment is positive. Since~$T_i=E_i^\vee$, this gives~\eqref{eq:width} with~$\mu(T_n)$ the minimum.

To bound slopes of sheaves on~$S$, we restrict to a general smooth member~$D\in|P|$. We verify smoothness in each degree. When~$P^2\ge2$, apply~\cite[Theorem 2.3]{DR} with~$k=0$ and~$M=2P$. A nonzero effective obstruction divisor~$C$ would have~$P\cdot C<1$, so the system is base point free. When~$P^2=1$, Kodaira vanishing and Riemann--Roch give a pencil. Each member is integral since~$P$ is ample of square one. Two distinct members meet with multiplicity one at a single point, so the pencil is smooth there. Bertini applies elsewhere. In either case~$D$ is connected by Kodaira vanishing and has genus one by adjunction.

For a nonzero bundle $\mathcal E$ on $D$ write $\deg_D \mathcal E=\int_D c_1(\mathcal E)$. The curve slope and the semistability condition are
\[
 \mu_D(\mathcal E)=\frac{\deg_D \mathcal E}{\rank \mathcal E},\qquad
 \mu_D(A)\le\mu_D(\mathcal E)\quad\text{for every nonzero proper saturated subbundle }A\subset \mathcal E.
\]
In particular $\mu_D(T_i|_D)=\mu(T_i)$. The divisor sequence, exceptionality and Serre duality give $\operatorname{End}_D(T_i|_D)=\C$, so each restriction is simple. A destabilizing saturated subbundle~$A$ with quotient~$A'$ would satisfy
\[
 \chi_D(A',A)=\rank(A')\deg_D(A)-\rank(A)\deg_D(A')>0
\]
by Riemann--Roch on~$D$. A nonzero map $A'\to A$ would then induce a nonzero square-zero endomorphism of $T_i|_D$, a contradiction. Thus all the restrictions are semistable.

The slope bounds on the two extreme cohomology sheaves will also apply away from the rank ray. Put
\[
 l=\mu(T_1)-P^2\,,\qquad u=\mu(T_n)\,,\qquad
 I_{\max}=\{i\mid \mu(T_i)=\mu(T_1)\}\,.
\]
For any~$B$-module~$N$ set
\[
 F_N=H^{-2}\Xi N\,,\qquad G_N=H^0\Xi N\,.
\]
The projective resolution from Lemma~\ref{lem:completion} represents~$\Xi N$ by a complex of sums of~$T_i$ in degrees~$[-2,0]$. Thus~$F_N$ is a bundle, being a second syzygy on a smooth surface, and~$G_N$ is a quotient of a sum of~$T_i$. We claim
\begin{equation}\label{eq:extremes}
 \deg F_N\le l\rank F_N\,,\qquad \deg G_N\ge u\rank G_N\,.
\end{equation}

In fact~$\Phi F_N$ is concentrated in degree two. With~$\tau_{\ge j}$ denoting truncation in degrees at least~$j$, apply~$\Phi$ to the triangle
\[
 F_N[2]\longrightarrow \Xi N\longrightarrow \tau_{\ge-1}\Xi N\longrightarrow F_N[3]\,.
\]
The third object stays in degrees~$\ge-1$, so the first has no negative cohomology after applying~$\Phi$. The dimension of~$S$ bounds the cohomology of~$\Phi F_N$ above by degree two. Set~$U_N=\Phi(F_N[2])=\operatorname{Ext}^2_S(T,F_N)$, a module. The indecomposable injective at~$i$ is the Serre functor applied to~$Be_i$, so it corresponds to~$T_i(-P)[2]$. Applying~$\Xi$ to an injective resolution of~$U_N$ and taking cohomology in degree~$-2$ embeds~$F_N$ in a sum of the~$T_i(-P)$. The injection remains injective on a general~$D$, since it has full generic rank there and the source is locally free. Semistability on~$D$ proves the first inequality.

If equality holds with~$F_N\ne0$, its restriction is semistable of slope~$l$, since every subbundle satisfies the same upper bound. Consequently
\begin{equation}\label{eq:edge}
 (U_N)_i^\vee=\operatorname{Hom}(F_N,T_i(-P))=0\qquad(i\notin I_{\max})
\end{equation}
by Serre duality and the strict slope inequality on~$D$. A nonzero map of these bundles would remain nonzero on a general~$D$.

For the second inequality put~$G=G_N$. First remove the torsion of~$G$, whose first Chern class is effective or zero. The torsion-free quotient restricts to~$D$ with degree equal to its intersection degree since the divisor equation acts injectively. Even if its restriction has torsion at a base point, removing this torsion can only lower the degree. The resulting bundle is a quotient of a sum of~$T_i|_D$, giving the bound by semistability.

We now apply both bounds to a proper nonzero submodule of a point module. Fix~$0\to U\to P_p\to V\to0$ with~$U,V$ nonzero. The triangle with middle term~$k(p)$ gives~$H^{-2}\Xi U=0$ and~$H^{-1}\Xi U=F_V$. Thus for~$l\le\lambda<u$,
\begin{equation}\label{eq:pointbound}
 (\lambda\rank-\deg)(\Xi U)
 \le(\lambda-u)\rank G_U+(l-\lambda)\rank F_V\,.
\end{equation}
For~$l<\lambda<u$ equality with zero would imply~$F_V=0$ and~$G_U$ of rank and degree zero. Such a sheaf has finite length since~$P$ is ample, so~$\dim U$ would be a multiple of~$\rr$, which is impossible. This proves~\eqref{eq:pointweight}. Both functionals vanish on~$k(p)$.
\end{proof}

\subsection{Semistability and sheaves of finite length}

Until the end of Section~\ref{sec:coeff}, fix a directed tilting presentation satisfying~\eqref{eq:matrix} for which all point modules are stable for a common weight. Proposition~\ref{prop:width} gives such a presentation after a cyclic rotation. Use $T_i,E_i,B,Q'$ for this presentation and $\cut=\cut_0$ for its descending cut. The notation~$P$ for the anticanonical divisor is local to the preceding discussion.

For $N\ne0$ we return to the module slope $\mu_\theta(N)=\theta(\dim N)/|\dim N|$. Semistability requires~$\mu_\theta(U)\le\mu_\theta(N)$ for each nonzero proper submodule~$U$, and stability requires strict inequality.

For any of the directed tilting presentations in Section~\ref{sec:surface}, the classes of the~$T_i$ form a basis of integral~$K_0(S)$ by~\eqref{eq:equiv} and the projective basis on the algebra side. Duality gives the basis~$[E_i]$. In particular there are integers~$a_i$ such that
\begin{equation}\label{eq:primitive}
 [\mathcal O_S]=\sum_i a_i[E_i]\,,\qquad \sum_i a_i r_i=1\,.
\end{equation}
Thus $\gcd_{i\in Q_0}r_i=1$, so $\rr$ is primitive and $\Q\rr\cap\mathbb N^{Q_0}=\mathbb N\rr$. Strict stability of all points persists under a small perturbation, since the set of possible subdimensions is finite. In~$\rr^\perp$ avoid the countably many proper hyperplanes perpendicular to integral vectors outside~$\Q\rr$. Thus we may fix any generic $\theta\in\rr^\perp$ for which all $P_p$ remain stable. Every such weight separates slopes of nonproportional dimension vectors. Indeed~$|\mathbf b|\mathbf a-|\mathbf a|\mathbf b$ has coordinate sum zero, so can belong to~$\Q\rr$ only if it is zero. In particular the nonzero dimension vectors of slope zero are exactly the~$m\rr$, $m\ge1$.

\begin{prop}\label{prop:stable}
For any generic $\theta\in\rr^\perp$ stabilizing all $P_p$ and any $m\ge1$, a~$J$-module of dimension~$m\rr$ is semistable if and only if its restriction to~$B$ is semistable. Every stable~$J$-module of slope zero restricts to a point module~$P_p$. The stack of semistable~$B$-modules of dimension~$m\rr$ is the stack~$\operatorname{Coh}_m(S)$ of length~$m$ sheaves, compatibly with short exact sequences.
\end{prop}

\begin{proof}
We first show that, after forgetting the cut arrows, every stable object of slope zero is a point module. We then pass to extensions and families.

By~\eqref{eq:resolution}, restriction along~$B\hookrightarrow J=T_B M$ forgets the cut arrows. A~$J$-module is a pair~$(N,\alpha)$ with~$N\in B\text{-}\mathrm{mod}$ and~$\alpha\in\operatorname{Hom}_B(M\otimes_B N,N)$. A~$B$-map~$g:N\to N'$ is a~$J$-map precisely when~$g\alpha=\alpha'(1_M\otimes g)$. For each point fix an isomorphism~$\epsilon_p:M\otimes_B P_p\to P_p$ by trivializing the fiber of~$K_S^{-1}$ at~$p$. The full derived functor satisfies~$\mathcal F_B(P_p)\simeq P_p$. Each extension~$(P_p,\lambda\epsilon_p)$ for~$\lambda\in\C$ remains stable, since its~$J$-submodules are~$B$-submodules.

Suppose~$(N,\alpha)$ is stable of slope zero. There is a point~$p$ with a nonzero map in at least one direction between~$P_p$ and~$N$ as~$B$-modules. Otherwise Serre duality makes~$\operatorname{Ext}^2_B(P_p,N)$ zero for every~$p$. The Euler pairing is zero because~$[N]=m[P_p]$ in the Grothendieck group of modules and the point self-pairing is~$1-2+1=0$ by the local Koszul resolution. Thus~$\operatorname{Ext}^1_B(P_p,N)$ also vanishes. The resolution~\eqref{eq:resolution} rules out higher groups. Serre duality would now give $\mathrm{RHom}_S(\Xi N,k(p))=0$ for every $p$. These are the dual derived fibers of the perfect complex $\Xi N$. Nakayama would imply $N=0$, a contradiction.

If~$\operatorname{Hom}_B(P_p,N)\ne0$, take an eigenvector of~$g\mapsto\alpha(1\otimes g)\epsilon_p^{-1}$. Its eigenvalue~$\lambda$ makes it a nonzero~$J$-map from~$(P_p,\lambda\epsilon_p)$ to~$(N,\alpha)$. For the other direction the map
\begin{equation}\label{eq:hom}
\operatorname{Hom}_B(N,P_p)\longrightarrow\operatorname{Hom}_B(M\otimes_B N,P_p)\,,
\qquad f\longmapsto\epsilon_p(1\otimes f)
\end{equation}
is an isomorphism. Indeed apply the equivalence~$\mathcal F_B$ and use that~$\mathcal F_B(N)$ is in degrees~$[-2,0]$. A map from this complex to a module factors uniquely through its zeroth cohomology by truncation. Transport~$f\mapsto f\alpha$ back by~\eqref{eq:hom}. An eigenvector now gives a nonzero~$J$-map in the reverse direction. Either map is an isomorphism by stability at the same slope.

The statement for semistable~$J$-modules follows by a Jordan--Hölder filtration at slope zero and extension closure on restriction. The converse follows by testing submodules. Taking the cut arrows zero shows that the stable~$B$-modules of slope zero are exactly the~$P_p$. Their extension closure corresponds under~\eqref{eq:equiv} to the finite-length sheaves, since extensions in either heart are represented by triangles and each heart is extension closed.

To identify the stacks, work over a locally Noetherian base~$A$. Write~$p:S\times A\to S$ and~$q:S\times A\to A$ for the projections. For a semistable module family~$N$ with locally free vertex spaces the inverse functor is represented in degrees~$[-2,0]$ by~$p^*T\otimes_B L_\bullet\otimes_B q^*N$, a complex of bundles on~$S\times A$. It commutes with base change. The fiberwise calculation and the local flatness criterion~\cite[Tag 00MI]{Stacks} give a flat sheaf in degree zero. Conversely, a flat family~$\mathcal E$ of length-$m$ sheaves gives vertex bundles~$q_*(p^*E_i\otimes\mathcal E)$. These commute with base change since the support is finite over~$A$. The unit and counit are isomorphisms on fibers, hence globally. These constructions on the finite type atlases descend and preserve exact sequences, giving the stack assertion.
\end{proof}
\section{Dimensional reduction and the surface product}\label{sec:product}

For the cut and weight of Section~\ref{sec:stab}, dimensional reduction identifies the critical cohomology on the semistable open in dimension~$m\rr$ with the homology of the stack of length~$m$ sheaves on~$S$. We compare the products by tracing the equations of a flag through this identification. The order of the two factors and the sign of the refined pullback enter separately. We begin with the normalization and a flag calculation used again on the simple locus and in the toric examples.

For the stack $\Coh_m(S)$ of length-$m$ sheaves let
\[
 \mathcal B(S)=\bigoplus_{m\ge0}\mathcal B(S)_m,\quad
 \mathcal B(S)_m=H_*^{\BM}(\Coh_m(S),\Q),\quad
 \mathcal B(S)_l\star\mathcal B(S)_m\subseteq\mathcal B(S)_{l+m}.
\]
Here $\star$ takes the quotient first~\cite[Section 1.3]{MMSV}. For an extension $0\to A\to M\to B'\to0$, the input order is $(B',A)$ on the surface and $(A,B')$ in~\eqref{eq:def}. At length one, $\Coh_1(S)=S\times B\C^*$. With $t=c_1(\mathcal L_{\rm sc})$ for the universal scalar line, cap product gives the following identification for $\gamma\in H^*(S,\Q)$ and $j\ge0$
\[
 H^*(S,\Q)\otimes\Q[t]\xrightarrow{\sim}\mathcal B(S)_1,\quad
 \gamma t^j\longmapsto \mathsf{T}_j(\gamma):=\gamma t^j\cap[\Coh_1(S)].
\]
For fixed $j$ this defines a linear map $\mathsf{T}_j:H^*(S,\Q)\to\mathcal B(S)_1$. We reserve $T_i$ for the summands of the tilting bundle.

\subsection{Reduction and flags of whole vertex spaces}\label{sec:reduce}

For a complex variety $X$ we use the bounded constructible derived category
\[
 D^b_c(X,\Q)=\{K\in D^b(X,\Q):\mathcal H^j(K)\text{ is constructible for all }j\}.
\]
Here $\mathcal H^j(K)$ is the $j$th cohomology sheaf of $K$.

In this subsection we allow any cut $\cut$. We suppress the dimension vector in the \hyperref[def:cuts]{cut decomposition} of Section~\ref{sec:algebra}. Thus $Y=X\oplus F$, with change-of-basis group $G$. Write $R\colon X\to F^\vee$ for the map $x\mapsto((\partial_cW)(x))_{c\in\cut}$ under the trace pairing. Then $f(x,z)=\langle R(x),z\rangle$ and $Z=R^{-1}(0)$. For a closed invariant~$M\subset f^{-1}(0)$ define~$\eta_M\colon H_*^{\BM,G}(M)\to\HH_{\mathbf d}$ by dualizing the compactly supported equivariant map induced by
\[
 \varphi_f\longrightarrow\Q_{f^{-1}(0)}\longrightarrow\Q_M\,,
\]
with closed direct images implicit. The first arrow is the vanishing-cycle triangle map in convention~\eqref{eq:def}. Thus~$\eta_N=\eta_M(N\hookrightarrow M)_*$ if~$N\subset M$. Dimensional reduction in~\cite[Theorems A.1 and A.11, Section A.2, p.~61]{D} identifies~$\rho=\eta_{Z\times F}\colon H_*^{\BM,G}(Z\times F)\to\HH_{\mathbf d}$ as an isomorphism. Indeed scaling~$F$ gives weight one to~$f$, the full representation spaces are closed under extensions and independent of the cut coordinates, and~$f=\langle\partial_z f,z\rangle$ puts all critical values at zero. We use also the restriction to opens pulled back from~$X$, by base change.

Let $g=\dim G$ and $b=\dim F$. With the stack normalization of compact supports in~\cite[Section 2.4, (30)]{D}, the degree convention is
\[
 \eta_M:H^{\BM,G}_j(M)\longrightarrow
 \big(H^{j-2g}_{c,G}(Y,\varphi_f)\big)^\vee .
\]
For $M=Z\times F$, the inverse Thom isomorphism lowers the geometric homology degree by $2b$. Thus a compact-support index $q=j-2g$ gives stack homology degree $q-2b$ on $[Z/G]$.

For $\mathbf d\ne0$ choose an order $i_1<_\pi\cdots<_\pi i_k$ of its support. Define
\[
 L_\pi=\{y\in Y:y_a=0\text{ if }(s(a),t(a))=(i_p,i_q)\text{ for some }p<q\}\,.
\]
Every directed cycle on the support uses a forward arrow, so $f|_{L_\pi}=0$. Since there are no loops, the arrow space in dimension $he_i$ is a point. Denote its fundamental class by $1_{he_i}=1\in\HH_{he_i}=R_{he_i}$ for $h\ge1$.

\begin{lem}\label{lem:blocks}
For this order the product of the vertex classes is
\[
 1_{d_{i_1}e_{i_1}}*\cdots*1_{d_{i_k}e_{i_k}}
 =\eta_{L_\pi}[L_\pi].
\]
Equivariant classes from the vertex factors act by cap product on the result.
\end{lem}
\begin{proof}
The unique graded flag of these dimensions has $j$th term $\bigoplus_{p\le j}\C^{d_{i_p}}$, supported at $i_1,\ldots,i_j$. Its stabilizer is $G$, and the space of representations preserving it is precisely $L_\pi$.

More explicitly, append one vertex at a time. In the correspondence of~\cite[Section 3.2, (50)--(63) and Remark 3.6]{D} the projection to the previous representation space adds a vector space of backward arrows. The trace on the extension space pulls back from the previous space, since the new diagonal block has zero potential. Thom--Sebastiani with this zero function is the exterior product with the point class. Smooth pullback takes the preceding flag class to its product with the full vector space of new parameters, by smooth base change for the vanishing-cycle triangle. The remaining closed pushforward is dual to the map induced by restriction of the constant sheaf followed by vanishing cycles. Naturality of the triangle and proper base change compose it with the previous restriction to give exactly~$\eta_{L_\pi}$. This proves the claim by induction from a single vertex. The stabilizer stays the product of the vertex groups, so the projection formula gives the assertion about coefficients.
\end{proof}

At one vertex~$i$ write~$z_1,\ldots,z_h$ for the Chern roots in dimension~$he_i$. For exponents~$0\le k_1<\cdots<k_h$ the one-vertex shuffle formula gives
\begin{equation}\label{eq:alternant}
 e_{i,k_1}*\cdots*e_{i,k_h}
 =\frac{\det(z_b^{k_a})_{1\le a,b\le h}}{\prod_{1\le a<b\le h}(z_b-z_a)}\in R_{he_i}
\end{equation}
by antisymmetrizing the numerator in~\cite[Section 2.4, Theorem 2]{KS}. Here the potential is zero because there are no loops. The numerators form a basis of alternating polynomials. Each is divisible by all pairwise differences, so the quotients form a basis of symmetric polynomials. In particular the entire single-vertex component is spherical.

\subsection{The semistable product}

Return to the directed tilting presentation with stable point modules fixed in Section~\ref{sec:stab}. Use its descending cut $\cut=\cut_0$ and any generic weight~$\theta\in\rr^\perp$ preserving their stability. For~$m\ge1$ a superscript~$\theta\text{-}\mathrm{ss}$ denotes the semistable open for the indicated quiver. For the full quiver put
\begin{equation*}
 \mathcal A_m=H^*_{c,G_{m\rr}}\bigl(Y_{m\rr}^{\theta\text{-}\mathrm{ss}},\varphi_{f_{m\rr}}\bigr)^\vee\,,
 \qquad \mathcal A_0=\Q\,,\qquad
 \mathcal A=\bigoplus_{m\ge0}\mathcal A_m\,.
\end{equation*}
For $l,m>0$ the product
\[
 *\colon\mathcal A_l\otimes\mathcal A_m\longrightarrow\mathcal A_{l+m}
\]
uses the Hall correspondence restricted to flags whose subobject, quotient and middle term are all $\theta$-semistable, in dimensions $l\rr,m\rr,(l+m)\rr$ respectively. The length-zero summand supplies the unit. For the noncut quiver~$Q'$ put
\begin{equation*}
 U_m=X_{m\rr}^{\theta\text{-}\mathrm{ss}}\,,\qquad
 Z_m=Z_{m\rr}\cap U_m\,,\qquad
 \dim F_{m\rr}=m^2 c_\rr\,.
\end{equation*}
Thus~$Z_m$ denotes the semistable part of the full relation scheme~$Z_{m\rr}$.

The open $U_m\times F_{m\rr}$ tests semistability after forgetting the cut arrows. It lies in the full semistable open because forgetting arrows can only add submodules. By Proposition~\ref{prop:stable} it contains the entire critical locus there, since the derivatives of the trace impose the Jacobi relations. Thus restriction to it induces an isomorphism on critical groups. For either quiver, on a flag with both factors of slope zero the middle object is semistable if and only if both factors are. One direction follows by testing subobjects and lifting them from the quotient, the other by intersection and projection. The flag projection to the middle term is proper. Before taking the quotient by the change-of-basis group it projects a closed incidence variety in the product of the representation space with a product of Grassmannians. By the equivalence of semistability conditions, its restriction to either open is a base change of this proper map. The projection to the two factors is smooth, since the upper blocks are free. Proper and smooth base change therefore show that both open restrictions commute with multiplication.

In particular restriction defines an algebra homomorphism
\begin{equation}\label{eq:restriction}
 \operatorname{res}\colon\bigoplus_{m\ge0}\HH_{m\rr}\longrightarrow\mathcal A\,.
\end{equation}

The cut identifies~$F_{m\rr}$ with the dual of the space of relations by trace. Dimensional reduction~\cite[Theorem A.1 and Corollary A.9]{D}, in the direction inverse to~$\rho$ in Section~\ref{sec:reduce}, followed by the Thom isomorphism and Proposition~\ref{prop:stable}, gives
\begin{equation}\label{eq:dr}
 \Psi_m\colon\mathcal A_m\xrightarrow{\sim}
 H_*^{\BM,G_{m\rr}}(Z_m)\simeq H_*^{\BM}(\operatorname{Coh}_m(S),\Q)\,.
\end{equation}
We take~$\Psi_0$ to be the identity. For~$m>0$, writing~$b_m=\dim F_{m\rr}$ and~$g_m=\dim G_{m\rr}$, the two degree changes after~$\rho^{-1}$ are
\begin{equation*}
 H^{\BM,G_{m\rr}}_{j+2b_m}(Z_m\times F_{m\rr})
 \simeq H^{\BM,G_{m\rr}}_j(Z_m)
 \simeq H^{\BM}_{j-2g_m}(\Coh_m(S))\,.
\end{equation*}
The reversal of the input order reflects the quotient-first convention of~\cite[Section 1.3]{MMSV}. The sign comes from the cut coordinates.

\begin{prop}\label{prop:product}
For~$a\in\mathcal A_l$, $b\in\mathcal A_m$ one has
\begin{equation}\label{eq:sign}
 \Psi_{l+m}(a*b)=(-1)^{c_{\rr}lm}\,\Psi_m(b)\star\Psi_l(a)\,.
\end{equation}
With $x\star_{\rm op} y=y\star x$ on $\mathcal B(S)^{\rm op}$, the map~$(-1)^{c_{\rr}\binom m2}\Psi_m$ identifies~$\mathcal A$ with the opposite surface algebra, graded by length. In particular~$\mathcal A$ is generated by~$\mathcal A_1$.
\end{prop}

Yang and Zhao give a multiplication formula for a cut on unrestricted representation spaces~\cite[Appendix A, Theorem A.2]{YZ}. To compare the products on our semistable opens, consider the lower block of a cut arrow. It vanishes on a flag and is dual to an equation on the extension coordinates. We show directly that imposing this vanishing gives the refined Gysin map, including when the equation has excess zeros. For a section~$d$ write~$Z(d)$ for its zero scheme and~$Z(d,r)=Z(d)\cap Z(r)$ for the common zero scheme of two sections on the same base.

For the standard pairing, Davison computes the sign in~\cite[Lemma 4.1]{DavSign}. We need the corresponding formula with supports.

\begin{lem}\label{lem:gysin}
Let~$D,E$ be complex algebraic vector bundles of ranks~$a,b$ over a smooth base~$L$, with sections~$d,r$. On~$D^\vee\oplus E^\vee$ put
\[
 g(x,y)=\langle d,x\rangle+\langle r,y\rangle\,.
\]
Write $p:D^\vee\oplus E^\vee\to L$ for the projection and $j:D^\vee\hookrightarrow D^\vee\oplus E^\vee$ for the inclusion $y=0$. With $\varphi_g=\phi_g\Q[-1]$ as in~\eqref{eq:def}, restriction of the constant sheaf induces
\[
 Rp_!\varphi_g\longrightarrow Rp_!Rj_*\varphi_{g\circ j}
 \simeq R(p\circ j)_!\varphi_{g\circ j}
\]
by proper base change for vanishing cycles along $j$. Under dimensional reduction this map is
\begin{equation}\label{eq:thom}
 \Q_{Z(d,r)}[-2a-2b]\longrightarrow\Q_{Z(d)}[-2a]\,,
\end{equation}
given by~$(-1)^b$ times the pullback along~$r|_{Z(d)}$ of the Thom class of the zero section of~$E$, with supports. Closed direct images are implicit. The same formula holds equivariantly.
\end{lem}

\begin{proof}
We first check that the map is compatible with pullback on the base. For $h:L'\to L$ let $p'$ be the projection of the pulled-back bundle, $\widetilde h$ its map to $D^\vee\oplus E^\vee$ and $g'=g\circ\widetilde h$. Consider the composite
\[
 h^*Rp_!\varphi_g
 \ \xrightarrow{\ \sim\ }\ Rp'_!\widetilde h^*\varphi_g
 \ \longrightarrow\ Rp'_!\varphi_{g'} .
\]
The first arrow is base change for compact supports. The second comes from the comparison $\widetilde h^*\varphi_g\to\varphi_{g'}$ for nearby cycles and their defining triangle with vanishing cycles. This comparison commutes with the maps to the constant sheaves on the zero fibers. Its counterpart for the inclusion $j$ is adjoint to the restriction $\varphi_g\to Rj_*\varphi_{g\circ j}$ above. Functoriality for the two factorizations of the inclusion of the pulled-back subbundle gives a commutative square with the corresponding composite for $y=0$.

Dimensional reduction first maps to the constant sheaf on the zero fiber, then restricts over the zeros of the coefficients and integrates along the vector fibers~\cite[Section A.2, p.~61]{D}. The comparison commutes with these operations by the preceding naturality and the complex orientation. Thus after reduction the displayed composite is the canonical identification
\[
 h^*\Q_{Z(d,r)}[-2a-2b]\xrightarrow{\ \sim\ }
 \Q_{Z(h^*d,h^*r)}[-2a-2b].
\]
The same argument on $y=0$ identifies the pullback of the target in~\eqref{eq:thom}. Hence~\eqref{eq:thom} pulls back along $h$ without any assumption that the comparison for vanishing cycles is an isomorphism before integration.

Replace~$L$ by the total space of~$D\oplus E$ and use the two tautological sections. The original case is the pullback along the graph~$(d,r)$. In the universal case the two zero loci are~$L\subset E$, so after cancelling the common shift and closed direct image the map belongs to
\[
 \operatorname{Hom}_{D^b_c(E,\Q)}(i_*\Q_L,\Q_E[2b])=H^0(L,\Q)
\]
by Thom purity for the zero section~$i$. It suffices to evaluate the scalar at one point of each connected component of~$L$.

On that fiber give~$x,r$ weight~$1$ and~$d,y$ weight~$-1$ under an auxiliary~$\C^*$, and write~$z$ for its first Chern class. In dual compact supports compare the two linear subspaces
\[
 \{d=r=0\}=D^\vee\oplus E^\vee\,,\qquad
 \{d=y=0\}=D^\vee\oplus E
\]
of the zero fiber of the universal pairing. The first gives the dimensional reduction basis by the map~$\eta$ of Section~\ref{sec:reduce}. The second gives the image under the map being computed, by first restricting to~$y=0$ and then reducing~$x$. The unsigned Thom pullback sends the fundamental class of~$E$ to that of the origin. Equivariant reduction makes this module free over $\Q[z]$ on the first class. The two classes have the same degree, so the scalar $u$ comparing the second with the first lies in $H^0_{\C^*}(\mathrm{pt})=\Q$ and agrees with the ordinary scalar. Pushing the origin through both subspaces gives the same class by functoriality of $\eta$. The Euler classes of the two subspaces are $z^a(-z)^b$ and $z^{a+b}$, respectively. In the free module just described we obtain
\[
 z^{a+b}u=z^a(-z)^b,\qquad u=(-1)^b .
\]
The calculation applies on finite-dimensional free approximations to equivariant bundles, by~\cite[Corollary A.9]{D}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:product}]
If $lm=0$, the formula follows from the unit. Assume $l,m>0$. We identify the extension complex of the two diagonal representations and then compare the pullbacks for its three terms. Fix a flag with submodule spaces~$N_i$ of dimension~$lr_i$ and quotient spaces~$P_i$ of dimension~$mr_i$. The noncut upper triangular arrows form a vector bundle over~$U_l\times U_m$. Its free upper blocks form the middle space~$C^1$ of the following sequence, which is a complex over~$Z_l\times Z_m$
\begin{equation}\label{eq:extcomplex}
 \underbrace{\bigoplus_i\operatorname{Hom}(P_i,N_i)}_{C^0}
 \longrightarrow
 \underbrace{\bigoplus_{a\in Q'_1}\operatorname{Hom}(P_{s(a)},N_{t(a)})}_{C^1}
 \longrightarrow
 \underbrace{\bigoplus_{c\in\cut_0}\operatorname{Hom}(P_{t(c)},N_{s(c)})}_{C^2}\,.
\end{equation}
Over~$Z_l\times Z_m$ denote the diagonal representations by~$N,P$. Write~$N_a,P_a$ for their arrow maps. In the order~$N_i\oplus P_i$ the noncut arrows are~$\left(\begin{smallmatrix}N_a&\xi_a\\0&P_a\end{smallmatrix}\right)$. For~$b\in C^0$, $\xi\in C^1$ the differentials are
\begin{equation*}
 (d^0b)_a=N_a b_{s(a)}-b_{t(a)}P_a\,,\qquad
 (d^1\xi)_c=\sum_{p}\lambda_{c,p}\sum_{p=uav} N_u\,\xi_a\,P_v\,,
\end{equation*}
where~$R_c=\sum_p\lambda_{c,p}p$ and a path subscript denotes composition along that path. The first map changes the splitting and the second takes the upper block of each relation. This is precisely the Hom complex from~\eqref{eq:resolution}, by tensoring with the quotient and mapping to the submodule. It represents relative derived Hom of the corresponding sheaves. Indeed the resolution supplies a relative projective resolution, and the adjunction giving~\eqref{eq:equiv} identifies the relative Hom complexes on its projective terms, also after base change. The extension associated to an upper block in the kernel is the sequence with that block as its cocycle, modulo changes of splitting. Thus this identification respects the extension stack itself.

Factor the flag restriction of~\cite[Section 3.2, (50)--(63)]{D} into two closed conditions. First impose upper triangularity of the noncut arrows while leaving all cut coordinates free. This is a base restriction for dimensional reduction, so on the reduced side it gives ordinary restriction to the zero locus over the noncut flag space. On dual compact supports this is proper pushforward. For the second condition, write the cut coordinates as diagonal~$x$, upper~$w$ and lower~$y$. The trace is exactly
\[
 \langle d,x\rangle+\langle r,y\rangle\,,
\]
where~$d$ consists of the diagonal relations and~$r$ is the upper block in~$C^2$. The variable~$w$ pairs with the identically zero lower relation and cancels by the Thom isomorphism. Imposing~$y=0$ now gives, by Lemma~\ref{lem:gysin}, the refined zero-section pullback for~$r$ on dual compact supports, multiplied by~$(-1)^{\dim C^2}$.

These block calculations can be made after choosing splittings of the universal flag. Passing from its parabolic stabilizer to the block diagonal subgroup pulls back along an affine bundle of splittings, giving the Thom identification on both sides. On returning to the flag stack the free upper blocks are therefore taken modulo the additive group~$C^0$. Proper pushforward forgetting the flag commutes with reduction since the full cut bundle before imposing~$y=0$ is pulled back from the middle term. The pullback from the two diagonal inputs is the smooth pullback to the free upper blocks, with the exterior product identified by~\cite[Proposition A.8]{D}.

On homology, the operations in order are smooth pullback to~$[C^1/C^0]$, refined pullback for~$C^2$ and proper pushforward. This is the prescription of~\cite[Section 1.3, (1.6)--(1.7), pp.~10--11]{MMSV} for the three-term representative of relative derived Hom shifted by one. Since~$\dim C^2=c_{\rr}lm$, the refined pullback accounts for the sign in~\eqref{eq:sign}.

It remains to check the parity of the inputs. Kodaira vanishing applied to~$K_S\otimes K_S^{-1}$ gives~$H^{>0}(S,\mathcal O_S)=0$, so Hodge symmetry and duality give even cohomology. By~\cite[Theorem B, Section 7.6]{MMSV} the surface algebra is generated by length one. Thus all its groups are even. Swapping the inputs adds no parity sign. This proves~\eqref{eq:sign}. The rescaling follows from~$\binom{l+m}2-\binom l2-\binom m2=lm$, and generation follows from the same theorem.
\end{proof}
\section{Indecomposables on the rank ray}\label{sec:global}

Two restriction maps determine the indecomposables on the rank ray. Restriction to the semistable locus gives the surface Hall algebra. Its kernel consists of sums of products, so generation in length one rules out new generators at higher multiples of~$\rr$. In dimension~$\rr$, restriction to the simple locus detects the quotient by products.

\begin{main}[Restriction to the rank ray]\label{th:rank}
Let $S$ be a smooth connected projective complex del Pezzo surface and $T=\bigoplus_{i=1}^n T_i$ a directed tilting bundle with pairwise nonisomorphic indecomposable summands, $n\ge2$. Form $(Q,W)$ as in Section~\ref{sec:intro} using either a minimal presentation with~\eqref{eq:van} or a presentation satisfying~\eqref{eq:matrix}. Then $\rr$ is primitive and some cyclic rotation gives a cut with stable point modules. Fix any such cut and a generic weight~$\theta\in\rr^\perp$ preserving point stability. For $m\ge0$ define the signed restriction using~\eqref{eq:restriction} and~\eqref{eq:dr} by
\[
 \HH_{m\rr}\xrightarrow{\operatorname{res}}\mathcal A_m
 \xrightarrow[\sim]{\Psi_m}\mathcal B(S)_m,\qquad
 \mathcal R_m=(-1)^{c_\rr\binom{m}{2}}\Psi_m\circ\operatorname{res}.
\]
With the sign in~\eqref{eq:sign}, the direct sum $\mathcal R=\bigoplus_{m\ge0}\mathcal R_m$ is a surjection of length-graded algebras with the following kernel.
\begin{equation}\label{eq:kernel}
 \mathcal R\colon\HH^{(\rr)}\longrightarrow\mathcal B(S)^{\rm op}\,,\qquad
 \ker\mathcal R_m=
 \sum_{\substack{\mathbf a+\mathbf b=m\rr\\ \theta(\mathbf a)>0}}
 \HH_{\mathbf a}*\HH_{\mathbf b}\qquad(m\ge1)\,.
\end{equation}
We have~$\PPi_{m\rr}=0$ for~$m\ge2$. In dimension~$\rr$ the simple Jacobi stack is~$K_S^\times\times B\C^*$. Restriction induces
\begin{equation}\label{eq:high}
 \PPi_\rr\simeq\Q[t]\otimes H^{\rm even}(K_S^\times,\Q)\,,\qquad
 \deg_{\rm pol}(t^j H^{2s})=c_{\rr}-1+j+s\,.
\end{equation}
The coefficient ring~$H^*(BG_\rr)$ acts through the Chern classes of~$\pi^* E_i\otimes\mathcal L_{\rm sc}$, with~$t=c_1(\mathcal L_{\rm sc})$ for the universal line on the~$B\C^*$ factor. At length one the image of the spherical subalgebra under $\mathcal R_1$ is exactly~$\Q[t]\otimes c_1(K_S)H^*(S,\Q)$ under the fundamental-class identification of~$\mathcal B(S)_1$.

With $b_2(S)=\dim_\Q H^2(S,\Q)$ we have $b_2(S)=n-2$ and
\begin{equation}\label{eq:series}
 \operatorname{Hilb}_z\PPi_{\rr}
 =z^{c_{\rr}-1}\frac{1+(n-3)z}{1-z}\,,\qquad
 c_{\rr}=\frac12\left(\sum_{a\in Q_1}r_{s(a)}r_{t(a)}-\sum_i r_i^2\right).
\end{equation}
In particular~$\HH$ is never spherically generated under these hypotheses.
\end{main}

Proposition~\ref{prop:width} and~\eqref{eq:primitive} give the required cut and primitivity. Proposition~\ref{prop:product} gives compatibility with multiplication. It remains to determine the kernel of restriction and its effect on generators. The products in~\eqref{eq:kernel} are taken in the full algebra. The two factors have opposite nonzero weights and hence both lie off the rank ray. We prove~\eqref{eq:kernel} here and~\eqref{eq:high} in Section~\ref{sec:simple}. Section~\ref{sec:coeff} then uses the geometric identification~\eqref{eq:high} to recover the coefficient module from $Q,\rr$ and to finish the proof of~\eqref{eq:series}.

\subsection{What restriction loses}

Let a weight~$u\in\mathbb R^{Q_0}$ give distinct slopes to nonproportional dimension vectors. For the open immersion~$j:Y_{\mathbf d}^{u\text{-}\mathrm{ss}}\hookrightarrow Y_{\mathbf d}$ put
\begin{equation*}
 \HH^{u\text{-}\mathrm{ss}}_{\mathbf d}
 =H^*_{c,G_{\mathbf d}}\bigl(Y_{\mathbf d}^{u\text{-}\mathrm{ss}},j^*\varphi_{f_{\mathbf d}}\bigr)^\vee\,.
\end{equation*}
Restriction from~$\HH_{\mathbf d}$ is dual to the compactly supported map induced by~$j_!j^*\varphi_{f_{\mathbf d}}\to\varphi_{f_{\mathbf d}}$. The weight may depend on $\mathbf d$. A generic weight in $\mathbf d^\perp$ has this separation property for $\mathbf d\ne0$. Indeed equality of slopes for $\mathbf a,\mathbf b\ne0$ puts $|\mathbf b|\mathbf a-|\mathbf a|\mathbf b$ in $\Q\mathbf d$, and its coordinate sum is zero. The following consequence of the cohomological Poincaré--Birkhoff--Witt theorem (PBW) separates two uses of stability in our argument.

\begin{lem}\label{lem:pbw}
If restriction~$\HH_{\mathbf d}\to\HH^{u\text{-}\mathrm{ss}}_{\mathbf d}$ is surjective, then for~$\mathbf d\ne0$ its kernel is precisely the sum of~$\HH_{\mathbf a}*\HH_{\mathbf b}$ over decompositions~$\mathbf d=\mathbf a+\mathbf b$ into nonzero vectors with~$u(\mathbf a)/|\mathbf a|>u(\mathbf d)/|\mathbf d|$. In particular~$\PPi_{\mathbf d}=0$ if the semistable Jacobi locus is empty.
\end{lem}
\begin{proof}
We use the absolute PBW decomposition to separate the summands that vanish on restriction. Surjectivity then lets us identify the remaining summand by comparing graded dimensions.

Take the central charge~$Z_u(\mathbf b)=-u(\mathbf b)+\sqrt{-1}\,|\mathbf b|$, whose phase increases with slope. It is generic in the sense of~\cite[Definition 3.1]{PBW}, since equal-slope vectors are proportional and the skew form $\chi_Q(\mathbf a,\mathbf b)-\chi_Q(\mathbf b,\mathbf a)$ vanishes on each ray. We use the all-representations case of~\cite[Section 5.2, Theorems C and D, Corollary 6.13]{PBW}. The trace has no nonzero critical value by the cut identity. On underlying vector spaces the monodromic vanishing cycles therefore give the shifted vanishing cycles in~\eqref{eq:def}. In the PBW comparison restore the virtual shifts on both full and open groups. The Euler twists of the tensor products keep track of the corresponding shifts on products. The optional scalar signs on homogeneous multiplications do not change any product spans.

For $U=Y_{\mathbf d}$ or $Y_{\mathbf d}^{u\text{-}\mathrm{ss}}$ and $x\in H^q_{c,G_{\mathbf d}}(U,\varphi_{f_{\mathbf d}}|_U)^\vee$, use the component degree $p$ and the virtual degree $v$ given by
\[
 \begin{aligned}
 p(x)&=\dim Y_{\mathbf d}-(q+2\dim G_{\mathbf d})/2,\\
 v(x)&=2p(x)+\chi_Q(\mathbf d,\mathbf d)=-q-\chi_Q(\mathbf d,\mathbf d).
 \end{aligned}
\]
On the full space this agrees with the grading in Section~\ref{sec:algebra} by the Thom shift in Section~\ref{sec:reduce}. On the open it defines the grading directly from compact supports, whether or not the open is pulled back from $X_{\mathbf d}$. For homogeneous inputs $x,y$ of dimensions $\mathbf a,\mathbf b$, the product in the full algebra has degrees
\[
 \begin{aligned}
 p(x*y)&=p(x)+p(y)-\chi_Q(\mathbf a,\mathbf b),\\
 v(x*y)&=v(x)+v(y)+\chi_Q(\mathbf b,\mathbf a)-\chi_Q(\mathbf a,\mathbf b).
 \end{aligned}
\]
The first shift is the dimension of the space of forbidden arrow blocks from subobject to quotient minus the dimension of the flag variety. Expanding the Euler form gives the second shift, which vanishes for factors of equal slope. Across slopes we use only the underlying vector space decomposition.

Fix the lifts in the absolute PBW isomorphism of~\cite[Theorem D]{PBW} once for all dimensions. For $\mathbf b\ne0$, compose the inverse of the one-slope PBW isomorphism of~\cite[Theorem C]{PBW} with the inclusion of the corresponding single-slope summand in the absolute isomorphism. This gives a linear embedding preserving virtual degree,
\[
 \ell_{\mathbf b}:\HH^{u\text{-}\mathrm{ss}}_{\mathbf b}\hookrightarrow\HH_{\mathbf b},
 \qquad U_{\mathbf b}=\operatorname{im}\ell_{\mathbf b}.
\]
Here the vector subscript distinguishes these spaces from the opens $U_m$ of Section~\ref{sec:product}. We make no assumption that $\ell_{\mathbf b}$ splits restriction. With $\mu_u(\mathbf b)=u(\mathbf b)/|\mathbf b|$, the ordered multiplication in~\cite[Theorem~D]{PBW} gives a vector space isomorphism
\begin{equation*}
 \bigoplus_{\substack{l\ge1,\ \mathbf b_1+\cdots+\mathbf b_l=\mathbf d\\
   \mathbf b_i\ne0,\ \mu_u(\mathbf b_1)>\cdots>\mu_u(\mathbf b_l)}}
 U_{\mathbf b_1}\otimes\cdots\otimes U_{\mathbf b_l}
 \xrightarrow{\ \sim\ }\HH_{\mathbf d}\qquad(\mathbf d\ne0)\,.
\end{equation*}
In particular $U_{\mathbf d}$ and $\HH^{u\text{-}\mathrm{ss}}_{\mathbf d}$ have equal dimensions in each virtual degree.

Every summand involving two or more slopes restricts to zero. The first block in the flag is a subobject whose slope strictly exceeds that of the whole representation. Hence the flag correspondence misses the semistable open. Splitting off the first block puts every such summand in the stated sum. Conversely every product in that sum vanishes on restriction by the same flag test. The assumed surjectivity now implies that $U_{\mathbf d}$ maps onto the target under restriction. Since restriction preserves virtual degree and the two spaces have the same finite dimension in each degree, this map is an isomorphism. Finally, vanishing cycles on the open are supported on the semistable critical locus, which is the Jacobi locus there.
\end{proof}

\begin{prop}\label{prop:restrict}
Under the assumptions of Theorem~\ref{th:rank}, restriction~\eqref{eq:restriction} is surjective. The map~$\mathcal R_m=(-1)^{c_{\rr}\binom m2}\Psi_m\operatorname{res}$ satisfies~\eqref{eq:kernel} and~$\PPi_{m\rr}=0$ for~$m\ge2$.
\end{prop}
\begin{proof}
The stack~$[Z_1/G_\rr]$ is~$S\times B\C^*$ by Proposition~\ref{prop:stable}. It is smooth and irreducible. The atlas~$Z_1$ has dimension~$\dim G_\rr+1$. For the ambient space~$X=X_\rr$ of~$Q'$-representations of dimension~$\rr$, the resolution~\eqref{eq:resolution} gives
\[
 0=\chi_B(P_p,P_p)=\dim G_\rr-\dim X+c_{\rr}\,.
\]
Thus~$Z_1$ has codimension~$c_{\rr}-1$ in~$U_1$. Let~$\overline{Z_1}\subset Z_\rr$ be its reduced closure in the full relation scheme. With the isomorphism~$\rho$ of Section~\ref{sec:reduce} set
\begin{equation*}
 v=\rho\bigl[\overline{Z_1}\times F_{\rr}\bigr]\in\HH_\rr\,,
 \qquad \mathcal R_1(v)=[S\times B\C^*]\,,
\end{equation*}
where the second equality follows from compatibility of dimensional reduction with open restriction.

The universal length-one sheaf is the sheaf of the graph of the point tensored by the scalar line~$\mathcal L_{\rm sc}$. Thus the vertex bundles are~$\mathcal V_i=E_i\otimes\mathcal L_{\rm sc}$. By~\eqref{eq:primitive} we have
\begin{equation}\label{eq:scalar}
 t=\sum_i a_i c_1(\mathcal V_i)\,,\qquad
 c_1(E_i)=c_1(\mathcal V_i)-r_i t\,.
\end{equation}
We use the same letter for the lift~$t=\sum_i a_i\sum_{u=1}^{r_i}x_{iu}\in H^2(BG_\rr,\Q)$. Applying~$c_1$ to the expansions of line bundles in the basis~$[E_i]$ shows that the~$c_1(E_i)$ span~$\operatorname{Pic}(S)\otimes\Q$. This is~$H^2(S,\Q)$ by the exponential sequence and Kodaira vanishing. The square of an ample class spans the top degree. Since the odd groups vanish, cap products of~$v$ lift the entire length-one group.

By Proposition~\ref{prop:product} the target is generated in length one and restriction is multiplicative. The length-one lifts therefore prove surjectivity in all lengths. At length zero the map is the identity on $\Q$. For $m\ge1$ we can now apply Lemma~\ref{lem:pbw} with $u=\theta$. Since $\mu_\theta(m\rr)=0$, the slope inequality in the lemma reads $\theta(\mathbf a)>0$, giving~\eqref{eq:kernel}. For~$m\ge2$, write the image of a given class as a sum of products of~$m$ length-one classes. Lift the factors and subtract the resulting sum of products from the original class. The remainder belongs to the kernel, so is itself a sum of positive products.
\end{proof}
\subsection{Restriction to simple representations}\label{sec:simple}

In dimension~$\rr$ we identify the quotient by products with the image of length-one cohomology on the complement of the zero section. We describe the restriction map, including the coefficient system of vanishing cycles. Write~$X=X_\rr$ and~$R:U_1\to F_{\rr}^\vee$ for the restriction of the relation map of Section~\ref{sec:reduce}. We have~$Z_1=R^{-1}(0)$. Here and below a critical stack on an invariant open~$U\subset Y_\rr$ means~$[\{y\in U:df_\rr(y)=0\}/G_\rr]$.

\begin{lem}\label{lem:simple}
On the open~$U_1\times F_{\rr}$ of Section~\ref{sec:product} the critical stack is the total space of~$K_S$ times~$B\C^*$. Its complement of the zero section is the full simple Jacobi stack in dimension~$\rr$.
\end{lem}

\begin{proof}
The scheme~$Z_1$ is smooth, so~$dR$ has rank equal to the codimension~$c_\rr-1$ there. At~$(x,z)\in U_1\times F_{\rr}$ the critical equations for~$\langle R(x),z\rangle$ are~$R(x)=0$ and~$(dR_x)^\vee z=0$. They give the total space of the line bundle~$L=\ker((dR)^\vee|_{Z_1})$ in the exact sequence
\[
 0\longrightarrow L\longrightarrow F_{\rr}\otimes\mathcal O_{Z_1}
 \longrightarrow \Omega_{U_1}|_{Z_1}
 \longrightarrow \Omega_{Z_1}\longrightarrow0\,.
\]
The determinant character of the full arrow space~$Y_\rr$ is trivial. For~$g=(g_i)_i\in G_\rr$ the exponent of~$\det g_i$ is
\begin{equation*}
 \sum_{a:\,t(a)=i} r_{s(a)}-\sum_{a:\,s(a)=i} r_{t(a)}
 =\chi_B(S_i^B,P_p)-\chi_B(P_p,S_i^B)\,.
\end{equation*}
The equality follows from~\eqref{eq:resolution} for the vertex simple~$S_i^B$, since each relation is opposite a cut arrow. Serre duality and~$k(p)\otimes K_S\simeq k(p)$ give equality of the pairings. The determinant sequence therefore gives~$L\simeq K_{Z_1}$ equivariantly. The adjoint representation of~$G_\rr$ has trivial determinant. Passing to~$[Z_1/G_\rr]=S\times B\C^*$ thus identifies this equivariant line with the pullback of~$K_S$.

Every simple of dimension~$\rr$ is stable, so Proposition~\ref{prop:stable} places it in this open. If all cut arrows act by zero, the space at a sink of~$Q'$ gives a proper nonzero submodule. For a nonzero cut action recall the bimodule $M=\operatorname{Ext}^2_B(B^\vee,B)$ and the functor $\mathcal F_B$ of Lemma~\ref{lem:completion}. A trivialization of $K_S^{-1}|_p$ induces $M\otimes_B P_p\simeq P_p$. Since $\operatorname{End}_B(P_p)=\C$, the action is a nonzero scalar multiple of that isomorphism. We show that each nonzero vertex vector generates the whole representation.

Fix a vertex~$j$ and the map~$Be_j\to P_p$ given by a nonzero vector at~$j$. On the surface this is a nonzero evaluation~$T_j\to k(p)$. Apply~$\mathcal F_B^h$ and take zeroth cohomology. For every~$h\ge1$ and module~$N$,
\[
 H^0\mathcal F_B^h(N)\simeq M^{\otimes_B h}\otimes_B N\,,
\]
since~$\mathcal F_B$ preserves complexes in degrees~$\le0$ and Lemma~\ref{lem:completion} applies at every truncation. Consequently the image in~$P_p$ after the iterated action is contained in the submodule generated at~$j$. At vertex~$i$ this map evaluates sections of
\[
 T_i^\vee\otimes T_j\otimes K_S^{-h}
\]
at~$p$ and contracts the~$T_j$ factor with the chosen nonzero functional on~$T_j|_p$. The remaining one-dimensional twist is trivialized by the iterated action. By ampleness of $K_S^{-1}$ we can choose $h$ large enough for global generation for every pair $i,j$. Contraction against the chosen functional maps onto $T_i^\vee|_p$ for each $i$, proving simplicity.
\end{proof}

\begin{lem}\label{lem:excess}
The product of the fundamental classes~$1\in\HH_{r_i e_i}$, taken in an order obtained by removing sinks of~$Q'$ successively, maps under~$\mathcal R_1$ to
\begin{equation}\label{eq:excess}
  (-1)^{c_{\rr}+1}c_1(K_S)\cap[S\times B\C^*]\,.
\end{equation}
All its~$H^*(BG_\rr)$-multiples belong to~$\sph$.
\end{lem}
\begin{proof}
Each block uses a whole vertex space. Thus the flag is unique, with stabilizer~$G_\rr$. Its invariant representations are exactly~$X\times\{0\}\subset X\times F_{\rr}$, since every cut arrow is opposite a path in~$Q'$. Lemma~\ref{lem:blocks} gives the product as~$\eta_{X\times\{0\}}[X\times\{0\}]$. It restricts over~$U_1$ to the analogous class by proper base change.

In Lemma~\ref{lem:gysin} take the first bundle to be zero and the second to be~$F_{\rr}^\vee$, with section~$R$. Under dimensional reduction the product becomes~$(-1)^{c_{\rr}}$ times the localized top Chern class of~$R$ on~$U_1$. The normal bundle~$N_{Z_1/U_1}$ embeds by~$dR$ in~$F_{\rr}^\vee|_{Z_1}$ with cokernel~$L^\vee$, where $L=\ker((dR)^\vee|_{Z_1})$ as in the proof of Lemma~\ref{lem:simple}. Thus the localized class is~$c_1(L^\vee)\cap[Z_1]$. Indeed on a tubular neighborhood one can scale the normal coordinates by~$\epsilon$ and divide the section by~$\epsilon$ to deform it to the normal derivative, preserving support of the zero locus. For the derivative, split off its image in the target bundle. The Thom class factors into the normal Thom class and the Euler class of the quotient on the zero section. This argument applies on equivariant approximations, or with invariant metrics for a maximal compact subgroup. Lemma~\ref{lem:simple} gives~\eqref{eq:excess}.

Finally~$H^*(BG_\rr)$ is the tensor product of the coefficient rings of the blocks. Cap multiples can be taken on the inputs since the flag stabilizer is unchanged. Every block class belongs to~$\sph$ by the one-vertex formula~\eqref{eq:alternant}.
\end{proof}

\begin{proof}[Proof of the geometric assertions of Theorem~\ref{th:rank}]
Primitivity follows from~\eqref{eq:primitive}, and Proposition~\ref{prop:restrict} proves the claims on the semistable quotient and higher multiples. It remains to determine the kernel of restriction to simples at~$\rr$.

Near~$Z_1$ take~$c_{\rr}-1$ independent entries of~$R$ as transverse coordinates. They generate the ideal locally by smoothness and Nakayama's lemma. Absorb the remaining entry by a triangular change of the dual variables. The trace is a sum of~$c_{\rr}-1$ independent pairings~$u_i v_i$ transverse to the critical line bundle. The Milnor fiber calculation and Thom--Sebastiani give a rank-one local system there shifted by~$-2(c_{\rr}-1)$ with convention~\eqref{eq:def}. It comes from the base since the line bundle retracts to its zero section. Write $\mathcal L_{\rm van}$ for that base system on $Z_1$. Integration with compact supports along the critical line lowers the shift by a further two. Dimensional reduction of the full cut bundle therefore gives
\[
 \mathcal L_{\rm van}[-2(c_{\rr}-1)-2]\simeq \Q_{Z_1}[-2c_{\rr}]
\]
equivariantly, so $\mathcal L_{\rm van}$ is constant. This also identifies the class~$v$ in Proposition~\ref{prop:restrict} with a nonzero constant on the critical line, which we normalize to one.

By duality on the smooth critical stack, restriction to its simple open becomes ordinary cohomological restriction with the common shift above. Under the length-one identification of~$\mathcal B(S)_1$ it is
\begin{equation*}
 1\otimes\pi^*\colon\Q[t]\otimes H^*(S,\Q)\longrightarrow
 \Q[t]\otimes H^*(K_S^\times,\Q)\,,\qquad \pi:K_S^\times\to S\,.
\end{equation*}
On the base factor the Thom sequence of the zero section gives
\begin{equation}\label{eq:gysin}
 H^{\rm even}(K_S^\times,\Q)=\Q\oplus\big(H^2(S,\Q)/\Q c_1(K_S)\big)\,.
\end{equation}
Indeed the map into~$H^{2i}(S)$ is multiplication by~$c_1(K_S)$ on~$H^{2i-2}(S)$, the odd groups of~$S$ vanish and~$K_S^2\ne0$ gives surjectivity onto~$H^4(S)$. Thus the image from~$\mathcal B(S)_1$ is exactly the right side of~\eqref{eq:high} and the kernel is
\[
 \Q[t]\otimes c_1(K_S)H^*(S,\Q)\,.
\]

Every positive product in dimension~$\rr$ vanishes on the simple open, since its flag would give a nonzero proper submodule. Conversely, Lemma~\ref{lem:excess} and the coefficient generators in~\eqref{eq:scalar} lift the whole displayed kernel to spherical products. Subtracting these products from a class vanishing on simples leaves an element of~$\ker\mathcal R_1$. By~\eqref{eq:kernel}, this element is again a sum of positive products. This proves both the spherical image statement and injectivity on indecomposables. The shift is the codimension computed in Proposition~\ref{prop:restrict}, and the vertex bundles there give the asserted action.
\end{proof}
\section{Coefficients and the canonical orthogonal lattice}\label{sec:coeff}

\subsection{The annihilator in arbitrary rank}

We use the geometric identification~\eqref{eq:high} proved in Section~\ref{sec:simple} and the coefficient action~\eqref{eq:coeffdesc} to recover $\PPi_\rr$ from the quiver and the ranks. The Hilbert series~\eqref{eq:series} will follow from this calculation. The first step is to express the higher Chern classes in terms of the first Chern classes. The remaining linear relations are determined by the skew adjacency matrix. In this section $x_i$ denotes the \emph{sum} of the Chern roots at vertex $i$. With $s$ a formal variable, set
\[
 1+\sum_{k=1}^{r_i} c_{ik}s^k=\prod_{u=1}^{r_i}(1+x_{iu}s),
 \qquad x_i=c_{i1}=\sum_{u=1}^{r_i}x_{iu},
 \qquad x=(x_i)_{i\in Q_0}.
\]
We regard $x$ as a column and use polynomial degrees $\deg c_{ik}=k$. The ideal of the line $\Q\rr$ in $\Q[x_1,\ldots,x_n]$ is
$\mathfrak a_\rr=(x_i/r_i-x_1/r_1\mid 2\le i\le n)$.

\begin{cor}\label{cor:highann}
Under the assumptions of Theorem~\ref{th:rank}, $\PPi_\rr$ is cyclic over~$H^*(BG_\rr)$, generated by~$\bar v$ corresponding to~$1\otimes 1$ in~\eqref{eq:high}. Its annihilator $\operatorname{Ann}(\PPi_\rr)=\{u\in H^*(BG_\rr):u\bar v=0\}$ is
\begin{equation}\label{eq:highann}
 \big((B_Qx)_i\mid 1\le i\le n\big)+\mathfrak a_{\rr}^2+
 \left(c_{ik}-\binom{r_i}{k}(x_i/r_i)^k\ \bigg|\ 2\le k\le r_i,\ 1\le i\le n\right).
\end{equation}
After eliminating the higher Chern classes this gives the first infinitesimal neighborhood of the rank line in~$\ker B_Q$.
\end{cor}

\begin{proof}
Put $K=c_1(K_S)$, $K^2=K\cdot K$, $D_i=c_1(E_i)$ and $P_S=H^2(S,\Q)/\Q K$, with $\bar D$ the class of $D$ in $P_S$. By~\eqref{eq:scalar} and~\eqref{eq:gysin} the degree-one coefficient map is the surjection
\[
 \bigoplus_{i\in Q_0}\Q x_i\longrightarrow\Q t\oplus P_S,\qquad
 x_i\longmapsto r_i t+\bar D_i .
\]
This proves cyclicity. Since products of any two classes in~$P_S$ vanish, the Chern polynomial with formal variable~$s$ on the simple locus is
\[
 c_s(\pi^* E_i\otimes\mathcal L_{\rm sc})
 =(1+ts)^{r_i}+\bar D_i s(1+ts)^{r_i-1}
 =(1+(x_i/r_i)s)^{r_i}
\]
in the coefficient action. This eliminates the higher Chern classes.

To compute the linear relations, let~$C$ be as in~\eqref{eq:matrix}, $H=C^{-1}$ and~$w_i=-K\cdot D_i$. The tilting assumption gives~$C_{ij}=\chi(E_i,E_j)$. Counting the reversed relations and applying Riemann--Roch gives
\[
 B_Q=H^{\mathsf T}-H=H^{\mathsf T}(C-C^{\mathsf T})H\,,\qquad
 C-C^{\mathsf T}=\rr w^{\mathsf T}-w\rr^{\mathsf T}\,.
\]
The rank and anticanonical degree functionals are independent, as seen on~$\mathcal O_S$ and~$K_S$ since~$K^2>0$. Thus~$\operatorname{im} B_Q$ is spanned by~$H^{\mathsf T}\rr$ and~$H^{\mathsf T}w$.

For $b=(b_i)_i\in\Q^{Q_0}$ and $F=\sum_i b_i[E_i]\in K_0(S)\otimes\Q$, the vector~$C^{\mathsf T}b$ has entries~$\chi(F,E_j)$. A linear relation~$\sum b_i x_i$ means exactly~$\rank F=0$ and~$c_1(F)\in\Q K$. For rank zero, Riemann--Roch gives
\[
 \chi(F,E_j)=r_j\chi(F,\mathcal O_S)-c_1(F)\cdot D_j\,.
\]
Hence every relation vector lies in~$\operatorname{im} B_Q$. Conversely~$H^{\mathsf T}\rr$ and~$H^{\mathsf T}w$ are the coordinate vectors of~$[k(p)]$ and~$[K_S]-[\mathcal O_S]-K^2[k(p)]$, respectively, by the same formula and~$\chi(K_S^{-1})-\chi(\mathcal O_S)=K^2$. Both give relations. Skew symmetry identifies this image with the row span.

After imposing the linear relations, we obtain the polynomial ring~$\operatorname{Sym}(\Q t\oplus P_S)$. The ideal of the rank line is generated there by~$P_S$, since its linear forms are those whose~$t$ coefficient vanishes. Quotienting by its square leaves exactly~$\Q[t]\otimes(\Q\oplus P_S)$, proving~\eqref{eq:highann}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:rank}]
By the proof of Corollary~\ref{cor:highann} the linear relations have rank two and~$\Q t\oplus P_S$ has dimension~$n-2$. Equation~\eqref{eq:gysin} gives
\begin{equation}\label{eq:betti}
 b_2(S)=n-2\,,\qquad \dim P_S=n-3\,.
\end{equation}
In Proposition~\ref{prop:restrict} we found~$\dim X_\rr=\dim G_\rr+c_{\rr}$. Adding the cut coordinates gives~$\dim Y_\rr=\dim G_\rr+2c_{\rr}$, proving the cut-independent formula~\eqref{eq:series}. The series follows by taking the degrees of the constant and the~$n-3$ independent divisor classes. Finally, the constant class survives in~\eqref{eq:high}. Since~$\rr$ has at least two positive entries, every spherical word at~$\rr$ is a product of positive classes. Hence the constant class admits no spherical lift.
\end{proof}

\subsection{The integral lattice}

We now use the integral kernel of the skew adjacency matrix to recover the intersection pairing on the orthogonal complement of the canonical class. To compare coefficient actions, put
\[
 \Lambda_Q=\ker(B_Q:\mathbb Z^{Q_0}\to\mathbb Z^{Q_0})\,,\qquad
 A_{Q,\rr}=H^*(BG_\rr)/\operatorname{Ann}(\PPi_\rr)\,,
\]
with~$\deg x_i=1$. For the current thread order $\prec$, equation~\eqref{eq:skew} gives $H_{ii}=1$, $H_{ij}=-(B_Q)_{ij}$ for $i\prec j$ and $H_{ij}=0$ for $j\prec i$.

\begin{cor}\label{cor:lattice}
Under the hypotheses of Theorem~\ref{th:rank}, the pairing~$v^{\mathsf T}Hw$ on~$\Lambda_Q$ induces an integral isometry
\begin{equation}\label{eq:lat}
 \Lambda_Q/\mathbb Z\rr\simeq
 K_S^\perp=\{D\in\operatorname{Pic}(S)\mid K_S\cdot D=0\}\,,
\end{equation}
where the right side carries the negative of the intersection pairing. This lattice is positive definite. The degree-one nilpotent elements of~$A_{Q,\rr}$ form its rational dual.

\end{cor}
\begin{proof}
Use $K_0(S)\to\mathbb Z^{Q_0}$, $F\mapsto v=(\chi(F,E_i))_{i\in Q_0}$. This is an integral change of coordinates since~$v=C^{\mathsf T}b$ for the coordinates~$b$ of~$F$ in the exceptional basis. Now~$B_Qv=0$ means~$H^{\mathsf T}v=Hv$, equivalently~$\chi(F,-)=\chi(-,F)$. By Riemann--Roch this is exactly~$\rank F=0$ and~$K_S\cdot c_1(F)=0$. On this kernel the map~$v\mapsto c_1(F)$ is onto~$K_S^\perp$ by taking a line bundle minus~$\mathcal O_S$. Its kernel is~$\mathbb Z\rr$ by the rank-zero Euler formula in Corollary~\ref{cor:highann} and the class of a point. If~$w$ corresponds to~$G$, then
\[
 v^{\mathsf T}Hw=\chi(G,F)=-c_1(F)\cdot c_1(G)\,.
\]
Since~$\operatorname{Pic}^0(S)=0$ by Kodaira vanishing and~$-K_S$ is ample, the Hodge index theorem gives positive definiteness in~\eqref{eq:lat}. A rotation fixes these coordinates since twisting a target~$E_i$ by~$K_S$ does not change its pairing with~$F$ on this kernel.

By Corollary~\ref{cor:highann} the ring~$A_{Q,\rr}$ consists of polynomial functions on~$\Lambda_Q\otimes\Q$ modulo the square of the ideal of~$\Q\rr$. The degree-one nilpotents are precisely the linear forms vanishing on the rank line. Evaluation therefore gives the duality
\[
 \{\ell\in(A_{Q,\rr})_1:\ell^2=0\}
 \xrightarrow{\sim}\operatorname{Hom}_{\mathbb Z}(\Lambda_Q/\mathbb Z\rr,\Q),
 \qquad \ell\longmapsto([v]\mapsto\ell(v)).
\]
\end{proof}
\section{Empty semistable loci away from the rank ray}\label{sec:empty}

For each dimension vector $\mathbf d$, define its attractor weight by
\[
 \vartheta(\mathbf d)=-B_Q\mathbf d,\qquad
 \vartheta(\mathbf d)_i=\sum_j(a_{ji}-a_{ij})d_j .
\]
For $\mathbf d\notin\Q\rr$ with $|\operatorname{supp}(\mathbf d)|\ge2$, consider the following assertion, using the Euclidean norm.
\begin{equation}\label{eq:empty}
 \forall\epsilon>0\quad\exists\ \text{generic }\theta\in\mathbf d^\perp:
 \quad\|\theta-\vartheta(\mathbf d)\|<\epsilon,\qquad
 \operatorname{Jac}_{\mathbf d}(Q,W)^{\theta\text{-}\mathrm{ss}}=\varnothing.
\end{equation}

\begin{main}[Generators and empty loci]\label{th:gen}
Under the hypotheses of Theorem~\ref{th:rank}, statement~\eqref{eq:empty} holds for every~$\mathbf d\notin\Q\rr$ with at least two positive entries. For the \hyperref[def:indecomposables]{space of \mbox{indecomposables}} $\PPi=\HH_+/\HH_+^2$ we obtain
\begin{equation}\label{eq:answer}
 \operatorname{Supp}\PPi=\{e_1,\ldots,e_n,\rr\}\,.
\end{equation}
Choose a homogeneous basis~$\mathcal D_{\rm ev}$ of~$H^{\rm even}(K_S^\times,\Q)$. The vertex classes $e_{i,j}=x_i^j$ for $i\in Q_0$, $j\ge0$, together with homogeneous lifts of $t^j\otimes\alpha$ for $j\ge0$, $\alpha\in\mathcal D_{\rm ev}$, form a minimal homogeneous generating set.
\end{main}

A single generic weight with empty semistable locus for each of the indicated vectors suffices to prove generation. To establish~\eqref{eq:empty}, we choose the cut from the signs of~$\vartheta(\mathbf d)$ and use both ends of a complex of bundles to exclude semistable modules. Corollary~\ref{cor:interior} gives emptiness on an entire neighborhood in the interior case in~\eqref{eq:interval}. At an endpoint, semistable modules may exist for the attractor weight itself. We perturb the weight and use the bottom cohomology sheaf to exclude them. The proof is independent of the cyclic order constructed in Section~\ref{sec:directions}.

Return to $P=-K_S$ and $\Xi=\Phi^{-1}$ for the chosen thread. For a $B$-module $N$ define
\[
 R(\dim N)=\rank(\Xi N),\qquad D(\dim N)=P\cdot c_1(\Xi N).
\]
These additive functionals on $\mathbb Z^{Q_0}$ depend on the cut. Write $\theta(N)=\theta(\dim N)$ for any weight, and $\chi_B(\mathbf v,\mathbf d)=\mathbf v^{\mathsf T}H\mathbf d$ for the Euler pairing in the simple basis. For all dimension vectors~$\mathbf v,\mathbf d$,
\begin{equation}\label{eq:detweight}
 \vartheta(\mathbf d)(\mathbf v)
 =\chi_B(\mathbf v,\mathbf d)-\chi_B(\mathbf d,\mathbf v)
 =R(\mathbf v)D(\mathbf d)-D(\mathbf v)R(\mathbf d)\,.
\end{equation}
Indeed the resolution in Lemma~\ref{lem:completion} gives the Euler matrix~$H=1-U+V$ in the simple basis. Now use~\eqref{eq:skew} and Riemann--Roch. In particular the determinant is independent of the rotation.

\subsection{Choosing a cut and perturbing the weight}

Fix~$\mathbf d\notin\Q\rr$ with at least two positive entries. First suppose~$\theta=\vartheta(\mathbf d)\ne0$. Since~$R(\rr)=D(\rr)=0$, we have~$\theta(\rr)=0$. As every rank is positive, the coordinates of~$\theta$ take both signs. By Lemma~\ref{lem:rotate} we may rotate, numbering the new order from one, so that
\[
 \theta_n<0\le\theta_1\,.
\]
Use~$l=\mu(T_1)-P^2$, $u=\mu(T_n)$ and~$I_{\max}=\{i:\mu(T_i)=\mu(T_1)\}$ as in Section~\ref{sec:stab}. The first simple is injective and the last projective over~$B$. Their inverse images are~$T_1(-P)[2]$ and~$T_n$. Hence
\[
 \frac{\theta_1}{r_1}=D(\mathbf d)-lR(\mathbf d)\,,\qquad
 \frac{\theta_n}{r_n}=D(\mathbf d)-uR(\mathbf d)\,.
\]
The period of the slopes gives~$l\le u$. Subtraction now forces~$l<u$ and~$R(\mathbf d)>0$. Thus
\begin{equation}\label{eq:interval}
  \lambda=D(\mathbf d)/R(\mathbf d)\in[l,u)\,,\qquad
  \theta=R(\mathbf d)(\lambda R-D)\,.
\end{equation}

For the chosen thread recall the point extensions of Proposition~\ref{prop:stable}. A trivialization of $K_S^{-1}|_p$ gives
\[
 \epsilon_p:M\otimes_B P_p\xrightarrow{\sim}P_p,\qquad
 (P_p,\nu\epsilon_p)\in J\text{-}\mathrm{mod}\quad(\nu\in\C).
\]

\begin{lem}\label{lem:interior}
Fix a thread and any $\sigma\in\rr^\perp$ stabilizing all point modules over $B$. Every $\sigma$-semistable Jacobi module of weight zero and nonnegative rank has only factors of the form $(P_p,\nu\epsilon_p)$ in a stable filtration of weight zero.
\end{lem}
\begin{proof}
Take a Jordan--H\"older filtration in the category of semistables of weight zero. For such a factor with underlying~$B$-module~$N$ of nonnegative rank,
\[
 \chi_B(P_p,N)=R(\dim N)\ge0
\]
by Riemann--Roch. If both Hom spaces between~$P_p$ and~$N$ vanish for every~$p$, then Serre duality kills~$\operatorname{Ext}^2_B(P_p,N)$, and the inequality forces~$\operatorname{Ext}^1_B(P_p,N)=0$ as well. This contradicts detection by point sheaves. As in Proposition~\ref{prop:stable}, a nonzero Hom space gives a nonzero Jacobi map in one direction to or from a point extension~$(P_p,\nu\epsilon_p)$. Both objects are stable of slope zero since the underlying point module is stable and the factor is stable. They are isomorphic. Thus every nonnegative-rank factor has rank zero and dimension~$\rr$. All factors thus have nonpositive rank. Nonnegative total rank excludes every negative-rank factor.
\end{proof}

\begin{cor}\label{cor:interior}
If $l<\lambda<u$ in~\eqref{eq:interval}, the semistable Jacobi locus in dimension $\mathbf d$ is empty for every weight in some neighborhood of $\vartheta(\mathbf d)$ in $\mathbf d^\perp$.
\end{cor}
\begin{proof}
Proposition~\ref{prop:width} gives point stability at $\theta$ itself. Lemma~\ref{lem:interior} would force rank zero, contradicting $R(\mathbf d)>0$. Explicitly, put $[0,\mathbf d]=\{\mathbf v\in\mathbb N^{Q_0}:0\le v_i\le d_i\text{ for all }i\}$. The open neighborhood
\[
 \{\sigma\in\mathbf d^\perp:\sigma(\mathbf v)\theta(\mathbf v)>0
   \text{ for every }\mathbf v\in[0,\mathbf d]\text{ with }\theta(\mathbf v)\ne0\}
\]
preserves every strictly destabilizing inequality.
\end{proof}

At the endpoint the attractor weight itself can admit semistables. In the initial plane model take $\mathbf d=(2,1,1)$, so $\theta=(0,3,-3)$. Two copies of the first vertex simple together with a representation on vertices two and three with one nonzero arrow $2\to3$ give a semistable direct sum. All Jacobi relations vanish, and the only nonzero proper submodule of the last summand is the third vertex simple. We now give a perturbation that works throughout~\eqref{eq:interval}.

Each vertex in~$I_{\max}$ is a source of~$Q'$ by the formula for slope increments in Proposition~\ref{prop:width}. There are no arrows between these vertices, even in~$Q$, since there are no paths between them giving relations. In particular~$R(e_i)=r_i$ and~$\theta_i\ge0$ for~$i\in I_{\max}$. Write~$L(\mathbf v)=\sum_{i\notin I_{\max}}v_i$. If~$L(\mathbf d)=0$, every module of this dimension splits as a sum of vertex simples. Any generic weight in~$\mathbf d^\perp$ gives a positive-weight summand. This proves~\eqref{eq:empty} in that case.

Assume~$L(\mathbf d)>0$. Set
\begin{equation}\label{eq:perturb}
 b=R-\frac{R(\mathbf d)}{L(\mathbf d)}L\,,\qquad \tau=\theta+\epsilon b\,.
\end{equation}
Then~$b(\mathbf d)=0$, $b(\rr)<0$ and~$b(e_i)=r_i$ on~$I_{\max}$. We claim that for all sufficiently small~$\epsilon>0$,
\begin{equation}\label{eq:twosigns}
 \tau_i>0\quad(i\in I_{\max})\,,\qquad
 \tau(\dim U)<0\quad(0\ne U\subseteq P_p,\ p\in S)
\end{equation}
where~$U$ is any~$B$-submodule, including the whole point module.

Recall from the proof of Proposition~\ref{prop:width} that for a $B$-module $N$ we have
\[
 F_N=H^{-2}(\Xi N),\qquad G_N=H^0(\Xi N),\qquad
 U_N=\Phi(F_N[2])\simeq\operatorname{Ext}^2_S(T,F_N).
\]
For a proper nonzero submodule $U\subset P_p$ use~\eqref{eq:pointbound} with the quotient $V=P_p/U$. We obtain $\theta(\dim U)\le0$. Equality requires~$G_U$ to have rank and degree zero and~$F_V$ to attain the first bound in~\eqref{eq:extremes}, since~$\lambda<u$. Thus~$G_U$ has finite length~$m$ and
\[
 \dim U=m\rr-\dim U_V\,.
\]
Here the minus sign comes from~$H^{-1}\Xi U=F_V$. By~\eqref{eq:edge}, $U_V$ is supported on~$I_{\max}$. Necessarily $m>0$, so $b(\dim U)=m b(\rr)-\sum_{i\in I_{\max}} r_i(\dim U_V)_i<0$. The whole module has negative~$b$-weight as well. There are only finitely many subvectors of~$\rr$, proving the uniform claim. We also take~$\epsilon$ small enough to preserve all strict signs of~$\theta$ on the integral box~$[0,\mathbf d]$.

\subsection{The obstruction from the bottom cohomology sheaf}

At the endpoint we will derive a contradiction by constructing a nonzero Jacobi submodule of positive~$\tau$-weight. Suppose there is a~$\tau$-semistable Jacobi module~$(N,\alpha)$ of dimension~$\mathbf d$, with underlying~$B$-module~$N$. It is also~$\theta$-semistable. There is no nonzero~$B$-map~$N\to P_p$ for any~$p$. Otherwise the eigenvector argument using~\eqref{eq:hom} gives a nonzero Jacobi map to~$(P_p,\nu\epsilon_p)$ for some scalar~$\nu$. Its image has negative~$\tau$-weight by~\eqref{eq:twosigns}, impossible for a quotient. Since
\[
 \operatorname{Hom}_B(N,P_p)=\operatorname{Hom}_S(G_N,k(p))
\]
by truncation, this proves~$G_N=0$. But~$R(\mathbf d)>0$, so~$F_N\ne0$.

Applying $\Phi$ to the truncation $F_N[2]\to\Xi N$ gives a map
\begin{equation}\label{eq:bottom}
 U_N=\Phi(F_N[2])\longrightarrow N
\end{equation}
whose image is a Jacobi submodule. Indeed the action~$\alpha:M\otimes_B N\to N$ is equivalently a map~$\mathcal F_B(N)\to N$ by truncation, hence a map~$(\Xi N)(P)\to\Xi N$. Taking the bottom cohomology sheaf gives a map~$F_N(P)\to F_N$. The square with the two bottom truncations commutes since twist is exact. Applying~$H^0\Phi$ and using Lemma~\ref{lem:completion} makes~\eqref{eq:bottom} a map of modules over~$T_B M$.

For the map $\beta:U_N\to N$ in~\eqref{eq:bottom} put $K=\ker\beta$, $I=\operatorname{im}\beta$ and $\overline N=N/I$. Set~$A=H^{-1}(\Xi N)$. Since $G_N=0$, applying~$\Phi$ to the truncation triangle $F_N[2]\to\Xi N\to A[1]\to F_N[3]$ gives
\[
 \operatorname{Cone}(\beta)\simeq(\Phi A)[1],\qquad
 H^{-1}(\operatorname{Cone}(\beta))=K,\qquad
 H^0(\operatorname{Cone}(\beta))=\overline N .
\]
These are the only possible nonzero cohomology modules. Truncating the cone and shifting by $[-1]$ gives the triangle
\[
 K\longrightarrow\Phi A\longrightarrow\overline N[-1]\longrightarrow K[1].
\]
After applying $\Xi$, the long exact sequence contains
\[
 H^{j-2}(\Xi\overline N)\longrightarrow H^j(\Xi K)\longrightarrow H^j(A).
\]
For $j<0$ both outer terms vanish since $\Xi\overline N$ has degrees in $[-2,0]$ and $A$ is a sheaf. Thus $\Xi K$ is concentrated in degree zero, where it is a quotient of a sum of the $T_i$. In particular $I\ne0$, since otherwise $K=U_N$ and $\Xi K\simeq F_N[2]$ with $F_N\ne0$. By~\eqref{eq:extremes} and~\eqref{eq:interval},
\[
 \theta(K)\le0\,,\qquad
 \theta(U_N)=R(\mathbf d)(\lambda\rank F_N-\deg F_N)\ge0\,.
\]
Thus~$0\ge\theta(I)=\theta(U_N)-\theta(K)\ge0$. Since $F_N$ is a nonzero bundle, equality forces $\lambda=l$ and $\deg F_N=l\rank F_N$. Now~\eqref{eq:edge} puts~$U_N$ and hence~$I$ on~$I_{\max}$. Since~$I\ne0$, equation~\eqref{eq:twosigns} gives~$\tau(I)>0$, contradicting semistability. This argument includes the case~$\theta_1=0$.

\subsection{Zero attractor weight and complete generation}

If~$\vartheta(\mathbf d)=0$, then~$R(\mathbf d)=D(\mathbf d)=0$ by~\eqref{eq:detweight}. The two functionals are independent, as is seen on~$\mathcal O_S$ and~$\mathcal O_S(P)$. Choose a thread with~$l<u$ and a weight~$\sigma=\lambda R-D$ with~$l<\lambda<u$. It lies in~$\mathbf d^\perp$. By Proposition~\ref{prop:width} it stabilizes all point modules. Lemma~\ref{lem:interior} therefore rules out a semistable module, since its dimension would be a multiple of~$\rr$.

Scaling~$\sigma$ by arbitrarily small positive constants preserves the empty locus. In both cases emptiness persists under sufficiently small perturbations in~$\mathbf d^\perp$, since one need only preserve the strict signs on~$[0,\mathbf d]$. Avoiding the countably many proper hyperplanes $\{\tau\in\mathbf d^\perp:\tau(\mathbf v)=0\}$ for $\mathbf v\in\mathbb Z^{Q_0}\setminus\Q\mathbf d$ gives~\eqref{eq:empty}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:gen}]
For each tested~$\mathbf d$ the generic weight just found separates slopes by the argument after~\eqref{eq:primitive}. Lemma~\ref{lem:pbw} gives~$\PPi_{\mathbf d}=0$. At a single vertex formula~\eqref{eq:alternant} gives $\PPi_{h e_i}=0$ for $h\ge2$, while $\PPi_{e_i}=\HH_{e_i}=\Q[x_i]$. Proposition~\ref{prop:restrict} handles~$m\rr$ for~$m>1$. The remaining components are nonzero by~\eqref{eq:high} and the vertex definition. Any homogeneous lifts of their bases generate by induction on total dimension, since every class modulo these lifts is a sum of products of smaller total dimensions. Independence in the quotient proves minimality.
\end{proof}
\subsection{Contracted curves and additional generators}\label{sec:boundary}

We now drop the assumption that $S$ is del Pezzo. The vanishing in~\eqref{eq:van} leaves room for curves of anticanonical degree zero. Such a curve produces an additional family of generators. Here we use all finite-dimensional modules of the ordinary Jacobi algebra
\begin{equation*}
 J=\C Q/(\partial_aW:a\in Q_1)\,.
\end{equation*}
In particular we impose no nilpotence condition on cycles.

\begin{main}[An ampleness criterion]\label{th:ample}
Let~$S$ be a smooth connected projective complex surface. Let~$T=\bigoplus_{i=1}^nT_i$ be a tilting bundle with pairwise nonisomorphic indecomposable summands,~$n\ge2$, directed endomorphism algebra and vanishing~\eqref{eq:van}. Form~$(Q,W)$ from the minimal presentation of~$B=\operatorname{End}_S(T)^{\rm op}$ as above, and put~$\rr=(\rank T_i)_i$. The following conditions are equivalent.
\begin{enumerate}
\item The divisor~$-K_S$ is ample.
\item For every~$\mathbf d\notin\Q\rr$ with~$|\operatorname{supp}(\mathbf d)|\ge2$, the emptiness assertion~\eqref{eq:empty} holds.
\item The support of~$\HH_+/\HH_+^2$ is exactly~$\{e_i:i\in Q_0\}\cup\{\rr\}$.
\end{enumerate}
If ampleness fails, there exists a vector~$\mathbf d$ as in~{\rm(2)} with~$\mathbf d\le\rr$ for which a simple~$J$-module of dimension~$\mathbf d$ exists and~$\PPi_{\mathbf d}$ contains a polynomial family of linearly independent classes starting in degree~$\dim F_{\mathbf d}-1$ for the original cut.
\end{main}

Write~$P=-K_S$. If~$P$ is ample, Theorem~\ref{th:gen} gives both conclusions. For the converse we construct an additional generator from a curve contracted by the anticanonical morphism. We find a simple quotient of a point module whose restriction to the cut algebra has an open orbit. On an open neighborhood in the critical locus the vanishing cycles are constant up to shift. This detects a class that survives modulo products.

Suppose henceforth that~$P$ is not ample. Proposition~\ref{prop:test} gives~$\operatorname{gl.dim}\operatorname{End}_S(T)=\operatorname{gl.dim}B=2$. Tomonaga's theorem for such tilting bundles~\cite[Theorem 0.3]{Tom} implies that~$P$ is semiample and big. In particular~$P$ is nef and~$P^2>0$. We use the equivalence~\eqref{eq:equiv}, the grading~\eqref{eq:roll} and the functor~$\mathcal F_B$ of Lemma~\ref{lem:completion}. All three are available before imposing ampleness. The basis argument of~\eqref{eq:primitive} also applies without point stability.

\paragraph{A simple quotient over a contracted curve.}
By the Nakai--Moishezon criterion there is an integral curve~$C$ with~$P\cdot C=0$. The Hodge index theorem gives~$C^2<0$. For the arithmetic genus $p_a(C)=1-\chi(\mathcal O_C)$, adjunction gives~$2p_a(C)-2=C^2$. Hence~$C^2=-2$ and~$C\simeq\PP^1$. In particular~$\mathcal O_C(P)$ is trivial. Write~$\iota:C\hookrightarrow S$ for the inclusion and split
\begin{equation*}
 E_i|_C=\bigoplus_{\nu=1}^{r_i}\mathcal O_C(a_{i\nu})\,,\qquad
 a=\max_{i,\nu}a_{i\nu}\,.
\end{equation*}
Some~$a_{i\nu}$ is strictly smaller than~$a$. Otherwise all the complexes
\begin{equation*}
 \mathrm R\operatorname{Hom}_S(T_i,\iota_*\mathcal O_C(-a-1))
 \simeq \mathrm R\Gamma(C,\mathcal O_C(-1))^{\oplus r_i}
\end{equation*}
would vanish, contradicting generation by~$T$.

Fix~$p\in C$ and a trivialization of~$\mathcal O_S(P)|_p$. Evaluate the maps in~\eqref{eq:roll} at~$p$ using the induced trivializations of all powers. Twisted composition makes~$V=\bigoplus_i E_i|_p$ a~$J$-module. The fibers of the summands of degree~$a$ form a nonzero proper submodule. Indeed the restrictions of the twisted maps have no component from degree~$a$ to any lower degree. Choose a simple quotient~$N$ of~$V$ and put~$\mathbf d=\dim N$. Then~$0\ne\mathbf d\le\rr$ and~$\mathbf d\ne\rr$. Primitivity implies~$\mathbf d\notin\Q\rr$.

For~$h=2,3$ choose~$\sigma_h\in H^0(S,\mathcal O_S(hP))$ with value one at~$p$. To justify both choices, apply the Beltrametti--Sommese criterion as stated in~\cite[Theorem 2.3]{DR} with~$k=0$ and~$M=(h+1)P$. This divisor is nef of square at least nine. A base point of~$K_S+M$ would give an effective divisor~$D$ satisfying
\begin{equation*}
 M\cdot D-1\le D^2<M\cdot D/2<1\,.
\end{equation*}
Divisibility forces~$M\cdot D=0$, hence~$D^2=-1$, contradicting the evenness of~$D^2+K_S\cdot D$. Each~$\sigma_h$ gives the central element~$\bigoplus_i\sigma_h\,1_{E_i}\in J_h$ by~\eqref{eq:roll}. Both act as the identity on~$N$. Every positive-degree element kills a module supported at a single vertex, since there are no loops. Thus~$\mathbf d$ has at least two positive entries. Simplicity implies stability for every~$\theta\in\mathbf d^\perp$, contradicting~\eqref{eq:empty} for this~$\mathbf d$.

\paragraph{Rigidity after forgetting the cut.}
To show that the orbit of the quotient is open in the scheme of relations, we prove rigidity after restriction. Two consecutive powers of the anticanonical twist determine the action of a single twist.

\begin{lem}\label{lem:nullrigid}
On restriction to~$B$, the module~$N$ satisfies
\begin{equation*}
 \mathcal F_B N\simeq N\,,\qquad
 \operatorname{End}_B(N)=\C\,,\qquad
 \operatorname{Ext}^1_B(N,N)=0\,,\qquad
 \dim\operatorname{Ext}^2_B(N,N)=1\,.
\end{equation*}
\end{lem}
\begin{proof}
Use the bimodule~$M$ of~\eqref{eq:resolution}. For~$h\ge1$ the action of~$J_h=M^{\otimes_B h}$ defines a morphism
\begin{equation*}
 a_h:\mathcal F_B^h N\longrightarrow H^0\mathcal F_B^h N
       \simeq J_h\otimes_B N\longrightarrow N\,.
\end{equation*}
The first map is truncation in nonpositive degrees. Since maps from such complexes to a module factor uniquely through zeroth cohomology, associativity gives~$a_{h+1}=a_1\circ\mathcal F_B(a_h)$.

For~$h=2,3$ let~$b_h:N\to\mathcal F_B^h N$ be induced by multiplication by~$\sigma_h$ on~$\Xi N$. Its map on zeroth cohomology sends~$v$ to~$\sigma_h\otimes v$. This follows on~$B$ from~\eqref{eq:roll} and on~$N$ by naturality for~$B\to N$, $1\mapsto v$. Hence~$a_h b_h=1_N$. As $D^b(B\text{-}\mathrm{mod})$ is idempotent complete, this splitting gives $\mathcal F_B^h N\simeq N\oplus N'_h$. The endomorphism spaces of~$\mathcal F_B^h N$ and~$N$ in the derived category have the same finite dimension, since~$\mathcal F_B$ is an equivalence. If $N'_h\ne0$, its identity would contribute at least one extra dimension to the first space. Thus~$N'_h=0$ and $a_h=b_h^{-1}$.

For $u\in\operatorname{End}_B(N)$, naturality of multiplication by $\sigma_h$ gives $\mathcal F_B^h(u)b_h=b_hu$, hence $u a_h=a_h\mathcal F_B^h(u)$ for $h=2,3$. By associativity $a_1=a_3\mathcal F_B(a_2)^{-1}$ is an isomorphism. Applying $\mathcal F_B$ to the identity for $h=2$ gives the middle equality in
\[
 u a_1=a_3\mathcal F_B^3(u)\mathcal F_B(a_2)^{-1}
      =a_3\mathcal F_B(a_2)^{-1}\mathcal F_B(u)=a_1\mathcal F_B(u).
\]
Taking zeroth cohomology shows that every $u$ commutes with the cut action. Since~$J=T_B M$, simplicity gives~$\operatorname{End}_B(N)=\operatorname{End}_J(N)=\C$. Put~$L=\Xi N$. We have~$L(P)\simeq L$, so Serre duality gives the assertion in degree two.

Write~$D_L=c_1(L)$. Comparing Chern characters under the twist gives~$\rank L=0$ and~$P\cdot D_L=0$. If~$D_L$ were numerically trivial, Riemann--Roch would give~$d_i=\chi(T_i,L)=r_i\chi(\mathcal O_S,L)$, contrary to~$\mathbf d\notin\Q\rr$. Thus~$-D_L^2$ is strictly positive by the Hodge index theorem and even by adjunction. By Riemann--Roch again,
\begin{equation*}
 2-\dim\operatorname{Ext}^1_B(N,N)=\chi_B(N,N)=\chi(L,L)=-D_L^2\,.
\end{equation*}
Consequently~$D_L^2=-2$ and the first extension group vanishes.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:ample}]
Abbreviate~$X=X_{\mathbf d}$, $F=F_{\mathbf d}$, $Z=Z_{\mathbf d}$, $G=G_{\mathbf d}$, $c=\dim F$ and~$g=\dim G$ for the original cut. Let~$x\in Z$ represent the restriction of~$N$ to~$B$, and put~$O=Gx$. Its stabilizer is the scalar group~$\C^*$ by Lemma~\ref{lem:nullrigid}. The quotient~$T_xZ/T_xO$ identifies with~$\operatorname{Ext}^1_B(N,N)$. Indeed a first-order variation of the arrow matrices satisfying the linearized relations gives the upper right blocks of a self-extension. Changing its vertex splittings adds exactly an infinitesimal orbit vector. Therefore~$\dim T_x Z=\dim O=g-1$, and~$O$ is a smooth open orbit in the scheme~$Z$. Evaluating~\eqref{eq:resolution} on~$N$ gives
\begin{equation*}
 g-\dim X+c=\chi_B(N,N)=2\,,\qquad
 \operatorname{codim}_X O=c-1\,.
\end{equation*}

Under dimensional reduction~\cite[Theorem A.1 and Corollary A.9]{D} and the Thom isomorphism of Section~\ref{sec:reduce}, let~$v\in\HH_{\mathbf d}$ correspond to the equivariant fundamental class~$[\overline O]\in H^{\BM,G}_{2(g-1)}(Z)$. Its polynomial degree is~$c-1$. On the invariant open~$U=X\setminus(Z\setminus O)$ it restricts to the class corresponding to~$[O]$, by compatibility of reduction with restriction on the base.

Write~$R:U\to F^\vee$ for the relations. The critical locus in~$U\times F$ is the line bundle~$\ker((dR)^\vee|_O)$ over~$O$, where the kernel is taken after dualizing~$dR$. Indeed~$R$ cuts out~$O$ scheme-theoretically. Locally along~$O$, choose~$c-1$ independent entries of~$R$ as normal coordinates. They generate the ideal, so a triangular change in~$F$ absorbs the remaining entry. In the resulting coordinates the function is~$\sum_{j=1}^{c-1}u_j v_j$ with one free fiber coordinate. Each transverse pairing contributes a rank-one vanishing cycle shifted by $-2$ in convention~\eqref{eq:def}. Thom--Sebastiani therefore gives a rank-one system shifted by $-2(c-1)$, independently of ampleness. It descends to~$O$ by contraction of the line. For the projection~$\pi_U:U\times F\to U$, relative dimensional reduction gives
\begin{equation*}
 \mathrm R(\pi_U)_!\varphi_{f_{\mathbf d}|_{U\times F}}\simeq\Q_O[-2c]
\end{equation*}
with extension by zero and Tate twists suppressed. Integration over the critical line contributes the remaining shift~$-2$, so the descended system is constant. Thus duality identifies the class over~$U$ with a nonzero constant on the critical line. This argument includes~$c=1$, when the local function vanishes.

The point defined by~$N$ is nonzero on this line since a simple module with zero cut action would be a vertex simple of~$B$. Scaling its cut action by any nonzero scalar preserves all submodules. Transitivity on~$O$ shows that the entire punctured line consists of simple modules. Its quotient stack is~$\C^*\times B\C^*$, since the stabilizer of~$x$ acts trivially on~$F$. Restriction to this open of the critical locus preserves the constant and kills all positive products by the absence of invariant flags. For any~$i$ with~$d_i>0$ put
\begin{equation*}
 t_i=\frac1{d_i}\sum_{u=1}^{d_i}x_{iu}\in R_{\mathbf d}\,.
\end{equation*}
Its restriction generates~$H^*(B\C^*,\Q)$. Hence the classes of~$t_i^j v$ for~$j\ge0$ are linearly independent modulo products. Thus~{\rm(3)} fails at the same dimension vector that disproves~{\rm(2)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:generators}]
The equivalence follows from {\rm(1)} and {\rm(3)} of Theorem~\ref{th:ample}. When $-K_S$ is ample, Theorem~\ref{th:rank} identifies the rank component and its degrees by~\eqref{eq:high}. Theorem~\ref{th:gen} gives the vertex components and shows that lifting bases of these components and the rank component gives a minimal generating set.
\end{proof}

\paragraph{The contracted section of the second Hirzebruch surface.}
Take $\FF_2=\PP_{\PP^1}(\mathcal O\oplus\mathcal O(2))$ in the convention of one-dimensional quotients. For a divisor $D$ on $\FF_2$ write $H^q(D)=H^q(\FF_2,\mathcal O_{\FF_2}(D))$. Let~$C$ be the section of self-intersection~$-2$, $F$ the class of a fiber of the ruling~$\pi:\FF_2\to\PP^1$ and~$H=C+2F$. Thus~$P=2H$ and~$P\cdot C=0$. Use
\begin{equation*}
 (E_1,E_2,E_3,E_4)=(\mathcal O,\mathcal O(F),\mathcal O(H),\mathcal O(H+F))\,,
 \qquad T=\bigoplus_i E_i^\vee\,.
\end{equation*}
The successive differences, including the closing difference to~$E_1(P)$, are~$(F,H-F,F,H-F)$ as in the~$\FF_2$ row of~\cite[Table 14]{EXZ}. The class called~$S$ in that row is our~$H$. Here~$H^2=2$ and~$H\cdot F=C\cdot F=1$, correcting the printed intersection number. The projective bundle formula gives fullness. For~$b\in\mathbb Z$ and~$a\ge0$ we have
\begin{equation*}
 \mathrm R\pi_*\mathcal O(aH+bF)=
 \bigoplus_{j=0}^{a}\mathcal O_{\PP^1}(b+2j)\,,\qquad
 \mathrm R\pi_*\mathcal O(-H+bF)=0\,.
\end{equation*}
For all differences of the four divisors, before and after adding~$P$, the coefficient of~$F$ in this basis is at least~$-1$. These formulas verify higher vanishing and~\eqref{eq:van}. Backward differences have either~$a=-1$ or~$(a,b)=(0,-1)$, giving directedness.

For the pair~$(2,4)$ the only intermediate vertex is~$3$. Composition through it is
\begin{equation*}
 H^0(H-F)\otimes H^0(F)\longrightarrow H^0(H)\,.
\end{equation*}
Under the preceding splitting this is multiplication of two binary linear forms into the quadratic summand of~$H^0(H)$. Its image has dimension three, and kernel and cokernel each have dimension one. Hence there is one direct arrow and one reverse relation arrow. The same calculation through~$2$ applies to~$(1,3)$. These pairs also appear in~\cite[after (4.58)]{BMP}. For either pair~$(i,j)$ set~$\mathbf d=e_i+e_j$. Every term of the potential visits at least three vertices, so~$f_{\mathbf d}=0$. Write~$x_k=x_{k1}$ for~$k=i,j$. By the zero-potential product~\cite[Section 2.4]{KS}, the two orders of the vertex factors span the ideals generated by~$x_j-x_i$ and~$x_i-x_j$, respectively. Thus
\begin{equation*}
 \PPi_{e_i+e_j}=\Q[x_i,x_j]/(x_j-x_i)\simeq\Q[t]\,,\qquad
 (i,j)=(1,3),(2,4)\,.
\end{equation*}
These families occur away from~$\Q(1,1,1,1)$. The calculation uses both arrows, which cancel in the skew adjacency matrix.

\subsection{Testing ampleness with one weight}\label{sec:oneweight}

Retain the hypotheses of Theorem~\ref{th:ample} and put~$P=-K_S$. To detect a contracted curve in dimension~$\rr$ itself, keep all the simple factors of the fiber module in Section~\ref{sec:boundary}. Their dimensions add up to~$\rr$, and a single weight vanishes on all of them.

Number the original thread in ascending order. For this cut write $C_{ij}=\dim_\C e_j B e_i$ and let $H$ be the Euler matrix in the simple basis. By~\eqref{eq:matrix},
\[
 H_{ij}=\chi_B(S_i^B,S_j^B),\qquad H=C^{-1}.
\] The identities~\eqref{eq:skew} and~\eqref{eq:detweight} use only the presentation and Riemann--Roch, so both hold before assuming ampleness. In particular~$B_Q\rr=0$ since~$\rr$ is the class of a point under~$\Phi$. For the first and last vertex simples, injectivity at the first vertex and projectivity at the last give inverse images~$T_1(-P)[2]$ and~$T_n$, respectively. With~$l=\mu(T_1)-P^2$ and~$u=\mu(T_n)$, formula~\eqref{eq:detweight} gives
\begin{equation}\label{eq:weightends}
 (B_Q)_{n1}=r_nr_1(u-l)\,,\qquad
 -B_Q\left(\frac{e_1}{r_1}+\frac{e_n}{r_n}\right)=(l+u)R-2D\,.
\end{equation}
Here~$u-l=\mu(E_1(P))-\mu(E_n)$. For~$1\le i<n$, upper triangularity gives~$(B_Q)_{i,i+1}=C_{i,i+1}=r_i r_{i+1}(\mu(E_{i+1})-\mu(E_i))$ by Riemann--Roch and semiorthogonality. These slope increments, including the last one, sum to~$P^2>0$ by Section~\ref{sec:boundary}.

Choose any consecutive pair~$(a,b)$ in this cyclic order with~$(B_Q)_{ab}>0$. Define
\begin{equation}\label{eq:oneweight}
 \sigma=-B_Q\left(\frac{e_a}{r_a}+\frac{e_b}{r_b}\right)\in\rr^\perp\,.
\end{equation}
One may clear denominators by positive scaling. No genericity is required. For a weight~$\tau\in\rr^\perp$, a module~$M$ of dimension~$\rr$ is \emph{strictly~$\tau$-semistable} if it is~$\tau$-semistable and~$\tau(\dim U)=0$ for some~$0\ne U\subsetneq M$.

\begin{cor}[Strict semistability at the rank vector]\label{cor:oneweight}
Under the hypotheses of Theorem~\ref{th:ample}, $P$ is ample if and only if there is no strictly~$\sigma$-semistable~$J$-module of dimension~$\rr$ for the weight~\eqref{eq:oneweight}. Ampleness is also equivalent to the existence of some~$\tau\in B_Q\mathbb R^{Q_0}$ for which no strictly~$\tau$-semistable~$J$-module of dimension~$\rr$ exists.
\end{cor}
\begin{proof}
Suppose~$P$ is ample. Rotate by Lemma~\ref{lem:rotate} so that~$a$ is last and~$b$ first. Evaluate~$l,u,R,D$ in this thread. By~\eqref{eq:weightends} we have~$l<u$ and~$\sigma/2=((l+u)/2)R-D$. Proposition~\ref{prop:width} gives stability of all point modules. Since~$R(\rr)=0$, Lemma~\ref{lem:interior} forces each stable factor of a~$\sigma$-semistable Jacobi module of dimension~$\rr$ to have dimension~$\rr$. There is only one factor, so the module is stable.

Suppose~$P$ is not ample. Use the original cut and let~$N_1,\ldots,N_s$ be the simple composition factors, listed with repetitions, of the fiber module~$V_p=\bigoplus_i E_i|_p$ at a point~$p$ of the contracted curve in Section~\ref{sec:boundary}. Put~$\mathbf d_j=\dim N_j$. Since~$V_p$ has a nonzero proper submodule, $s\ge2$ and each~$\mathbf d_j$ is a nonzero proper subvector of~$\rr$, hence lies outside~$\Q\rr$ by~\eqref{eq:primitive}. The central sections~$\sigma_2,\sigma_3$ act as the identity on~$V_p$ and therefore on each~$N_j$. This excludes single-vertex support. The proof of Lemma~\ref{lem:nullrigid} uses only these properties and simplicity, so it gives
\begin{equation}\label{eq:fiberfactors}
 R(\mathbf d_j)=D(\mathbf d_j)=0\,,\qquad
 \mathbf d_j^{\mathsf T}H\mathbf d_j=2\,,\qquad
 \sum_{j=1}^s\mathbf d_j=\rr\,,
\end{equation}
where the last identity is additivity of dimension. Thus~$B_Q\mathbf d_j=0$ by~\eqref{eq:detweight}. By skew symmetry every~$\tau\in B_Q\mathbb R^{Q_0}$ vanishes on each~$\mathbf d_j$. The direct sum $\bigoplus_{j=1}^s N_j$ is semisimple, so the dimension of each submodule is a sum of some of the $\mathbf d_j$, counting multiplicities. All submodules therefore have weight zero, and any one summand is nonzero and proper. This gives strict semistability for every such~$\tau$, including~$\sigma$.
\end{proof}

\paragraph{A finite test away from the rank ray.}
For the original cut let $[0,\rr]=\{\mathbf d\in\mathbb N^{Q_0}:d_i\le r_i\text{ for all }i\}$ and form the finite set
\begin{equation*}
 \mathcal D_{\rr}=\bigl\{\mathbf d\in[0,\rr]\setminus\{0,\rr\}\mid
 B_Q\mathbf d=0,\quad |\operatorname{supp}(\mathbf d)|\ge2,\quad
 \mathbf d^{\mathsf T}H\mathbf d=2\bigr\}\,.
\end{equation*}
By primitivity no member lies on~$\Q\rr$. Choose~$\eta\in\rr^\perp\cap\Q^{Q_0}$ with~$\eta(\mathbf d)\ne0$ for every~$\mathbf d\in\mathcal D_{\rr}$. This excludes only finitely many proper rational hyperplanes in~$\rr^\perp$. Set~$\mathcal D_{\rr}^{\pm}=\{\mathbf d\in\mathcal D_{\rr}\mid \pm\eta(\mathbf d)>0\}$. The form~$\eta$ selects the dimensions to test. The stability weight remains~$\sigma$.

\begin{cor}[Complementary dimensions]\label{cor:halftest}
Under the hypotheses of Theorem~\ref{th:ample}, $\mathcal D_{\rr}^{+}$ contains exactly half of~$\mathcal D_{\rr}$. Each of the following conditions is equivalent to ampleness of~$P$.
\begin{enumerate}
\item For every~$\mathbf d\in\mathcal D_{\rr}^{+}$, $\operatorname{Jac}_{\mathbf d}(Q,W)^{\sigma\text{-}\mathrm{ss}}=\varnothing$.
\item No simple~$J$-module has dimension in~$\mathcal D_{\rr}^{+}$.
\item For every~$\mathbf d\in\mathcal D_{\rr}^{+}$, $\PPi_{\mathbf d}=0$.
\end{enumerate}
If ampleness fails, each of~$\mathcal D_{\rr}^{+}$ and~$\mathcal D_{\rr}^{-}$ contains a dimension~$\mathbf d$ of a simple~$J$-module for which~$\PPi_{\mathbf d}$ contains a polynomial family of linearly independent classes starting in polynomial degree~$\dim F_{\mathbf d}-1$ for the original cut.
\end{cor}
\begin{proof}
For~$\mathbf d\in\mathcal D_{\rr}$, formula~\eqref{eq:detweight} implies~$R(\mathbf d)=D(\mathbf d)=0$ since~$R,D$ are independent on the classes of~$\mathcal O_S$ and~$\mathcal O_S(P)$. Pairing with a point gives~$\rr^{\mathsf T}H\mathbf d=R(\mathbf d)=0$ and~$\rr^{\mathsf T}H\rr=0$. Since~$B_Q\rr=0$, the reversed pairing also vanishes. Thus~$\rr-\mathbf d$ lies in~$\ker B_Q$ and has Euler self-pairing two. It cannot be supported at one vertex since~$(m e_i)^{\mathsf T}H(m e_i)=m^2$ for every integer~$m$. As~$\eta(\rr-\mathbf d)=-\eta(\mathbf d)$, complementation exchanges the two sets bijectively.

If~$P$ is ample, the rotated thread in the proof of Corollary~\ref{cor:oneweight} again gives~$R(\mathbf d)=D(\mathbf d)=0$ by~\eqref{eq:detweight}. Lemma~\ref{lem:interior} excludes semistability at~$\sigma$ since~$\sigma(\mathbf d)=0$ and~$\mathbf d\notin\Q\rr$. Simplicity would imply stability. Theorem~\ref{th:gen} gives~$\PPi_{\mathbf d}=0$.

Otherwise the vectors in~\eqref{eq:fiberfactors} all belong to~$\mathcal D_{\rr}$. Their nonzero~$\eta$-values sum to zero, so both signs occur. Each~$N_j$ is simple and~$\sigma$-stable. Its restriction to~$B$ has an open orbit with scalar stabilizer by the rigidity calculation in Lemma~\ref{lem:nullrigid}, and its cut action is nonzero since~$\sigma_2$ acts as the identity. The orbit argument following that lemma therefore applies to each~$N_j$. The orbit closure class~$v$ has degree~$\dim F_{\mathbf d_j}-1$, and restriction to the punctured critical line detects the classes~$t_i^k v$ modulo products for~$k\ge0$ and any fixed~$i\in\operatorname{supp}(\mathbf d_j)$. This gives the asserted families in at least two distinct dimensions.
\end{proof}

The matrices determine the candidate list. Deciding which candidates support simple modules still involves the Jacobi equations.

We return to the del Pezzo hypotheses in the next section.
\section{A single additional generator in a product}\label{sec:mixed}

For~$\mathbf a\in\mathbb N^{Q_0}$ put
\[
 h(\mathbf a)=\sum_{\alpha:i\to j}r_i a_j-\sum_i r_i a_i\,.
\]
The first sum is unchanged on exchanging~$\rr$ and~$\mathbf a$ since $B_Q\rr=0$ by~\eqref{eq:detweight}.

\begin{main}[One additional letter]\label{th:mixed}
Under the hypotheses of Theorem~\ref{th:rank}, let~$\mathbf a$ have~$a_i<r_i$ for at least one vertex. Hall multiplication gives a vector space isomorphism
\begin{equation}\label{eq:mixed}
 \PPi_\rr\otimes\HH_{\mathbf a}\xrightarrow{\sim}
 \HH_{\rr+\mathbf a}/\sph_{\rr+\mathbf a}\,,\qquad
 \bar v\otimes w\longmapsto [v*w]=(-1)^{h(\mathbf a)}[w*v]\,.
\end{equation}
Here~$v$ is any lift of~$\bar v$. In particular, the assertion allows arbitrary multiplicities on any proper support.
\end{main}

The brackets in~\eqref{eq:mixed} denote classes modulo a vector subspace. The difference before taking this quotient can be nonzero, as the plane calculation in Section~\ref{sec:comm} shows.

Fix~$\mathbf a\ne0$ as in Theorem~\ref{th:mixed} and put~$\mathbf d=\rr+\mathbf a$. Since some~$d_i<2r_i$, a word of dimension~$\mathbf d$ contains at most one lift of a class in~$\PPi_\rr$. To detect words containing such a lift, we restrict to representations with a simple direct summand of dimension~$\rr$. We then use the empty loci of Section~\ref{sec:empty} to move the lift to the left modulo vertex words.

\subsection{Separating the two summands}

Use the cut fixed in Section~\ref{sec:stab} and put~$P=-K_S$. Here $\pi:K_S^\times\to S$ again denotes the punctured canonical bundle. For $\mathbf b\in\mathbb N^{Q_0}$ use the Jacobi stack and, in dimension $\rr$, its simple open
\[
 \mathfrak C_{\mathbf b}=[\operatorname{Jac}_{\mathbf b}(Q,W)/G_{\mathbf b}],
 \qquad
 \mathfrak U=\{N\in\mathfrak C_\rr:N\text{ is simple}\}
 \simeq K_S^\times\times B\C^* .
\]
We use the underlying reduced spaces for constructible sheaves.

\begin{lem}\label{lem:separate}
For~$N\in\mathfrak U$ and~$A\in\mathfrak C_{\mathbf a}$, some central element acts by a nonzero scalar on~$N$ and nilpotently on~$A$. In particular the $J$-module Hom and~$\operatorname{Ext}^1_J$ groups between the two modules vanish in both directions.
\end{lem}
\begin{proof}
The central action of the section ring of $P$ in~\eqref{eq:roll} is given in degree $m$ by
\[
 H^0(S,\mathcal O_S(mP))\longrightarrow J_m,\qquad
 s\longmapsto\bigoplus_{i\in Q_0}s\,\mathrm{id}_{E_i}\qquad(m\ge0).
\]
The ideal of positive degrees in this ring cannot kill~$N$. Indeed, take~$m>0$ with~$mP$ very ample. Tensor the evaluation sequence of~$\mathcal O_S(mP)$ by~$E_i^\vee\otimes E_j((k-m)P)$. Serre vanishing for the twisted kernel shows that the degree~$k$ part of~$J$ is generated by products with these central sections for~$k$ sufficiently large. In the quotient by the positive central ideal, positive degrees thus form a nilpotent ideal and degree zero is directed. The only simples there are the vertex simples. By Schur's lemma a homogeneous central section~$s$ of positive degree therefore acts invertibly on~$N$.

Every finite-dimensional simple on which~$s$ acts invertibly has dimension~$\rr$. In fact, for $S_s=\{p\in S:s(p)\ne0\}$ we have
\[
 J[s^{-1}]\simeq
 \operatorname{End}_{\pi^{-1}(S_s)}
 \left(\left.\pi^*\Big(\bigoplus_i E_i\Big)\right|_{\pi^{-1}(S_s)}\right).
\] To check this, expand along the nonzero fiber in all integral degrees. A section of each twisted Hom bundle on~$S_s$ extends to~$S$ after multiplication by a sufficiently high power of~$s$, by clearing poles along its divisor. Composition is the twisted composition in~\eqref{eq:roll}. The open~$S_s$ is affine by ampleness, and the punctured line bundle over it is affine as well. The bundle is a projective generator there, since the evaluation pairing with its dual splits off the structure sheaf. Morita equivalence thus gives the simple fibers with vertex dimensions~$r_i$. Since some~$a_i<r_i$, no such simple occurs in~$A$. This gives nilpotence. The generalized eigenspaces of~$s$ are submodules, which proves the last assertions.
\end{proof}

\subsection{The flag maps on the direct-sum locus}

Consider the direct sum map
\[
 \mathfrak D=\mathfrak U\times\mathfrak C_{\mathbf a}
   \longrightarrow\mathfrak C_{\mathbf d},\qquad
 (N,A)\longmapsto N\oplus A .
\]
In this section $\mathcal V_{\mathbf b}$ denotes the complex $\varphi_{f_{\mathbf b}}$ of~\eqref{eq:def} on $\mathfrak M_{\mathbf b}$, supported on $\mathfrak C_{\mathbf b}$. We use the corresponding equivariant complexes on representation spaces. The usual smooth shifts for changing atlases are implicit.

\begin{lem}\label{lem:axis}
Direct sum identifies~$\mathfrak D$ with an open substack of~$\mathfrak C_{\mathbf d}$. On this open the Hall correspondence with subobject of dimension~$\rr$ identifies the dual compactly supported groups, up to shifts, with the tensor product of those on~$\mathfrak U$ and~$\mathfrak C_{\mathbf a}$. More precisely, restriction of a product to~$\mathfrak D$ is the exterior product of the restrictions under this identification. When~$\mathbf a=e_i$, the opposite order gives the same map multiplied by~$(-1)^{h(e_i)}$ after interchanging the inputs.
\end{lem}
\begin{proof}
We first construct local coordinates at~$N\oplus A$. Choose a homogeneous central section $s$ of positive degree as in the proof of Lemma~\ref{lem:separate}, so $s|_N=\nu\,\mathrm{id}_N$ for some $\nu\in\C^*$ and $s^{|\mathbf a|}|_A=0$. In a Jacobi flag there, a submodule of dimension~$\rr$ must be~$N$, and one of dimension~$\mathbf a$ must be~$A$. Indeed it splits according to the generalized eigenspaces of $s$, and~$N$ is simple and does not fit inside dimension~$\mathbf a$.

Fix the vertex splittings $N_i\oplus A_i$. For $(L,M)=(N,A)$ or $(A,N)$ the infinitesimal changes of splitting have image given by
\[
 \begin{aligned}
 \delta_{L,M}\colon\bigoplus_{i\in Q_0}\operatorname{Hom}(L_i,M_i)
 &\longrightarrow\bigoplus_{a\in Q_1}\operatorname{Hom}(L_{s(a)},M_{t(a)}),\\
 (b_i)_i&\longmapsto(M_a b_{s(a)}-b_{t(a)} L_a)_a .
 \end{aligned}
\]
Here $L_a,M_a$ are the arrow maps. Choose linear complements to the two images. Both maps are injective since $\ker\delta_{L,M}=\operatorname{Hom}_J(L,M)=0$. Thus the two complements have the same dimension~$h=h(\mathbf a)$ by~$B_Q\rr=0$. Use coordinates $u,v$ on the complements for $(N,A),(A,N)$ respectively, $y=(y_1,y_2)\in Y_\rr\times Y_{\mathbf a}$ on the diagonal arrow blocks, and parameters for the off-diagonal changes of basis near the identity. Acting by these changes of basis gives local analytic coordinates by the inverse function theorem. The function is independent of the last parameters. The images of the two flag maps are locally the axes~$u=0$ and~$v=0$. Indeed the respective triangular matrices give flags there. The differential of forgetting a flag has kernel the Hom space from submodule to quotient, hence zero. The dimensions agree. The flag map is proper by the closed incidence description in Section~\ref{sec:product}, so uniqueness of the flag over $N\oplus A$ excludes any other local branch.

For a holomorphic $h\times h$ matrix $M(y,u,v)$ the trace in these coordinates has the form
\[
 f_\rr(y_1)+f_{\mathbf a}(y_2)+v^{\mathsf T}M(y,u,v)u\,,
\]
since each term leaving a diagonal block must return. The matrix at the base point is invertible. A kernel vector would solve the linearized Jacobi equations in one triangular direction, hence give an extension of the two modules. Indeed in a triangular matrix the off-diagonal part of a relation is exactly its linearization in that direction. By Lemma~\ref{lem:separate} such an extension is a change of splitting, excluded by our choice of complement. The coordinate change $v'=M(y,u,v)^{\mathsf T}v$ now gives the standard pairing and preserves both axes and the diagonal projection there.

It follows that locally the critical locus is the direct sum locus, with the two diagonal critical equations and~$u=v=0$. Simplicity of the first factor is open. The decomposition is unique, with product stabilizer by Hom vanishing. These coordinates identify the reduced analytic stacks locally. One can also recover the two summands by the spectral projections of~$s$ around its two separated eigenvalues. The image is algebraically constructible and analytically open, hence Zariski open. For an algebraic inverse on this reduced open, work where~$\nu=\Tr(s)/|\rr|$ is nonzero, taking the trace over all vertices. Then~$(s/\nu)^{|\mathbf a|}$ is the projector onto the first summand, since the nilpotence index on the second is at most~$|\mathbf a|$. Its image and kernel give the two bundles. These constructions agree by uniqueness.

To determine the product we must identify the global morphism inducing these local comparisons. For $0\to L\to M\to N'\to0$ in $\mathfrak E_{\rr,\mathbf a}$ write $q(L\subset M)=M$ and $p(L\subset M)=(L,N')$. Remove the closed complement of~$\mathfrak D$ in the critical locus from the ambient stack and write~$i$ for the resulting closed inclusion of~$\mathfrak D$. Its inverse image under $q$ is a copy of $\mathfrak D$, with inclusion $i'(N,A)=(N\subset N\oplus A)$. Over the diagonal data~$\mathfrak D$, the stack of all quiver extensions is a vector bundle of rank~$h$. It is the quotient of the triangular arrow blocks by the freely acting changes of splitting. Its zero section is~$i'$, since Jacobi extensions split. The entire bundle remains after the removal.

Put~$\mathcal W_{\rm ax}=(\mathcal V_\rr|_{\mathfrak U})\boxtimes\mathcal V_{\mathbf a}$. On the compactly supported side the flag operation first restricts to the triangular locus with vanishing cycles, then integrates along the extension fibers, as in~\cite[Section 3.2, (50)--(63)]{D}. By proper base change for~$i^!$ and adjunction, the first map on the indicated open is specified by
\begin{equation}\label{eq:axis}
 \mathcal V_{\mathbf d}|_{\mathfrak D}
 \longrightarrow i'^!p^*(\mathcal V_\rr\boxtimes\mathcal V_{\mathbf a})
 \simeq \mathcal W_{\rm ax}[-2h]\,.
\end{equation}
Here the source before adjunction is supported on~$i$. Write $K=\mathcal V_\rr\boxtimes\mathcal V_{\mathbf a}$ and $k=p i'$. Smoothness of $p$ of relative dimension $h$ gives
\[
 i'^!p^*K=i'^!p^!K[-2h]=k^!K[-2h]=k^*K[-2h].
\]
For the last equality first factor through the closed product of critical loci, which supports $K$. The remaining map identifies $\mathfrak D$ with the open where the first factor is simple. Hence $k^*K=\mathcal W_{\rm ax}$ even if the second critical locus is singular. Integration via the smooth trace after the zero-section counit gives the counit $k_!k^!K\to K$ by composition of adjunctions.

In the local coordinates the map is the identity on the diagonal vanishing cycles tensored, by Thom--Sebastiani, with the axis map for~$v^{\mathsf T}u$. Dimensional reduction identifies the axis map as an isomorphism after the indicated shift, as in Section~\ref{sec:reduce}. Thus~\eqref{eq:axis} is an isomorphism. Integration along the extension bundle cancels the zero-section Gysin map. Extension by zero from the chosen ambient open on the compactly supported side gives exactly the restriction of the Hall product on the dual side. This proves the assertion by Künneth.

For~$\mathbf a=e_i$ the second function is zero and the interchange contributes no parity sign from this factor. For the pairing give the two axes auxiliary weights~$1,-1$ with parameter~$z$. Pushing the origin through either axis gives the same class, with Euler factors~$z^h$ and~$(-z)^h$ multiplying their fundamental classes, as in Lemma~\ref{lem:gysin}. Hence the two identifications differ by~$(-1)^h$. The diagonal complex here is a shifted rank-one local system by Section~\ref{sec:simple}, so this local comparison determines the global sign.
\end{proof}

\subsection{Moving the extra letter}

\begin{proof}[Proof of Theorem~\ref{th:mixed}]
The assertion for~$\mathbf a=0$ follows from~\eqref{eq:answer}, since every product of smaller dimensions adding to~$\rr$ is spherical. In particular~$\PPi_\rr=\HH_\rr/\sph_\rr$. Every~$\HH_{\mathbf a}$ in the theorem is spherical by Theorem~\ref{th:gen}, so the two maps in~\eqref{eq:mixed} are well defined.

A vertex word restricts to zero on~$\mathfrak D$. A flag for it would make all sufficiently long paths act by zero, contrary to the invertible action on~$N$ of a positive-degree central section. Restriction to~$\mathfrak U$ detects~$\PPi_\rr$ by Theorem~\ref{th:rank}. Its image is the even part there. Lemma~\ref{lem:axis} therefore gives injectivity of the first map in~\eqref{eq:mixed}.

For $\mathbf a=e_i$ the vector $\rr+e_i$ has full support and lies off the rank ray, since $n\ge3$ and every $r_j$ is positive. Choose a generic empty weight in~$(\rr+e_i)^\perp$ by Theorem~\ref{th:gen}. By Lemma~\ref{lem:pbw} the component is a sum of products with positive first weight. Modulo the spherical subspace the only possible pair of dimensions is~$\rr,e_i$ in some order. Exactly one order has positive first weight. Thus that order spans the quotient. Its restriction to~$\mathfrak D$ is injective by the same argument in either order. The sign comparison of Lemma~\ref{lem:axis} proves~\eqref{eq:mixed} for this pair.

For general $\mathbf a$ take $w=e_{i_1,k_1}*\cdots*e_{i_l,k_l}$ with $\sum_{j=1}^l e_{i_j}=\mathbf a$. Moving $v\in\HH_\rr$ across this word gives
\[
 v*w\equiv(-1)^{\sum_{j=1}^l h(e_{i_j})}w*v
          =(-1)^{h(\mathbf a)}w*v\pmod{\sph_{\mathbf d}} .
\]
Indeed each correction is a sum of vertex words and remains spherical after multiplication by the remaining vertex classes. Moving the extra letter to the left in every word proves surjectivity.
\end{proof}
\section{Polynomial mutation and the exchanged bundle}\label{sec:exchange}

Order the vertices so that the arrows of $Q'$ ascend. For nonzero vectors $u_i\in\mathbb R^2$ indexed in this order, cyclic counterclockwise order with ties means that one can choose arguments $\varphi_i$ with
\[
 u_i=\|u_i\|(\cos\varphi_i,\sin\varphi_i),\qquad
 \varphi_1\le\cdots\le\varphi_n\le\varphi_1+2\pi.
\]
Proposition~\ref{prop:directions} shows that $Q$ has no two-cycles and admits such a configuration with
\begin{equation}\label{eq:angular}
 (B_Q)_{ij}=\det(u_i,u_j)\,.
\end{equation}
To form the premutated quiver $\widetilde Q_k$ at $k$, retain all arrows not incident with $k$, introduce an arrow $[ba]:i\to j$ for each path $i\xrightarrow{a}k\xrightarrow{b}j$ and reverse the incident arrows to $a^*:k\to i$ and $b^*:j\to k$. In cyclic words replace each passage $ba$ by $[ba]$, writing the result as $[W]_k$. Our premutation has potential
\[
 \widetilde W_k=[W]_k-\sum_{a,b:\,t(a)=k=s(b)}a^*b^*[ba].
\]
The minus sign amounts to negating one family of reversed arrows. For the current cut $\cut_0$ put
\[
 d(a)=\mathbf 1_{\cut_0}(a),\qquad
 d(a_l\cdots a_1)=\sum_{j=1}^l d(a_j).
\]
For a grading of $\widetilde Q_k$ making $\widetilde W_k$ homogeneous of degree one, a graded polynomial splitting consists of a homogeneous arrow basis, still denoted by $(\widetilde Q_k)_1$, and a graded automorphism $\sigma$ of $\C\widetilde Q_k$ fixing the vertices, with
\[
 \sigma(\widetilde W_k)\equiv_{\rm cyc}
 W^{\rm mut}+\sum_{\nu=1}^h b_\nu a_\nu,\qquad
 (Q^{\rm mut})_1=(\widetilde Q_k)_1\setminus\{a_\nu,b_\nu:1\le\nu\le h\}.
\]
Here $\equiv_{\rm cyc}$ means equality modulo cyclic rotation. The $2h$ displayed arrows are distinct, paired in opposite directions and absent from $W^{\rm mut}$, which has no quadratic part. Both $\sigma$ and $\sigma^{-1}$ substitute finite sums of paths. The reduced mutation~\cite[Section 5, (5.8)--(5.9), Definition 5.5]{DWZ} is represented by
\[
 \mu_k(Q,W)=(Q^{\rm mut},W^{\rm mut}),\qquad (Q^{\rm mut})_0=Q_0 .
\]
We construct the grading and prove existence of this polynomial splitting below. No identification of Hall algebras under mutation is assumed.

\begin{main}[Mutation and growth]\label{th:transport}
Under the hypotheses of Theorem~\ref{th:rank}, after every finite sequence of reduced mutations there is again a directed tilting presentation satisfying~\eqref{eq:matrix} on the same surface. At a single step let $\rr$ and $\rr'$ denote the ranks before and after mutation at $k$. Then $r'_i=r_i$ for $i\ne k$ and
\begin{equation}\label{eq:rankchange}
 r'_k=\sum_{a:\,t(a)=k} r_{s(a)}-r_k
     =\sum_{a:\,s(a)=k} r_{t(a)}-r_k\,.
\end{equation}
All ranks stay positive. Each presentation satisfies the hypotheses of Theorem~\ref{th:rank} for a suitable cut. The arrow multiplicities are unbounded in every such mutation class. After finitely many mutations one can alternate at the ends of a single edge so that the maximum rank grows at least exponentially.
\end{main}

The positive form on the divisor lattice forces the cyclic order in~\eqref{eq:angular}. This lets us insert the exchanged bundle between the outgoing and incoming neighbors. Corollary~\ref{cor:growth} proves the growth assertion. We also give a direct reflection argument for the preservation of~\eqref{eq:empty}.

The divisor lattice orthogonal to~$K_S$, with negative intersection form, is recovered integrally as~$\ker(B_Q:\mathbb Z^{Q_0}\to\mathbb Z^{Q_0})/\mathbb Z\rr$ by Corollary~\ref{cor:lattice}. Corollary~\ref{cor:transport} describes the isometry and the substitution on coefficients under mutation.

Write~$P=-K_S$ throughout this section. We call an ordered list $(E_1,\ldots,E_n)$ a \emph{geometric thread} if its extension $E_{i+hn}=E_i(hP)$ for $1\le i\le n$, $h\in\mathbb Z$, is a geometric helix as in Lemma~\ref{lem:roll}. To prove Theorem~\ref{th:transport}, we construct the exchanged bundle and identify the ordinary Jacobi algebra of the mutated presentation. A formal change of arrows need not act on arbitrary matrices. The grading by descending arrows will give polynomial changes in both directions.

\subsection{The cyclic order is forced by the lattice}\label{sec:directions}

The exchange at a vertex requires an order with all of its outputs before its inputs, after rotating that vertex to the end. We derive the order from the intersection form. In the proof, indices refer to positions in the original thread.

\begin{prop}\label{prop:directions}
Under the hypotheses of Theorem~\ref{th:rank}, the quiver has no two-cycles. There are nonzero vectors $u_i\in\mathbb R^2$ in cyclic counterclockwise order, with ties allowed, satisfying~\eqref{eq:angular}.
\end{prop}
\begin{proof}
By~\eqref{eq:series}, $n=b_2(S)+2\ge3$. Each cyclic monomial of $W$ passes through at least three distinct vertices, since the original relations have length at least two in an acyclic quiver. Deleting one arrow in a cyclic derivative still leaves a path through all vertices of the monomial. A pair of opposite arrows would therefore give a simple Jacobi module with one-dimensional spaces at the two endpoints and both maps nonzero. It would be stable for every weight of total weight zero on its dimension vector, contradicting Theorem~\ref{th:gen}.

By Corollary~\ref{cor:highann}, $B_Q$ has rank two. Factor it as $(\det(u_i,u_j))_{ij}$, initially allowing arbitrary directions. For example, a nonzero entry $b=(B_Q)_{pq}$ gives $u_i=(-(B_Q)_{qi}/b,(B_Q)_{pi})$. Put $S_0=0$ and $S_i=\sum_{j\le i}r_j u_j$. These vectors form a closed polygonal path since $B_Q\rr=0$ and the $u_i$ span the plane.

Write $H=C^{-1}$ as in Corollary~\ref{cor:lattice}. Its diagonal entries are one and its entries above the diagonal are $-(B_Q)_{ij}$. On $\ker B_Q$ over $\mathbb R$ its form is positive semidefinite with radical $\mathbb R\rr$. Thus $H\rr$ annihilates $\ker B_Q$ under the dot product and has entries $\det(t_0,u_i)$ for some $t_0\in\mathbb R^2$. Upper triangularity gives
\[
 \det(t_0,u_i)=r_i-\sum_{j>i}(B_Q)_{ij}r_j
              =r_i-\det(S_{i-1},u_i).
\]
Consequently the translated vertices $P_i=t_0+S_i$ satisfy
\begin{equation}\label{eq:oriented}
 \det(P_{i-1},u_i)=\det(P_i,u_i)=r_i>0 .
\end{equation}
In particular no direction vanishes.

We claim that this path is simple. Otherwise a proper nonconstant subarc closes up. Let $x_i$ be the fraction of edge $i$ traversed along this arc, taken in the linear order from $P_0$ to $P_n$. Set $v_i=x_i r_i$. Closure gives $v\in\ker B_Q$. In fact $\sum_i v_i u_i=0$, so $(B_Qv)_k=\det(u_k,\sum_i v_i u_i)=0$ for all $k$. If $t_1$ is the initial point of the subarc, then $t_1+\sum_{j<i}v_j u_j$ lies on edge $i$ whenever $x_i>0$. Using~\eqref{eq:oriented} on these edges gives
\[
 \sum_i x_i r_i^2=\sum_{j<i}v_jv_i(B_Q)_{ji},\qquad
 v^{\mathsf T}Hv=\sum_i (x_i^2-x_i)r_i^2\le0 .
\]
Equality would force all $x_i$ to be zero or one, and $v$ to be proportional to $\rr$. This excludes a proper nonconstant subarc.

Along each edge the argument of the position increases by strictly less than $\pi$, by~\eqref{eq:oriented}. Its total increase is $2\pi$. Indeed, if the increase were $2m\pi$ with $m>1$, the radius as a function of the lifted angle would be $2m\pi$-periodic. Its difference with the translate by $2\pi$ has integral zero over a period, so two distinct points of the parametrization would coincide.

Let $\theta_i$ be the lifted argument of $P_i$. Choose $\varphi_i=\arg u_i$ in $(\theta_i,\theta_{i-1}+\pi)$ and set $\varphi_{n+1}=\varphi_1+2\pi$. Consecutive arguments lie in $(\theta_i,\theta_i+\pi)$. Their determinant is nonnegative because consecutive vertices of a thread admit no relation of length at least two between them. This includes the last and first vertices by Lemma~\ref{lem:rotate}. The arguments are therefore nondecreasing and make exactly one turn.
\end{proof}
\subsection{Orders and ordinary path algebras}

Start with the cyclic order and vectors~$u_i$ of Proposition~\ref{prop:directions}. Write $[b]_+=\max(b,0)$ for the positive part of a real number $b$. At a vertex~$k$ put
\[
 p_i=[(B_Q)_{ik}]_+\,,\quad q_i=[(B_Q)_{ki}]_+\,,\qquad
 M_k=1+(p-2e_k)e_k^{\mathsf T}\,,
\]
where $p=(p_i)_i$ and $q=(q_i)_i$ are the columns of incoming and outgoing multiplicities. We have~$M_k^2=1$. The skew matrix after mutation is
\begin{equation}\label{eq:cong}
 B_{Q^{\rm mut}}=M_k B_Q M_k^{\mathsf T}\,.
\end{equation}
Indeed outside~$k$ this adds~$p_i q_j-q_i p_j$ in entry~$ij$, counting the composites, and the row and column at~$k$ change sign. Cancelling opposite pairs leaves this matrix unchanged. Using~$q$ instead of~$p$ gives the same formula.

Set $u'_k=-u_k$ and $u'_i=u_i+p_i u_k$ for $i\ne k$. This realizes~\eqref{eq:cong}. The map on the other vectors is an orientation-preserving linear shear on the incoming half-plane and the identity on the outgoing half-plane. The two prescriptions agree on their common boundary. Hence the other vertices keep their cyclic order. Rotate the old order to put~$k$ last. All outgoing targets precede all incoming sources. The new vertex lies between these two sets, with freedom among ties on the opposite ray.

For the initial thread put $E=\bigoplus_{i=1}^n E_i$. The rolled-up helix algebra in~\cite[Section 4.2]{VdB} includes all integral twists. By~\eqref{eq:negtwist} its negative pieces vanish, so~\eqref{eq:roll} gives graded algebra isomorphisms
\[
 J \simeq \bigoplus_{h\ge0}\operatorname{Hom}_S(E,E(hP))
   \simeq \bigoplus_{h\in\mathbb Z}\operatorname{Hom}_S(E,E(hP)).
\]
The degree counts descending arrows on the left and twists by $P$ on the right. The degreewise completion in~\cite[Section 2]{VdB} adds no paths. Indeed, a path of degree~$h$ has $h$ descending arrows separated or flanked by at most $h+1$ ascending paths of length at most $n-1$. Its length is at most $h+(h+1)(n-1)=n(h+1)-1$. The potential is reduced and homogeneous of degree one. Thus~\cite[Theorem 4.2.2 and Corollary 3.3]{VdB} give nondegeneracy, so every reduced mutation has no loops or two-cycles.

With $k$ last in the old order, $d(a)=0$ for $a:i\to k$ and $d(b)=1$ for $b:k\to j$. Write $Z=\{\gamma\in Q_1:k\notin\{s(\gamma),t(\gamma)\}\}$. The grading of~\cite[Section 2]{VdB} is
\[
 \widetilde d(\gamma)=d(\gamma)\quad(\gamma\in Z),\qquad
 \widetilde d([ba])=\widetilde d(a^*)=1,\qquad \widetilde d(b^*)=-1 .
\]
Regrade at $k$ by setting, for each premutated arrow $\gamma$,
\[
 d'(\gamma)=\widetilde d(\gamma)+\mathbf 1_{t(\gamma)=k}-\mathbf 1_{s(\gamma)=k}.
\]
This preserves cyclic degrees. In the new order $[ba]$ descends and the reversed arrows ascend, in agreement with $d'([ba])=1$ and $d'(a^*)=d'(b^*)=0$. The potential $\widetilde W_k$ is homogeneous of degree one.

We apply the graded splitting theorem of~\cite[Section 2]{VdB}. The ascending subquiver of the premutation is acyclic, so the same length bound applies to every homogeneous arrow substitution and its inverse. Thus both are polynomial. The split quadratic pairs have zero arrows in the Jacobi algebra, so removing them preserves this graded algebra. In particular the reduction is valid on ordinary Jacobi representations and preserves all their subrepresentations under the given substitutions.

\subsection{The exchange sequence}

Assume inductively that~\eqref{eq:roll} and~\eqref{eq:skew} hold for a geometric thread in this order. Put~$K=E_k$ and
\[
 I=\bigoplus_{i\ne k}E_i^{\oplus p_i}\,,\qquad O=\bigoplus_{i\ne k}E_i^{\oplus q_i}\,.
\]
Index the summands of $I$ by arrows $a:i\to k$ and those of $O$ by $b:k\to j$. Let $X=(X_a)_a:I\to K$ and $Y=(Y_b)_b:K(-P)\to O$ be the incoming and outgoing maps. For the composite arrows $D=(D_{ba})_{b,a}$ set
\[
 D_{ba}=[ba],\qquad W_0(D,Z)=[W]_k,\qquad
 \partial_ZW_0=(\partial_\gamma W_0)_{\gamma\in Z}.
\]
Since $k$ is last, each visit to $k$ uses a descending arrow on exit. Each monomial of $W$ contains just one descending arrow, so it visits $k$ at most once. Thus $W_0$ is at most linear in the arrows $D_{ba}$. The old evaluation and the transpose array of cyclic derivatives are
\[
 D_{ba}\longmapsto Y_b(P)\circ X_a:E_i\to E_j(P),\qquad
 \Gamma_{ab}=\partial_{D_{ba}}W_0:E_j\to E_i .
\]
The derivatives depend only on $Z$ and have degree zero, giving $\Gamma=\Gamma(Z):O\to I$. We write $D=YX$ for $D=Y(P)\circ X:I\to O(P)$, keeping the twists of~\eqref{eq:roll} implicit.

\begin{lem}\label{lem:sequence}
There is an exact sequence of bundles
\begin{equation}\label{eq:exchange}
 0\longrightarrow K(-P)\xrightarrow{Y}O\xrightarrow{\Gamma}I
      \xrightarrow{X}K\longrightarrow0\,.
\end{equation}
Replacing~$K$ by~$L=\operatorname{im}\Gamma$ in the new order gives a geometric thread.
\end{lem}
\begin{proof}
The old derivatives at incident arrows are~$X\Gamma$ and~$\Gamma Y$. Here and below~$D$ in the old algebra is evaluated at~$YX$. To see exactness at~$I,K$, fix a vertex~$j\ne k$ and take maps from~$E_j$ to the sequence twisted by~$hP$ for large~$h$. Every path ending at~$k$ ends in an incoming arrow. The relations among these last arrows are generated over the path algebra by~$X\Gamma$. Indeed in a sum of terms~$u(\partial_aW)v$ ending at~$k$, all terms with a nontrivial final path~$u$ already vanish in the coefficients after removing the last arrow. The remaining derivatives end at~$k$, so are the entries of~$X\Gamma$. This proves exactness on these Hom spaces by~\eqref{eq:roll}. For paths starting at $k$, the first arrow is an entry of $Y$. The same argument using $\Gamma Y$ gives exactness at the last two Hom spaces of
\[
 \operatorname{Hom}(I,E_j(hP))
 \longrightarrow\operatorname{Hom}(O,E_j(hP))
 \longrightarrow\operatorname{Hom}(K,E_j((h+1)P))\longrightarrow0 .
\]
This tests the dual sequence at $O^\vee$ and $K^\vee(P)$. These tests imply sheaf exactness at the stated terms by Serre vanishing and global generation after high twists, since tensoring with a nonzero vector bundle detects zero sheaves. Thus $X$ is onto and $\operatorname{im}\Gamma=\ker X$ is a subbundle of $I$. In particular $\Gamma$ has constant rank. Dual exactness identifies $\ker\Gamma$ with $K(-P)$ via $Y$.

For an outside term~$E_j$, both~$\mathrm{RHom}(K,E_j)$ and~$\mathrm{RHom}(E_j,K(-P))$ vanish. The two short sequences in~\eqref{eq:exchange} give
\[
 \mathrm{RHom}(E_j,L)\simeq\mathrm{RHom}(E_j,O)\,,\qquad
 \mathrm{RHom}(L,E_j)\simeq\mathrm{RHom}(I,E_j)\,.
\]
The right sides are concentrated in degree zero by strength of the old thread. If $E_j$ follows $L$, it follows every summand of $O$, so $\mathrm{RHom}(E_j,O)=0$. If $E_j$ precedes $L$, every summand of $I$ follows it, so $\mathrm{RHom}(I,E_j)=0$. In particular~$\mathrm{RHom}(I,L)=0$. Since $\mathrm{RHom}(K,I)=0$, applying $\mathrm{RHom}(K,-)$ to $0\to L\to I\to K\to0$ gives $\mathrm{RHom}(K,L)=\C[-1]$. Applying $\mathrm{RHom}(-,L)$ to the same sequence now gives $\mathrm{RHom}(L,L)=\C$. Thus $L$ is nonzero and has positive rank. The same sequence recovers $K$, proving fullness.

For~$h\ge1$, apply~$\operatorname{Hom}(E_j,-)$ to~$0\to K((h-1)P)\to O(hP)\to L(hP)\to0$. This gives vanishing of all higher Ext into~$L(hP)$ from the old terms, including~$K$. Applying~$\operatorname{Hom}(-,E_j(hP))$ and~$\operatorname{Hom}(-,L(hP))$ to the other short sequence proves the remaining higher vanishings. Serre rotation as in Lemma~\ref{lem:roll} completes the proof.
\end{proof}

\subsection{Identifying the ordinary Jacobi algebra}

\begin{prop}\label{prop:exchange}
The reduced mutation has the presentation of Lemma~\ref{lem:rotate} for the exchanged thread. Its rank vector is obtained by~\eqref{eq:rankchange}.
\end{prop}
\begin{proof}
Use the sign convention obtained by negating one set of reversed arrows in~\cite[Section 5, (5.8)--(5.9)]{DWZ}. Group the reversed arrows as $A=(a^*)_a$ and $B=(b^*)_b$. In cyclic notation the premutated potential is
\[
 \widetilde W_k=W_0(D,Z)-\Tr(ABD),\qquad
 \Tr(ABD)=\sum_{a,b:\,t(a)=k=s(b)}a^*b^*D_{ba}.
\]
On bundles take the inclusion $A:L\hookrightarrow I$ and the projection $B:O\twoheadrightarrow L$ in~\eqref{eq:exchange}, so $\Gamma=AB$ there. The Jacobi equations are
\begin{equation}\label{eq:pre}
 AB=\Gamma(Z)\,,\qquad DA=BD=0\,,\qquad\partial_ZW_0=0\,.
\end{equation}
On bundles the two zero composites are $D\circ A:L\to O(P)$ and $B(P)\circ D:I\to L(P)$. All the equations hold for these maps with~$D=YX$, so we obtain a graded homomorphism to the new twisted Hom algebra. We verify that this map is an isomorphism on each corner before removing the split pairs.

\paragraph{Both endpoints outside the exchanged vertex.}
Write $J^{\rm pre}$ for the Jacobi algebra of the premutation and $e=\sum_{i\ne k}e_i$. The corners $eJe$ and $eJ^{\rm pre}e$ have the same presentation. Both have generators~$D,Z$ and relations
\[
 \partial_Z W_0=0\,,\qquad D\Gamma=0\,,\qquad \Gamma D=0\,.
\]
Indeed each visit to the old vertex compresses uniquely to~$YX$. An incident derivative with an endpoint there must be extended by one more arrow to have both ends outside, giving precisely the last two relations. At the new vertex each visit is~$AB$, eliminated by~\eqref{eq:pre}. Extending~$DA,BD$ gives the same two relations. These descriptions generate the entire corner ideals by factoring paths on either side of each derivative. Thus the old identification proves the new one on these corners.

\paragraph{One endpoint at the exchanged vertex.}
For~$j\ne k$ and~$h\ge0$ every map~$E_j\to L(hP)$ lifts through~$B$, since~$\operatorname{Ext}^1(E_j,K((h-1)P))=0$ also for~$h=0$ by Serre duality. Conversely a path sum~$Bu$ mapping to zero has coefficient~$u=Yv$ on bundles. Here~$v:E_j\to K((h-1)P)$ vanishes for~$h=0$. Otherwise it is a sum of old paths ending in~$X$, so~$u=Dv'$ in the already identified outside corner. Thus~$Bu=0$ by~\eqref{eq:pre}.

Every map~$L\to E_j(hP)$ extends over~$I$ by~$\operatorname{Ext}^1(K,E_j(hP))=0$. If~$uA$ maps to zero then~$u=vX$ on bundles. The map~$v:K\to E_j(hP)$ vanishes at~$h=0$ and otherwise is a sum of old paths starting with~$Y$. Thus~$u=v'D$ in the outside corner and~$uA=0$. These tests exhaust the paths because the incident arrows are exactly~$A,B$.

\paragraph{Both endpoints at the exchanged vertex.}
Degree zero consists of scalars on both sides. For~$h>0$ every map~$L\to L(hP)$ extends over~$I$ by~$\operatorname{Ext}^1(K,L(hP))=0$. This gives surjectivity by the preceding case. If~$uA$ maps to zero, then~$u=vX$ with~$v:K\to L(hP)$. The map~$v$ lifts through~$B$ by~$\operatorname{Ext}^1(K,K((h-1)P))=0$. This lift is a sum of old paths starting with~$Y$, so~$u=Bv'D$ in the identified corner from~$I$ to~$L(hP)$. Again~$uA=0$. This proves~\eqref{eq:roll} in every degree.

Finally $[L]=[I]-[K]$ gives the change of basis $M_k$ on the classes of the thread. Let $E'_k=L$ and $E'_i=E_i$ for $i\ne k$. Before permuting the vertices, the path matrix $C'=(\chi(E'_i,E'_j))_{ij}$ and its inverse $H'$ satisfy
\[
 C'=M_k^{\mathsf T}CM_k,\qquad H'=(C')^{-1}=M_k H M_k^{\mathsf T},
\]
since $M_k^2=1$. Equation~\eqref{eq:cong} gives~\eqref{eq:skew}, and~\eqref{eq:exchange} gives the two equal expressions in~\eqref{eq:rankchange}. After polynomial splitting, Lemma~\ref{lem:rotate} gives the cut presentation. In its simple basis $H'$ is the Euler matrix.
\end{proof}

Induction now gives a geometric presentation after every mutation. Proposition~\ref{prop:width} supplies a rotation with stable point modules at the final step. Hence Theorem~\ref{th:rank} applies there. These changes of arrows describe the models and their Jacobi representations. We make no claim that the critical Hall algebras of different models are isomorphic.
\subsection{Growth along mutations}\label{sec:growth}

\begin{cor}\label{cor:growth}
Under the hypotheses of Theorem~\ref{th:rank}, the mutation class of the presentation contains a quiver with an edge of multiplicity at least three. After reaching such an edge one can make the largest rank grow at least exponentially in the number of further mutations. The arrow multiplicities in the class are unbounded as well.
\end{cor}
\begin{proof}
Proposition~\ref{prop:exchange} gives the rank recurrence~\eqref{eq:rankchange} at each step and ensures that the lattice and cyclic order calculations apply to every resulting quiver. We first rule out bounded ranks by considering the possible edge multiplicities. Suppose that the ranks are bounded throughout the mutation class. For any edge of multiplicity~$m=|(B_Q)_{ij}|\ge2$, mutation at either endpoint preserves~$m$. Order the endpoint ranks as~$y_{-1}=x\le y_0=y$ and alternate mutations, beginning at the endpoint of rank~$x$ (either endpoint if $x=y$). Write $y_s$ for the new rank at step $s\ge1$. By~\eqref{eq:rankchange},
\[
 y_{s+1}\ge m y_s-y_{s-1}\ge y_s\qquad(s\ge0)
\]
by induction. For $m\ge3$ this gives $y_s\ge2^s y$. For $m=2$ and $x<y$, the successive increases are at least $y-x$. Hence only single and double edges occur, and a double edge always has equal ranks at its ends.

For a double edge $i\to j$ of common rank $x$, mutation at either end must preserve that rank. By~\eqref{eq:rankchange} there are no further outputs of $i$ or inputs of $j$. For $k\ne i,j$ use the scalar multiplicities $p=(B_Q)_{ki}$ and $q=(B_Q)_{jk}$. Mutating $i$ gives signed multiplicity $2p-q$ from $k$ to $j$. It lies between zero and two since $j\to i$ is now double and $j$ can have no other output. Mutating $j$ instead gives $0\le 2q-p\le2$. With $p,q\in\{0,1,2\}$ this forces $p=q$. In fact $u_k=-(p/2)(u_i+u_j)$ by the two determinant equations. Since $u_k\ne0$ we have $p>0$ and $j\to k\to i$. Thus all outside vectors lie on one ray, so there are no edges among the outside vertices. Rotating to start at $i$, all outside vertices follow $j$ by the determinant signs. The double edge cancels the first two squares in $\rr^{\mathsf T}H\rr$, and the two contributions for each outside vertex cancel. We obtain $\rr^{\mathsf T}H\rr=\sum_{k\ne i,j}r_k^2>0$, contrary to Corollary~\ref{cor:lattice}.

It remains to treat single edges. No transitive triangle is possible, since mutation at its middle vertex creates a double edge. Vertices on distinct unoriented lines through the origin are adjacent by~\eqref{eq:angular}. There are at most three such lines, since among four pairwise adjacent vertices some vertex has at least two outgoing edges, giving a transitive triangle.

With three lines, every triangle meeting all three is cyclic. Reversing just one direction would break this property, so each line contains only one ray of the configuration. The quiver consists of three blocks with all arrows going cyclically between blocks. By $B_Q\rr=0$ each block $D$ has the same total rank $t=\sum_{i\in D} r_i$. Starting at a block boundary gives $0=\rr^{\mathsf T}H\rr=\sum_i r_i^2-t^2$. If every block had size at most two, Cauchy--Schwarz would give $\sum_{i\in D}r_i^2\ge t^2/2$ for each block $D$, hence $\sum_i r_i^2\ge 3t^2/2$. Mutate all vertices of a block of size at least three. They are nonadjacent, so each adds one arrow between any chosen pair in the other two blocks, against the initial arrow. The result has multiplicity at least two, a contradiction.

With two lines, $\sum_i r_i u_i=0$ and $r_i>0$ force both rays on each line. This gives four cyclic blocks with no edges between opposite blocks. Two vertices in one block could be mutated successively to create a double edge between its neighbors. With four singleton blocks balance gives $\rr=(a,b,a,b)$ and $\rr^{\mathsf T}H\rr=2(a^2+b^2-ab)>0$. One line is excluded by rank two. This proves unboundedness of the ranks.

To pass from ranks to arrows, observe that bounded multiplicities would give only finitely many skew matrices and orders, hence finitely many triangular matrices $H$. In each case Corollary~\ref{cor:lattice} recovers $\rr$ as the unique positive primitive generator of the radical on $\ker B_Q$. Thus the multiplicities are unbounded. Choose an edge with $m\ge3$ and apply the first paragraph.
\end{proof}
\begin{cor}[Eventual growth rates]\label{cor:rates}
In Corollary~\ref{cor:growth}, fix an edge of multiplicity $m\ge3$ and mutate alternately at its endpoints, starting with the smaller rank and choosing either endpoint in case of equality. Write $Q^{(s)},\rr^{(s)}$ for the quiver and rank vector after $s$ steps. Let $y_{-1}\le y_0$ be the initial endpoint ranks and $y_s$ the new rank at step $s\ge1$. Put $\lambda_+=(m+\sqrt{m^2-4})/2$. For all sufficiently large $s$,
\[
 y_{s+1}=m y_s-y_{s-1},\qquad c_{\rr^{(s)}}=m y_{s-1}y_s .
\]
Both $|\rr^{(s)}|$ and the largest arrow multiplicity are bounded above and below by positive constant multiples of $\lambda_+^s$. The lowest degree of an additional generator is bounded above and below by positive constant multiples of~$\lambda_+^{2s}$.
\end{cor}
\begin{proof}
We first determine the eventual orientations of the arrows joining the two endpoints to the other vertices. These orientations make the rank recurrence exact. Let~$i_s$ be the vertex to be mutated next and $i_{s+1}$ the other endpoint. The sign $\epsilon$ of the entry at $(i_s,i_{s+1})$ in $B_{Q^{(s)}}$ is independent of $s$. For a fixed outside vertex $v$ put $b_s=\epsilon(B_{Q^{(s)}})_{v i_s}$. Since the previous mutation reversed the edge incident with $i_{s+1}=i_{s-1}$, we have $\epsilon(B_{Q^{(s)}})_{v i_{s+1}}=-b_{s-1}$ for $s\ge1$. Counting two-step paths through $i_s$ now gives
\[
 b_{s+1}=m\max(b_s,0)-b_{s-1}\qquad (s\ge1).
\]
Two consecutive terms cannot both vanish by Proposition~\ref{prop:directions}, since the two endpoint vectors span the plane. If a negative term occurs at $s\ge1$, either the next term is positive or the term after it is positive. A positive term following a nonpositive one begins a strictly increasing positive tail. If the sequence is eventually nonnegative, an interior zero in that tail would force both its neighbors to vanish. Thus $b_s>0$ eventually for every outside vertex.

Consequently, once $s$ is sufficiently large, the two signed entries $b_s$ and $-b_{s-1}$ have opposite signs. If the chosen edge is oriented $i\to j$ at that step, we have~$j\to v\to i$ for every other vertex~$v$. Use the outgoing sum at $i$ or the incoming sum at $j$ in~\eqref{eq:rankchange} to obtain the recurrence for the ranks. The outside vectors lie strictly between $-u_i$ and $-u_j$ in the counterclockwise sector of angle less than $\pi$ by~\eqref{eq:angular}. In the thread starting at $j$ and ending at $i$, all arrows except the $m$ arrows from $i$ to $j$ ascend. Computing the cut dimension in that rotation gives the second equality.

The characteristic roots are $\lambda_+$ and $\lambda_+^{-1}$. The growth bound in Corollary~\ref{cor:growth} excludes the decaying solution for the ranks. The ranks at the other vertices stay fixed, and the same recurrence bounds every $b_s$ above by a constant times $\lambda_+^s$. The arrows among outside vertices eventually stay fixed since there is then no two-step path between them through the mutated vertex. At the head $j$, balance gives $\sum_{v\ne i,j}a_{jv}r_v=m r_i$ in the current quiver. This gives the matching lower bound on the largest multiplicity. The degree assertion follows from~\eqref{eq:series}.
\end{proof}
\begin{proof}[Conclusion of the proof of Theorem~\ref{th:transport}]
Proposition~\ref{prop:exchange} proves the presentation and rank assertions inductively. Corollary~\ref{cor:growth} proves the two growth statements.
\end{proof}

\paragraph{Consequences for each presentation.}
Every exchanged presentation satisfies the geometric hypotheses of Theorems~\ref{th:generators}--\ref{th:optimal}. In particular, the generator results of Theorems~\ref{th:rank} and~\ref{th:gen}, the ampleness criterion of Theorem~\ref{th:ample} and the mixed product formula of Theorem~\ref{th:mixed} apply at every step. The same holds for the shuffle and filtration results proved below in Theorems~\ref{th:full}, \ref{th:jets}, \ref{th:cutjets} and~\ref{th:powers}, and for the symbol, relation and BPS results of Sections~\ref{sec:symbols}--\ref{sec:bps}.

\subsection{Reflecting a semistable module backwards}

We give a second proof that mutation preserves the emptiness assertion. This argument uses only the quiver equations and the transformation of the rank vector. In particular, it specifies which perturbations to use when the two branches agree.

Return to the multiplicity columns $p,q$ of~\eqref{eq:cong}. We now interpret the exchange maps on representations. For a tuple $U=(U_i)_{i\ne k}$ of outside spaces write
\[
 U_I=\bigoplus_{i\ne k} U_i^{\oplus p_i},\qquad
 U_O=\bigoplus_{i\ne k} U_i^{\oplus q_i}.
\]
Use $I,O$ for these sums on the full outside spaces. For either~$a=p$ or~$a=q$ define the involution
\[
 R_a=1+e_k(a-2e_k)^{\mathsf T}\,,\qquad
 (R_a\mathbf d)_k=a^{\mathsf T}\mathbf d-d_k\,.
\]
The other coordinates are unchanged. We use column weights $\tau(\mathbf v)=\tau^{\mathsf T}\mathbf v$. Thus $R_p=M_k^{\mathsf T}$ and $R_p\rr=R_q\rr=\rr'$ by~\eqref{eq:exchange}.

\begin{lem}\label{lem:reflect}
Suppose a semistable module of the reduced mutation has dimension~$\mathbf d'$ and weight~$\tau'$ with~$\tau'(\mathbf d')=0$ and~$\tau'_k\ne0$. Assume there is a nonzero space outside~$k$. Take~$a=q$ if~$\tau'_k<0$ and~$a=p$ if~$\tau'_k>0$. There is a semistable module of the old Jacobi algebra with
\begin{equation}\label{eq:reflect}
 \mathbf d=R_a\mathbf d'\,,\qquad \tau=R_a^{\mathsf T}\tau'\,.
\end{equation}
\end{lem}
\begin{proof}
Restore the split pairs with zero action and undo the polynomial change of arrows. This preserves invariant subspaces. Write~$K'$ for the new vertex space, with~$A:K'\to I$, $B:O\to K'$ as in~\eqref{eq:pre}.

If~$\tau'_k<0$, the map~$B$ is onto since otherwise there is a negative-weight quotient at~$k$. Take~$K=\ker B$, $Y:K\hookrightarrow O$, and let~$X:I\to K$ be induced by~$D$. If~$\tau'_k>0$, the map~$A$ is injective since otherwise there is a positive-weight subobject at~$k$. Take~$K=\operatorname{coker} A$, $X:I\twoheadrightarrow K$, and let~$Y:K\to O$ be induced by~$D$. In both cases~$YX=D$, $BY=XA=0$ by~\eqref{eq:pre}, so
\[
 X\Gamma=0\,,\qquad\Gamma Y=0\,,\qquad\partial_ZW_0=0\,.
\]
These are the old Jacobi equations by the cyclic chain rule, including when a term visits~$k$ several times. The dimension and the total weight follow from~\eqref{eq:reflect}.

Write an old submodule as $(U,U_k)$, where $U$ is the tuple of outside spaces and $U_k\subseteq K$. Then $X(U_I)\subseteq U_k$ and $Y(U_k)\subseteq U_O$. The outside spaces preserve~$D,Z$ and hence~$\Gamma$. When~$\tau'_k<0$ set~$U'_k=B(U_O)$. Then~$A(U'_k)\subseteq U_I$ and~$\dim U'_k\le\dim U_O-\dim U_k$. When~$\tau'_k>0$ set~$U'_k=A^{-1}(U_I)$. Then~$B(U_O)\subseteq U'_k$ and~$\dim U'_k=\dim U_I-\dim X(U_I)\ge\dim U_I-\dim U_k$. In both cases~$(U,U'_k)$ is a submodule of the premutation. Put $\mathbf b=\sum_{i\ne k}(\dim U_i)e_i$. Writing $\tau(U,U_k)=\tau(\mathbf b+(\dim U_k)e_k)$ and likewise for $\tau'$ gives
\[
 \tau(U,U_k)-\tau'(U,U'_k)
 =\tau'_k(a^{\mathsf T}\mathbf b-\dim U_k-\dim U'_k)\le0\,.
\]
Thus the old module is semistable.
\end{proof}

\subsection{Choosing the branch at a tie}

\begin{prop}\label{prop:empty}
Condition~\eqref{eq:empty} is preserved under mutation in Theorem~\ref{th:transport}.
\end{prop}
\begin{proof}
Let~$\mathbf d'\notin\Q\rr'$ have at least two positive entries. At~$k$ the new attractor weight~$\vartheta'=-B_{Q^{\rm mut}}\mathbf d'$ has component~$(q-p)^{\mathsf T}\mathbf d'$. Thus for any sufficiently close generic weight the choice in Lemma~\ref{lem:reflect} gives the same candidate old vector, with
\begin{equation}\label{eq:min}
 d_k=\min(p^{\mathsf T}\mathbf d',q^{\mathsf T}\mathbf d')-d'_k\,.
\end{equation}
On the equality wall either branch gives this value. If it is negative, the reflection lemma already proves emptiness. Otherwise~$\mathbf d$ still has at least two positive entries. Indeed if there were just one positive outside entry, then~$d'_k>0$ and the minimum would be zero since there are no two-cycles. Also~$\mathbf d\notin\Q\rr$ because~$R_a\rr'=\rr$ and both possible transformations are invertible.

On the original quiver, choose weights~$\tau$ satisfying~\eqref{eq:empty} and approaching~$\vartheta=-B_Q\mathbf d$. Use~$a=q$ when~$\tau_k>0$ and~$a=p$ when~$\tau_k<0$. This coordinate is nonzero by genericity. Since~$\vartheta_k=(p-q)^{\mathsf T}\mathbf d'$, this selects the branch of~\eqref{eq:min} for all sufficiently close weights, allowing either choice at a tie. Put~$\tau'=R_a^{\mathsf T}\tau$. Then~$\tau'_k=-\tau_k$, so Lemma~\ref{lem:reflect} uses exactly this branch. Unimodularity preserves genericity in the respective hyperplanes. By~\eqref{eq:cong},
\[
 R_a^{\mathsf T}\vartheta
 =-R_a^{\mathsf T}B_Q R_a\mathbf d'
 =-B_{Q^{\rm mut}}\mathbf d'=\vartheta'\,.
\]
There are only two transformations, so~$\tau'$ approaches~$\vartheta'$ even if the branch varies. A semistable module there would give an old semistable module for the chosen good weight, a contradiction.
\end{proof}

For instance the square quiver of Figure~\ref{fig:cuts} has~$\ker(B_Q:\Q^4\to\Q^4)=\{(a,b,a,b):a,b\in\Q\}$. The vector~$(1,2,1,2)$ has zero attractor weight but lies off the rank ray. Equation~\eqref{eq:min} and the inverse choice of weights handle precisely this ambiguity. No implication from a vanishing numerical invariant to an empty moduli space is used.

\subsection{Transport of the coefficient action}

Let $\HH'$ be the algebra~\eqref{eq:def} for $(Q^{\rm mut},W^{\rm mut})$ and $\cut'_0$ its descending cut in the exchanged order. Put
\[
 \HH'_+=\bigoplus_{\mathbf d\ne0}\HH'_{\mathbf d},\qquad
 \PPi'=\HH'_+/(\HH'_+)^2,\qquad
 c'_{\rr'}=\sum_{a\in\cut'_0}r'_{s(a)}r'_{t(a)} .
\]
Choose the bottom generators via~\eqref{eq:high} for the two presentations,
\[
 \begin{aligned}
  \PPi_\rr\ni\bar v&\longmapsto1\otimes1,&
  \deg_{\rm pol}\bar v&=c_\rr-1,\\
  \PPi'_{\rr'}\ni\bar v'&\longmapsto1\otimes1,&
  \deg_{\rm pol}\bar v'&=c'_{\rr'}-1 .
 \end{aligned}
\]
As in Section~\ref{sec:coeff}, take the columns of first Chern classes for $G_{\rr}$ and $G_{\rr'}$,
\[
 x=(c_{i1})_{i\in Q_0},\qquad x'=(c'_{i1})_{i\in Q_0},\qquad
 c_{i1}=\sum_{u=1}^{r_i}x_{iu},\qquad c'_{i1}=\sum_{u=1}^{r'_i}x'_{iu}.
\]
\begin{cor}\label{cor:transport}
Assume the mutation hypotheses of Theorem~\ref{th:transport}. Use the notation of Corollary~\ref{cor:lattice}. At each mutation~$R_p,R_q$ induce the same isometry to the new lattice. Pullback identifies the coefficient rings by
\begin{equation}\label{eq:substitute}
 A_{Q^{\rm mut},\rr'}\longrightarrow A_{Q,\rr}\,,\qquad x'\longmapsto R_p x=R_q x\,.
\end{equation}
Matching bottom generators identifies~$\PPi_\rr$ with~$\PPi'_{\rr'}$ up to a grading shift. Sequences returning to the same ordered quiver and ranks act through a finite group on the degree-one nilpotent subspace.
\end{cor}
\begin{proof}
Under exchange the new coordinates of~$F\in K_0(S)$ as in Corollary~\ref{cor:lattice} are~$M_k^{\mathsf T}v=R_p v$ by~\eqref{eq:exchange}. Since~$p-q=B_Qe_k$, this equals~$R_qv$ on~$\Lambda_Q$. The map sends~$\rr$ to~$\rr'$ and is unimodular. It preserves the pairing by~\eqref{eq:lat}, and pullback of functions gives~\eqref{eq:substitute}. Both substitutions agree in~$A_{Q,\rr}$ since~$B_Qx=0$ there. This also follows from~\eqref{eq:exchange} on~$K_S^\times$, where~$K_S$ is trivialized. For bottom generators $\bar v,\bar v'$ the module identification is
\[
 \PPi'_{\rr'}\longrightarrow\PPi_\rr,\qquad
 f(x')\bar v'\longmapsto f(R_p x)\bar v.
\]
By~\eqref{eq:high} and Corollary~\ref{cor:highann} both sides are free of rank one over their effective coefficient rings. The change in polynomial degree is $c_\rr-c'_{\rr'}$. Finally, an integral positive definite lattice has only finitely many isometries since the images of basis vectors have prescribed norms. For a fixed ordered quiver the matrix~$H$ is fixed by~\eqref{eq:skew}, proving the last assertion.
\end{proof}
\section{Three-block collections on non-toric surfaces}\label{sec:blocks}

On a smooth complex del Pezzo surface $S$, a complete three-block collection is a full exceptional collection of sheaves in three consecutive groups, with $\operatorname{Ext}^q_S(E,F)=0$ for every ordered pair of distinct members $E,F$ of the same group and every $q\in\mathbb Z$. Write the blocks as $\mathcal X,\mathcal Y,\mathcal Z$. Use a basis of each $\operatorname{Hom}$ between consecutive blocks as arrows. For $X\in\mathcal X$ and $Z\in\mathcal Z$ the relation space is the kernel of composition
\[
 \bigoplus_{Y\in\mathcal Y}\operatorname{Hom}(Y,Z)\otimes\operatorname{Hom}(X,Y)
 \longrightarrow\operatorname{Hom}(X,Z),\qquad g\otimes f\longmapsto gf .
\]
For each basis relation $R_c$ add $c:Z\to X$ and take $W=\sum_c cR_c$. We say that $p_1,\ldots,p_s\in\PP^2$ are in del Pezzo position if they are distinct and $-K_{\operatorname{Bl}_{p_1,\ldots,p_s}\PP^2}$ is ample.

\begin{main}[Three-block collections]\label{th:block}
For any complete three-block collection on a smooth complex del Pezzo surface, the resulting polynomial quiver with potential and the graded polynomial representatives of all its successive reduced mutations constructed in Section~\ref{sec:exchange} satisfy the hypotheses of Theorem~\ref{th:rank} for a suitable cut. In particular, Theorems~\ref{th:generators}--\ref{th:optimal} apply to each of them. The initial ranks are those of the collection, and subsequent ranks follow~\eqref{eq:rankchange}. On the blow-up of~$\PP^2$ at~$s$ points in del Pezzo position, $4\le s\le8$, such examples exist and exactly~$s+1$ polynomial families beyond the vertices suffice and are necessary, in the sense of the free rank of~$\PPi_\rr$ over~$\Q[t]$.
\end{main}

The block mutation sequence determines the relations of the cut algebra and the cyclic order needed for mutation. Table~\ref{tab:blocks} gives the degrees and multiplicities in one model for each of these surfaces.

\begin{proof}[Proof of Theorem~\ref{th:block}]
By~\cite[Sections 1.7 and 3.3, Corollary 3.4]{KN} all members are vector bundles, and each pair from an earlier to a later block has nonzero Hom and no higher Ext. Thus the direct sum of the dual bundles is tilting. For~$Z\in\mathcal Z$ define the left mutation through $\mathcal Y$ by
\[
 L_{\mathcal Y}Z=\ker\!\left(
 \mathrm{ev}_Z:\bigoplus_{Y\in\mathcal Y}\operatorname{Hom}(Y,Z)\otimes Y
 \longrightarrow Z\right),\qquad \mathrm{ev}_Z(f\otimes y)=f(y).
\]
By~\cite[Proposition 2.2 and Corollary 3.4]{KN} each $\mathrm{ev}_Z$ is surjective and the mutated collection
\[
 (\mathcal X,L_{\mathcal Y}\mathcal Z,\mathcal Y),\qquad
 L_{\mathcal Y}\mathcal Z=(L_{\mathcal Y}Z)_{Z\in\mathcal Z},
\]
is again a complete three-block collection. Applying~$\operatorname{Hom}(X,-)$ to the resulting short exact sequence for $X\in\mathcal X$ gives a surjection onto $\operatorname{Hom}(X,Z)$, since $\operatorname{Ext}^1(X,L_{\mathcal Y}Z)=0$. Its kernel is the nonzero space~$\operatorname{Hom}(X,L_{\mathcal Y} Z)$. There are no longer paths. Consequently~$C=1+U+U^2-V$, where~$V$ is supported from the first block to the last. Since $U^3=UV=VU=V^2=0$, multiplication by $1-U+V$ gives~\eqref{eq:matrix}.

The resulting quiver is complete tripartite, oriented cyclically with the added arrows going from~$\mathcal Z$ to~$\mathcal X$. More precisely, the multiplicities on~$\mathcal X\to\mathcal Y$, $\mathcal Y\to\mathcal Z$, $\mathcal Z\to\mathcal X$ are positive constants~$c,a,b$ per pair of vertices, respectively, by the interblock formulas of~\cite[Section 3.3, (15)--(17)]{KN} applied also to the mutated collection. The three vectors
\[
 (1,0)\,,\qquad (0,c)\,,\qquad (-a/c,-b)
\]
repeated within the respective blocks satisfy~\eqref{eq:angular}. Theorem~\ref{th:transport} now gives the assertions even for sequences of individual mutations that leave the three-block form. Existence for the stated blow-ups follows from~\cite[Proposition 4.2]{KN}. By~\eqref{eq:series} the number of families is $1+(n-3)=b_2(S)=1+s$.
\end{proof}

\subsection{Extra generators in surface degrees one through five}

Let $(\alpha,\beta,\gamma)=(|\mathcal X|,|\mathcal Y|,|\mathcal Z|)$. For $X\in\mathcal X$, $Y\in\mathcal Y$ and $Z\in\mathcal Z$, the three arrow multiplicities used above are
\[
 c=\dim\operatorname{Hom}(X,Y),\qquad
 a=\dim\operatorname{Hom}(Y,Z),\qquad
 b=\dim\operatorname{Hom}(X,L_{\mathcal Y}Z).
\]
Ranks are constant within each block by~\cite[Section 3.3]{KN}. We write
\[
 r_X=r_{\mathcal X}\ (X\in\mathcal X),\qquad
 r_Y=r_{\mathcal Y}\ (Y\in\mathcal Y),\qquad
 r_Z=r_{\mathcal Z}\ (Z\in\mathcal Z).
\]
By $B_Q\rr=0$ the three weighted arrow sums agree. The last counts the cut,
\[
 c\alpha\beta r_{\mathcal X}r_{\mathcal Y}
 =a\beta\gamma r_{\mathcal Y}r_{\mathcal Z}
 =b\gamma\alpha r_{\mathcal Z}r_{\mathcal X}
 =c_\rr .
\]
Rotation preserves this sum by the same balance at the moved vertex. Thus~\eqref{eq:series} gives
\[
 c_\rr=\alpha r_{\mathcal X}^2+\beta r_{\mathcal Y}^2+\gamma r_{\mathcal Z}^2\,.
\]
For $4\le s\le8$ take $s$ points in del Pezzo position and put
\[
 S=\dP_s=\operatorname{Bl}_{p_1,\ldots,p_s}\PP^2,\qquad
 \deg S=K_S^2=9-s.
\]
Choose one collection per surface from~\cite[Section 3.5, rows (4), (5), (6.1), (7.1), (8.2), and Section 4.2]{KN}. For degree one we use type~(8.2) as described also in~\cite[Section 5.8.2]{BMP}, avoiding the issue with the displayed collection of type~(8.1) noted in~\cite[Section 5.8.1]{BMP}. The last column gives the numerator of~\eqref{eq:series} in the series variable $z$.

\begin{center}
\begin{minipage}{\linewidth}\centering
\refstepcounter{table}\label{tab:blocks}%
\begin{tabular}{@{}lccccc@{}}
\toprule
$S$ & Block lengths & Block ranks & $|\rr|$ & $c_\rr$ & $(1-z)\operatorname{Hilb}_z\PPi_\rr$\\
\midrule
$\dP_4$ & $(1,1,5)$ & $(1,2,1)$ & $8$ & $10$ & $z^9(1+4z)$\\
$\dP_5$ & $(2,2,4)$ & $(1,1,1)$ & $8$ & $8$ & $z^7(1+5z)$\\
$\dP_6$ & $(3,3,3)$ & $(1,1,1)$ & $9$ & $9$ & $z^8(1+6z)$\\
$\dP_7$ & $(1,1,8)$ & $(2,2,1)$ & $12$ & $16$ & $z^{15}(1+7z)$\\
$\dP_8$ & $(1,2,8)$ & $(4,2,1)$ & $16$ & $32$ & $z^{31}(1+8z)$\\
\bottomrule
\end{tabular}
\par\smallskip
\small Table \thetable. All additional generators for five three-block collections.
\end{minipage}
\end{center}

For example, on~$\dP_4$ the ranks give~$c_\rr=1+4+5=10$. The three arrow multiplicities are~$(c,a,b)=(5,1,2)$ by dividing the common weighted sum by the corresponding products of block sizes and ranks. Mutating the middle vertex changes its rank to~$5-2=3$. The new triangle has five arrows from the middle vertex to the first, three from the first to each last vertex and one from each last vertex to the middle. Thus each weighted sum becomes~$15$. The five families now start in degrees~$14$ and~$15$.

Theorem~\ref{th:mixed} also gives products for this non-toric example. In the initial~$\dP_4$ presentation let~$i$ be the middle vertex. Then~$h(e_i)=5-2=3$. For any~$k\ge1$, multiplication identifies
\[
 \HH_{\rr+k e_i}/\sph_{\rr+k e_i}
 \simeq\PPi_\rr\otimes H^*(B\mathrm{GL}_k,\Q)
\]
as vector spaces, with sign~$(-1)^k$ for exchanging the factors. The identification uses~\eqref{eq:alternant} at~$i$. Even the full-support vector~$\mathbf a=\delta=(1,\ldots,1)$ satisfies the hypothesis of~\eqref{eq:mixed} in place of~$k e_i$, because the middle rank is two. Here~$h(\delta)=9+3+5=17$, so the exchange sign is again negative.

In each row of Table~\ref{tab:blocks} the class in the lowest displayed degree already obstructs spherical generation. Theorem~\ref{th:gen} excludes additional generators in any other dimension vector. The same argument applies to the five toric presentations below.
\clearpage
\part{The shuffle embedding and the cut equations}\label{part:full}
\section{Comparison with the ordinary Hall product}\label{sec:push}

To prove Theorem~\ref{th:full}, we must show that the comparison map~\eqref{eq:ambient} respects multiplication and detects every class over the original coefficient ring. The Euler class of the arrow space plays a different role in each step. In the polynomial target we can cancel it to prove multiplicativity. In the source its annihilator is precisely the kernel we seek to rule out.

We first work with an arbitrary cut. A local factorization over the ring of labeled roots shows that a kernel in least total dimension must be supported on the small diagonal. In Sections~\ref{sec:polygon} and~\ref{sec:degree} we use the surface to exclude such a kernel.

\subsection{Euler classes and multiplication}\label{sec:cutcomparison}

Let the quiver be loopless and let the potential admit a cut. We assume that every term of the potential has length at least two. Suppress the dimension vector and use $Y=X\oplus F$, $Z$, $\eta_M$ and $\rho$ as in Section~\ref{sec:reduce}. For the inclusion $\iota:Z\times F\hookrightarrow Y$, the comparison is
\[
 \lambda_{\mathbf d}=\iota_*\rho^{-1}\colon\HH_{\mathbf d}
   \longrightarrow H_*^{\BM,G_{\mathbf d}}(Y)\simeq R_{\mathbf d},
 \qquad p\cap[Y]\longleftrightarrow p .
\]
For any such cut, whether or not the comparison is injective, put
\[
 \mathcal J_{\mathbf d}=\lambda_{\mathbf d}(\HH_{\mathbf d})\subseteq R_{\mathbf d}\,.
\]
This is an ideal by $R_{\mathbf d}$-linearity. The Euler class
\[
 E_{\mathbf d}=e_{G_{\mathbf d}}(Y_{\mathbf d})
   =\prod_{\alpha:i\to j}\prod_{u=1}^{d_i}\prod_{v=1}^{d_j}(x_{jv}-x_{iu})
\]
is nonzero, since the two ends of each arrow are distinct.

\begin{lem}\label{lem:zeroimage}
For any closed invariant $M\subset f^{-1}(0)$ we have $\lambda_{\mathbf d}\eta_M=(M\hookrightarrow Y)_*$ in ordinary equivariant homology. The map $\lambda_{\mathbf d}$ is independent of the cut and
\[
 E_{\mathbf d}\HH_{\mathbf d}\subseteq\sph_{\mathbf d}\,,\qquad
 \ker\lambda_{\mathbf d}=\ker(E_{\mathbf d}\colon\HH_{\mathbf d}\to\HH_{\mathbf d})\,.
\]
\end{lem}
\begin{proof}
At the origin the two maps agree because its inclusion factors through $Z\times F$ and $\rho=\eta_{Z\times F}$. On $M\setminus\{0\}$ the constant equivariant bundle with fiber $Y$ has the nowhere zero section $y\mapsto y$. Hence $E_{\mathbf d}$ kills its equivariant Borel--Moore homology. By the closed--open exact sequence, after multiplication by $E_{\mathbf d}$ every class of $M$ comes from the origin, or is zero if the origin is absent. The two coefficient-linear maps therefore agree after multiplication by the Euler class. Cancelling $E_{\mathbf d}$ in $R_{\mathbf d}$ proves the assertion. Taking $M$ to be the reduction locus times the cut space for any second cut proves independence.

Applied to $Z\times F$, the same exact sequence gives $E_{\mathbf d}\HH_{\mathbf d}\subseteq\operatorname{im}\eta_{\{0\}}$. The latter image is spherical. Indeed, factor the origin through $L_\pi$ of Lemma~\ref{lem:blocks}. Its class there is the Euler class of $L_\pi$ times the fundamental class. All coefficients come from the whole vertex groups, which are spherical by~\eqref{eq:alternant}. Finally $\lambda_{\mathbf d}\eta_{\{0\}}$ is multiplication by $E_{\mathbf d}$ on $R_{\mathbf d}$ and is injective. Thus any class in the kernel is killed by~$E_{\mathbf d}$. The converse follows by cancellation in~$R_{\mathbf d}$.
\end{proof}

\begin{prop}\label{prop:algebra}
The maps~\eqref{eq:ambient} preserve the Hall product, with target product~\eqref{eq:ordinary}.
\end{prop}
\begin{proof}
We first compare the flag correspondences when the left factor is supported at one vertex. Represent the right factor using $\eta_{Z\times F}$. On the triangular space the trace is pulled back from the right diagonal block. Thom--Sebastiani with a zero function is exterior product with the constant sheaf. Thus smooth pullback takes the two ordinary representatives to the corresponding representative on the extension space, by smooth base change for the vanishing-cycle triangle. The inverse image of their supporting loci has closed image in the zero fiber under the proper flag projection. Naturality of the triangle and proper base change, as in Lemma~\ref{lem:blocks}, identify the critical pushforward with $\eta$ on this image applied to the ordinary flag pushforward. Lemma~\ref{lem:zeroimage} gives the ordinary product. Associativity and linearity extend the assertion to any spherical left factor.

To reduce the general product to this case, take~$a\in\HH_{\mathbf a}$ and~$b\in\HH_{\mathbf b}$ and put $\mathbf d=\mathbf a+\mathbf b$. Under $G_{\mathbf a}\times G_{\mathbf b}\hookrightarrow G_{\mathbf d}$ split the roots into blocks $(A_i)_i,(B_i)_i$ of sizes $a_i,b_i$ as in~\eqref{eq:ordinary}. The off-diagonal arrow blocks have Euler class
\[
 \sum_l p_l\otimes q_l=
 \prod_{\alpha:i\to j}
 \left(\prod_{x\in A_i,\,y\in B_j}(y-x)\right)
 \left(\prod_{y\in B_i,\,x\in A_j}(x-y)\right)
 \in R_{\mathbf a}\otimes R_{\mathbf b}.
\]
The diagonal blocks contribute $E_{\mathbf a}\otimes E_{\mathbf b}$. The projection formula gives
\[
 E_{\mathbf d}(a*b)=\sum_l (p_l E_{\mathbf a}a)*(q_l E_{\mathbf b}b)\,.
\]
Every left factor here is spherical by Lemma~\ref{lem:zeroimage}. The identical projection formula for the ordinary correspondence therefore gives
\[
 E_{\mathbf d}\lambda_{\mathbf d}(a*b)
   =E_{\mathbf d}\big(\lambda_{\mathbf a}(a)\star_Q\lambda_{\mathbf b}(b)\big).
\]
Since~$R_{\mathbf d}$ is a domain, we can cancel~$E_{\mathbf d}$ here without any assumption on its action on the critical groups.
\end{proof}

\paragraph{Failure of injectivity for a cut.}
Consider the two-arrow Markov triangle with potential $c_1b_1a_1+c_2b_2a_2$ of~\cite[Section 3.2]{DM}, where $a_i:1\to2$, $b_i:2\to3$, $c_i:3\to1$ for $i=1,2$. Cut both $c_i$ and take dimension $(1,1,1)$. The equations are $a_1b_1=a_2b_2=0$. The two components defined by $a_1=b_2=0$ and by $a_2=b_1=0$ give independent top classes, as one sees on their disjoint dense opens. Both push to $(x_2-x_1)(x_3-x_2)$. Their difference is a nonzero kernel class.

\subsection{The small diagonal}\label{sec:small}

The preceding example shows why one must control the kernel before using the shuffle formula to distinguish classes. We begin by locating its support under the hypotheses of Section~\ref{sec:cutcomparison}. In the rest of Part~\ref{part:full} we use the Thom isomorphism on~$F_{\mathbf d}$, so~$\lambda_{\mathbf d}$ becomes~$(Z_{\mathbf d}\hookrightarrow X_{\mathbf d})_*$. For~$\mathbf d\ne0$ let
\begin{equation*}
 h=|\mathbf d|=\sum_i d_i\,,\qquad
 \tau=\tau_{\mathbf d}=\frac{1}{h}\sum_{i,u}x_{iu}\,,\qquad
 R_{\mathbf d}=R^0_{\mathbf d}[\tau]\,,
\end{equation*}
where~$R^0_{\mathbf d}=\Q[x_{iu}-\tau]^{\prod_i\mathfrak S_{d_i}}$, $\mathfrak m_{\mathbf d}=(R^0_{\mathbf d})_{>0}$ and $\mathcal J^0_{\mathbf d}=\mathcal J_{\mathbf d}\cap R^0_{\mathbf d}$. This mean root need not be the scalar coordinate chosen in~\eqref{eq:scalar}. Put~$G=G_{\mathbf d}$ and~$G^0=\ker(\prod_i\det\colon G\to\C^*)$. Write~$\lambda^0_{\mathbf d}$ for the same pushforward equivariant for~$G^0$.

Distinguish the common scalar torus from the full diagonal torus by writing
\[
 T_{\rm sc}=\{(s\,\mathrm{id}_{\C^{d_i}})_i:s\in\C^*\}
 \ \subseteq\ T_{\rm diag}=\prod_i(\C^*)^{d_i}\ \subseteq\ G.
\]
In the labeled root ring $P=H^*(BT_{\rm diag})=\Q[x_{iu}]$ put
\[
 \mathfrak d=(x_{iu}-x_{jv}:i,j\in Q_0,\ 1\le u\le d_i,\ 1\le v\le d_j).
\]
The small diagonal is $V(\mathfrak d)=\{\mathfrak p\in\operatorname{Spec}P:\mathfrak d\subseteq\mathfrak p\}$. We have $\sqrt{\mathfrak m_{\mathbf d}P}=\mathfrak d$. Indeed all centered invariants of positive degree vanish on this diagonal, and vanishing of the elementary symmetric functions of the centered roots at each vertex forces every root to equal $\tau$.

At a prime $\mathfrak p\subset P$, partition the roots by $x\sim y$ if and only if $x-y\in\mathfrak p$. There is just one part precisely on $V(\mathfrak d)$. For each part~$L$, set
\[
 \mathbf b(L)=(b_i(L))_{i\in Q_0},\qquad
 b_i(L)=\#\{u:x_{iu}\in L\},\qquad
 P_L=\Q[x:x\in L].
\]
Write $\lambda_L=\lambda_{\mathbf b(L)}\otimes_{R_{\mathbf b(L)}}\mathrm{id}_{P_L}$, using the roots in $L$ at each vertex.

\begin{lem}\label{lem:cutblocks}
We have~$\lambda_{\mathbf d}=\lambda_{\mathbf d}^0\otimes\mathrm{id}_{\Q[\tau]}$ and~$\mathcal J_{\mathbf d}=\mathcal J_{\mathbf d}^0[\tau]$. As maps of ungraded~$P_{\mathfrak p}$-modules,
\begin{equation*}
 \lambda_{\mathbf d}\otimes_{R_{\mathbf d}}P_{\mathfrak p}
 \simeq \left(\bigotimes_{L}\lambda_L\right)_{\mathfrak p}\,,
\end{equation*}
where the tensor product over the parts is over~$\Q$. Injectivity of~$\lambda_{\mathbf d}$ implies injectivity of~$\lambda_{\mathbf b}$ for every~$\mathbf b\le\mathbf d$.
\end{lem}
\begin{proof}
Multiplication gives a finite central isogeny~$G^0\times T_{\rm sc}\to G$. Its finite kernel has trivial positive rational cohomology. Pullback sends~$\tau$ to the scalar class and the centered roots to the roots of~$G^0$, giving~$H^*(BG^0)=R^0_{\mathbf d}$. The scalars act trivially on both spaces, so the comparison extends from~$G^0$ by the polynomial variable~$\tau$. Taking images gives the asserted splitting of the ideal.

Passing to~$T_{\rm diag}$ extends coefficients freely to~$P$ by the flag bundle formula. Indeed the map from the torus quotient to the Borel quotient is an affine bundle and the next map is a product of complete flag bundles. Smooth base change identifies the new comparison with torus-equivariant pushforward.

We now localize at~$\mathfrak p$. In~$X_{\mathbf d}$ retain only the maps between lines of the same part. The Euler class of the discarded coordinates lies outside~$\mathfrak p$. On the complement of the retained subspace their coordinate vector is a nowhere zero section, also after intersection with~$Z_{\mathbf d}$. The Euler class therefore kills the equivariant homology of both complements. The localization sequences make the two closed pushforwards from the retained loci isomorphisms at~$\mathfrak p$. They intertwine the retained and full comparisons. Since every path evaluates block by block, the retained subspace intersects~$Z_{\mathbf d}$ in the product of the block relation loci. The torus is also a product over the parts. Applying K\"unneth to products of finite approximations in each degree identifies the retained pushforward with the tensor product in the statement.

For~$0\ne\mathbf b\le\mathbf d$ with~$\mathbf b\ne\mathbf d$, take a block of dimension~$\mathbf b$ at root value zero and assign pairwise distinct nonzero rational values to the remaining roots. Use the maximal ideal of this configuration for~$\mathfrak p$. All outside parts are singletons with identity comparison, since there are no loops. A nonzero kernel in dimension~$\mathbf b$ would give a nonzero homogeneous kernel element after free extension to the block root ring. Its annihilator is homogeneous and proper, hence contained in the ideal of the block roots. Tensoring with the outside polynomial ring extends this annihilator into~$\mathfrak p$, so the element survives localization. This contradicts injectivity in dimension~$\mathbf d$. In dimension zero the comparison is the identity.
\end{proof}

\begin{lem}\label{lem:least}
If $|\mathbf d|=\min\{|\mathbf b|:\ker\lambda_{\mathbf b}\ne0\}$ and $\ker\lambda_{\mathbf d}\ne0$, there is a nonzero homogeneous kernel class $v$ with $\mathfrak m_{\mathbf d}v=0$. We can choose $v$ constant in $\tau$ in the scalar splitting of equivariant homology.
\end{lem}
\begin{proof}
Whenever there is more than one part at~$\mathfrak p$, each block comparison is injective by minimality. Their tensor product over~$\Q$ is injective. By Lemma~\ref{lem:cutblocks} the kernel after extension to~$T_{\rm diag}$ is therefore supported on the small diagonal where all roots agree. By faithful flatness over~$R_{\mathbf d}$ and the scalar splitting, the kernel for~$G^0$ is supported at the origin. A nonzero homogeneous element generates a cyclic submodule killed by a power of~$\mathfrak m_{\mathbf d}$, by Noetherianity. Choose a nonzero homogeneous vector in its last nonzero power and tensor it with $1\in\Q[\tau]$.
\end{proof}
\section{Detection by semistable restriction}\label{sec:polygon}

The coefficient filtration in the first subsection works for any cut as in Section~\ref{sec:cutcomparison}. For the reduction to the rank ray and throughout Section~\ref{sec:degree} we assume the hypotheses of Theorem~\ref{th:rank}. We then work in a cyclic order for which the cut $\cut=\cut_0$ has stable point modules.

Throughout this section and Section~\ref{sec:degree}, fix the class of Lemma~\ref{lem:least} in the scalar splitting of Lemma~\ref{lem:cutblocks} by taking
\[
 v=v^0\otimes1,\qquad 0\ne v^0\in\ker\lambda_{\mathbf d}^0,\qquad
 \mathfrak m_{\mathbf d}v^0=0,
\]
with $v^0$ homogeneous. Among the centered polynomials that annihilate~$v$ is the quadratic
\begin{equation}\label{eq:var}
 \Delta_{\mathbf d}=h\sum_{i,u}x_{iu}^2-\Big(\sum_{i,u}x_{iu}\Big)^2.
\end{equation}
On a product of blocks of distinct slopes, each block has its own mean root. The quadratic then has a nonzero leading coefficient in any one of these variables. To turn this calculation into an injectivity statement, we first construct a filtration compatible with the action of the coefficient ring.

\subsection{Ordered products and coefficients}

Fix a weight $\theta$ separating the slopes $\mu_\theta(\mathbf b)=\theta(\mathbf b)/|\mathbf b|$ of nonproportional vectors. A generic weight in $\mathbf d^\perp$ for $\mathbf d\ne0$ has this property. Indeed, equality of two slopes gives $|\mathbf c|\mathbf b-|\mathbf b|\mathbf c\in\ker\theta$. This integral vector is a rational multiple of $\mathbf d$ and has coordinate sum zero, so it vanishes. For each $\mathbf b\ne0$ set
\[
 K_{\mathbf b}=\sum_{\substack{\mathbf c+\mathbf e=\mathbf b,\ \mathbf c,\mathbf e\ne0\\
                         \mu_\theta(\mathbf c)>\mu_\theta(\mathbf b)}}\HH_{\mathbf c}*\HH_{\mathbf e}\,,
 \qquad L_{\mathbf b}=\HH_{\mathbf b}/K_{\mathbf b}\,.
\]
The projection formula makes~$K_{\mathbf b}$ a submodule over~$R_{\mathbf b}$. Working with the quotient~$L_{\mathbf b}$ allows us to postpone the comparison with semistable restriction until the dimension vector and the weight have been chosen.

\begin{lem}\label{lem:poly}
The module $K_{\mathbf d}$ has a finite filtration with successive quotients
\begin{equation}\label{eq:ordered}
 L_{\mathbf b_1}\otimes\cdots\otimes L_{\mathbf b_l}\,,
 \quad \sum_j\mathbf b_j=\mathbf d,\quad\mathbf b_j\ne0,\quad
 \mu_\theta(\mathbf b_1)>\cdots>\mu_\theta(\mathbf b_l)\,,\quad l\ge2,
\end{equation}
as ungraded $R_{\mathbf d}$-modules. For the ordered list $\boldsymbol b=(\mathbf b_1,\ldots,\mathbf b_l)$, the action on the tensor product is via
\[
 R_{\mathbf d}\to\bigotimes_{j=1}^l R_{\mathbf b_j},
 \qquad p\longmapsto p\bigl(X^{(1)}\sqcup\cdots\sqcup X^{(l)}\bigr),
\]
where $X^{(j)}$ lists the roots of block $j$ and the union is taken separately at each vertex.
\end{lem}
\begin{proof}
In the absolute PBW isomorphism used in Lemma~\ref{lem:pbw}, write $U_{\mathbf b}$ for the image of the summand with just the slope of $\mathbf b$. Theorem D of~\cite{PBW} gives a direct sum decomposition by products of these spaces in strictly decreasing slope order, including the products with a single block. We use the same embeddings in every dimension. In particular the map from the tensor product for an ordered decomposition is given by multiplication.

To track the effect of reordering, associate to~$\boldsymbol b$ the polygonal path joining the points $\sum_{j=1}^k(|\mathbf b_j|,\theta(\mathbf b_j))$ successively for $0\le k\le l$. For strictly decreasing slopes, the slope and horizontal length of each segment determine its dimension vector by our choice of weight. Order the finitely many such paths with higher paths first, extending the pointwise partial order to a total order.

Consider a product of $U$-blocks in any order. Whenever two adjacent slopes are increasing or equal, expand the product of the corresponding blocks in the PBW decomposition for their sum. Each replacement path is concave and lies on or above the chord. The old pair lay on or below the chord. For increasing slopes the new path is strictly higher at the old breakpoint. For equal slopes the only replacement preserving the path is a single block. Every branch of the expansion terminates, since there are finitely many paths in a fixed dimension and each step preserving the path shortens the word. In particular reordering can never lower a path.

Every product with at least two blocks in strictly decreasing slope order belongs to $K_{\mathbf d}$ by its first block. Conversely, expand the two inputs in any defining product of $K_{\mathbf d}$. The break between the two inputs lies strictly above the chord of the total and reordering cannot remove this inequality. This identifies~$K_{\mathbf d}$ with the direct sum of the summands having at least two slopes. Applying the same argument in dimension $\mathbf b$ shows that the quotient map induces a vector space isomorphism $U_{\mathbf b}\xrightarrow{\sim}L_{\mathbf b}$.

For the lists with at least two slopes, written as $\boldsymbol b(1),\ldots,\boldsymbol b(N)$ in path order, set
\[
 0=K^{(0)}\subseteq\cdots\subseteq K^{(N)}=K_{\mathbf d},\qquad
 K^{(t)}=\bigoplus_{j=1}^t U(\boldsymbol b(j)),\qquad
 U(\boldsymbol b)=U_{\mathbf b_1}*\cdots*U_{\mathbf b_l}.
\]
By the projection formula~\eqref{eq:coeffdesc}, a coefficient acts on a product through its restriction to the blocks. Write this restriction as a sum of pure tensors and expand each resulting block in the PBW decomposition. Whenever a block splits into several slopes the path rises strictly somewhere, and this persists after reordering. Thus each initial segment is stable under coefficients. On the corresponding graded piece only the single-block terms survive, and each gives the induced action on $L_{\mathbf b}$. This gives~\eqref{eq:ordered}.
\end{proof}

\begin{lem}\label{lem:translate}
For each $\mathbf b\ne0$, one has $L_{\mathbf b}\simeq (L_{\mathbf b}/\tau_{\mathbf b}L_{\mathbf b})\otimes_\Q\Q[\tau_{\mathbf b}]$ over $R^0_{\mathbf b}[\tau_{\mathbf b}]$. Multiplication by $\Delta_{\mathbf d}$ is injective on $K_{\mathbf d}$.
\end{lem}
\begin{proof}
Tensor every vertex bundle with the same line of first Chern class $z$. All arrow Hom bundles are unchanged, as are the equations and the flag correspondences. Equivalently one pulls back along $(g,s)\mapsto sg$ from $G_{\mathbf b}\times\C^*$, and on a flag the line is the same on both diagonal blocks. Thus the operation on a product acts simultaneously on its two inputs. In the scalar splitting this acts by $u\,p(\tau_{\mathbf b})\mapsto u\,p(\tau_{\mathbf b}+z)$ for $u$ constant in $\tau_{\mathbf b}$. In particular $K_{\mathbf b}$ is stable under taking coefficients of this translation. If $\sum_{i=0}^n u_i\tau_{\mathbf b}^i$ belongs to it with $u_i$ constant in the mean root, the coefficient of $z^n$ gives $u_n\in K_{\mathbf b}$. Subtracting $u_n\tau_{\mathbf b}^n$ and descending proves the assertion for the quotient.

On~\eqref{eq:ordered} the mean roots are independent polynomial variables. Writing $h_j=|\mathbf b_j|$, $\tau_j=\tau_{\mathbf b_j}$ and $X_j$ for the roots in block $j$, one has
\[
 \Delta_{\mathbf d}=h\sum_j\sum_{x\in X_j}(x-\tau_j)^2
             +\sum_{i<j}h_i h_j(\tau_i-\tau_j)^2.
\]
The coefficient of the square of the first mean root in~\eqref{eq:var} is $|\mathbf b_1|(h-|\mathbf b_1|)\ne0$. Comparison of the highest powers of this variable gives injectivity on each graded piece and hence on the filtered module by Lemma~\ref{lem:poly}.
\end{proof}

\subsection{Reduction to the rank ray}

The quadratic annihilates~$v$ for every choice of weight. We can therefore choose the weight separately in each dimension to exploit the emptiness theorem away from the rank ray and the surface comparison on the ray.

\begin{prop}\label{prop:detect}
In the situation of Lemma~\ref{lem:least}, $\mathbf d=m\rr$ for some $m\ge1$. For the weight of Theorem~\ref{th:rank}, the class $v$ has nonzero image in $\mathcal B(S)_m$, still killed by $\mathfrak m_{\mathbf d}$.
\end{prop}
\begin{proof}
A single vertex has zero potential and identity comparison. If $\mathbf d\notin\Q\rr$ has at least two positive entries, take the weight in Theorem~\ref{th:gen}. Since $\theta(\mathbf d)=0$, the defining inequality for $K_{\mathbf d}$ reads $\theta(\mathbf c)>0$. By Lemma~\ref{lem:pbw}, emptiness gives $K_{\mathbf d}=\HH_{\mathbf d}$. This contradicts Lemma~\ref{lem:translate} since $\Delta_{\mathbf d}v=0$. Primitivity gives $\mathbf d=m\rr$. For the weight with stable point modules, Theorem~\ref{th:rank} identifies $K_{\mathbf d}$ with the kernel of $\mathcal R_m$. Again $v$ cannot belong to $K_{\mathbf d}$. Restriction is coefficient-linear, with the coefficients acting on the surface by the vertex bundles of the universal module.
\end{proof}
\section{Two bounds on a kernel class}\label{sec:degree}

Proposition~\ref{prop:detect} gives two descriptions of a hypothetical kernel class. Its restriction to the surface is nonzero, so its leading symbol in the order filtration is nonzero. Two power sums force this symbol to have a single part, and divisors force that part to carry the point class $\eta=[\mathrm{pt}]\in H^4(S,\Q)$, normalized by $\int_S\eta=1$. This gives an upper bound on the homological degree.

The lower bound comes from the number of equations defining the affine relation locus. To apply it we must pass from equivariant to ordinary homology without losing the class. Purity allows us to do this one character at a time, keeping track of the degree at every step.

Use stack Borel--Moore degrees throughout this section. Fix the dimension $\mathbf d=m\rr$, $m\ge1$, of Proposition~\ref{prop:detect}. For $g=\dim G_{\mathbf d}=\sum_i d_i^2$ we have on underlying vector spaces
\[
 H_l^{\BM,G_{\mathbf d}}(Z_{\mathbf d})=
 H_j^{\BM}([Z_{\mathbf d}/G_{\mathbf d}]),\qquad j=l-2g.
\]
The Thom shift of the cut space has already been removed. In these degrees restriction to the open stack $\Coh_m(S)$ in~\eqref{eq:dr} preserves $j$. We retain the Tate twists in the weight argument below, with $\Q(1)$ of weight $-2$.

\subsection{The upper bound from the surface}\label{sec:orderfiltration}

Choose integers $a_i$ with $\sum_i a_i[E_i]=[\mathcal O_S]$ as in~\eqref{eq:primitive}. For $D\in H^2(S,\Q)$ choose the $b_i=b_i(D)\in\Q$ linearly in $D$ with $\sum_i b_i r_i=0$ and $\sum_i b_i c_1(E_i)=D$. Such choices exist by the divisor calculation after~\eqref{eq:scalar}. Use the same coefficients at every length. In dimension $\ell\rr$ put
\[
 P_k(\ell)=\sum_i a_i\sum_{u=1}^{\ell r_i} x_{iu}^k\quad(k=1,2)\,,
 \qquad P_D(\ell)=\sum_i b_i\sum_{u=1}^{\ell r_i}x_{iu}\,.
\]
The cap actions on $\mathcal B(S)$ are
\[
 P_k=\bigoplus_{\ell\ge0}P_k(\ell)\,,\qquad
 P_D=\bigoplus_{\ell\ge0}P_D(\ell)\,,
 \qquad P_k(0)=P_D(0)=0\,.
\]
On a single component we suppress the argument. At length $m$, since $\sum_i a_i mr_i=m$, translation of all roots by $z$ sends $P_1$ to $P_1+mz$ and $P_2$ to $P_2+2zP_1+mz^2$. In particular
\begin{equation}\label{eq:tests}
 P_2-P_1^2/m\,,\qquad P_D\qquad(D\in H^2(S,\Q))
\end{equation}
belong to $\mathfrak m_{m\rr}$. We use the quadratic expression only at this fixed length.

To compute the action of these operators we return to the quotient-first multiplication of~\cite{MMSV}, reversing the order of multiplication in Proposition~\ref{prop:product}. Write $W^+(S)$ for the positive half generated by the elements $\mathsf{T}_n(\alpha)$ of~\cite[Definition 3.1]{MMSV}. The isomorphism $\mathcal B(S)\simeq W^+(S)$ of~\cite[Theorem B, Section 7.6, (7.7)]{MMSV} identifies these generators with
\[
 \mathsf{T}_n(\alpha)=\alpha u^n\cap[\Coh_1(S)]\,,\qquad
 u=t=c_1(\mathcal L_{\rm sc})\,,\qquad \alpha\in H^*(S,\Q),\quad n\ge0.
\]
For homogeneous $\alpha$, the second grading in~\cite[(3.1)]{MMSV} is the negative of the stack degree $2-2n-\deg\alpha$ of $\mathsf{T}_n(\alpha)$. For bracket expressions in the letters $\mathsf{T}_n(\alpha)$ define
\[
 o(\mathsf{T}_n(\alpha))=n,\qquad o([A,B])=o(A)+o(B)-1,\qquad
 [A,B]=A\star B-B\star A .
\]
For $p\in\mathbb Z$ the order filtration $\mathcal O_p$ is the span of products $A_1\star\cdots\star A_l$ of such expressions with $\sum_j o(A_j)\le p$, including the unit for $p\ge0$. Write
\[
 \sigma_p:\mathcal O_p\longrightarrow\operatorname{gr}_p\mathcal B(S)
 =\mathcal O_p/\mathcal O_{p-1},\qquad x\longmapsto x+\mathcal O_{p-1}.
\]
The Leibniz rule gives $[\mathcal O_p,\mathcal O_q]\subseteq\mathcal O_{p+q-1}$, so the commutator induces the bracket
\[
 \{\sigma_p(x),\sigma_q(y)\}=\sigma_{p+q-1}([x,y]).
\]

At fixed length $m\ge1$ and stack degree $j$, this filtration is finite. Indeed, take homogeneous decorations and a product of $l$ bracket expressions of total order $p$. Let $d$ be the sum of the cohomological degrees of all its input decorations. The stack degree is additive under the surface product, so counting the $m-l$ brackets gives
\[
 j=2l-2p-d,\qquad 1\le l\le m,\qquad 0\le d\le4m.
\]
Only finitely many $p$ can occur. The length-one classes generate the algebra, so the filtration is exhaustive and every nonzero homogeneous class $x$ has a leading symbol $\sigma_p(x)\ne0$ for $p=\min\{r:x\in\mathcal O_r\}$.

The associated graded algebra is
\begin{equation}\label{eq:order}
 \operatorname{gr}\mathcal B(S)
 =\operatorname{Sym}\Big(\bigoplus_{a\ge1,\ n\ge0} D_{a,n}(H^*(S,\Q))\Big).
\end{equation}
Here the coefficients of $D_{a,n}$ run over the full surface cohomology, before passage to $\AS$ in~\eqref{eq:liebracket}. The symbol $D_{a,n}(\alpha)$ is linear in $\alpha$, has length $a$, order $n$ and stack degree $2-2n-\deg\alpha$, and $D_{1,n}$ is the symbol of $\mathsf{T}_n$. Its bracket is
\[
 \{D_{a,n}(\alpha),D_{b,l}(\beta)\}
   =(nb-al)D_{a+b,n+l-1}(\alpha\beta)
\]
with zero value when $n=l=0$. These are the order-graded formulas in~\cite[Section 3.3, (3.4), (3.16)--(3.17), and the paragraph preceding (5.3)]{MMSV}. In particular the positive generators give a surjection in~\eqref{eq:order} by the bracket formula and the spanning assertion of Proposition 3.8 there. At fixed length and stack degree both spaces are finite-dimensional, and the character of the symmetric algebra agrees with that of the surface algebra by~\cite[Theorem 3.2(a)]{MMSV}. The surjection is therefore an isomorphism. All surface cohomology here is even.

\begin{lem}\label{lem:psymbol}
The coefficient actions of $P_k$ and $P_D$ are derivations satisfying $P_k\mathcal O_p\subseteq\mathcal O_{p+k}$ and $P_D\mathcal O_p\subseteq\mathcal O_p$, respectively. On the associated graded their maps of the indicated orders are
\begin{align*}
 D_{a,n}(\alpha)&\longmapsto aD_{a,n+k}(\alpha)\,,\\
 D_{a,n}(\alpha)&\longmapsto aD_{a,n}(D\alpha)\,.
\end{align*}
\end{lem}
\begin{proof}
On the extension stack the vertex bundle of the middle term is an extension of the corresponding bundles of the two inputs. Additivity of power sums and the projection formula give the derivation rule. At length one the bundles are $E_i\otimes\mathcal L_{\rm sc}$, so the actions are multiplication by $u^k$ and $D$. Replacing one input of an iterated bracket therefore raises its order by at most $k$ for the first action and by at most zero for the second. The symbols are Poisson derivations. To compute them in length $a+1$, apply the derivation rule to
\[
 (n+1)D_{a+1,n}(\alpha)=\{D_{a,n+1}(\alpha),D_{1,0}(1)\}.
\]
For $P_k$ the two coefficients add to $a(n+1+k)+(n+1-ak)=(a+1)(n+1)$. For $P_D$ the two terms carry the same decoration $D\alpha$ with coefficients $a(n+1)$ and $n+1$. This proves both formulas by induction.
\end{proof}

\begin{prop}\label{prop:upper}
A nonzero homogeneous class of $\mathcal B(S)_m$, $m\ge1$, killed by~\eqref{eq:tests} has stack degree $j\le-2$.
\end{prop}
\begin{proof}
Take the leading order symbol in~\eqref{eq:order}. For a partition $\lambda=(\lambda_1,\ldots,\lambda_l)$ of $m$, the summand with these lengths is
\[
 \left(H^*(S,\Q)^{\otimes l}\otimes \Q[u_1,\ldots,u_l]\right)^{\mathfrak S_\lambda},
 \qquad \mathfrak S_\lambda=\{\sigma\in\mathfrak S_l:\lambda_{\sigma(i)}=\lambda_i\ \forall i\}.
\]
Identify $\prod_i D_{\lambda_i,n_i}(\alpha_i)$ with the average of $(\bigotimes_i\alpha_i)\prod_i u_i^{n_i}$ under simultaneous permutation of factors and variables. By Lemma~\ref{lem:psymbol} the order-two map of the first operator in~\eqref{eq:tests} multiplies by
\[
 \sum_{i=1}^l \lambda_i u_i^2-\frac1m\Big(\sum_{i=1}^l \lambda_i u_i\Big)^2\,.
\]
For $l>1$ the coefficient of~$u_1^2$ is positive. Multiplication by this scalar polynomial is therefore injective, even after restriction to the invariant subspace. Only the one-part summand can contribute to the leading symbol, which must have the form~$D_{m,n}(\alpha)$. The order-zero maps now give $D\alpha=0$ for every divisor. A nonzero degree-zero class fails this test and the intersection pairing on $H^2(S)$ is nondegenerate. Thus $\alpha$ is a multiple of $\eta$ and $j=2-2n-4\le-2$.
\end{proof}

\subsection{Purity and removal of the group action}

For a mixed Hodge structure $H$ write $W_\bullet H$ for its increasing weight filtration and put
\[
 \operatorname{Gr}^W_w H=W_w H/W_{w-1}H\,.
\]
Purity of weight $w$ means $\operatorname{Gr}^W_a H=0$ for $a\ne w$. We use the Tate twist $H(q)=H\otimes\Q(q)$, where $\Q(q)$ has dimension one and type $(-q,-q)$.

For a quotient $[M/H]$ use a free open $U$ in a representation of dimension $L$ with complement of sufficiently high codimension. The stack convention in degree $k$ is
\[
 H_k^{\BM}([M/H])=H_{k+2L}^{\BM}((M\times U)/H)(-L)\,.
\]
All uses involve a finite range of degrees at a time. Increasing the codimension of the omitted set stabilizes this range by the vector bundle formula and the localization sequence.

\begin{lem}\label{lem:pure}
For every $\mathbf d$, $H_j^{\BM}([Z_{\mathbf d}/G_{\mathbf d}])$ vanishes for odd $j$ and is a sum of copies of $\Q(j/2)$ for even $j$.
\end{lem}
\begin{proof}
We prove that cycle classes span by checking this property on generators and showing that Hall multiplication preserves algebraicity. The generators of Theorem~\ref{th:gen} may be chosen algebraic on the reduced side. At a vertex these are Chern powers. At $\rr$, Proposition~\ref{prop:restrict} and the proof of~\eqref{eq:high} give Chern polynomials on the fundamental class of the closure of the point locus.

The flag calculation of Section~\ref{sec:product} extends to arbitrary dimension vectors. Replace $U_l,U_m$ there by the full noncut representation spaces of the two inputs, with arbitrary subobject and quotient spaces $N_i,P_i$. The upper noncut blocks still give $C^1$ in~\eqref{eq:extcomplex}, and the lower cut blocks are dual to the upper relations in $C^2$. Before imposing triangularity the cut bundle is pulled back from the middle representation. Imposing triangularity of the noncut arrows restricts its base. On this base the diagonal relations and the upper relations are again the two sections of Lemma~\ref{lem:gysin}. Thus after reduction one takes an exterior product, smooth pullback for the free upper blocks modulo $C^0$, the refined zero-section pullback with sign $(-1)^{\dim C^2}$ for the upper relation block paired with the omitted lower cut block and proper flag pushforward. Only the interpretation of the complex as sheaf extensions required the semistable opens. The exterior product comparison is~\cite[Proposition A.8 and Corollary A.9]{D}.

More explicitly, let $\mathbf a$ be the dimension of the subobject and let $B=\prod_i\operatorname{Gr}(a_i,d_i)$. Before imposing relations, the noncut flag space is a vector bundle over $B$, hence smooth. We compute the supported Thom class there and restrict it to the locus of the diagonal relations, which may be singular. After imposing the upper relations as well, the map forgetting the flag is the projection to $Z_{\mathbf d}$ of the closed incidence scheme
\[
 \{(x,L)\in Z_{\mathbf d}\times B:
       x_\alpha L_{s(\alpha)}\subseteq L_{t(\alpha)}
         \text{ for all }\alpha\in Q_1\setminus\cut\}\,.
\]
It is proper because $B$ is projective.

On finite algebraic approximations these operations preserve cycle classes. In particular the supported Thom class in Lemma~\ref{lem:gysin} gives the cycle class of the refined intersection with a zero section, even for excess zeros, by compatibility of the cycle map with refined Gysin pullback~\cite[Sections 6.2 and 19.2]{Fulton}. Passing to splittings of flags and back uses affine bundle invariance on both cycles modulo rational equivalence and homology. It follows that products of the chosen generators are algebraic and span the reduced homology. In degree $2p$ their span is pure of type $\Q(p)$ in the stated normalization, which proves the lemma.
\end{proof}

The next lemma explains why purity suffices to remove torus equivariance. At each step the Gysin boundary recovers the class on the highest possible weight piece. This choice of weight also ensures that the remaining character classes continue to annihilate the lift.

\begin{lem}\label{lem:weight}
Let a torus $T'$ of rank $s$ act on $Z$, and suppose $H_k^{\BM}([Z/T'])$ is pure of weight $-k$ for every $k$. If a nonzero class in degree $J$ is killed by all first Chern classes of characters, then $H_{J+s}^{\BM}(Z)\ne0$.
\end{lem}
\begin{proof}
Choose a basis $\chi_1,\ldots,\chi_s$ of the character lattice of $T'$. Let $L_i$ be the associated line bundles on $\mathcal Y_0=[Z/T']$. Starting with $\pi_0=\mathrm{id}_{\mathcal Y_0}$, set
\[
  \mathcal Y_{i+1}=(\pi_i^*L_{i+1})^\times,\qquad
  \pi_{i+1}:\mathcal Y_{i+1}\longrightarrow \mathcal Y_i\xrightarrow{\pi_i}\mathcal Y_0
   \quad(0\le i<s),
\]
where the first map is projection and the superscript $\times$ removes the zero section. The final space $\mathcal Y_s$ is $Z$, since a frame for every basis character trivializes the torsor. The Gysin sequence at step~$i$ contains
\begin{equation}\label{eq:weight}
 H_{k-1}^{\BM}(\mathcal Y_i)(1)\longrightarrow H_{k+1}^{\BM}(\mathcal Y_{i+1})
 \xrightarrow{\partial} H_k^{\BM}(\mathcal Y_i)
 \xrightarrow{c_1(\pi_i^*L_{i+1})} H_{k-2}^{\BM}(\mathcal Y_i)(1).
\end{equation}
It is an exact sequence of mixed Hodge structures by localization and the Thom isomorphism. One may use the same approximation $U=(\C^L\setminus0)^s$ throughout. The last space is then $Z\times U$, with shift $2Ls$ and twist $-Ls$. The complement in $Z\times\C^{Ls}$ has codimension $L$, so the last groups are the required groups of $Z$ for large $L$.

We claim by induction that~$H_k^{\BM}(\mathcal Y_i)$ has weights at most~$-k+i$. The case~$i=0$ is the purity hypothesis. For the inductive step, the left term of~\eqref{eq:weight} has weights at most $-k+i-1$ and the third at most $-k+i$. This proves the next bound. By strictness~\cite[Theorem 2.3.5]{Del}, on $\operatorname{Gr}^W_{-k+i}$ the boundary identifies the second term with the kernel of the last arrow.

Put $w=-k+i$. Suppose $\alpha\in\operatorname{Gr}^W_w H_k^{\BM}(\mathcal Y_i)$ is killed by all remaining characters. There is a unique lift $\widetilde\alpha\in\operatorname{Gr}^W_w H_{k+1}^{\BM}(\mathcal Y_{i+1})$ under $\partial$. For $r>i+1$, naturality of cap product gives
\[
 \partial\big(c_1(\pi_{i+1}^*L_r)\cap\widetilde\alpha\big)
    =c_1(\pi_i^*L_r)\cap\alpha=0\,.
\]
Here the boundary acts from $H_{k-1}^{\BM}(\mathcal Y_{i+1})(1)$ to $H_{k-2}^{\BM}(\mathcal Y_i)(1)$ on $\operatorname{Gr}^W_w$. It is injective there by~\eqref{eq:weight} in degree $k-2$, since the twist lowers the weight bound to $-(k-2)+i-2=w$. Thus every unused character also kills $\widetilde\alpha$. Starting at $k=J$ and iterating with $k=J+i$ gives a nonzero class in $\operatorname{Gr}^W_{-J}H_{J+s}^{\BM}(Z)$.
\end{proof}

\subsection{The lower bound from the equations}

The class supplied by Lemma~\ref{lem:least} is annihilated by the positive-degree centered symmetric polynomials. To apply Lemma~\ref{lem:weight} we need annihilation by every torus character. After changing groups, multiplication by the top class of the flag variety gives precisely this stronger annihilation.

\begin{prop}\label{prop:lower}
The class $v=v^0\otimes1$ fixed in Section~\ref{sec:polygon} in dimension $m\rr$ has stack degree $j\ge-1$.
\end{prop}
\begin{proof}
Put $Z=Z_{\mathbf d}$ and $h=|\mathbf d|$. With $T_{\rm diag}$ and $G^0$ as in Section~\ref{sec:small}, let $T'=T_{\rm diag}\cap G^0$ and $s=\rank T'=h-1$. The factor $1$ in $v=v^0\otimes1$ represents the fundamental class of $BT_{\rm sc}$ of stack degree $-2$. Thus $v^0$ has stack degree $j+2$ on $[Z/G^0]$. Pull back to $[Z/T']$, a smooth change of group of relative dimension $g-1-s$. Multiply by
\[
 \prod_i\prod_{1\le p<q\le d_i}(x_{iq}-x_{ip})\,.
\]
To see that the result is nonzero, recall that $v^0$ spans a copy of $R^0_{\mathbf d}/\mathfrak m_{\mathbf d}$. Free extension to $H^*(BT')$ embeds a shifted copy of the coinvariant ring
\[
 H^*(BT')\otimes_{R^0_{\mathbf d}}(R^0_{\mathbf d}/\mathfrak m_{\mathbf d})
 \simeq H^*(G^0/T',\Q)
\]
in homology. The projection from $G^0/T'$ to the product of complete flag varieties is an affine bundle. On that product the Vandermonde has polynomial degree $(g-h)/2$ and integral $\prod_i d_i!$ up to sign, so it represents a nonzero top class. Every character class has positive degree or is zero, so it kills this top class. Our resulting class has stack degree
\[
 J=j+2+2(g-1-s)-(g-h)=j+g+1-s\,.
\]
Purity in Lemma~\ref{lem:pure} passes to the scalar-independent direct summand by the rational isogeny and to $T'$ by the flag bundle formula with its Tate shifts. Lemma~\ref{lem:weight} now gives
\begin{equation}\label{eq:nonvan}
 H^{\BM}_{j+g+1}(Z)\ne0\,.
\end{equation}

Write $N=\dim X_{\mathbf d}$ and $c=\dim F_{\mathbf d}=m^2c_\rr$. Since the Euler pairing of a finite-length sheaf with itself is zero, the resolution~\eqref{eq:resolution} gives $g-N+c=0$. The locus $Z$ is defined by $c$ equations in $\C^N$. If $Z\ne X_{\mathbf d}$ then $c>0$, and the fiber $f_{\mathbf d}^{-1}(1)$ projects onto $X_{\mathbf d}\setminus Z$ as an affine bundle of rank $c-1$, by solving for a variable with nonzero coefficient. This fiber is smooth affine of dimension $N+c-1$. Hence the complement has no cohomology above $N+c-1$ by the Andreotti--Frankel theorem~\cite[Theorem 7.2]{Milnor}. By relative duality
\[
 H_k^{\BM}(Z)\simeq H^{2N-k}(\C^N,\C^N\setminus Z;\Q)=0
 \qquad(k<N-c=g)
\]
on underlying vector spaces. The same vanishing is immediate for $Z=X_{\mathbf d}$. Combining with~\eqref{eq:nonvan} gives $j\ge-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:full}]
Suppose the comparison has a nonzero kernel. By Proposition~\ref{prop:detect}, the class $v=v^0\otimes1$ fixed in Section~\ref{sec:polygon} restricts to a nonzero surface class killed by~\eqref{eq:tests}. Restriction preserves the stack degree~$j$. Proposition~\ref{prop:upper} gives~$j\le-2$ for the restriction, whereas Proposition~\ref{prop:lower} gives~$j\ge-1$ for the original class. This contradiction proves injectivity.

Multiplicativity and independence of the cut follow from Proposition~\ref{prop:algebra} and Lemma~\ref{lem:zeroimage}. The grading and coefficient assertions follow from~\eqref{eq:ambient}. The class used in Proposition~\ref{prop:restrict} maps to $q_T$. Its coefficient multiples lift generators of $\PPi_\rr$ by Corollary~\ref{cor:highann}. Theorem~\ref{th:gen} therefore gives~\eqref{eq:realization}.
\end{proof}
\section{The shuffle ideal and the cut equations}\label{sec:weights}

We now turn from the kernel of the comparison to its image. Two questions about the image ideal are closely related. What does a free resolution of the ideal tell us about the ordinary Borel--Moore homology of the cut equations? How many Taylor coefficients determine membership in the ideal?

When the comparison is injective, the graded Betti numbers of the ideal determine the weights on homology. For the surfaces of Theorem~\ref{th:rank} this detects odd homology from directed cycles. The highest relevant syzygies also determine the optimal order of the Taylor test. This last assertion uses the local factorization of the ideal and holds even when the comparison has a kernel.

We work throughout this section with a finite loopless quiver and a polynomial potential admitting a cut, imposing further hypotheses where indicated. Choose any cut, fix~$\mathbf d$ and abbreviate
\begin{equation*}
 X=X_{\mathbf d},\quad Z=Z_{\mathbf d},\quad N=\dim X,\quad
 R=R_{\mathbf d},\quad \mathcal J_{\mathbf d}=\lambda_{\mathbf d}(\HH_{\mathbf d})\subseteq R\,.
\end{equation*}
The labeled root ring~$P=\Q[x_{iu}:i\in Q_0,\,1\le u\le d_i]$ is free over~$R$. The ideal is independent of the cut by Lemma~\ref{lem:zeroimage}, whereas~$N$ can change. In graded $\operatorname{Tor}$ we use polynomial degree, so the $j$th elementary symmetric function has degree $j$. We take $\Q=R/R_{>0}$ in degree zero. For a graded free resolution $F_\bullet\to\mathcal J_{\mathbf d}$ the homological index $a$ and the internal degree $b$ are specified by
\[
 \operatorname{Tor}^{R}_a(\mathcal J_{\mathbf d},\Q)_b
    = H_a(F_\bullet\otimes_R\Q)_b\,.
\]
For a nonzero finitely generated graded module $M$ over a positively graded polynomial ring $R$ over $\Q$, a graded free resolution is minimal if its differentials satisfy $\partial_a F_a\subseteq R_{>0} F_{a-1}$ for $a\ge1$. Tensoring with the residue field then kills the differentials, so the projective dimension is
\[
 \operatorname{pd}_R M
 =\max\{a:F_a\ne0\}
 =\max\{a:\operatorname{Tor}^R_a(M,\Q)\ne0\}
\]
for such a minimal resolution.

\subsection{From equivariant classes to ordinary homology}

\begin{prop}\label{prop:weights}
Assume~$\lambda_{\mathbf d}$ is injective. For~$q\in\mathbb Z$ and~$a\ge0$ there are isomorphisms of pure Hodge structures
\begin{equation}\label{eq:weights}
 \operatorname{Gr}^{W}_{-2q} H^{\BM}_{2q+a}(Z,\Q)
 \simeq \operatorname{Tor}^{R}_a(\mathcal J_{\mathbf d},\Q)_{N-q}
              \otimes\Q(q).
\end{equation}
All weight pieces outside this range vanish. The vector space preceding the Tate twist has type $(0,0)$.
\end{prop}

Franz and Weber used purity to recover ordinary cohomology from equivariant cohomology~\cite[Theorem 1.6 and the discussion on p.~676]{FW}. We give the Borel--Moore calculation to fix both shifts in~\eqref{eq:weights}. Theorem~\ref{th:full} supplies the required injectivity for the surface models.

\begin{proof}
Let~$T_{\rm diag}$ be the diagonal torus of~$G_{\mathbf d}$, of rank~$s=|\mathbf d|$, and put~$P=H^*(BT_{\rm diag})=\Q[x_{iu}]$. The flag bundle formula extends coefficients freely from~$R$ to~$P$. Thus the assumed injection gives an injective closed pushforward from~$[Z/T_{\rm diag}]$ to~$[X/T_{\rm diag}]$, with image~$\mathcal J_{\mathbf d}P$. This is a map of mixed Hodge structures. The ambient stack has dimension~$N-s$, so the source vanishes in odd degrees and
\[
 H^{\BM}_{2(N-s-p)}([Z/T_{\rm diag}])\simeq
 (\mathcal J_{\mathbf d}P)_p\otimes\Q(N-s-p).
\]
By cut independence this proves purity for every cut of the same potential.

List the roots in lexicographic order of $(i,u)$ as $x_1,\ldots,x_s$ and let $L_j$ denote the coordinate line bundle on $[Z/T_{\rm diag}]$ with $c_1(L_j)=x_j$. Put $D_\varnothing=\bigoplus_{j=1}^sL_j$ and $D_I=\bigoplus_{j\notin I}L_j\subseteq D_\varnothing$ for $I\subseteq\{1,\ldots,s\}$. The complement of the coordinate hyperplanes is $Z$. On the finite approximation using $U=(\C^L\setminus0)^s$ it is $Z\times U$. Resolve the extension by zero of its constant sheaf by the alternating complex of the constant sheaves on $D_I$, pushed forward to $D_\varnothing$, placing $D_I$ in degree $|I|$. At a boundary point the stalk complex is the exact augmented cochain complex of the simplex on the set of vanishing coordinates. Taking compactly supported cohomology yields a spectral sequence of mixed Hodge structures. Indeed one forms the complex in the constructible heart of mixed Hodge modules and realizes its filtration as in~\cite[Section 3.2]{Petersen}. The stalk calculation applies under the faithful exact rational realization.

Dualizing this spectral sequence gives
\begin{equation}\label{eq:koszultorus}
 E^1_{a,b}=\bigoplus_{|I|=a}
 H^{\BM}_{b-2(s-a)}([Z/T_{\rm diag}])(s-a)
 \quad\Longrightarrow\quad H^{\BM}_{a+b}(Z).
\end{equation}
Here a summand before the Thom isomorphism is $H^{\BM}_{b+2Ls}(D_I)(-Ls)$ on the approximation. The bounded set of columns lets us choose $L$ large enough for all groups and maps in any fixed total degree and its neighbors, as in Lemma~\ref{lem:weight}. Deleting one index from $I$ gives a zero-section pushforward. For $I=\{i_1<\cdots<i_a\}$ the component of $d_1$ from $I$ to $I\setminus\{i_k\}$ is $(-1)^{k-1}x_{i_k}\cap(-)$ after the Thom isomorphisms.

Row $b$ is pure of weight $-b$. Since $d_r:E^r_{a,b}\to E^r_{a-r,b+r-1}$ preserves weights, it vanishes for $r\ge2$. In total degree $n$ the increasing column filtration has successive weights $a-n$, so $E^2_{a,n-a}=\operatorname{Gr}^W_{a-n}H_n^{\BM}(Z)$. For $b=2q$ the coefficient in column $a$ has polynomial degree $N-q-a$ and twist $q$. This is precisely the degree $N-q$ part of the Koszul complex of the variables of $P$ with coefficients in $\mathcal J_{\mathbf d}P$, up to the common twist. Extending a graded free resolution from $R$ to $P$ and then taking the residue field gives the same $\operatorname{Tor}$ groups as over $R$. This proves~\eqref{eq:weights}.
\end{proof}

\subsection{A test for odd homology}

The unit ideal has a direct geometric characterization. For every cut we have
\begin{equation}\label{eq:cuttrace}
 \mathcal J_{\mathbf d}=R\quad\Longleftrightarrow\quad Z=X
 \quad\Longleftrightarrow\quad f_{\mathbf d}\equiv0\,.
\end{equation}
Indeed if~$Z=X$ the comparison is the identity after reduction. If~$Z$ is proper then~$\dim Z<N$, so its equivariant Borel--Moore homology vanishes in degree~$2N$ by the dimension bound on finite approximations. The pushforward cannot hit~$1$. The last equivalence uses the nondegenerate trace pairing between the cut coordinates and the defining equations of~$Z$.

\begin{cor}\label{cor:odd}
Under the hypotheses of Theorem~\ref{th:rank}, the following are equivalent.
\begin{enumerate}
\item The induced quiver $Q[\operatorname{supp}(\mathbf d)]$ on $\{i:d_i>0\}$ is acyclic.
\item $Z=X$.
\item $\mathcal J_{\mathbf d}$ is principal.
\item $H^{\BM}_*(Z)$ is concentrated in even degrees.
\end{enumerate}
In this case $\mathcal J_{\mathbf d}=R$ and the only Borel--Moore homology class up to scale is the fundamental class in degree $2N$.
\end{cor}
\begin{proof}
The trace vanishes on an acyclic support. Conversely suppose that the support contains a directed simple cycle with vertex set $U$. If $U\subsetneq Q_0$, put $\mathbf u=\sum_{i\in U}e_i$. An identically zero trace in dimension $\mathbf u$ would make every such representation Jacobi, by differentiation. Taking nonzero maps around the cycle would then give a simple module off the rank ray, contradicting Theorem~\ref{th:gen}. If $U=Q_0$, some arrow belongs to the original cut since $Q'$ is acyclic. Its nonzero relation has distinct scalar monomials, because paths in an acyclic quiver are determined by their sets of arrows. The trace at the all-ones vector is therefore nonzero as a polynomial. In either case extension by zero on complementary summands preserves the trace. Now apply~\eqref{eq:cuttrace}.

To test principality, we exhibit two coprime elements of the ideal. Multiply the classes $1\in R_{d_i e_i}$ in any block order on the support and in its reverse. These are vertex products by~\eqref{eq:alternant}. The two forward products have no common linear factor even in the full root ring, since Proposition~\ref{prop:directions} excludes opposite arrows. Thus the only possible principal ideal is $R$.

Finally a nonzero homogeneous ideal in $R$ has rank one. Its first $\operatorname{Tor}$ with the residue field vanishes exactly when a minimal graded free resolution has no relations among its generators, equivalently when it is principal. By Theorem~\ref{th:full} we may apply~\eqref{eq:weights}, so a nonzero first~$\operatorname{Tor}$ contributes to odd homology. A principal ideal has no positive $\operatorname{Tor}$.
\end{proof}

\subsection{Factorization at a configuration of roots}

We again allow an arbitrary cut as at the beginning of this section. Lemma~\ref{lem:cutblocks} describes the image near any configuration, including collisions within a single color. For a labeled configuration~$\xi=(\xi_{iu})\in\C^{|\mathbf d|}$ put~$P_\C=P\otimes_\Q\C$ and
\[
 \mathfrak m_\xi=(x_{iu}-\xi_{iu})_{i,u}\subset P_\C,\quad
 I_i(\lambda)=\{u:\xi_{iu}=\lambda\},\quad
 \mathbf d(\lambda)_i=|I_i(\lambda)|.
\]
A subscript $\xi$ denotes localization at $\mathfrak m_\xi$. For color $i$ the block at $\lambda$ uses the variables $x_{iu}$ with $u\in I_i(\lambda)$.

\begin{prop}\label{prop:localideal}
At the maximal ideal of $\xi$ one has
\begin{equation}\label{eq:localideal}
 (\mathcal J_{\mathbf d}P_{\C})_\xi
 =\left(\prod_{\lambda}\mathcal J_{\mathbf d(\lambda)}P_{\C}\right)_\xi ,
\end{equation}
where the product ranges over the distinct root values. The configuration is a common zero of~$\mathcal J_{\mathbf d}$ exactly when~$f_{\mathbf d(\lambda)}$ is not identically zero for at least one such value~$\lambda$. Under the hypotheses of Theorem~\ref{th:rank} this means that the multisets have a common root along some directed cycle.
\end{prop}
\begin{proof}
For~$\mathbf d=0$ both sides are the unit ideal. Otherwise apply Lemma~\ref{lem:cutblocks} at~$\mathfrak p=\mathfrak m_\xi\cap P$ and extend to~$(P_\C)_\xi$. The parts group roots by equal value. The tensor product of the block comparisons has image the product of the block ideals, since the variables are disjoint. The ambient pushforward from the retained subspace multiplies by the Euler class of the discarded coordinates, a unit here. Flat base change and localization therefore give~\eqref{eq:localideal}.

Each block ideal is invariant under simultaneous translation of its roots by Lemma~\ref{lem:cutblocks}. A proper homogeneous block ideal vanishes at the origin and hence at every constant configuration. Thus the product is proper locally precisely when some block ideal is proper. Apply~\eqref{eq:cuttrace} and, in the surface case, Corollary~\ref{cor:odd}.
\end{proof}

By separating two groups of roots, we obtain lower bounds for the Betti numbers of the ideal and, under injectivity, for the total Borel--Moore Betti number. Define
\[
 \beta_{\mathbf d}(z)=\sum_{a\ge0}
 \dim_{\Q}\operatorname{Tor}^{R_{\mathbf d}}_a(\mathcal J_{\mathbf d},\Q)\,z^a
\]
with all internal degrees included. When~$\lambda_{\mathbf d}$ is injective,~\eqref{eq:weights} gives~$\beta_{\mathbf d}(1)=\sum_k\dim_\Q H^{\BM}_k(Z_{\mathbf d})$.

\begin{cor}\label{cor:bettiineq}
For all $\mathbf d,\mathbf e$ one has the coefficientwise inequality
$\beta_{\mathbf d+\mathbf e}(z)\ge\beta_{\mathbf d}(z)\beta_{\mathbf e}(z)$.
\end{cor}
\begin{proof}
The assertion is equality if either vector is zero since $\beta_{\mathbf0}=1$. Otherwise use two distinct root values in~\eqref{eq:localideal}. Extend minimal graded resolutions of the two block ideals to their labeled root rings and translate to the two constant configurations. Translation preserves the ideals. Each translated differential vanishes in the corresponding residue field. Tensoring the resolutions over $\C$ therefore gives a minimal resolution of the product after localization, since the variables are disjoint. A global minimal resolution for $\mathbf d+\mathbf e$ also resolves that product after free extension and localization. Its ranks bound those of the local minimal resolution, as seen by tensoring with the residue field and taking homology.
\end{proof}
\subsection{Finite jets and the optimal order}\label{sec:jets}

\paragraph{Testing membership along diagonals.}

The degree of a polynomial to be tested can be arbitrarily large. When the comparison is injective, the quiver and the dimension vector alone bound the number of transverse Taylor coefficients to check. Write~$\Omega_{\mathbf d}=\{x_{iu}:i\in Q_0,\ 1\le u\le d_i\}$. For a nonempty block~$L\subseteq\Omega_{\mathbf d}$ put
\begin{equation*}
 b_i=\#\{u:x_{iu}\in L\},\qquad
 \tau_L=\frac{1}{|L|}\sum_{x\in L}x,\qquad
 y_x=x-\tau_L\quad(x\in L)\,.
\end{equation*}
Use the roots in~$L$ for the variables of~$R_{\mathbf b}$, where~$\mathbf b=\mathbf b(L)=(b_i)_i$. Define
\begin{equation*}
 R^0_{\mathbf b}=\Q[y_x:x\in L]^{\prod_i\mathfrak S_{b_i}},\quad
 \mathcal J^0_{\mathbf b}=\mathcal J_{\mathbf b}\cap R^0_{\mathbf b},\quad
 E_L=\Q[x:x\in\Omega_{\mathbf d}\setminus L][\tau_L]\,.
\end{equation*}
The centered roots satisfy~$\sum_{x\in L}y_x=0$. With the outside roots fixed, expand~$f\in R_{\mathbf d}$ in an indeterminate~$u$ by
\begin{equation*}
 f\big|_{x\mapsto\tau_L+u y_x,\ x\in L}
 =\sum_{k\ge0}u^k f_{L,k},\qquad
 f_{L,k}\in(R^0_{\mathbf b})_k\otimes E_L\,.
\end{equation*}
Subscripts~$k$ denote polynomial degrees. In graded~$\operatorname{Tor}$ the internal degree uses the same convention, with residue field~$\Q=R_{\mathbf d}/(R_{\mathbf d})_{>0}$.

For an integer $r$ let the test through order $r$ on $L$ define the subspace
\[
 T_L(r)=\{f\in R_{\mathbf d}: f_{L,k}\in(\mathcal J^0_{\mathbf b})_k\otimes E_L
                       \text{ for }0\le k\le r\}.
\]
Thus $T_L(r)=R_{\mathbf d}$ for $r<0$. For $\mathbf d\ne0$ and prescribed integer bounds $B=(B_{\mathbf b})$ on the nonempty proper blocks, put
\[
 \begin{aligned}
 U_{\mathbf d}(B)&=\bigcap_{\varnothing\ne L\subsetneq\Omega_{\mathbf d}}
 T_L(B_{\mathbf b(L)}),\\
 \kappa_{\mathbf d}(B)&=\min\{r\in\mathbb Z_{\ge-1}:
 U_{\mathbf d}(B)\cap T_{\Omega_{\mathbf d}}(r)=\mathcal J_{\mathbf d}\}.
 \end{aligned}
\]
An empty intersection means $R_{\mathbf d}$. We use $\kappa_{\mathbf d}(B)$ only when the minimum exists. It measures the least full-block order on the domain $U_{\mathbf d}(B)$.

For any finite loopless quiver with a cut, set
\[
 M_{\mathbf b}=\left\lfloor\frac{\dim Y_{\mathbf b}-\dim G_{\mathbf b}}2\right\rfloor.
\]
The tests with bounds $M=(M_{\mathbf b})$ on all blocks read
\begin{equation}\label{eq:jettest}
 f_{L,k}\in(\mathcal J^0_{\mathbf b})_k\otimes E_L
 \qquad(\varnothing\ne L\subseteq\Omega_{\mathbf d},\quad 0\le k\le M_{\mathbf b})\,.
\end{equation}
Write $h=|\mathbf d|$ and $g=\dim G_{\mathbf d}$. Set $s_{\mathbf d}=-1$ if $h\le1$ or $\mathcal J_{\mathbf d}=R_{\mathbf d}$. Otherwise, including $h=2$, put
\begin{equation}\label{eq:jetopt}
 s_{\mathbf d}=\max\{t\in\mathbb Z_{\ge0}:\operatorname{Tor}^{R_{\mathbf d}}_{h-2}(\mathcal J_{\mathbf d},\Q)_{t+(g+h)/2-1}\ne0\}\,.
\end{equation}
An empty maximum has value $-1$. Apply the same definition to each block, using its own size and group dimension.

\begin{main}[Finite jets of the shuffle image]\label{th:jets}
Under the hypotheses of Theorem~\ref{th:rank}, a polynomial $f\in R_{\mathbf d}$ belongs to $\mathcal J_{\mathbf d}$ if and only if it satisfies~\eqref{eq:jettest}. One block per dimension vector suffices. For $h\ge3$ the optimal full-block order after the proper-block tests in~\eqref{eq:jettest} is $\kappa_{\mathbf d}(M)=s_{\mathbf d}$.
\end{main}

The proof below also computes the test spaces by finitely many shuffles from~$q_T$ and the vertex classes. Section~\ref{sec:families} applies the criterion to the plane and square.
\paragraph{Arbitrary cuts.}
The ideal determines the optimal order even when the comparison has a kernel. Injectivity supplies a bound in terms of dimensions. Let~$Q$ be any finite loopless quiver and~$W$ a polynomial potential admitting a cut. Use the image~$\mathcal J_{\mathbf d}$ of~\eqref{eq:ambient} even when~$\lambda_{\mathbf d}$ has a kernel. Write $s=(s_{\mathbf b})$ for the bounds just defined.

\begin{main}[Jets for a quiver with a cut]\label{th:cutjets}
For~$Q,W$ as above, the comparison~\eqref{eq:ambient} is a homomorphism to~$\Sh(Q)$ independent of the cut. For every~$\mathbf d$ and~$f\in R_{\mathbf d}$, membership in~$\mathcal J_{\mathbf d}$ is equivalent to~\eqref{eq:jettest} with~$s_{\mathbf b}$ in place of~$M_{\mathbf b}$. One block of each dimension vector suffices. For~$\mathbf d\ne0$, the optimal full-block order on $U_{\mathbf d}(s)$ is $\kappa_{\mathbf d}(s)=s_{\mathbf d}$.

If~$\lambda_{\mathbf d}$ is injective, then~$\lambda_{\mathbf b}$ is injective for every~$\mathbf b\le\mathbf d$, and the criterion remains valid with the bounds~$M_{\mathbf b}$ of Theorem~\ref{th:jets}. More precisely,
\[
 s_{\mathbf b}\le\max\{-1,M_{\mathbf b}\}
 \qquad (0\ne\mathbf b\le\mathbf d)\,.
\]
\end{main}

Section~\ref{sec:push} proves the assertions about the comparison. We prove the criterion below using the local factorization in Proposition~\ref{prop:localideal}. A configuration is a common zero of the ideal exactly when the trace of the potential is nonzero as a polynomial on at least one block of equal roots. For arbitrary cuts, the criterion presupposes the test spaces~$(\mathcal J^0_{\mathbf b})_k$.

Use the block expansion of Theorem~\ref{th:jets} for any cut as in Theorem~\ref{th:cutjets}. Write~$\Omega=\Omega_{\mathbf d}$, $h=|\mathbf d|$, $g=\dim G_{\mathbf d}$ and~$J=\mathcal J_{\mathbf d}$. For~$h\le1$ there are no arrow coordinates and~$J=R$. Assume~$h\ge2$.

\paragraph{The conditions on proper blocks.}
We follow the induction on subblocks in Negu\c{t}'s Laurent shuffle calculation~\cite[Proposition 3.13, Claim 3.14 and (3.38)--(3.43)]{NegLoop}. The tests on proper blocks determine membership away from the small diagonal. The remaining obstruction is a quotient supported on that diagonal, and its highest centered degree gives the optimal order. We use injectivity only to bound this degree in terms of the dimensions of the arrow space and the group.

For~$\varnothing\ne L\subseteq\Omega$ let~$I_L=\mathcal J_{\mathbf b}P$ in the variables of~$L$, extended to all labeled roots. For~$f\in R$,
\begin{equation}\label{eq:alljets}
 f\in I_L
 \quad\Longleftrightarrow\quad
 f_{L,k}\in(\mathcal J^0_{\mathbf b})_k\otimes E_L
 \quad\text{for every }k\ge0\,.
\end{equation}
Indeed, write~$f$ as a combination of generators from~$\mathcal J_{\mathbf b}$ and average its coefficients over permutations of roots of the same color in~$L$. This gives coefficients in~$R_{\mathbf b}$ with the outside roots adjoined. The scalar splitting of Lemma~\ref{lem:cutblocks} gives~$\mathcal J_{\mathbf b}=\mathcal J^0_{\mathbf b}[\tau_L]$. Taking homogeneous parts in the centered roots proves~\eqref{eq:alljets}.

We now compare the ideal cut out by all proper blocks with the saturation of the full ideal along the small diagonal. Put~$\mathfrak m=(R^0_{\mathbf d})_{>0}$ and define
\begin{equation*}
 K=R\cap\bigcap_{\varnothing\ne L\subsetneq\Omega} I_L,\qquad
 (J:\mathfrak m^\infty)=\{f\in R:\mathfrak m^a f\subseteq J\text{ for some }a\ge0\}\,.
\end{equation*}
\begin{lem}\label{lem:jetsaturation}
We have~$K=(J:\mathfrak m^\infty)$.
\end{lem}
\begin{proof}
Fix a nonempty proper block~$L$. If~$I_L=P$ it imposes no condition. Otherwise invert the product of cross differences
\begin{equation*}
 d_L=\prod_{x\in L,\ y\notin L}(y-x)\,,
\end{equation*}
where~$y$ runs over the remaining roots. At any complex point with~$d_L\ne0$, each equal-value block lies in~$L$ or in its complement. Applying~\eqref{eq:localideal} both to~$\Omega$ and to~$L$ gives~$JP\subseteq I_L$ locally there. Thus the inclusion holds over~$P[d_L^{-1}]$, by testing at all complex closed points and descending to~$\Q$. Each factor~$y-x$ is monic in an outside variable on the polynomial extension~$P/I_L$. Hence~$d_L$ is a nonzero divisor there, and~$JP\subseteq I_L$ before localization. This proves~$J\subseteq K$.

In fact~$(J:\mathfrak m^\infty)\subseteq K$. The polynomial
\begin{equation*}
 h\sum_{x\in\Omega}x^2-\left(\sum_{x\in\Omega}x\right)^2
 =h\sum_{x\in\Omega}(x-\tau_\Omega)^2
\end{equation*}
belongs to~$\mathfrak m$ and has leading coefficient~$h-1$ as a quadratic in any outside variable. Its powers can therefore be cancelled modulo each~$I_L$.

Conversely, at any configuration off the full diagonal the equal-value blocks are proper. An element of~$K$ lies in the intersection of their extended ideals. This intersection is their product since they use disjoint variables. Indeed, in each block ring choose a vector space complement to its ideal and distribute the tensor product over these direct sums. By~\eqref{eq:localideal} the product gives~$JP_\C$ locally. Thus~$(K/J)\otimes_R P_\C$ is supported on the full diagonal, where~$\mathfrak m$ vanishes. Finite generation gives annihilation by a power of~$\mathfrak m$, and faithful flatness gives the same annihilation over~$R$.
\end{proof}

\paragraph{The last possible degree.}
Put~$R^0=R^0_{\mathbf d}$, $J^0=\mathcal J^0_{\mathbf d}$, $\bar R=R^0/J^0$ and
\begin{equation*}
 \mathcal D=\{v\in\bar R:\mathfrak m^a v=0\text{ for some }a\ge0\},
 \qquad \operatorname{soc}(\bar R)=\{v\in\bar R:\mathfrak m v=0\}\,.
\end{equation*}
Lemma~\ref{lem:jetsaturation} and the scalar splitting give~$K/J=\mathcal D[\tau_\Omega]$ by taking coefficients in~$\tau_\Omega$. The ascending sequence of annihilators of~$\mathfrak m^a$ in~$\bar R$ stabilizes. Thus~$\mathcal D$ is finitely generated over some finite-dimensional quotient~$R^0/\mathfrak m^a$. Its highest nonzero degree, when it exists, is the highest degree of~$\operatorname{soc}(\bar R)$, since positive degrees kill the top of~$\mathcal D$ and~$\operatorname{soc}(\bar R)\subseteq\mathcal D$.

The ring~$R^0$ is polynomial on~$h-1$ generators. Indeed~$R^0\simeq R/(\tau_\Omega)$ and the mean replaces one degree-one elementary symmetric function among the generators of~$R$. Their remaining degrees sum to
\begin{equation*}
 w=\sum_i\sum_{j=1}^{d_i}j-1=(g+h)/2-1\,.
\end{equation*}
For~$J=R$ we have~$\mathcal D=0$. Suppose~$J$ is proper. The last term of the Koszul complex on these generators has one basis vector of internal degree~$w$. Its cycles with coefficients in~$\bar R$ give, for~$t\ge0$,
\begin{equation}\label{eq:jetsocle}
 \operatorname{soc}(\bar R)_t
 \simeq\operatorname{Tor}^{R^0}_{h-1}(\bar R,\Q)_{t+w}
 \simeq\operatorname{Tor}^{R}_{h-2}(J,\Q)_{t+w}\,.
\end{equation}
For the second isomorphism use the long exact sequence of~$0\to J^0\to R^0\to\bar R\to0$. When~$h\ge3$ both adjacent groups for~$R^0$ vanish in positive homological degrees. When~$h=2$ the map~$J^0\otimes_{R^0}\Q\to\Q$ is zero because~$J^0\subseteq\mathfrak m$. In either case extend a graded free resolution of~$J^0$ by~$\tau_\Omega$ to obtain the displayed group over~$R$. Thus~$s_{\mathbf d}$ is the top degree of~$\mathcal D$, with the convention~$-1$ for~$\mathcal D=0$.

\paragraph{The bound under injectivity.}
Suppose~$\lambda_{\mathbf d}$ is injective. We can then bound the socle degree using the same affine vanishing that entered the proof of injectivity. For any nonzero group in~\eqref{eq:jetsocle}, substitute~$a=h-2$ and~$q=N-t-w$ in~\eqref{eq:weights}. Since~$2q+a=2N-2t-g$, this gives
\begin{equation*}
 H^{\BM}_{2N-2t-g}(Z,\Q)\ne0\,.
\end{equation*}
Put~$c=\dim F_{\mathbf d}$. The vanishing~$H_k^{\BM}(Z)=0$ for~$k<N-c$ in the proof of Proposition~\ref{prop:lower} uses only the cut. Indeed for~$Z\ne X$, the smooth affine fiber~$f_{\mathbf d}^{-1}(1)$ is an affine bundle of rank~$c-1$ over~$X\setminus Z$. Thus the complement has no cohomology above~$N+c-1$ by~\cite[Theorem~7.2]{Milnor}. Relative duality gives the vanishing, which also holds for~$Z=X$. Consequently~$2t\le N+c-g=\dim Y_{\mathbf d}-g$. Whenever a test is needed, its order is at most~$M_{\mathbf d}$.

\begin{proof}[Proof of Theorems~\ref{th:cutjets} and~\ref{th:jets}]
Lemma~\ref{lem:zeroimage} and Proposition~\ref{prop:algebra} give cut independence and multiplicativity. Necessity of all tests follows from~$J\subseteq K$ and~\eqref{eq:alljets}. For sufficiency use the cutoffs~$s_{\mathbf b}$ and induct on~$h$, starting with~$h\le1$. For a nonempty proper block~$L$, expand~$f$ in monomials of the outside roots. Each coefficient belongs to~$R_{\mathbf b}$ and passes the tests for all nonempty blocks contained in~$L$, since the substitutions leave those outside variables fixed. Induction puts each coefficient in~$\mathcal J_{\mathbf b}$. Hence~$f\in K$.

The full-block test through order~$s_{\mathbf d}$ now kills every centered degree of the class of~$f$ in~$\mathcal D[\tau_\Omega]$. Thus~$f\in J$. If~$\mathcal D\ne0$, a homogeneous representative in~$R^0$ of a nonzero class of its highest degree passes all proper tests and all lower full-block tests, yet lies outside~$J$. This proves $\kappa_{\mathbf d}(s)=s_{\mathbf d}$. Any two blocks with the same dimension vector differ by a color-preserving permutation, which fixes~$f$.

If~$\lambda_{\mathbf d}$ is injective, Lemma~\ref{lem:cutblocks} gives injectivity at each block. Applying the preceding bound in each dimension $\mathbf b$ gives $s_{\mathbf b}\le M_{\mathbf b}$ whenever $s_{\mathbf b}\ge0$. For a block requiring no test, $s_{\mathbf b}=-1$ need not be bounded by $M_{\mathbf b}$. For instance, at $\mathbf b=2e_i$ the ideal is the unit ideal but $M_{\mathbf b}=-2$. In all cases the prescribed range $0\le k\le M_{\mathbf b}$ suffices. For $\mathbf d\ne0$ we have $U_{\mathbf d}(M)\subseteq U_{\mathbf d}(s)$, so the order $s_{\mathbf d}$ suffices on $U_{\mathbf d}(M)$. If $s_{\mathbf d}\ge0$, the same highest-degree representative passes every proper test. Thus $\kappa_{\mathbf d}(M)=s_{\mathbf d}$. This proves the assertions for arbitrary cuts. For the surface case of Theorem~\ref{th:rank}, injectivity follows from Theorem~\ref{th:full}. Blocks of size at most two have acyclic support by Proposition~\ref{prop:directions}, so their ideals are unit ideals. For~$h\ge3$ a unit ideal gives an empty maximum in~\eqref{eq:jetopt} since~$h-2>0$.
\end{proof}

\paragraph{Two tests outside the surface setting.}
For~$r\ge1$ take arrows~$a_j:1\to2$ and~$b_j:2\to1$ for~$1\le j\le r$, and cut all the~$b_j$. For~$W=\sum_{j=1}^r b_j a_j$ the equations in dimension~$(1,1)$ are~$a_j=0$. Thus~$\mathcal J_{(1,1)}=((x_{21}-x_{11})^r)$ and the centered quotient has top socle degree~$r-1$. This attains the bound~$M_{(1,1)}$. With~$W=0$ the same cut gives the unit ideal. Hence a directed cycle alone cannot detect the zero set in Proposition~\ref{prop:localideal}.

For the Markov triangle at the end of Section~\ref{sec:cutcomparison} put~$\mathbf d=(1,1,1)$, $u=x_{21}-x_{11}$ and~$v=x_{31}-x_{21}$. The four components of~$Z$ are coordinate planes of codimension two. Their fundamental classes push to~$u^2,uv,uv,v^2$. No class can push to a polynomial of degree less than two by the dimension bound. Hence~$\mathcal J^0_{\mathbf d}=(u,v)^2\subset\Q[u,v]$. Proper blocks have unit ideals and the optimal order is one, even though the comparison has a kernel.

\paragraph{Computing the test spaces on a surface.}
Return to Theorem~\ref{th:rank}. To compute~$(\mathcal J^0_{\mathbf b})_k$ from~\eqref{eq:realization}, list the finitely many sequences~$\mathbf v_1,\ldots,\mathbf v_l\in\{e_i:i\in Q_0\}\cup\{\rr\}$ with sum~$\mathbf b$. Let~$p$ count the occurrences of~$\rr$ and put
\begin{equation*}
 \chi_Q(\mathbf a,\mathbf b)=\sum_i a_i b_i-\sum_{\alpha:i\to j}a_i b_j\,.
\end{equation*}
By~\eqref{eq:ordinary} and~$\deg q_T=c_\rr-1$, the polynomial coefficients of these letters must have total degree
\begin{equation*}
 k-p(c_\rr-1)+\sum_{i<j}\chi_Q(\mathbf v_i,\mathbf v_j)\,.
\end{equation*}
Discard sequences for which this total is negative. For each remaining sequence, choose a basis of the coefficient space for each admissible tuple of degrees. Form the shuffle products and set the mean root to zero. The resulting finite list spans the required space.
\subsection{When the full block can be omitted}

We bound the length of a projective resolution of the image ideal to decide when proper blocks suffice. In the setting of Theorem~\ref{th:cutjets} the arguments of Lemmas~\ref{lem:pbw} and~\ref{lem:poly} use a cut, the absolute PBW theorem and the projection formula. They apply without the surface hypotheses. Fix a weight $\theta$ giving distinct slopes to nonproportional dimension vectors and use the modules $L_{\mathbf b}$ of Section~\ref{sec:polygon}. Let $\tau_{\mathbf b}$ be the mean of all roots in a nonempty block, and put
\[
 L_{\mathbf b}^0=L_{\mathbf b}/\tau_{\mathbf b}L_{\mathbf b},
 \qquad \operatorname{soc} L_{\mathbf b}^0
 =\{v\in L_{\mathbf b}^0:(R^0_{\mathbf b})_{>0}v=0\}.
\]
A decomposition $\mathbf d=\sum_{j=1}^l\mathbf b_j$ contributes if all its blocks are nonzero, their slopes strictly decrease and every $L_{\mathbf b_j}$ is nonzero. Under the hypotheses below the full block needs no test if every contributing decomposition has at least three blocks.

\begin{cor}\label{cor:omit}
Assume that $h=|\mathbf d|\ge2$, $\lambda_{\mathbf d}$ is injective and there are no $\theta$-semistable Jacobi modules of dimension $\mathbf d$. Let $l_0$ be the smallest number of blocks in a contributing decomposition. Then the projective dimension satisfies
\[
 \operatorname{pd}_{R_{\mathbf d}}\mathcal J_{\mathbf d}\le h-l_0.
\]
If the full block still requires a test after all proper blocks pass, some contributing decomposition has two blocks and both centered modules have nonzero socle.
\end{cor}
\begin{proof}
The image contains the nonzero product, in any order, of one constant block $1_{d_i e_i}$ for each vertex with $d_i>0$. By Lemma~\ref{lem:pbw} the empty locus gives $L_{\mathbf d}=0$, so Lemma~\ref{lem:poly} filters the entire module by the contributing products and $l_0\ge2$. Theorem~\ref{th:cutjets} gives injectivity for every $\mathbf b\le\mathbf d$. Thus each $L_{\mathbf b}$ is a finitely generated graded quotient of an ideal. The scalar splitting of Lemma~\ref{lem:translate} gives $L_{\mathbf b}=L_{\mathbf b}^0[\tau_{\mathbf b}]$.

A minimal graded free resolution of $L_{\mathbf b}^0$ over $R_{\mathbf b}^0$ has length at most $|\mathbf b|-1$. Indeed its ranks are the dimensions of the Tor groups with the residue field, computed by the Koszul complex on the $|\mathbf b|-1$ variables. The last Koszul homology group is the socle up to a degree shift. Adjoin the mean root to each resolution and tensor the resulting resolutions over $\Q$. For $l$ blocks this gives a resolution of length at most $h-l$, strictly shorter if any centered socle vanishes. Restricting scalars to $R_{\mathbf d}$ preserves projectivity, since the block ring is a direct summand of the free labeled root ring by averaging within blocks. The projective dimension bound follows by the long exact Tor sequence along the filtration. If no contributing pair has two nonzero socles, every filtration quotient has projective dimension strictly less than $h-2$, so~\eqref{eq:jetsocle} excludes a full-block test.
\end{proof}
\clearpage
\part{The algebra on its minimal generators}\label{part:relations}
\section{The associated graded algebra and positive symbols}\label{sec:powers}

Assume the hypotheses of Theorem~\ref{th:rank}. By Proposition~\ref{prop:test} these are equivalent to the hypotheses of Theorem~\ref{th:full}. Choose a homogeneous linear section $\sigma:\PPi_\rr\to\HH_\rr$ of the quotient map. We filter by the number of additional letters. With $F_{-1}\HH=0$, set
\[
 F_m\HH=\sum_{j=0}^m\sph*\bigl(\sigma(\PPi_\rr)*\sph\bigr)^{*j}\qquad(m\ge0).
\]
Thus a word may contain any number of vertex letters, including none. Since all proper subvectors of $\rr$ have only vertex generators, $(\HH_+^2)_\rr=\sph_\rr$. Changing lifts therefore preserves this filtration. It is multiplicative and exhaustive by Theorem~\ref{th:gen}, with $F_0\HH=\sph$.

For $u\in F_i\HH$ write $[u]_i=u+F_{i-1}\HH$. For $i,j\ge0$ and $v\in F_j\HH$ the associated graded algebra has components and product
\[
 \grF\HH=\bigoplus_{i\ge0}\grF_i\HH,\qquad
 \grF_i\HH=F_i\HH/F_{i-1}\HH,\qquad
 [u]_i*[v]_j=[u*v]_{i+j}.
\]
We identify $\grF_0\HH$ with $\sph$. A word in dimension $m\rr$ contains at most $m$ additional letters. These top layers form an algebra
\[
 \rayalg=\bigoplus_{m\ge0}\rayalg_m,\qquad
 \rayalg_m=(\grF_m\HH)_{m\rr},\qquad
 \rayalg_1=\PPi_\rr .
\]
Put $\raylie=\operatorname{Lie}\langle\PPi_\rr\rangle\subseteq\rayalg$ for the Lie subalgebra generated under $[b,c]=b*c-c*b$, and $\raylie_d=\raylie\cap\rayalg_d$. Tensor, symmetric and enveloping algebras are ordinary ones over $\Q$. For $N\ge1$ and $b_i\in\raylie$ we symmetrize all factors together, including those of different lengths, by
\[
 \operatorname{sym}(b_1,\ldots,b_N)
 =\frac1{N!}\sum_{\pi\in\mathfrak S_N}b_{\pi(1)}*\cdots*b_{\pi(N)}\in\rayalg.
\]

\begin{main}[Associated graded algebra]\label{th:powers}
Under the hypotheses of Theorem~\ref{th:rank}, multiplication gives vector space isomorphisms for every $m\ge0$ and $\mathbf a\ge0$,
\begin{equation}\label{eq:rayfactor}
 \rayalg_m\otimes\sph_{\mathbf a}\xrightarrow{\ \sim\ }
 (\grF_m\HH)_{m\rr+\mathbf a},\qquad
 b\otimes w\longmapsto b*w=(-1)^{m h(\mathbf a)}w*b .
\end{equation}
All other components of $\grF_m\HH$ vanish. On $\rayalg$ the rule
$\Delta(p)=p\otimes1+1\otimes p$ for $p\in\PPi_\rr$ extends uniquely to a coproduct which is an algebra homomorphism. The canonical map $U(\raylie)\to\rayalg$ is an isomorphism. In particular, for $m\ge1$ symmetrization of the $N=\sum_d k_d$ factors followed by right multiplication gives
\begin{equation}\label{eq:raypbw}
 \bigoplus_{\substack{k_1,\ldots,k_m\ge0\\\sum_{d=1}^m d k_d=m}}
 \left(\bigotimes_{d=1}^m\Sym^{k_d}(\raylie_d)\right)\otimes\sph_{\mathbf a}
 \xrightarrow{\ \sim\ }(\grF_m\HH)_{m\rr+\mathbf a}.
\end{equation}
\end{main}

For $\bar v_i\in\PPi_\rr$ write $v_i=\sigma(\bar v_i)$, $1\le i\le m$. The summand $k_1=m$ in~\eqref{eq:raypbw} gives the injection
\begin{equation}\label{eq:powerinj}
 \Sym^m(\PPi_\rr)\otimes\sph_{\mathbf a}
 \hookrightarrow (\grF_m\HH)_{m\rr+\mathbf a},\qquad
 \bar v_1\cdots\bar v_m\otimes w\longmapsto
 \left[\frac{1}{m!}\sum_{\pi\in\mathfrak S_m}
 v_{\pi(1)}*\cdots*v_{\pi(m)}*w\right]_m.
\end{equation}
Thus $v^{*m}\notin F_{m-1}\HH$ for $v=\sigma(\bar v)$ whenever $\bar v\ne0$. For $m=1$ the map is an isomorphism for every $\mathbf a$. The restriction in Theorem~\ref{th:mixed} ensures that this layer exhausts the quotient by spherical classes. We prove strictness for every $m\ge2$ at the end of the proof of Theorem~\ref{th:lie}. Theorem~\ref{th:plane} gives a direct shuffle calculation in the initial plane model.

For a component $L_{\mathbf d}$ of a graded space we write $L_{\mathbf d,k}=(L_{\mathbf d})_{\deg_{\rm pol}=k}$, and similarly $\rayalg_{m,k}=(\rayalg_m)_{\deg_{\rm pol}=k}$.

In polynomial degree the map~\eqref{eq:rayfactor} adds $m h(\mathbf a)$ to the sum of the input degrees, and multiplication on $\rayalg_k\otimes\rayalg_l$ adds $2c_\rr kl$.

The key observation is that splitting a rank letter among several blocks makes its restriction spherical in each block. Thus a product of $m$ additional letters contributes to the top layer of a block of size $m\rr$ only when all $m$ letters lie entirely in that block. This separates the spherical factor. Applying the same argument to two top layers gives the coproduct once we show that the relative order of letters in different blocks is immaterial.

\subsection{Splitting an input}

Assume the hypotheses of Theorem~\ref{th:rank}. By Theorem~\ref{th:full} we identify~$\HH_{\mathbf b}$ with~$\mathcal J_{\mathbf b}\subseteq R_{\mathbf b}$ and~$*$ with~$\star_Q$. Juxtaposition of polynomials denotes ordinary multiplication. Put~$S_{\mathbf b}=\lambda_{\mathbf b}(\sph_{\mathbf b})$, with~$S_0=\Q$. This is a polynomial ideal. Indeed one can pull any symmetric coefficient inside the shuffle sum for a vertex word and expand it in powers of the individual roots. The same formula shows that~$S_{\mathbf b}$ is stable under common translation, since the shuffle factors involve only differences.

Split the roots into blocks $X_c=(X_{c,i})_i$, where $\mathbf b_c=(|X_{c,i}|)_i$ and $\sum_{c=1}^l\mathbf b_c=\mathbf b$. Restriction to the blocks is the inclusion
\begin{equation*}
 \iota:R_{\mathbf b}\hookrightarrow\bigotimes_{c=1}^l R_{\mathbf b_c},\qquad
 (\iota p)(X_1,\ldots,X_l)=p\Big(\bigsqcup_c X_c\Big)\,.
\end{equation*}
The union is taken at each vertex. To clear denominators between blocks put
\[
 D(X_1,\ldots,X_l)=\prod_{c<d}\prod_i\prod_{x\in X_{c,i},\,y\in X_{d,i}}(y-x).
\]
For distinct integers $\ell_c$ translate every root in block $c$ by $\ell_c z$. We will repeatedly use the following cancellation rule. If the leading coefficient of a translated polynomial $p$ in $z$ is a nonzero rational number, then multiplication by $p$ is injective modulo every ideal stable under the translation. Indeed, translate an equality $pf=0$ in the quotient. Comparing highest powers in the polynomial ring over the quotient gives that the translate of $f$ is zero. Set $z=0$. In particular this applies to $D$.

\begin{lem}\label{lem:blockres}
For any partition into blocks,
\[
 \iota(S_{\mathbf b})\ \subseteq\ \bigotimes_{c=1}^l S_{\mathbf b_c}\,.
\]
If $\mathbf b=\rr$ and at least two blocks are nonempty, the same inclusion holds with $\HH_\rr$ in place of $S_\rr$ on the left.
\end{lem}
\begin{proof}
In the iterated shuffle, fix the number of roots that each input draws from each vertex of each block. Sum first over assignments with these fixed numbers. After multiplication by $D$ all denominators between distinct blocks cancel, since each pair occurs at most once. The remaining factors between blocks are polynomial and symmetric separately in each intersection of an input with a block. This includes the unused factors of $D$. Expand this polynomial as a sum of external products in those sets of variables. After expanding the restricted inputs in the same way, the sums over assignments of roots within each block are exactly the shuffle products within that block, in the original order. In particular, if all inputs are vertex letters, the result belongs to $\bigotimes_c S_{\mathbf b_c}$. This tensor product is a translation-stable ideal in the tensor product of the polynomial rings. Cancelling $D$ proves the first assertion.

In dimension $\rr$ we have $\HH_\rr/S_\rr=\PPi_\rr$. The polynomial $\Delta_\rr$ of~\eqref{eq:var} annihilates this quotient. Indeed Corollary~\ref{cor:highann} replaces the first two power sums at vertex $i$ by $r_i z_i,r_i z_i^2$, where $z_i=c_{i1}/r_i$. Then $\Delta_\rr$ becomes $\sum_{i<j}r_i r_j(z_i-z_j)^2$, which vanishes there. For $p\in\HH_\rr$ apply the first assertion to $\Delta_\rr p$. The coefficient of $z^2$ in the translate of $\iota(\Delta_\rr)$ is
\[
 \sum_{c<d}|\mathbf b_c|\,|\mathbf b_d|(\ell_c-\ell_d)^2>0\,.
\]
Cancelling this polynomial proves the second assertion.
\end{proof}

\subsection{Separating the spherical factor}

Recall that~$F_j\HH$ is spanned by words with at most~$j$ additional letters. For~$j\ge-1$ put~$I_j(\mathbf b)=\lambda_{\mathbf b}((F_j\HH)_{\mathbf b})$. Thus~$I_{-1}=0$, $I_0(\mathbf b)=S_{\mathbf b}$ and
\begin{equation*}
 (\grF_m\HH)_{\mathbf b}=\frac{I_m(\mathbf b)}{I_{m-1}(\mathbf b)},\qquad
 \rayalg_m=\frac{\mathcal J_{m\rr}}{I_{m-1}(m\rr)}\subseteq\frac{R_{m\rr}}{I_{m-1}(m\rr)}
 \qquad(m\ge0)\,.
\end{equation*}
Write~$K(X,Y)$ for the rational factor multiplying~$p(X)q(Y)$ in~\eqref{eq:ordinary}. Clearing its denominator gives
\begin{equation}\label{eq:crossN}
 N(X,Y)=D(X,Y)K(X,Y)
 =\prod_{\alpha:i\to j}\prod_{x\in X_i,\,y\in Y_j}(y-x).
\end{equation}

\begin{lem}\label{lem:layerideal}
Each $I_j(\mathbf b)$ is an ordinary polynomial ideal stable under common translation. For two blocks $X,Y$ of sizes $\mathbf b,\mathbf c$, multiplication by $N(X,Y)$ is injective on
\[
 (R_{\mathbf b}/I_j(\mathbf b))\otimes (R_{\mathbf c}/I_l(\mathbf c))
 \qquad(j,l\ge-1).
\]
\end{lem}
\begin{proof}
We may use arbitrary elements of $\HH_\rr=S_\rr+R_\rr q_T$ as additional letters, since two lifts of the same class differ by a spherical term. Pull a symmetric polynomial into the shuffle sum and expand it into products of symmetric coefficients on the individual inputs. Each input remains in its allowed space. This proves the ideal assertion.

Simultaneous scalar matrices act trivially on the representation space and on the cycle defining $q_T$. Thus pulling back its equivariant class along $(g,z)\mapsto(zg_i)_i$ or along $(g,z)\mapsto g$ from $G_\rr\times\C^*$ gives the same result. On Chern roots these maps differ by a common translation. This proves translation invariance of $q_T$. The vertex inputs are stable under translation and all kernels involve only differences. Finally, translating $X$ alone gives $N$ in~\eqref{eq:crossN} a nonzero scalar leading coefficient. The cancellation argument preceding Lemma~\ref{lem:blockres} applies in the indicated quotient.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:rayfactor}]
Apply Theorem~\ref{th:mixed} with $\mathbf a=e_i$, which is allowed since there are at least two vertices. Moving an additional letter past a vertex letter introduces the sign $(-1)^{h(e_i)}$ and a spherical correction. In a word with $m$ additional letters, each such correction belongs to $F_{m-1}\HH$. Moving all vertex letters to the right proves surjectivity. In $w*b$ with $w\in\sph_{\mathbf a}$ and $b\in\rayalg_m$, each vertex letter crosses all $m$ additional letters, giving $\prod_i(-1)^{m a_i h(e_i)}=(-1)^{m h(\mathbf a)}$ in~\eqref{eq:rayfactor}. Any surviving word has dimension at least $m\rr$ coordinatewise. In dimension $m\rr$ it has no vertex letters, so $\rayalg$ is generated by $\PPi_\rr$. The case $m=0$ is immediate.

To prove injectivity for~$m>0$, use blocks~$X,Y$ of sizes~$m\rr,\mathbf a$. Apply the map
\[
 R_{m\rr+\mathbf a}\longrightarrow
 (R_{m\rr}/I_{m-1}(m\rr))\otimes R_{\mathbf a},\qquad
 p\longmapsto [D(X,Y)\iota(p)]\,.
\]
Group the terms by the intersections of each input with the blocks as in Lemma~\ref{lem:blockres}. A split additional letter contributes spherical inputs in both blocks, even after multiplication by the external polynomial coefficients. A term can therefore survive the projection only if $m$ additional letters lie entirely in $X$. In particular, the map kills $F_{m-1}\HH$. On a product $b*w$ all $m$ letters must fill $X$, leaving $Y$ for the spherical word. The result is precisely $N(X,Y)(b\otimes w)$, since there is only one such distribution of the inputs. Lemma~\ref{lem:layerideal} gives injectivity. The degree shift is~$\deg K(X,Y)=m h(\mathbf a)$ by~\eqref{eq:ordinary}. For~$\mathbf a=l\rr$ this gives~$2c_\rr ml$ by~\eqref{eq:series}.
\end{proof}

\subsection{Reversing a pair of inputs}

For inputs in distinct blocks, reversing their order leaves the cleared cross factor unchanged after projection to the top layer of each block. In fact it suffices to reduce one input modulo spherical classes.

\begin{lem}\label{lem:reversekernel}
Suppose $X,Y$ both have size $\rr$. With the annihilator on the $X$ factor,
\[
 D(X,Y)K(Y,X)-N(X,Y)
 \ \in\ \operatorname{Ann}_{R_\rr}(\PPi_\rr)\otimes R_\rr .
\]
\end{lem}
\begin{proof}
Write $a_{ij}$ for the number of arrows $i\to j$. Reversal replaces $a_{ij}$ by $a_{ji}$ in $N(X,Y)$, with overall sign $(-1)^{h(\rr)}=1$ by~\eqref{eq:series}. Let $x_i=\sum_{u\in X_i}u$. By Corollary~\ref{cor:highann}, modulo the annihilator we may evaluate symmetric coefficients on $X_i$ at $r_i$ copies of $x_i/r_i=u_0+\epsilon_i$, where $u_0=x_1/r_1$ and $\epsilon_i\epsilon_j=0$ for all $i,j$.

For a root $y\in Y_j$, put $n_j=\sum_i r_i a_{ij}$. If $n_j>0$ its contribution is
\[
 \prod_i(y-u_0-\epsilon_i)^{r_i a_{ij}}
 =(y-u_0)^{n_j}-(y-u_0)^{n_j-1}\sum_i r_i a_{ij}\epsilon_i .
\]
Both $n_j$ and the last sum are unchanged under transposition, since $B_Q\rr=0$ and $B_Q(x-u_0\rr)=0$ in the quotient. When $n_j=0$ both products equal $1$. Multiplying over the roots of $Y$ proves the assertion.
\end{proof}

\subsection{The coproduct and the Lie algebra}

In a unital algebra $D$ with coproduct $\Delta_D$, an element $x\in D$ is primitive if $\Delta_D(x)=x\otimes1+1\otimes x$. Let~$\mu_0:T_\Q(\PPi_\rr)\twoheadrightarrow\rayalg$ send a tensor word~$u=p_1\cdots p_m$ to~$p_1*\cdots*p_m$. For~$A\subseteq\{1,\ldots,m\}$ let~$u_A$ be the subword in increasing order of positions, with~$u_\varnothing=1$. The multiplicative coproduct making every letter primitive is
\begin{equation*}
 \Delta_T(u)=\sum_{A\subseteq\{1,\ldots,m\}}u_A\otimes u_{A^c},\qquad
 \Delta_T(u)_{k,m-k}=\sum_{|A|=k}u_A\otimes u_{A^c}\,.
\end{equation*}
We use the ordinary tensor product of algebras.

\begin{prop}\label{prop:unshuffle}
Let~$k,l>0$ and~$m=k+l$. For blocks~$X,Y$ of sizes~$k\rr,l\rr$ the rule~$L_{k,l}([p])=[D(X,Y)\iota(p)]$ defines a map
\[
 L_{k,l}:\rayalg_m\longrightarrow
 (R_{k\rr}/I_{k-1}(k\rr))\otimes (R_{l\rr}/I_{l-1}(l\rr))\,.
\]
For any word~$u$ of length~$m$,
\begin{equation}\label{eq:unshuffle}
 L_{k,l}(\mu_0(u))=N(X,Y)\,(\mu_0\otimes\mu_0)\bigl(\Delta_T(u)_{k,l}\bigr),
\end{equation}
where the subscript denotes the indicated pair of lengths.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:blockres}, the projections require $k$ whole additional letters in the left block and $l$ in the right. The map thus vanishes on $F_{m-1}\HH$ and descends to the stated quotient. For $u$ it suffices to choose which letters go to the left.

Fix the positions of the $k$ left inputs. Before the two internal shuffle sums, factor $D(X,Y)$ over pairs of inputs assigned to different blocks. For a left input with roots $X'$ and a right input with roots $Y'$, the resulting cross factor is $N(X',Y')$ if the left input comes first, and $D(X',Y')K(Y',X')$ otherwise. Replace each reversed factor by $N(X',Y')$ in turn. Expand the error in symmetric coefficients on the individual inputs. By Lemma~\ref{lem:reversekernel} the coefficient on the indicated left input annihilates its class in $\PPi_\rr$. The input therefore becomes spherical and the internal product lies in $I_{k-1}(k\rr)$.

The product of the forward factors is $N(X,Y)$, which can be taken outside both internal shuffle sums. Each choice of positions contributes once, giving~\eqref{eq:unshuffle}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:powers}]
Extend the identity of Proposition~\ref{prop:unshuffle} linearly to every homogeneous tensor $u$. If $\mu_0(u)=0$, then~\eqref{eq:unshuffle} and Lemma~\ref{lem:layerideal} give
$(\mu_0\otimes\mu_0)\Delta_T(u)_{k,l}=0$ for each positive pair of lengths. The two end terms vanish as well. Since the kernel is homogeneous, the formula~$\Delta\mu_0=(\mu_0\otimes\mu_0)\Delta_T$ defines a coproduct on~$\rayalg$. Coassociativity and the counit~$\varepsilon_{\rayalg}:\rayalg\to\rayalg_0=\Q$ given by projection descend from the tensor algebra. Generation by~$\PPi_\rr$ gives uniqueness.

Commutators of primitive elements are primitive, so every element of $\raylie$ is primitive. Choose an ordered basis of $\raylie$ homogeneous in rank length. Its ordered monomials span $\rayalg$ by interchanging adjacent factors and expressing the correction with one fewer Lie factor. To prove independence, take a finite relation with maximal number $d>0$ of Lie factors. Apply the iterated coproduct into $d$ factors and project each to $\bigoplus_{i>0}\rayalg_i$. Shorter monomials vanish. Each remaining ordered monomial gives the sum over permutations of its basis tensor. Distinct ordered monomials have disjoint supports, and each multiplicity is a positive integer. Constants are detected by the counit. This proves independence and hence $U(\raylie)\simeq\rayalg$.

Averaging over all orders changes each ordered monomial only by terms with fewer Lie factors, preserving its rank length. This triangular change of basis and~\eqref{eq:rayfactor} give~\eqref{eq:raypbw}. Since $\raylie_1=\PPi_\rr$, the summand using only length-one factors is~\eqref{eq:powerinj}.
\end{proof}
\subsection{Relations of the positive symbols}\label{sec:abstractsymbols}

We next compute the relations in an abstract algebra. The calculation uses no geometry. In Section~\ref{sec:symbols} we use it to construct the map to the top layers, and in Section~\ref{sec:relations} we use it to distinguish the indispensable cubic relations in the full algebra.

Let $A$ be any commutative unital $\Q$-algebra, possibly infinite-dimensional. Use the positive symbols $\wl(A)$ of Section~\ref{sec:quotientintro} with bracket~\eqref{eq:liebracket}. We call $a$ the length of $D_{a,i}(\alpha)$ and $i$ its mode.

Three Lie polynomials enter both the comparison with the surface and the presentation of the full algebra. To use the same notation in each setting, consider linear maps $Y_n:A\to R$ for $n\ge0$, where $R$ is an associative $\Q$-algebra with bracket $[u,v]=uv-vu$. For $\mathbf n=(n_1,n_2,n_3)\in\mathbb N^3$ and $\boldsymbol\alpha=(\alpha_1,\alpha_2,\alpha_3)\in A^3$ put $Y_j'=Y_{n_j}(\alpha_j)$ and $Y_j^+=Y_{n_j+1}(\alpha_j)$ for $1\le j\le3$. For $i,j\ge0$ and $\alpha,\beta,\gamma\in A$ set
\begin{equation}\label{eq:positive}
\begin{aligned}
 B_{i,j}(\alpha,\beta,\gamma)
 &= [Y_i(\alpha\beta),Y_j(\gamma)]-[Y_i(\alpha),Y_j(\beta\gamma)],\\
 C_{i,j}(\alpha,\beta)
 &=\sum_{k=0}^3(-1)^k\binom3k[Y_{i+k}(\alpha),Y_{j+3-k}(\beta)],\\
 G_{\mathbf n}(\boldsymbol\alpha)
 &=\sum_{\sigma\in\mathfrak S_3}
 [Y'_{\sigma(3)},[Y'_{\sigma(2)},Y^+_{\sigma(1)}]] .
\end{aligned}
\end{equation}

For the universal choice of letters let~$L(A)=\bigoplus_{i\ge0}Y_i(A)$ be a direct sum of copies of~$A$ with~$Y_i(\alpha)$ linear in~$\alpha$. Define
\begin{equation*}
 \eta_A:T_{\Q}(L(A))\longrightarrow U(\wl(A)),\qquad
 Y_i(\alpha)\longmapsto D_{1,i}(\alpha)\,.
\end{equation*}
Put~$J(A)=\ker\eta_A$ and~$J_m(A)=J(A)\cap L(A)^{\otimes m}$ for~$m\ge0$. In~\eqref{eq:positive} use decorations in~$A$ and the commutator~$[u,v]=uv-vu$. The total mode of a word is the sum of its letter indices, so~$G_{\mathbf n}$ has total mode~$n_1+n_2+n_3+1$.

\begin{main}[Presentation of the positive symbols]\label{th:abstractsymbols}
For every commutative unital~$\Q$-algebra~$A$, the map~$\eta_A$ is surjective and~$J_2(A)$ is spanned by the relations~$B,C$ of~\eqref{eq:positive}. For~$\alpha$ ranging over any basis of~$A$, the classes of
\begin{equation}\label{eq:abstractcubics}
 G_{(s,0,0)}(\alpha,1,1)\quad(s\ge0),\qquad
 G_{(s-1,1,0)}(\alpha,1,1)\quad(s\ge3)
\end{equation}
form a basis of~$J_3(A)/(L(A)J_2(A)+J_2(A)L(A))$. The quadratics~$B,C$ and the cubics~\eqref{eq:abstractcubics} generate~$J(A)$ as a two-sided ideal and present~$\wl(A)$ as a Lie algebra on~$L(A)$.
\end{main}

Mellit, Minets, Schiffmann and Vasserot give a presentation of the positive half for surfaces in~\cite[Definition 3.1 and Remark 3.13]{MMSV}. In the undeformed case their relations (e), (3.5) and (g) give the families~\eqref{eq:positive} with surface coefficients~\cite[Definition 3.9]{MMSV}. We count the independent relations directly in positive lengths for every coefficient algebra. At each length the Jacobi identity describes the ambiguity in writing a Lie word as a bracket of two shorter words.

Fix~$A$ as in Theorem~\ref{th:abstractsymbols}. Put~$\mathfrak h=\wl(A)$, let~$\mathfrak h_a$ be its length-$a$ summand and identify~$L=L(A)$ with~$\mathfrak h_1$ by~$Y_i(\alpha)\mapsto D_{1,i}(\alpha)$. The identity
\begin{equation*}
 [D_{a,i+1}(\alpha),D_{1,0}(1)]=(i+1)D_{a+1,i}(\alpha)\qquad(a\ge1,\ i\ge0)
\end{equation*}
shows that~$L$ generates~$\mathfrak h$. Write~$J_m=J_m(A)$. For~$m\ge2$ and~$r=2,3$ let~$(\Lambda^r \mathfrak h)_m$ be the sum of the components of total length~$m$ in the exterior power over~$\Q$. Consider the complex
\begin{equation}\label{eq:cubiccomplex}
 (\Lambda^3 \mathfrak h)_m\xrightarrow{\ \partial_3\ }(\Lambda^2 \mathfrak h)_m
 \xrightarrow{\ \partial_2\ }\mathfrak h_m\,,
\end{equation}
where
\begin{equation*}
 \partial_3(u\wedge v\wedge w)=u\wedge[v,w]+v\wedge[w,u]+w\wedge[u,v],
 \qquad \partial_2(u\wedge v)=[u,v]\,.
\end{equation*}

\begin{lem}\label{lem:symbolrelations}
For~$m\ge2$ lift the two factors of each homogeneous wedge in~$(\Lambda^2 \mathfrak h)_m$ to elements of the same lengths in the free Lie algebra on~$L$. Taking their brackets induces an isomorphism
\begin{equation*}
 \ker \partial_2/\operatorname{im}\partial_3
 \ \xrightarrow{\ \sim\ }\ J_m/(LJ_{m-1}+J_{m-1}L)\,.
\end{equation*}
The middle homology also identifies with the length-$m$ Lie relations modulo the Lie ideal generated by all shorter relations.
\end{lem}
\begin{proof}
Let~$\mathfrak f$ be the free Lie algebra on~$L$, graded by length, and~$K$ the kernel of~$\mathfrak f\to \mathfrak h$. For~$K_r=K\cap\mathfrak f_r$, let~$\mathfrak l$ be the quotient of~$\mathfrak f$ by the Lie ideal generated by the~$K_r$ with~$r<m$. Then~$\mathfrak l_r=\mathfrak h_r$ for~$r<m$. Taking brackets in~$\mathfrak l$ gives a surjection
\begin{equation*}
 (\Lambda^2 \mathfrak h)_m/\operatorname{im}\partial_3\longrightarrow\mathfrak l_m
\end{equation*}
by Jacobi and generation in length one.

For the inverse, truncate at length~$m$. Give~$\bigoplus_{r=1}^{m-1}\mathfrak h_r\oplus ((\Lambda^2 \mathfrak h)_m/\operatorname{im}\partial_3)$ the bracket of~$\mathfrak h$ below total length~$m$, the class of~$u\wedge v$ at length~$m$ and zero above it. Jacobi at length~$m$ holds by the definition of~$\partial_3$. The map from~$\mathfrak f$ induced by the inclusion of~$L$ kills each~$K_r$ for~$r<m$. In length~$m$ the resulting map from~$\mathfrak l$ takes every bracket back to the class of its wedge. Under this identification~$\mathfrak l_m\to \mathfrak h_m$ is induced by~$\partial_2$, proving the Lie assertion.

By the universal properties,~$U(\mathfrak f)=T_{\Q}(L)$ and~$J(A)$ is the two-sided ideal generated by~$K$. Indeed an algebra map out of~$T_{\Q}(L)$ killing~$K$ is the same as a Lie map out of~$\mathfrak h$ into the commutator Lie algebra of the target. Thus killing the~$J_r$ for~$r<m$ gives~$U(\mathfrak l)$, since they generate the same ideal as the~$K_r$ in this range. In length~$m$ that ideal is~$LJ_{m-1}+J_{m-1}L$, by removing a first or last letter outside a shorter relation. The kernel of~$U(\mathfrak l)\to U(\mathfrak h)$ is generated by~$\ker(\mathfrak l\to \mathfrak h)$, which starts in length~$m$ or higher. The length-$m$ part of the associative kernel is therefore exactly~$\ker(\mathfrak l_m\to \mathfrak h_m)$, using the Poincar\'e--Birkhoff--Witt inclusion~$\mathfrak l\hookrightarrow U(\mathfrak l)$ over~$\Q$~\cite[Corollary 13.3]{EtPBW}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:abstractsymbols}]
Generation in length one gives surjectivity. By the preceding lemma, it remains to compute the middle homology of~\eqref{eq:cubiccomplex}. We determine it in lengths two and three, then prove that it vanishes in all higher lengths.

\paragraph{Length two.}
Here~$\partial_3=0$ and~$J_1=0$. Identify~$u\wedge v$ with~$uv-vu$. By~\eqref{eq:liebracket},~$\partial_2$ kills~$B$ by associativity of~$A$ and~$C$ because a third difference of an affine function vanishes. For a fixed total mode~$d\ge0$, the relations~$B$ combine both decorations on the first letter. Modulo these relations put
\begin{equation*}
 h_i(\alpha)=Y_i(\alpha)\wedge Y_{d-i}(1)\qquad(0\le i\le d,\ \alpha\in A)\,.
\end{equation*}
Then~$h_{d-i}=-h_i$. Modulo~$C$ the sequence~$h_i$ has vanishing third differences, so it agrees with a polynomial of degree at most two in~$i$. Indeed the first three values determine the rest recursively, and for~$d<3$ interpolation suffices. At~$d=0$ antisymmetry gives zero. For~$d>0$, taking the odd part about~$d/2$ gives
\begin{equation*}
 h_i(\alpha)=\frac{2i-d}{d}h_d(\alpha),\qquad
 \partial_2(h_d(\alpha))=dD_{2,d-1}(\alpha)\,.
\end{equation*}
Hence no further quadratics occur.

\paragraph{The Jacobi equations.}
For~$m\ge3$ decompose the middle space of~\eqref{eq:cubiccomplex} by the sum~$s\ge0$ of the two modes. Each nonzero bracket lowers the mode sum by one. Hence incoming triples have mode sum~$s+1$ and the bracket has mode~$s-1$, with zero output at~$s=0$. Lifting the two factors uses~$m-2$ inner brackets, so this summand accounts for words of total mode~$s+m-2$. We use full algebraic duals $V^\vee=\operatorname{Hom}_{\Q}(V,\Q)$ throughout this calculation. Dualizing is exact and detects zero spaces, since every linear functional on a subspace extends to the ambient space by basis extension. In particular no finiteness condition on~$A$ is needed. A linear functional~$f$ on the middle summand has bilinear values
\begin{equation*}
 f_{a,i}(\alpha,\beta)=f\bigl(D_{a,i}(\alpha)\wedge D_{m-a,s-i}(\beta)\bigr)
 \qquad(1\le a<m,\ 0\le i\le s)\,.
\end{equation*}
These bilinear forms satisfy~$f_{a,i}(\alpha,\beta)=-f_{m-a,s-i}(\beta,\alpha)$. For~$a,b,c\ge1$ with~$a+b+c=m$,~$i,j,k\ge0$ with~$i+j+k=s+1$, and~$\alpha,\beta,\gamma\in A$, the condition~$f\partial_3=0$ reads
\begin{equation}\label{eq:cubicjacobi}
 (jc-bk)f_{a,i}(\alpha,\beta\gamma)
 +(ka-ci)f_{b,j}(\beta,\gamma\alpha)
 +(ib-aj)f_{c,k}(\gamma,\alpha\beta)=0\,.
\end{equation}
A term with index~$s+1$ has zero coefficient and is omitted. The dual of the middle homology in this summand is the solution space modulo~$\operatorname{im}\partial_2^\vee$. For~$s>0$ this image consists of the forms
\begin{equation}\label{eq:symbolbracketdual}
 f_{a,i}(\alpha,\beta)=(mi-as)\ell(\alpha\beta)\qquad(\ell\in A^\vee)\,.
\end{equation}
At~$s=0$ the image is zero.

\paragraph{Length three.}
Here~$a=b=c=1$. The middle space is~$L\otimes \mathfrak h_2$, with the length-one factor first, so it suffices to specify~$f_i=f_{1,i}$. Taking~$i=j=0$ and~$\beta=1$ in~\eqref{eq:cubicjacobi} gives~$f_0(\alpha,\gamma)=f_0(1,\alpha\gamma)$. For~$1\le i\le s$ put~$j=0$,~$k=s+1-i$ and~$\gamma=1$. Then
\begin{equation*}
 k f_i(\alpha,\beta)=(k-i) f_0(1,\alpha\beta)+i f_k(1,\alpha\beta)\,.
\end{equation*}
Since~$k>0$, we have~$f_i(\alpha,\beta)=u_i(\alpha\beta)$ for~$u_i\in A^\vee$. The equation becomes
\begin{equation*}
 (j-k)u_i+(k-i)u_j+(i-j)u_k=0,\qquad i+j+k=s+1\,.
\end{equation*}

Its solutions are linear combinations, with coefficients in~$A^\vee$, of the scalar sequences
\begin{equation*}
 1,\qquad i,\qquad q_s(i)=i(i-1)(s-i)\qquad(0\le i\le s)\,.
\end{equation*}
Indeed the first two solve the equation and substitution of~$q_s$ gives~$(s+1-i-j-k)(i-j)(i-k)(j-k)$. For~$s=0,1$ the affine solutions give every sequence. For~$s\ge2$ subtract an affine solution to make~$u_0=u_1=0$. At~$s=2$ the triple~$(1,2,0)$ gives~$u_2=0$. For~$s\ge3$ use the triples~$(i,s-i,1)$ and~$(i+1,s-i,0)$ to eliminate~$u_{s-i}$. This gives
\begin{equation*}
 (i-1)(s-i)u_{i+1}=(i+1)(s-1-i)u_i\qquad(2\le i\le s-1)\,.
\end{equation*}
Only~$u_2$ remains free, and~$q_s(2)=2(s-2)\ne0$. For~$s>0$ the image~\eqref{eq:symbolbracketdual} removes the sequence~$3i-s$ with arbitrary coefficients in~$A^\vee$. Thus the dual of the middle homology has representatives given by constants for all~$s$ and also by multiples of~$q_s$ for~$s\ge3$.

For~$n_1+n_2+n_3=s$ and~$\alpha_1,\alpha_2,\alpha_3\in A$, consider~$G_{\mathbf n}(\boldsymbol\alpha)$ in~\eqref{eq:positive}. For fixed outer slot~$r$ and inner slots~$v,w$ the two inner bracket coefficients are~$n_v-n_w-1$ and~$n_w-n_v-1$. Their sum is~$-2$, so the corresponding element of~$L\otimes \mathfrak h_2$ is
\begin{equation*}
 -2\sum_{r=1}^3 D_{1,n_r}(\alpha_r)\otimes
 D_{2,s-n_r}\Bigl(\prod_{\substack{1\le j\le3\\j\ne r}}\alpha_j\Bigr)\,.
\end{equation*}
Its bracket vanishes since~$\sum_{r=1}^3(3n_r-s)=0$ for~$s>0$, and the bracket is zero at~$s=0$. For~$\ell\in A^\vee$ the constant solution~$\ell$ takes the value~$-6\ell(\alpha)$ on both families of~\eqref{eq:abstractcubics}. For~$s\ge3$ the solution~$q_s\ell$ takes value zero on the first family and~$-2(s-1)(s-2)\ell(\alpha)$ on the second. Thus the map from one copy of~$A$ for~$s<3$, or two copies for~$s\ge3$, to the middle homology defined by the indicated cubics has bijective dual. Indeed the displayed pairings give a triangular matrix on copies of~$A^\vee$ with invertible diagonal. The map itself is therefore an isomorphism. Lemma~\ref{lem:symbolrelations} gives the asserted basis. There is no middle summand for cubic words of total mode zero.

\paragraph{Lengths at least four.}
Let~$m\ge4$. We show that every solution of~\eqref{eq:cubicjacobi} lies in~$\operatorname{im}\partial_2^\vee$. For~$1\le a\le m-2$ set~$b=1$,~$c=m-a-1$,~$i=j=0$ and~$\beta=1$. With~$\ell(\delta)=f_{1,0}(1,\delta)$ for~$\delta\in A$, the equation gives
\begin{equation*}
 f_{a,0}(\alpha,\gamma)=a\ell(\alpha\gamma)\,.
\end{equation*}
At~$s=0$ antisymmetry for lengths~$2$ and~$m-2$ gives~$2\ell=-(m-2)\ell$, so~$\ell=0$. This also covers~$m=4$, when the two lengths coincide. For~$s>0$, subtract~\eqref{eq:symbolbracketdual} with coefficient~$-\ell/s$. In either case we may now assume~$f_{a,0}=0$ for~$1\le a\le m-2$.

For the same range of~$a$ and~$1\le i\le s$, put~$b=m-a-1$,~$c=1$,~$j=0$ and~$k=s+1-i$. The middle term of~\eqref{eq:cubicjacobi} vanishes, and division by~$b$ gives
\begin{equation*}
 k f_{a,i}(\alpha,\beta\gamma)=i f_{1,k}(\gamma,\alpha\beta)\,.
\end{equation*}
Taking~$\gamma=1$ gives~$f_{a,i}(\alpha,\beta)=u_i(\alpha\beta)$ with~$u_i=(i/k)f_{1,k}(1,-)\in A^\vee$ independent of~$a$. Put~$u_0=0$. Antisymmetry at lengths~$2$ and~$m-2$ now gives~$u_i=-u_{s-i}$, so
\begin{equation*}
 (s+1-i)u_i=i u_{s+1-i}=-i u_{i-1}\qquad(1\le i\le s)\,.
\end{equation*}
Thus all~$u_i$ vanish, and antisymmetry determines the remaining forms of length~$m-1$ from those of length one. This proves vanishing of the middle homology. By Lemma~\ref{lem:symbolrelations} and induction on length, the quadratics and the two cubic families generate all relations in both presentations.
\end{proof}

\begin{lem}\label{lem:pospres}
The algebra~$U(\wl(\AS))$ is presented by letters~$Y_n(\alpha)$, linear in~$\alpha\in\AS$, with the three families~\eqref{eq:positive} set to zero. The letter~$Y_n(\alpha)$ represents~$D_{1,n}(\alpha)$.
\end{lem}
\begin{proof}
Take~$A=\AS$ in Theorem~\ref{th:abstractsymbols}. Its proof shows that every~$G_{\mathbf n}(\boldsymbol\alpha)$ vanishes on symbols, and the two families~\eqref{eq:abstractcubics} already suffice among the cubics.
\end{proof}
\section{The Lie algebra on the rank ray}\label{sec:symbols}

The surface Hall relations give a surjection from the enveloping algebra of positive symbols onto the algebra of top layers. To prove injectivity we reduce the problem to detecting one copy of $\AS$ in each length. We restrict to the family of direct sums of copies of a simple module as that module varies over the punctured canonical bundle. On this family every word of lower filtration vanishes, while the unit and the surviving divisor classes can be distinguished by their restrictions.

\subsection{The surface quotient}

Fix the cut and weight of Theorem~\ref{th:rank}. With~$I=c_1(K_S)H^*(S,\Q)$ put
\begin{equation*}
 \AS=H^*(S,\Q)/I,\qquad
 C_S=\big(\mathcal B(S)/\langle \mathsf{T}_n(\gamma)\mid n\ge0,\ \gamma\in I\rangle\big)^{\rm op}\,.
\end{equation*}
Here~$\mathsf{T}_n(\gamma)=t^n\gamma\cap[\Coh_1(S)]$ uses the scalar class~$t$ of~\eqref{eq:scalar}. The opposite multiplication in~$C_S$ matches the signed reduction~$\mathcal R$ in~\eqref{eq:kernel}.

In~\eqref{eq:positive} take $A=\AS$, $R=C_S$ and $Y_n(\bar\gamma)$ equal to the image of $\mathsf{T}_n(\gamma)$, where $\bar\gamma=\gamma+I$. We now use the presentation of Theorem~\ref{th:abstractsymbols} to compare this quotient with the algebra of symbols.

\begin{lem}\label{lem:lieupper}
There are surjective algebra homomorphisms
\[
 U(\wl(\AS))\longrightarrow C_S\longrightarrow\rayalg
\]
taking $D_{1,n}(\bar\gamma)$ to the image of $\mathsf{T}_n(\gamma)$ and then to $p_n(\bar\gamma)$, where a bar denotes reduction modulo $I$.
\end{lem}
\begin{proof}
In each summand of~\eqref{eq:kernel} both factors have nonzero weight. Expand them in the generators of Theorem~\ref{th:gen}. If a resulting word contains $m$ additional letters, these account for the entire dimension $m\rr$. Each factor then has dimension a multiple of $\rr$, contradicting its weight. Thus $\ker\mathcal R_m\subseteq(F_{m-1}\HH)_{m\rr}$. Hence~$\mathcal R_m(v)\mapsto [v]\in\rayalg_m$ defines a surjection from~$\mathcal B(S)^{\rm op}$ onto~$\rayalg$. It kills exactly $\Q[t]\otimes I$ in length one by Theorem~\ref{th:rank}. This proves the second surjection.

For the first, identify $\mathcal B(S)$ with $W^+(S)$ as in Section~\ref{sec:degree}. Before reversing the product, we take the quotient by decorations in $I$ as in~\cite[Definition 5.1 and Remark 5.2(b)]{MMSV}. We explain why the undeformed relations apply. Following~\cite[p.~31]{MMSV}, set $c_i=c_i(TS)$ and $s_2=c_1^2-c_2$, so $c_1=-c_1(K_S)$. For the diagonal $\Delta:S\hookrightarrow S\times S$ and first projection $\operatorname{pr}_1:S\times S\to S$ put
\[
 \Delta_S=\Delta_*1\in H^4(S\times S,\Q),\qquad
 c_1\Delta_S:=\operatorname{pr}_1^*c_1\cup\Delta_S=\Delta_*c_1.
\]
 In~\cite[Definition 3.1(f)]{MMSV} we have $s_2\in H^4(S)\subset I$, and the class $c_1\Delta_S$ lies in $I\otimes H^*(S)$ by the projection formula for the diagonal. The $s_2$ terms and the diagonal term vanish in the quotient, leaving relation (3.5) of that paper.

Thus relations (e), (3.5) and (g) of~\cite[Sections 3.1--3.2]{MMSV} give precisely~$B,C,G$ of~\eqref{eq:positive} for the images of the length-one classes. All cohomology classes on~$S$ are even, and reversing the product changes the sign of each single bracket and preserves each double bracket. These relations therefore hold in~$C_S$. Theorem~\ref{th:abstractsymbols} applies to the finite-dimensional commutative unital algebra~$\AS$. It gives the first map by sending~$D_{1,n}(\bar\gamma)$ to the class of~$\mathsf{T}_n(\gamma)$. The map is surjective by length-one generation of the surface algebra, and its values on all symbols are determined by
\begin{equation}\label{eq:lierec}
 (n+1)D_{a+1,n}(\alpha)=[D_{a,n+1}(\alpha),D_{1,0}(1)]\qquad(a\ge1,\ n\ge0,\ \alpha\in\AS)\,.
\end{equation}
\end{proof}

Write~$E_{a,n}(\alpha)$ for the image of~$D_{a,n}(\alpha)$ under the composite in Lemma~\ref{lem:lieupper}. By~\eqref{eq:lierec} these elements span~$\raylie$. For homogeneous~$\alpha\in\AS$ the assigned polynomial degree is~$c_\rr a^2+n-1+\deg(\alpha)/2$, with~$\deg(\alpha)$ the cohomological degree. This follows by induction from~\eqref{eq:high} and the shift~$2c_\rr a$ in multiplication by a length-one class.

We shall prove that the two surjections are isomorphisms. This identifies the Lie algebra in Theorem~\ref{th:powers} and determines the ideal of surface classes that vanish in the top layers.

\begin{main}[Lie algebra on the rank ray]\label{th:lie}
Under the hypotheses of Theorem~\ref{th:rank}, the assignment $D_{1,n}(\alpha)\mapsto p_n(\alpha)$ extends uniquely to a Lie isomorphism
\begin{equation}\label{eq:lieiso}
 \wl(\AS)\xrightarrow{\ \sim\ }\raylie,\qquad
 D_{a,n}(\alpha)\longmapsto E_{a,n}(\alpha).
\end{equation}
For homogeneous $\alpha$ the image has length $a$ and polynomial degree $c_\rr a^2+n-1+\deg_{\rm coh}(\alpha)/2$. Moreover, writing $\mathsf{T}_n(\gamma)$ for the length-one surface class with coefficient $t^n\gamma$, we have algebra isomorphisms
\begin{equation}\label{eq:exactideal}
 \left(\mathcal B(S)/\langle \mathsf{T}_n(I)\mid n\ge0\rangle\right)^{\rm op}
 \xrightarrow{\ \sim\ }\rayalg
 \xleftarrow{\ \sim\ } U(\wl(\AS)).
\end{equation}
The first arrow is induced by the two quotients of $\HH^{(\rr)}$ in Theorems~\ref{th:rank} and~\ref{th:powers}. The ideal is two-sided. The map~\eqref{eq:powerinj} fails to be surjective for every $m\ge2$ and every $\mathbf a\ge0$.
\end{main}

We reduce injectivity to two tests and carry them out in Section~\ref{sec:coeffsymbols}. Corollary~\ref{cor:rayseries} then gives the Hilbert series in every length. Section~\ref{sec:intrinsic} identifies the differential operators giving these symbols and recovers~$\PPi_\rr$ as the abelianization of~$\raylie$. Together with~\eqref{eq:rayfactor}, the result describes the associated graded algebra in terms of the spherical algebra, the exchange sign and~\eqref{eq:liebracket}.

For~$D\in H^2(S,\Q)$ use the fixed coefficients~$b_i=b_i(D)$ of Section~\ref{sec:degree}. In length~$m$ the operator~$P_D$ is ordinary multiplication on representatives by
\begin{equation*}
 P_D=\sum_i b_i\sum_{u=1}^{mr_i}x_{iu},\qquad
 \sum_i b_i r_i=0,\qquad \sum_i b_i c_1(E_i)=D\,.
\end{equation*}

\begin{lem}\label{lem:liereduction}
To prove~\eqref{eq:lieiso} it suffices, for each $m\ge1$, to show that $E_{m,0}(1)$ is nonzero and that $D\mapsto P_D E_{m,0}(1)$ on $H^2(S,\Q)$ has kernel $\Q c_1(K_S)$.
\end{lem}
\begin{proof}
Translation of all roots by $z$ preserves the filtration by Lemma~\ref{lem:layerideal} and respects the shuffle product. On~\eqref{eq:high} it shifts $t$ by $z$ by tensoring the scalar line with a character. The derivative~$\partial p=\left.\frac{d}{dz}p((x_{iu}+z)_{i,u})\right|_{z=0}$ and multiplication by~$P_D$ are derivations on $\rayalg$. For $P_D$ this follows from additivity on disjoint sets of roots and stability of the filtration under coefficients. On length one the latter operation is multiplication by $\bar D$. Thus
\begin{equation}\label{eq:liederiv}
 \partial E_{m,n}(\alpha)=nE_{m,n-1}(\alpha),\qquad
 P_D E_{m,n}(\alpha)=m E_{m,n}(\bar D\alpha).
\end{equation}
Indeed the corresponding formulas on the $D_{m,n}$ are derivations of~\eqref{eq:liebracket}, and they agree on generators. The first expression is zero at $n=0$.

In any relation of fixed length take the highest index $n$ with nonzero coefficient in $\AS$ and apply $\partial^n$. This gives a relation at index zero. The unit and the divisor summand there have different polynomial degrees. The two stated tests and~\eqref{eq:liederiv} exclude such a relation.
\end{proof}

\subsection{A scalar direction in the equations}

Fix~$m\ge1$. Let~$U_m\subset X_{m\rr}$ be the semistable open of noncut representations from Section~\ref{sec:product}. Set~$F=F_{m\rr}$, $G=G_{m\rr}$ and~$c=\dim F=m^2c_\rr$. With~$R:U_m\to F^\vee$ the map of cut relations, we have~$Z_m=R^{-1}(0)$ and~$f(x,z)=\langle R(x),z\rangle$ on~$U_m\times F$. Let~$\iota_p:K_S|_p\hookrightarrow F_\rr$ be the kernel line of Lemma~\ref{lem:simple} at a framed point module~$P_p$. At~$x=P_p^{\oplus m}$ the corresponding cut vector is~$v_\lambda=\iota_p(\lambda)\otimes\mathrm{id}_{\C^m}$ for~$\lambda\in K_S|_p$.

Let $H=\mathrm{GL}_m$ act by simultaneous conjugation on pairs of matrices. We use the commuting scheme and its traceless subscheme, defined scheme-theoretically by
\[
 \mathfrak C_m=\{(A,B)\in\operatorname{End}(\C^m)^2:AB=BA\},\qquad
 \mathfrak C_m^0=\{(A,B)\in\mathfrak C_m:\Tr A=\Tr B=0\}.
\]

\begin{lem}\label{lem:syzygy}
In the local ring of $U_m$ at $x$ the ideal of $Z_m$ has exactly $c-1$ minimal generators. For any nonzero $\lambda$ there is a regular $F$-valued function $s$ near $x$ with $s(x)=v_\lambda$ and $\langle R,s\rangle=0$ identically.
\end{lem}
\begin{proof}
Differentiating paths at $x$ gives the derivative at $P_p$ tensored with the identity on $\operatorname{End}(\C^m)$. By Lemma~\ref{lem:simple} its rank is $c-m^2$. To count the remaining equations we pass to the completion at the repeated point. The calculation requires the full scheme structure defined by the relations.

Proposition~\ref{prop:stable} identifies $[Z_m/G]$ with $\Coh_m(S)$ on families. In formal coordinates at $p$, a deformation of $k(p)^{\oplus m}$ over a local Artin base with a frame of its global sections amounts to a commuting pair reducing to zero. Indeed, the coordinate matrices have entries in the nilpotent maximal ideal of the base, so all sufficiently long products vanish and the action extends to the completed local ring. Conversely the sections are free of rank $m$ by flatness and finite support. Adding both this frame and the vertex frames gives
\[
 \widehat{\mathcal O}_{Z_m,x}[[u_1,\ldots,u_{m^2}]]
 \simeq
 \widehat{\mathcal O}_{\mathfrak C_m,0}[[w_1,\ldots,w_{\dim G}]] .
\]
The added variables parametrize changes of the respective frames lifting fixed frames at the closed point.

Eliminate the $c-m^2$ independent linear parts as formal coordinates. The minimal number of generators of the remaining ideal is intrinsic to the completed ring and unchanged by adjoining smooth variables. Indeed a minimal power series presentation uses a basis of the cotangent space. Lifting an isomorphism between two such quotients gives a change of coordinates with invertible linear part, and a power series extension preserves the dimension of the ideal modulo its product with the maximal ideal. For $\mathfrak C_m$ the commutator entries are homogeneous quadratics. Their span has dimension $m^2-1$, since commutators span the traceless matrices and the trace gives one dependence. Thus the total number is $(c-m^2)+(m^2-1)=c-1$. Completion preserves this count.

Let~$J$ be the local ideal of~$Z_m$ and~$\mathfrak m$ the maximal ideal at~$x$. The surjection~$F\to J/\mathfrak m J$, $v\mapsto[\langle R,v\rangle]$, now has a one-dimensional kernel contained in
\[
 \ker (dR_x)^\vee=K_S|_p\otimes\operatorname{End}(\C^m).
\]
This kernel is invariant under the stabilizer $H$ acting by conjugation. Its only possibility is the scalar line, since this action factors through $\mathrm{PGL}_m$, which has no nontrivial characters. Hence $\langle R,v_\lambda\rangle\in\mathfrak m J$. Express this element as $\langle R,b\rangle$ with $b(x)=0$ and take $s=v_\lambda-b$.
\end{proof}

\subsection{Restriction to repeated points}

Write $\mathcal Y=[(U_m\times F)/G]$, $\mathcal X=[U_m/G]$, $p_F:\mathcal Y\to\mathcal X$ for the projection, $o$ for its zero section and $i:[Z_m/G]\to\mathcal X$ for the inclusion. We will restrict cohomology classes to a family of repeated points. The stack $[Z_m/G]\simeq\Coh_m(S)$ may be singular. We use ordinary inverse images of complexes. This construction requires no pullback of Borel--Moore homology along a closed immersion.

For the structure map $a_{\mathcal Z}:\mathcal Z\to\mathrm{pt}$ of a stack put $\omega_{\mathcal Z}=a_{\mathcal Z}^!\Q$. We use ordinary hypercohomology $\mathbb H^k(\mathcal Z,K)=H^k(R\Gamma(\mathcal Z,K))$, so $H_j^{\BM}(\mathcal Z,\Q)=\mathbb H^{-j}(\mathcal Z,\omega_{\mathcal Z})$ in stack degrees. On $\mathcal Y$ set
\[
 \mathbb D_{\mathcal Y}(K)=\mathrm R\mathcal Hom(K,\omega_{\mathcal Y}),
 \qquad \WW=(\mathbb D_{\mathcal Y}\varphi_f)[-2c].
\]
The shift removes the cut contribution. Since $\mathcal Y$ contains the semistable critical locus (Section~\ref{sec:product}), restriction and duality identify the following summand of $\mathcal A_m$ for each $j\in\mathbb Z$. The last map is the unsigned reduction~\eqref{eq:dr}.
\[
 \begin{aligned}
 \bigl(H^{j+2c}_{c,G}(Y_{m\rr}^{\theta\text{-}\mathrm{ss}},\varphi_{f_{m\rr}})\bigr)^\vee
 &\xrightarrow{\sim}\bigl(H_c^{j+2c}(\mathcal Y,\varphi_f)\bigr)^\vee\\
 &\simeq \mathbb H^{-j}(\mathcal Y,\WW)
   \xrightarrow[\ \Psi_m\ ]{\ \sim\ } H^{\BM}_j(\Coh_m(S),\Q).
 \end{aligned}
\]
For a map $g:\mathcal Z'\to\mathcal Z$, pullback of classes means the map induced by $K\to Rg_*g^*K$,
\[
 g^*:\mathbb H^k(\mathcal Z,K)\longrightarrow \mathbb H^k(\mathcal Z',g^*K).
\]

The family of repeated points gives a map
\[
 \kappa:\operatorname{Tot}(K_S)\times BH\longrightarrow\mathcal Y,\qquad
 (p,\lambda,V)\longmapsto (P_p,\lambda)\otimes V .
\]
Here~$V$ is the universal rank-$m$ bundle on~$BH$ and~$(P_p,\lambda)$ uses the cut action of Lemma~\ref{lem:simple}. Let~$\rho:\operatorname{Tot}(K_S)\times BH\to S\times BH$ forget~$\lambda$ and let~$\sigma:S\times BH\to\Coh_m(S)$ send~$(p,V)$ to~$k(p)\otimes V$.

\begin{lem}\label{lem:descent}
There is an identification
\begin{equation}\label{eq:descend}
 \kappa^*\WW\simeq\rho^*\sigma^*\omega_{\Coh_m(S)} .
\end{equation}
With $v\in\mathcal A_m$ and $\Psi_m(v)$ viewed as hypercohomology classes as above, this identification takes~$\kappa^*v$ to~$\rho^*\sigma^*\Psi_m(v)$.
\end{lem}
\begin{proof}
We first prove that $M=\kappa^*\WW$ is constant on each geometric fiber of $\rho$, including the origin of the line. To see this, at the corresponding framed point $x$ use $s$ of Lemma~\ref{lem:syzygy}. Choose a linear form $\ell$ on $F$ with $\ell(s(x))=1$ and divide $s$ by $\ell(s)$ on an open neighborhood. The change of coordinates
\[
 (x',w,t')\longmapsto (x',w+t's(x')),\qquad w\in\ker\ell,\quad t'\in\C ,
\]
makes the function independent of $t'$. At $x$ the line $w=0$ is exactly the required scalar line. Smooth pullback for vanishing cycles and duality give constancy, with a uniform shift. This assertion can be checked after taking frames and does not require equivariant choices of $s$.

To identify the restriction at zero, dimensional reduction gives
\[
 Rp_{F!}\varphi_f\simeq i_*\Q_{[Z_m/G]}[-2c],\qquad
 Rp_{F*}\WW\simeq i_*\omega_{[Z_m/G]}
\]
by duality, with the same comparison as in~\eqref{eq:dr} \cite[Theorem A.1, (88) and Section A.2]{D}. The restriction $Rp_{F*}\WW\to o^*\WW$ is an isomorphism by contraction. Indeed positive real dilations in $F$ multiply $f$ by the dilation factor. On the universal cover of the punctured target of $f$ they lift by addition of the real logarithm, compatibly with composition. Thus the nearby-cycle diagram, its vanishing cycles and their duals are conic for these dilations.

We recall the contraction argument since we will use it again below. For a conic complex the extension by zero from the complement of the vertex section has zero ordinary derived pushforward to the base. Locally use polar coordinates, with the proper map from the unit sphere bundle times $[0,\infty)$ collapsing the sphere at radius zero. The extension is the proper image of the exterior product of the restriction on the sphere with the extension by zero of $\Q_{(0,\infty)}$ to $[0,\infty)$. The latter has zero ordinary cohomology by the exact triangle for the endpoint. The same argument works on a closed cone using its link, and on equivariant approximations with an invariant metric for a maximal compact subgroup. The triangle for the vertex section now proves the assertion.

It remains to identify the comparison on the whole family. Pull back the adjunction counit $p_F^*Rp_{F*}\WW\to\WW$ along $\kappa$. Since $p_F\kappa=i\sigma\rho$ under Proposition~\ref{prop:stable}, this gives
\[
 \rho^*\sigma^*\omega_{\Coh_m(S)}\longrightarrow \kappa^*\WW .
\]
At the zero section it is the contraction isomorphism. On each geometric line both sides are constant, so the map is an isomorphism at every stalk. Here $o^*$ and $\sigma^*$ are ordinary inverse images of complexes. No pullback in Borel--Moore homology along a singular closed immersion is needed. This construction uses the local syzygy only to test constancy. The counit is canonical, and adjunction identifies the resulting map on classes with restriction of the original critical class.
\end{proof}

Put~$\kappa^\times=\kappa|_{K_S^\times\times BH}$. Using~\eqref{eq:restriction}, write
\[
 (\kappa^\times)^*v:=(\kappa^\times)^*(\operatorname{res}v)
 \qquad (v\in\HH_{m\rr}).
\]
Each word of dimension~$m\rr$ with at most~$m-1$ additional letters contains a vertex letter. Its flag image is closed by properness of the projection forgetting the flag. At a point of $\kappa^\times$ every subquotient is a sum of copies of one simple, by Lemma~\ref{lem:simple}. None has dimension $e_i$. Restriction off the flag image annihilates the word by proper base change in the Hall correspondence. It follows that
\begin{equation}\label{eq:vanlower}
 (\kappa^\times)^*\big((F_{m-1}\HH)_{m\rr}\big)=0\,.
\end{equation}

\subsection{Detecting the coefficients}\label{sec:coeffsymbols}

Write $\operatorname{ad}(v)(w)=[v,w]$. Choose lifts $y_1,y'_1\in\HH_\rr$ of $\mathsf{T}_0(1),\mathsf{T}_1(1)$ under $\mathcal R_1$, respectively, and put
\begin{equation}\label{eq:unitword}
 y_m=\frac{1}{(m-1)!}(\operatorname{ad} y'_1)^{m-1}y_1 .
\end{equation}
Its class in $\rayalg_m$ is $E_{m,0}(1)$ by~\eqref{eq:liebracket}. We must check nonvanishing even after multiplication by a divisor surviving in $\AS$.

For a smooth open surface $U$ we use the same stack $\Coh_m(U)$ of flat families of length-$m$ sheaves, requiring support finite over the base. Put
\[
 \mathcal B(U)_m=H_*^{\BM}(\Coh_m(U),\Q),\qquad
 \mathsf{T}_n(1)=t^n\cap[\Coh_1(U)]\quad(n\ge0).
\]
In particular $\Coh_m(\mathbb A^2)\simeq[\mathfrak C_m/H]$. Multiplication by the two coordinates gives commuting endomorphisms of the rank-$m$ bundle of sections. Conversely such a pair defines the module, with finite support by the characteristic polynomials of the two endomorphisms.

\begin{lem}\label{lem:freedetect}
Let $\operatorname{pr}_1:K_S^\times\times BH\to K_S^\times$ be projection. The map
\[
 H^*(K_S^\times,\Q)\longrightarrow
 \mathbb H^{*-2}(K_S^\times\times BH,(\kappa^\times)^*\WW),\qquad
 \gamma\longmapsto \operatorname{pr}_1^*\gamma\cup(\kappa^\times)^*y_m
\]
is injective. The shift comes from the stack degrees~$2$ and~$0$ of~$\mathsf{T}_0(1)$ and~$\mathsf{T}_1(1)$, respectively.
\end{lem}
\begin{proof}
We first describe the fiber calculation at $p\in S$. There is a Zariski neighborhood of $p$ isomorphic to an open set in $\mathbb A^2$ sending $p$ to the origin. Indeed $S$ is a product of two projective lines or a blowup of the plane at finitely many points~\cite[p.~4]{CKM}, and the blowup of the affine plane at a point has two affine plane charts. Extension by zero of sheaves with finite support identifies the stacks on these opens with open substacks of the respective sheaf stacks. Restricting the surface product to such an open gives the product of the restrictions. In an exact sequence the support of the middle term is the union of the two other supports, so the extension diagram and the relative Hom complex of~\cite[Section 1.3]{MMSV} restrict to the same diagram and complex on the open. Proper pushforward and the refined pullback commute with this restriction.

On $[\mathfrak C_m/H]$ ordinary restriction of the dualizing complex to the origin $BH$ induces an isomorphism on hypercohomology by simultaneous contraction of both matrices, as in Lemma~\ref{lem:descent}. The preceding open comparison therefore identifies the groups on $\{p\}\times BH$ with $\mathcal B(\mathbb A^2)_m$, taking the restriction of each surface word in the $\mathsf{T}_n(1)$ to the same word on $\mathbb A^2$.

By~\cite[Theorem B and its corollary, (3.4) and Section 7.6]{MMSV}, the affine plane algebra is $U(\wl(\Q))$, with $\mathsf{T}_n(1)$ corresponding to $D_{1,n}(1)$. Here the cohomology is pure and $c_1=s_2=0$. The word~\eqref{eq:unitword} gives $(-1)^{m-1+c_{\rr}\binom m2}D_{m,0}(1)$ after $\Psi_m$ and the preceding fiber identification. Each opposite bracket contributes one minus sign, and the remaining sign is~\eqref{eq:sign}. Indeed $[D_{1,1}(1),D_{a,0}(1)]=aD_{a+1,0}(1)$. It is thus nonzero. Complete this word to a homogeneous basis of $\mathcal B(\mathbb A^2)_m$ by linear combinations of words in the $\mathsf{T}_n(1)$. Take the same expressions on $S$. Their restrictions along $\sigma$ form a basis in the indicated groups for every $p$.

To pass from the fibers to the base, we show that these global classes split the derived direct image into shifts of the constant sheaf. Let $q_S:S\times BH\to S$ be projection. On the plane chart, subtracting the two normalized matrix traces identifies the commuting scheme with the product of $\mathbb A^2$ and the cone of traceless commuting pairs. The scalar pairs form the first factor times the origin. The dualizing complex on this product is an exterior product, and restriction to the open above leaves its stalks there unchanged. Writing $U$ for this chart and $i_0:BH\to[\mathfrak C_m^0/H]$ for its origin, we obtain
\[
 (\sigma^*\omega_{\Coh_m(S)})|_{U\times BH}
 \simeq \Q_U[4]\boxtimes i_0^*\omega_{[\mathfrak C_m^0/H]} .
\] In particular the stalks of $Rq_{S*}$ of this complex are computed by the indicated cohomology on $BH$, and this description persists under pullback to $K_S^\times$. One can equivalently use finite Grassmannian approximations to $BH$ with the stack shifts removed from the approximating spaces. In each fixed degree the calculation stabilizes, since the complex on the atlas is bounded and the cohomology of $BH$ is bounded below and finite in each degree.

Each basis class of degree $d$ defines a map $\Q_S[-d]\to Rq_{S*}\sigma^*\omega_{\Coh_m(S)}$. Their direct sum is an isomorphism on all stalks and hence an isomorphism. The sum is bounded below and finite in each degree. By~\eqref{eq:descend} it gives the same splitting over $K_S^\times$, where the word~\eqref{eq:unitword} spans one summand up to sign. Taking ordinary cohomology proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lie}]
On the repeated family the $i$th vertex bundle is the tensor product of the pullback of $E_i$ and the universal rank-$m$ bundle $V$ on $BH$. Therefore
\[
 (\kappa^\times)^* P_D
 =\sum_i b_i\big(m\pi^*c_1(E_i)+r_i c_1(V)\big)=m\pi^*D .
\]
By~\eqref{eq:gysin} the kernel of $D\mapsto\pi^*D$ on divisors is $\Q c_1(K_S)$. Lemma~\ref{lem:freedetect} and~\eqref{eq:vanlower} give both nonvanishing tests in Lemma~\ref{lem:liereduction}, with vanishing for multiples of $c_1(K_S)$ already given by~\eqref{eq:liederiv}. This proves~\eqref{eq:lieiso}. Uniqueness follows from~\eqref{eq:lierec}. By Theorem~\ref{th:powers} the composite in Lemma~\ref{lem:lieupper} is now an isomorphism. Since both maps are surjective, each is an isomorphism.

For $m\ge2$, the summand of~\eqref{eq:raypbw} with $k_2=1$, $k_1=m-2$ contains the factor $E_{2,0}(1)\ne0$. Every $\sph_{\mathbf a}$ is nonzero. At each vertex the successive exponents $0,\ldots,a_i-1$ give the constant polynomial by~\eqref{eq:alternant}, and multiplying the resulting disjoint blocks gives a nonzero product of arrow differences. This proves strictness for every $\mathbf a$.
\end{proof}

\subsection{Dimensions and changes of presentation}

\begin{cor}\label{cor:rayseries}
With the second subscript denoting polynomial degree, we have
\begin{equation}\label{eq:rayseries}
 \sum_{m,d\ge0}\dim\rayalg_{m,c_\rr m^2-m+d}\,u^m z^d
 =
 \prod_{a\ge1,\,n\ge0}
 \frac{1}{(1-u^a z^{a-1+n})(1-u^a z^{a+n})^{b_2(S)-1}} .
\end{equation}
At every $m\ge2$ the two lowest degrees are $c_\rr m^2-m$ and $c_\rr m^2-m+1$, of dimensions $1$ and $b_2(S)+1$, respectively.
\end{cor}
\begin{proof}
For a homogeneous element~$v\in\rayalg_m$ write~$w(v)=\deg_{\rm pol}(v)-c_\rr m^2+m$. This weight is additive on products by the shift~$2c_\rr kl$ in lengths~$k,l$. A Lie generator with indices $a,n$ and class of degree $2s$ contributes $a-1+n+s$. The ordered monomial basis gives~\eqref{eq:rayseries}. Only $E_{1,0}(1)$ has weight zero. Weight one allows one $E_{1,1}(1)$, one $E_{1,0}$ with divisor coefficient, or one $E_{2,0}(1)$, with the rest of the length supplied by weight-zero factors.
\end{proof}

If $L_m(z)$ denotes the coefficient of $u^m$ in~\eqref{eq:rayseries}, then~\eqref{eq:rayfactor} gives
\[
 \operatorname{Hilb}_z (\grF_m\HH)_{m\rr+\mathbf a}
 =z^{c_\rr m^2-m+m h(\mathbf a)}L_m(z)\operatorname{Hilb}_z(\sph_{\mathbf a}).
\]
The formula holds at each step of Theorem~\ref{th:transport}. After choosing the scalar coordinates of~\eqref{eq:high}, the algebras $\rayalg$ on the two sides of a mutation identify through the same $\wl(\AS)$, with the additive grading just used. Their spherical factors and the exchange signs must still be computed for the respective quivers.
\subsection{The Poisson symbol Lie algebra and its intrinsic structure}\label{sec:intrinsic}

The two indices in~\eqref{eq:liebracket} come from a power of the coordinate and an order of differentiation. On~$\Q[z,z^{-1}]$ take~$D=z\,d/dz$ and form the Lie algebra of differential operators
\begin{equation*}
 \mathfrak D^+=\bigoplus_{a\ge1}z^a\Q[D],\qquad
 O_n\mathfrak D^+=\bigoplus_{a\ge1}z^a\Q[D]_{\le n}\quad(n\ge0),\qquad
 O_{-1}\mathfrak D^+=0\,.
\end{equation*}
Since~$Dz^b=z^b(D+b)$, the commutator is
\begin{equation*}
 [z^aD^n,z^bD^l]=z^{a+b}\big((D+b)^nD^l-(D+a)^lD^n\big)\,.
\end{equation*}
Its order is at most~$n+l-1$. For~$n+l>0$ the coefficient of this order is~$nb-al$. With the induced bracket of order~$-1$, the principal symbols therefore give
\begin{equation*}
 \mathfrak w:=\operatorname{gr}^{O}\mathfrak D^+
 \simeq z\Q[z,\xi],\qquad z^aD^n+O_{n-1}\mathfrak D^+\longmapsto z^a\xi^n\,.
\end{equation*}
This is the positive-length classical symbol algebra for~$W_{1+\infty}$, with no central extension. The filtration degree in~\cite[Section 1.4, (1)--(3)]{DavAff} is~$2n-2$ for differential order~$n$. The order here is independent of the count of additional letters in~$F_\bullet\HH$. In~$\mathfrak w$ the elements~$L_a=z^a\xi$ and~$I_a=z^a$ for~$a\ge1$ satisfy
\begin{equation*}
 [L_a,L_b]=(b-a)L_{a+b},\qquad [L_a,I_b]=bI_{a+b},\qquad [I_a,I_b]=0\,.
\end{equation*}
Thus the positive Witt algebra acts on the positive powers of~$z$ by vector fields.

Put~$V_S=H^2(S,\Q)/\Q c_1(K_S)$, so~$\AS=\Q\oplus V_S$ and~$V_S^2=0$. Write $M_{\rm ab}$ for a vector space $M$ equipped with the zero bracket. Theorem~\ref{th:lie} gives
\begin{equation*}
 \raylie\simeq\mathfrak w\otimes\AS
 \simeq\mathfrak w\ltimes(\mathfrak w\otimes V_S)_{\rm ab},
 \qquad [x,y\otimes v]=[x,y]\otimes v\,.
\end{equation*}
The abelian ideal in the second summand is the direct sum of~$b_2(S)-1$ copies of the adjoint module. Hence the rational Lie algebra with its length and order indices depends only on~$b_2(S)$. For~$\PP^2$ it is~$\mathfrak w$. For both~$\FF_0$ and~$\FF_1$ it is the Takiff algebra~$\mathfrak w\otimes\Q[\epsilon]/(\epsilon^2)$, whereas the primitive generators of the lattices in Corollary~\ref{cor:lattice} have squared norms~$2$ and~$8$, respectively, by Section~\ref{sec:class}.

For a Lie algebra $\mathfrak h$ let $Z(\mathfrak h)=\{v\in\mathfrak h:[v,w]=0\text{ for all }w\in\mathfrak h\}$ denote its center.

\begin{cor}\label{cor:intrinsic}
For any commutative unital~$\Q$-algebra~$A$ set~$\mathfrak h=\wl(A)$ and~$\mathfrak h_{\ge i}=\bigoplus_{a\ge i,\ n\ge0} z^a\xi^n A$ for~$i\ge1$. For~$i,j\ge1$ we have
\begin{equation*}
 [\mathfrak h_{\ge i},\mathfrak h_{\ge j}]=\mathfrak h_{\ge i+j},\qquad
 \mathfrak h/[\mathfrak h,\mathfrak h]\simeq z A[\xi],\qquad
 Z(\mathfrak h)=0\,.
\end{equation*}
The lower central series~$\gamma_1=\mathfrak h$, $\gamma_{k+1}=[\mathfrak h,\gamma_k]$ and the derived series~$\mathfrak h^{(0)}=\mathfrak h$, $\mathfrak h^{(k+1)}=[\mathfrak h^{(k)},\mathfrak h^{(k)}]$ are given by~$\gamma_k=\mathfrak h_{\ge k}$ and~$\mathfrak h^{(k)}=\mathfrak h_{\ge 2^k}$.
\end{cor}
\begin{proof}
Lengths add, and for~$a,b\ge1$, $n\ge0$ and~$\alpha\in A$ we have
\begin{equation*}
 [D_{a,n+1}(\alpha),D_{b,0}(1)]=b(n+1)D_{a+b,n}(\alpha)\,.
\end{equation*}
Taking~$b=j$ gives the reverse inclusion. The abelianization is the length-one space, and induction gives the two series. Commuting with~$D_{1,0}(1)$ forces all positive orders to vanish. On the remaining space the bracket with~$D_{1,1}(1)$ is injective by~\eqref{eq:liebracket}.
\end{proof}
Thus~$\mathfrak h$ is residually nilpotent since~$\bigcap_k\gamma_k=0$, and for~$A\ne0$ no finite term of either series vanishes. Taking~$A=\AS$ recovers the corresponding assertions for~$\raylie$ with abelianization~$\PPi_\rr\simeq\AS[t]$.
\section{Normal forms and spherical corrections}\label{sec:normal}

A relation among symbols lifts to a linear combination of Lie words whose highest filtration component vanishes. To obtain normal forms in the full Hall algebra, we need to control the lower components as well. By projecting just one block of roots to its top layer, we eliminate every positive filtration component in turn. The correction is therefore a sum of vertex words.

Use the ordered basis of symbols in Section~\ref{sec:quotientintro} and the lifts defined by~\eqref{eq:liftrec}. For a length-homogeneous symbol $b\in\wl(\AS)_a$ write $|b|=a$. For a basis symbol $b=D_{a,n}(\alpha)$, the recursions~\eqref{eq:liftrec} and~\eqref{eq:lierec} for the lifts and symbols, respectively, give
\[
 X_b\in\HH_{a\rr},\qquad X_b+(F_{a-1}\HH)_{a\rr}=E_{a,n}(\alpha)\in\rayalg_a.
\]
Extend the assignment linearly and write $[v,w]=v*w-w*v$ in $\HH$.

\begin{main}[Spherical corrections]\label{th:normal}
Under the hypotheses of Theorem~\ref{th:rank}, the ordered products
\[
 X_{b_1}*\cdots*X_{b_j},\qquad b_1\le\cdots\le b_j,\quad j\ge0,
\]
form a basis of $\HH$ both as a right and as a left $\sph$-module. For $s\in\sph_{\mathbf a}$, $b\in\wl(\AS)_k$ and $c\in\wl(\AS)_l$, with $k,l\ge1$, both differences below belong to $\sph$. We extend the formulas by bilinearity.
\begin{equation}\label{eq:spherror}
 \begin{aligned}
 M(s,b)&=s*X_b-(-1)^{|b|h(\mathbf a)} X_b*s,\\
 L(b,c)&=X_b*X_c-X_c*X_b-X_{[b,c]} .
 \end{aligned}
\end{equation}
The bracket is~\eqref{eq:liebracket}. The multiplication table of $\sph$ and the two rules~\eqref{eq:spherror} with their spherical values give defining relations for $\HH$. Given the shuffle polynomials of the length-one lifts, each value can be computed by finite linear algebra in vertex words. The quotient of $\HH$ by the two-sided ideal generated by the vertex classes is $U(\wl(\AS))$.
\end{main}

The filtration alone puts $L(b,c)$ in $F_{|b|+|c|-1}\HH$. The next lemma excludes all intermediate layers. We prove the theorem in Section~\ref{sec:ordering}, including the identification of the vertex quotient. Sections~\ref{sec:defrel}--\ref{sec:expansion} compute a nonzero spherical value of $L$ for the plane.

\subsection{One-sided restriction of a Lie word}

On the tensor algebra~$T'=T_\Q(\HH_\rr)$ define evaluation~$\mu:T'\to\HH^{(\rr)}$ and its projection~$\bar\mu:T'\to\rayalg$ by
\begin{equation*}
 \mu(v_1\cdots v_m)=v_1*\cdots*v_m,\qquad
 \bar\mu(v_1\cdots v_m)=[v_1*\cdots*v_m]\in\rayalg_m\,.
\end{equation*}
Both maps send the empty word to~$1$. Use the multiplicative coproduct~$\Delta'(v)=v\otimes1+1\otimes v$ for~$v\in\HH_\rr$. As in Section~\ref{sec:powers}, subscripts on~$\Delta'(w)$ specify the two word lengths.

For~$0<k<m$ split the roots of~$m\rr$ into blocks~$X,Y$ of sizes~$k\rr,(m-k)\rr$. With~$\iota,D,I_j$ as in Section~\ref{sec:powers}, define
\[
 J_k:R_{m\rr}\longrightarrow
 (R_{k\rr}/I_{k-1}(k\rr))\otimes R_{(m-k)\rr},\qquad
 J_k(p)=[D(X,Y)\iota(p)]\,.
\]
Thus only the first factor is reduced. The polynomial~$N(X,Y)$ below is the numerator in~\eqref{eq:crossN}.

\begin{lem}\label{lem:oneside}
For $w\in T'$ of length $m$ we have
\begin{equation}\label{eq:oneside}
 J_k(\mu(w))=N(X,Y)(\bar\mu\otimes\mu)\bigl(\Delta'(w)_{k,m-k}\bigr).
\end{equation}
If $w$ is a linear combination of iterated Lie brackets and $\bar\mu(w)=0$, then $\mu(w)\in\sph_{m\rr}$.
\end{lem}
\begin{proof}
As in Proposition~\ref{prop:unshuffle}, any letter split across the two blocks contributes spherical pieces by Lemma~\ref{lem:blockres}. For the projection on $X$ to be nonzero, $k$ letters must lie entirely in $X$. These exhaust its roots, so every remaining letter lies entirely in $Y$. Factor the cleared cross terms over pairs of letters in distinct blocks. For each reversed pair the difference from the forward factor is a sum of products of symmetric coefficients on the two letters, with the coefficient on the $X$ letter annihilating $\PPi_\rr$ by Lemma~\ref{lem:reversekernel}. Expanding the other polynomial cross factors in the same sets of variables, one gets a spherical input on $X$ and hence zero after the projection. This argument uses no reduction on $Y$. The forward factors multiply to $N(X,Y)$, leaving precisely the two internal products in~\eqref{eq:oneside}.

A Lie word is primitive, so $J_k(\mu(w))=0$ for every $0<k<m$. We now descend through the filtration, starting with $\mu(w)\in F_{m-1}\HH$ by the hypothesis on $\bar\mu$. If $\mu(w)\in F_k\HH$ with $k>0$, write its class modulo $F_{k-1}\HH$ as a tensor in $\rayalg_k\otimes\sph_{(m-k)\rr}$ by~\eqref{eq:rayfactor}. The proof of that isomorphism shows that $J_k$ kills $F_{k-1}\HH$ and multiplies this tensor by $N(X,Y)$. This multiplication is injective by Lemma~\ref{lem:layerideal} with second index $-1$. The class is therefore zero. Descending to $F_0\HH$ proves the assertion, including the immediate case $m=1$.
\end{proof}

\subsection{Ordering the generators}\label{sec:ordering}

\begin{proof}[Proof of Theorem~\ref{th:normal}]
For a basis symbol~$b=D_{a,n}(\alpha)$ write~$E_b=E_{a,n}(\alpha)$. By~\eqref{eq:liftrec} each~$X_b$ is a Lie word up to a rational scalar, with top class~$E_b$. The expression defining $L(b,c)$ is a linear combination of Lie words of the same length whose top class vanishes by Theorem~\ref{th:lie}. Lemma~\ref{lem:oneside} puts it in $\sph$.

To obtain the mixed relation for a lift of length one, move the lift past each letter of a vertex word using Theorem~\ref{th:mixed}. We extend this relation to all Lie words by induction on their length. Fix~$s\in\sph_{\mathbf a}$ and put~$\epsilon_j=(-1)^{j h(\mathbf a)}$. If $U,V$ are Lie words of lengths $i,j$, write $s*U=\epsilon_i U*s+s_U$ and $s*V=\epsilon_j V*s+s_V$ where~$s_U\in\sph_{\mathbf a+i\rr}$ and~$s_V\in\sph_{\mathbf a+j\rr}$. Then
\[
 s*[U,V]-\epsilon_{i+j}[U,V]*s
 =(s_U*V-\epsilon_j V*s_U)-(s_V*U-\epsilon_i U*s_V).
\]
Since $h(\rr)=2c_\rr$ is even, replacing $\mathbf a$ by $\mathbf a+i\rr$ or $\mathbf a+j\rr$ leaves the signs unchanged. By induction, both parenthesized differences are spherical.

Fix a homogeneous $\Q$-basis of $\sph$. Ordered products followed by one such basis element give a $\Q$-basis in the associated graded by~\eqref{eq:rayfactor}, Theorem~\ref{th:lie} and the ordered monomial basis of the enveloping algebra. The same holds on the left by the exchange sign. In a fixed dimension vector the filtration has finite length. Successive subtraction of the top class proves spanning in $\HH$, and taking the largest filtration index in a relation proves independence. This gives both module assertions.

It remains to prove that the proposed relations suffice. Consider the unital algebra generated by a copy of $\sph$ and formal letters $X_b$, imposing~\eqref{eq:spherror} with the indicated values in that copy. Move spherical coefficients to the right and interchange adjacent inverted letters. Each spherical error strictly lowers the total Lie length, meaning the sum of the $|b|$. The bracket term preserves this sum and reduces the number of Lie letters. With both counts fixed, a move of a spherical coefficient decreases the number of pairs with a coefficient to the left of a Lie letter. A swap of Lie letters leaves this count fixed and removes an inversion. Combining adjacent spherical coefficients increases none of these counts and reduces the number of coefficients. The lexicographic order on the five counts therefore gives a terminating reduction to ordered products. Their images in $\HH$ are independent, so the relations suffice.

To compare the vertex quotient with the top layers, write $\Pi:\HH\twoheadrightarrow\HH/\mathfrak v$ for the quotient map and define $\Pi_{\rm top}:\HH\to\rayalg$ on $v\in\HH_{\mathbf d}$ by
\begin{equation*}
 \Pi_{\rm top}(v)=
 \begin{cases}
 v+(F_{m-1}\HH)_{m\rr}\in\rayalg_m & \text{if }\mathbf d=m\rr,\quad m\ge0,\\
 0 & \text{if }\mathbf d\notin\mathbb N\rr.
 \end{cases}
\end{equation*}
On the rank ray the product in $\rayalg$ makes this projection multiplicative. If two dimensions off the ray add to $m\rr$, their words together contain a vertex letter and hence have filtration at most $m-1$. All remaining products off the ray have zero image. Thus $\Pi_{\rm top}$ is a surjective algebra map. It kills every vertex class. Conversely, by Theorem~\ref{th:gen} every word off the ray contains a vertex letter, as does every word of dimension $m\rr$ with at most $m-1$ additional letters. In dimension zero the map is the identity. Hence
\[
 \ker\Pi_{\rm top}=\mathfrak v,\qquad
 \overline\Pi_{\rm top}:\HH/\mathfrak v\xrightarrow{\ \sim\ }\rayalg,
 \qquad \overline\Pi_{\rm top}\circ\Pi=\Pi_{\rm top}.
\]
Theorem~\ref{th:lie} now identifies the target with $U(\wl(\AS))$.
\end{proof}

A right $\rayalg$-coaction on $\HH$ is a linear map $\nu:\HH\to\HH\otimes\rayalg$ satisfying
\[
 (\nu\otimes\mathrm{id})\nu=(\mathrm{id}\otimes\Delta)\nu,\qquad
 (\mathrm{id}\otimes\varepsilon_{\rayalg})\nu=\mathrm{id}_{\HH}.
\]
The following coaction recovers both the filtration and the spherical subalgebra.

\begin{cor}\label{cor:coaction}
Give $\HH\otimes\rayalg$ the product
\[
 (x\otimes b)(y\otimes c)=(-1)^{k h(\mathbf d)}(x*y)\otimes(b*c)
 \quad (b\in\rayalg_k,\ y\in\HH_{\mathbf d}).
\]
There is a right coaction $\nu:\HH\to\HH\otimes\rayalg$ which is an algebra map for this product, defined by
\[
 \nu(s)=s\otimes1\quad(s\in\sph),\qquad
 \nu(X_b)=X_b\otimes 1+1\otimes E_b ,
\]
where~$E_b$ is the image of~$b$ in~\eqref{eq:lieiso}. Its coinvariants are~$\{v\in\HH:\nu(v)=v\otimes1\}=\sph$ and
$F_m\HH=\nu^{-1}(\HH\otimes\bigoplus_{j\le m}\rayalg_j)$.
\end{cor}
\begin{proof}
The sign cancels the cross terms of the mixed rule. The Lie rule uses $h(\rr)$ even and $[E_b,E_c]=E_{[b,c]}$, leaving each spherical correction tensored with $1$. Thus Theorem~\ref{th:normal} gives the algebra map. Coassociativity and the counit follow on generators from primitivity. Indeed the triple product uses the same signs for each crossing, since $h$ and length are additive and $h$ is even on the ray. On a product with a spherical coefficient on the left, the highest length on the right of the coaction occurs by sending all Lie letters to the right. The resulting tensors are independent for the ordered basis by Theorem~\ref{th:lie}. This identifies the filtration, including the coinvariants at length zero.
\end{proof}

\subsection{Computing the relations}

For a fixed dimension vector $\mathbf d$ and polynomial degree $d$, list the vertex sequences $i_1,\ldots,i_N$ of multiplicities~$\mathbf d$, with~$N=|\mathbf d|$. If $a_{ij}$ is the number of arrows $i\to j$, list all nonnegative exponents $v_j$ satisfying
\[
 \sum_j v_j=d-\sum_{p<q}\big(a_{i_p i_q}-\mathbf 1_{i_p=i_q}\big).
\]
These are finite lists, possibly empty. By~\eqref{eq:ordinary} their word polynomials span the required spherical component. Write the polynomials as columns in the monomial basis. Process the columns in any fixed order, retaining each column that increases the rank. This computes a basis and, by expanding products, the multiplication table degree by degree.

For the remaining generators choose divisor representatives~$D$ of a basis modulo the canonical class. With the coefficients of Section~\ref{sec:degree}, one choice of lifts in shuffle coordinates is
\begin{equation*}
 X_{D_{1,n}(1)}=P_1^n q_T,\qquad X_{D_{1,n}(\bar D)}=P_1^nP_D q_T
\end{equation*}
by~\eqref{eq:scalar} and Theorem~\ref{th:rank}. Compute the higher lifts by~\eqref{eq:liftrec} using the shuffle commutator. The two sides of each difference in~\eqref{eq:spherror} have matching component degrees, since $B_Q\rr=0$ and the length shift is $2c_\rr kl$. Compute the difference by~\eqref{eq:ordinary} and solve in the retained spherical columns. Theorem~\ref{th:normal} guarantees a solution, and linear independence makes it unique. This procedure uses only vertex words in the correction step, regardless of the two Lie lengths.
\section{Why the vertex quotient does not split}\label{sec:extension}

The ordered lifts of Theorem~\ref{th:normal} give a section compatible with the coaction. We ask whether any choice of lifts can give a multiplicative section. We give two obstructions. A recurrence forced by the shuffle kernel rules out even sections that mix dimension vectors. For lifts in the rank vector itself, the surface Hall algebra detects a whole family of quadratic relations that fail after lifting.

We identify $\HH/\mathfrak v$ with $\rayalg$ by the isomorphism $\overline\Pi_{\rm top}$ proved in Theorem~\ref{th:normal}. Under this identification the quotient map $\Pi$ is $\Pi_{\rm top}$. In dimension $m\rr$ it is reduction modulo $(F_{m-1}\HH)_{m\rr}$, and it vanishes in all other dimensions. Identify $\rayalg=U(\wl(\AS))$ by~\eqref{eq:exactideal} and put $p_n=p_n(1)$.

\begin{main}[Nonsplitting]\label{th:nosplit}
Under the hypotheses of Theorem~\ref{th:rank}, there is no Lie map $\wl(\AS)\to\HH$ whose composite with $\Pi$ is the canonical inclusion. In particular $\Pi$ has no algebra section, even without any grading or filtration condition.

More generally, let $Q$ be any finite quiver, possibly with loops, and give $\Sh(Q)$ the commutator bracket of~\eqref{eq:ordinary}. For every Lie map $\phi:\wl(\AS)\to\Sh(Q)$ and every component projection $\operatorname{pr}_{\mathbf d}:\Sh(Q)\to R_{\mathbf d}$ we have
\[
 \dim_\Q\operatorname{pr}_{\mathbf d}\phi\bigl([\wl(\AS),\wl(\AS)]\bigr)<\infty .
\]

Returning to the hypotheses of Theorem~\ref{th:rank}, let $Y_n\in\HH_\rr$ be any lifts of $p_n$. The products $Y_i*Y_j$ for all ordered pairs $i,j\ge0$ are linearly independent in $\HH_{2\rr}$.
\end{main}

For example, $[p_1,p_2]+[p_3,p_0]/3=0$, yet this relation fails on every choice of lifts in dimension $\rr$. In Section~\ref{sec:shuffleobstruction} we use a finite-rank Hankel matrix to obstruct arbitrary sections. In Section~\ref{sec:unitobstruction} the diagonal term in the surface Hall relations detects every quadratic defect among the unit-decorated letters.

\subsection{Derivations and the change of lifts}

For the surface quiver, extend the sign exponent~$h$ of Theorem~\ref{th:mixed} linearly to~$\mathbb Z^{Q_0}$. Choose a linear form~$\ell:\mathbb Z^{Q_0}\to\mathbb Z$ with~$\ell(\rr)=1$ by~\eqref{eq:primitive}. For~$x\in\HH_{\mathbf a}$ and~$y\in\HH_{\mathbf d}$ put
\[
 x\circ y=(-1)^{\ell(\mathbf a)h(\mathbf d)}x*y\,.
\]
The exponent is bilinear, so this product is associative. It agrees with $*$ on the rank ray since $h(\rr)=2c_\rr$. Write $\HH^\circ,\sph^\circ$ for the resulting algebras. The map~$\Pi$ remains an algebra map. In formulas involving $b,c\in\wl(\AS)$ use homogeneous symbols and extend linearly, writing $X_b$ for the lifts in Theorem~\ref{th:normal}. Write~$\Delta,\varepsilon_{\rayalg}$ for the coproduct and counit of~$\rayalg$ from Section~\ref{sec:powers}. Define the ordered lift~$j:\rayalg\to\HH^\circ$ on the ordered monomial basis by
\begin{equation*}
 j(E_{b_1}*\cdots*E_{b_t})=X_{b_1}\circ\cdots\circ X_{b_t}
 \qquad(b_1\le\cdots\le b_t),\qquad j(1)=1\,.
\end{equation*}
For linear maps~$f,g:\rayalg\to\HH^\circ$ write~$f\diamond g=m_\circ(f\otimes g)\Delta$, where~$m_\circ(x\otimes y)=x\circ y$. The convolution unit is~$e(v)=\varepsilon_{\rayalg}(v)1$.

\begin{prop}\label{prop:curvature}
Write $[x,y]_\circ=x\circ y-y\circ x$ and $\ad_\circ(x)(y)=[x,y]_\circ$. Put $\delta_b(s)=[X_b,s]_\circ$ on $\sph^\circ$ and $\Omega(b,c)=[X_b,X_c]_\circ-X_{[b,c]}$. Then $\delta_b$ is a derivation of $\sph^\circ$ and $\Omega$ is alternating with values in $\sph^\circ$. For $b,c,d\in\wl(\AS)$ they satisfy
\begin{equation}\label{eq:curvature}
 [\delta_b,\delta_c]-\delta_{[b,c]}=\ad_\circ\Omega(b,c),\qquad
 \sum_{\rm cyc}\big(\delta_b\Omega(c,d)-\Omega([b,c],d)\big)=0 .
\end{equation}
Here the sum runs over cyclic permutations of $(b,c,d)$. Under a linear change $X'_b=X_b+u_b$ with $u_b\in\sph_{|b|\rr}$ one has
\[
 \delta'_b=\delta_b+\ad_\circ u_b,\qquad
 \Omega'(b,c)=\Omega(b,c)+\delta_b u_c-\delta_c u_b+[u_b,u_c]_\circ-u_{[b,c]} .
\]
The map~$\nu$ of Corollary~\ref{cor:coaction} is an algebra coaction on~$\HH^\circ$ for the ordinary tensor product. The ordered lift~$j$ is convolution-invertible and satisfies~$\nu j=(j\otimes\mathrm{id})\Delta$.
\end{prop}
\begin{proof}
By~\eqref{eq:spherror} we have~$\delta_b(s)=-M(s,b)$ and~$\Omega(b,c)=L(b,c)$. The derivation rule, the two Jacobi identities and expansion after substitution give the stated formulas. Consider terms of~$\nu(x)$ and~$\nu(y)$ with right lengths~$k,l$, respectively. The sign exponent for multiplying their left factors satisfies
\begin{equation*}
 \ell(\mathbf a-k\rr)h(\mathbf d-l\rr)
 \equiv\ell(\mathbf a)h(\mathbf d)+k h(\mathbf d)\pmod 2\,.
\end{equation*}
The last term supplies the crossing sign of Corollary~\ref{cor:coaction}, proving multiplicativity for the ordinary tensor product. On an ordered monomial the coproduct chooses two ordered subwords. Lifting the first subword gives exactly the coaction on the lifted monomial. Since~$(e-j)(1)=0$, the convolution inverse on~$\rayalg_m$ is~$\sum_{r=0}^m(e-j)^{\diamond r}$, with zeroth power~$e$. Higher powers vanish because each factor must receive positive length to give a nonzero contribution.
\end{proof}

Thus $\HH^\circ$ is a cleft extension of $\sph^\circ$ by $\rayalg$, in the sense of the last assertion and the coinvariant calculation in Corollary~\ref{cor:coaction}. The identities~\eqref{eq:curvature} describe the failure of the derivations to act by a Lie representation. The next argument shows in particular that the displayed change of lifts can never make $\Omega$ vanish.

\subsection{A restriction on Lie maps to shuffle}\label{sec:shuffleobstruction}

Fix the output dimension vector of a proposed Lie lift. Only finitely many partitions of its roots occur in the shuffle product, even if the lift mixes dimension vectors. These partitions impose a recurrence on the projected brackets. The essential step is to show that the coefficients of the recurrence lie in $\Q$. It then follows that the projected brackets span a finite-dimensional rational vector space.

Let $N\ge0$, $F=\Q(x_1,\ldots,x_N)$ and $k_j=\Q(x_1,\ldots,\widehat{x_j},\ldots,x_N)$. For sequences~$u,v$ write~$u\otimes v=(u_i v_j)_{i,j\ge0}$ for their external product and~$(Tu)_i=u_{i+1}$ for the left shift.

\begin{lem}\label{lem:hankel}
Suppose the Hankel matrix $H=(g_{i+j})_{i,j\ge0}$ of elements of $F$ has finite rank. Suppose for each $1\le j\le N$ it can be written as a finite sum of external products of sequences over $F$, each product having at least one sequence over $k_j$. Then the $g_n$ satisfy a fixed monic linear recurrence~$g_{n+r}+\sum_{i=0}^{r-1}c_i g_{n+i}=0$ for~$n\ge0$, with~$c_i\in\Q$.
\end{lem}
\begin{proof}
Let $V$ be the column space over $F$, also the row space by symmetry. It is finite-dimensional and stable under the left shift $T$ of sequences. The matrix defines a tensor of full rank in $V\otimes_F V$. To see this, choose a basis of columns and expand all columns in that basis. Solving on an invertible finite minor expresses the coefficient sequences as linear combinations of rows. Finite sums of external products embed into matrices by this same finite-minor argument. The Hankel identity gives
\[
 (T\otimes1-1\otimes T)H=0 .
\]

Pass to an algebraic closure $\overline F$ and split $V_{\overline F}$ into generalized eigenspaces $V_\lambda$. The tensor has components only in $V_\lambda\otimes V_\lambda$, since on a pair of distinct eigenvalues the difference operator is a nonzero scalar plus a nilpotent. Each nonempty block has full rank.

Fix a root index $j$ with $1\le j\le N$. In the space of all sequences over $\overline F$, let $W$ consist of sequences whose entries span a finite-dimensional $k_j$-space. This is a shift-stable $\overline F$-vector subspace, since multiplying all entries by one scalar preserves the dimension bound. The tensor maps to zero upon quotienting both slots by $W$. Suppose $\lambda$ is transcendental over $k_j$. Then $V_\lambda\cap W=0$, since a nonzero intersection would contain an eigenvector, necessarily $(c\lambda^n)_{n\ge0}$ for $c\ne0$, which has infinitely many linearly independent entries over $k_j$. The different generalized eigenspaces remain separate in the quotient, by the polynomial projections for the shift on $V_{\overline F}$. Consequently the full-rank block at $\lambda$ would have nonzero image in the quotient. This contradiction proves that every eigenvalue is algebraic over $k_j$.

The characteristic polynomial of $T|_V$ is defined over $F$. Its coefficients are algebraic over $k_j$ and thus belong to $k_j$, since $F=k_j(x_j)$ is purely transcendental. Intersecting over all $j$ gives $\Q$. Cayley--Hamilton on the first column gives the recurrence. For $N=0$ the coefficient field is already $\Q$.
\end{proof}

\begin{proof}[Proof of the first two assertions of Theorem~\ref{th:nosplit}]
Let~$\phi:\wl(\AS)\to\Sh(Q)$ be a Lie map for any finite quiver~$Q$. Fix~$\mathbf d$, $a\ge2$ and~$\alpha\in\AS$. With~$\operatorname{pr}_{\mathbf d}:\Sh(Q)\to R_{\mathbf d}$ the component projection, put~$g_n=\operatorname{pr}_{\mathbf d}\phi(D_{a,n}(\alpha))$. By~\eqref{eq:liebracket},
\begin{align*}
 aD_{a,i+j}(\alpha)
 ={}&[D_{1,i+1}(1),D_{a-1,j}(\alpha)]\\
    &-[D_{1,i}(1),D_{a-1,j+1}(\alpha)] .
\end{align*}
Apply $\phi$, project to $\mathbf d$ and expand the two brackets by~\eqref{eq:ordinary}. There are only finitely many ways to split these roots between two inputs, independently of $i,j$. Each summand is a fixed rational kernel times a function of $i$ on one set of roots times a function of $j$ on the complementary set. For any distinguished root absorb the kernel into the slot containing it. The other sequence omits that root. Lemma~\ref{lem:hankel} applies to the field of the individual roots, so the $g_n$ span a finite-dimensional rational space.

The derived Lie algebra consists of the lengths $a\ge2$ by Corollary~\ref{cor:intrinsic}. Only $a\le|\mathbf d|$ can contribute. Indeed by~\eqref{eq:lierec} each symbol of length $a$ is a linear combination of brackets of $a$ letters, and any occurrence of a scalar component in such a bracket gives zero. There are only finitely many basis decorations. This proves the dimension assertion.

A Lie lift into $\HH$ would give such a map by Theorem~\ref{th:full}. At $\mathbf d=2\rr$ the projection of its length-two images onto $\rayalg_2$ must contain all $E_{2,n}(1)$, which are independent by Theorem~\ref{th:lie}. This is impossible. Restricting any algebra section to the Lie generators would give a Lie lift. The same proof applies to the quotient on the rank ray alone.
\end{proof}

\subsection{No quadratic relation on lifts of the unit modes}\label{sec:unitobstruction}

Put~$H_S=H^*(S,\Q)$, $\kappa_S=c_1(TS)$ and~$\eta=[\mathrm{pt}]\in H^4(S,\Q)$. Thus~$I=\Q\kappa_S\oplus\Q\eta$. As in Section~\ref{sec:symbols}, let~$s_2=\kappa_S^2-c_2(TS)$ and let~$\Delta:S\hookrightarrow S\times S$ now denote the diagonal. In~$\mathcal B(S)$ use juxtaposition for the quotient-first product of Section~\ref{sec:product}, so~$[u,v]=uv-vu$ and~$\{u,v\}_+=uv+vu$. For~$\tau=\sum_\nu\alpha_\nu\otimes\beta_\nu\in H_S^{\otimes2}$ put
\[
 A_{ij}(\tau)=\sum_\nu\{\mathsf{T}_i(\alpha_\nu),\mathsf{T}_j(\beta_\nu)\}_+ .
\]
Let~$U\subseteq\mathcal B(S)_2$ be the span of~$[\mathsf{T}_i(\alpha),\mathsf{T}_j(\beta)]$ for~$i,j\ge0$ and~$\alpha,\beta\in H_S$ with at least one of~$\alpha,\beta$ in~$I$.

\begin{lem}\label{lem:quadraticdefect}
In the vector space quotient $\mathcal B(S)_2/U$, the elements $C_{i,j}(1,1)$ from~\eqref{eq:positive} evaluated at $Y_n(1)=\mathsf{T}_n(1)$ are linearly independent for $0\le i\le j$.
\end{lem}
\begin{proof}
By~\cite[Definition 3.1(e),(f)]{MMSV} decorations in a bracket may be combined on one input. In the notation of that paper the third difference with combined decoration $\gamma$ equals
\[
 [\mathsf{T}_i(1),\mathsf{T}_{j+1}(s_2\gamma)]-[\mathsf{T}_{i+1}(1),\mathsf{T}_j(s_2\gamma)]
 -A_{ij}(\Delta_*(\kappa_S\gamma)),
\]
where the tensor is viewed in~$H_S^{\otimes2}$ by K\"unneth. For~$\gamma\in I$ the first two terms vanish and the remaining tensor is a multiple of $\eta\otimes\eta$. Thus modulo the span of the $A_{ij}(\eta\otimes\eta)$, the sequence
\[
 b_i=[\mathsf{T}_i(\gamma),\mathsf{T}_{N-i}(1)]\qquad (0\le i\le N)
\]
has vanishing third differences. It is antisymmetric about $N/2$ by (e). Quadratic interpolation then gives $b_i=(2i/N-1)b_N$ for $N>0$, also directly for $N=1,2$. For $N=0$ the bracket vanishes. Consequently $U$ lies in the span of these point-pair anticommutators and the endpoint brackets $[\mathsf{T}_N(\gamma),\mathsf{T}_0(1)]$, $N>0$, $\gamma=\kappa_S,\eta$.

For $\gamma=1$ the two $s_2$ terms belong to $U$, and
\[
 \Delta_*(\kappa_S)=\kappa_S\otimes\eta+\eta\otimes\kappa_S
\]
by the intersection pairing. In the order filtration~\eqref{eq:order} the endpoint brackets have symbols $ND_{2,N-1}(\gamma)$. The anticommutators have symbols twice the corresponding products of length-one symbols. Taking $i\le j$ in each family, the point pairs and the mixed $\kappa_S,\eta$ pairs have disjoint monomials from each other and from all endpoints in the symmetric algebra. Here $\kappa_S\ne0$ and we may include it in a basis of $H^2(S)$. These symbols are linearly independent at each order. Taking the largest order in any finite dependence proves the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:nosplit}]
Let~$Y_n\in\HH_\rr$ be arbitrary lifts with~$\Pi(Y_n)=p_n(1)$. A relation~$\sum_{i,j}d_{ij}Y_i*Y_j=0$ with finitely many nonzero~$d_{ij}\in\Q$ projects to one among the~$p_n=p_n(1)$. The PBW decomposition of Theorem~\ref{th:powers} forces~$d_{ij}+d_{ji}=0$. Encode a bracket $[Y_i,Y_j]$ by the antisymmetric polynomial $x^i y^j-x^j y^i$. By~\eqref{eq:liebracket} projection sends a polynomial~$f$ to~$(\partial_x f)(t,t)$, with~$t^k$ representing~$E_{2,k}(1)$. Thus the remaining possible relations are precisely the antisymmetric polynomials divisible by $(y-x)^3$. Indeed division by $y-x$ leaves a symmetric polynomial vanishing on the diagonal, which is itself divisible by $(y-x)^2$. A basis of this kernel, up to nonzero scalars, is
\[
 (y-x)^3(x^i y^j+x^j y^i),\qquad i\le j .
\]
These polynomials represent the third differences $C_{i,j}(1,1)$.

Under $\mathcal R_1$, each $Y_n$ differs from $\mathsf{T}_n(1)$ only by terms decorated in $I$, by Theorem~\ref{th:rank}. Applying $\mathcal R_2$ to the proposed relation therefore gives the same linear combination of surface third differences up to a common minus sign from the opposite product and terms in $U$. Lemma~\ref{lem:quadraticdefect} forces all coefficients to vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quotient}]
Compose the isomorphism of Theorem~\ref{th:lie} with the inverse of $\overline\Pi_{\rm top}$ from Theorem~\ref{th:normal}. The composite
\[
 U(\wl(\AS))\xrightarrow{\ \sim\ }\rayalg
 \xrightarrow{\ \overline\Pi_{\rm top}^{-1}\ }\HH/\mathfrak v
\]
sends $D_{1,n}(\alpha)$ to $p_n(\alpha)$. Theorem~\ref{th:normal} gives both module bases for the lifts~\eqref{eq:liftrec}. Any algebra section of $\Pi$ would restrict to a Lie lift of the symbols, contrary to Theorem~\ref{th:nosplit}.
\end{proof}
\subsection{The centralizer and the outer action}

The action on the sign-twisted spherical algebra by outer derivations is faithful and admits no Lie algebra lift to derivations. The key point is that the spherical algebra has scalar centralizer. To prove this, we vary the mode of a single vertex letter and use Vandermonde inversion to separate its possible positions in the shuffle product.

\begin{lem}\label{lem:vertexmodes}
Let~$Q$ be a finite quiver, $i\in Q_0$, $\mathbf d\in\mathbb N^{Q_0}$ and~$0\ne p\in R_{\mathbf d}$. Suppose~$d_j>0$ and~$a_{ij}\ne a_{ji}$ for some~$j\ne i$. For every~$\epsilon\in\Q^\times$ and integer~$k_0\ge0$ there is a~$k\in\{k_0,\ldots,k_0+d_i\}$ such that
\begin{equation*}
 e_{i,k}\star_Q p-\epsilon\,p\star_Q e_{i,k}\ne0\,.
\end{equation*}
\end{lem}
\begin{proof}
Write~$K(X,Y)$ for the fraction in~\eqref{eq:ordinary}. Let~$y$ run over the~$d_i+1$ output roots of color~$i$, writing~$y$ also for the singleton block of that color and~$X_y$ for its complement. If all the differences vanish, then
\begin{equation*}
 \sum_y y^{k-k_0}\,y^{k_0}p(X_y)
 \bigl(K(y,X_y)-\epsilon K(X_y,y)\bigr)=0
 \qquad(k_0\le k\le k_0+d_i)\,.
\end{equation*}
Over the rational function field of the labeled roots the Vandermonde matrix is invertible and every~$y^{k_0}p(X_y)$ is nonzero. Thus~$K(y,X_y)=\epsilon K(X_y,y)$ for each~$y$. The orders at~$y=x_{j1}$ are~$a_{ij}$ and~$a_{ji}$, respectively, a contradiction.
\end{proof}

For a subalgebra~$B\subseteq A$ write~$C_A(B)=\{x\in A:xs=sx\text{ for all }s\in B\}$ and~$Z(A)=C_A(A)$. On~$\sph^\circ$ let~$\operatorname{Der}(\sph^\circ)$ be the Lie algebra of~$\Q$-linear derivations with the commutator bracket. Its ideal of inner derivations is~$\ad_\circ(\sph^\circ)=\{s\mapsto[u,s]_\circ:u\in\sph^\circ\}$.

\begin{cor}\label{cor:outer}
Under the hypotheses of Theorem~\ref{th:rank}, for~$(A,B)=(\HH,\sph)$ or~$(\HH^\circ,\sph^\circ)$ one has
\begin{equation*}
 C_A(B)=Z(A)=Z(B)=\Q 1\,.
\end{equation*}
The Lie homomorphism
\begin{equation*}
 \wl(\AS)\longrightarrow
 \operatorname{Der}(\sph^\circ)/\ad_\circ(\sph^\circ),\qquad
 b\longmapsto[\delta_b]
\end{equation*}
is injective and admits no Lie lift to~$\operatorname{Der}(\sph^\circ)$.
\end{cor}
\begin{proof}
Every row of~$B_Q$ is nonzero. Indeed the vectors in Proposition~\ref{prop:directions} are nonzero and span the plane by~\eqref{eq:angular} and~$\rank B_Q=2$ from Corollary~\ref{cor:highann}. Commutation with the vertex powers holds separately in each dimension vector. For a nonzero component of dimension~$\mathbf d\ne0$, choose~$j$ with~$d_j>0$ and then~$i$ with~$a_{ij}\ne a_{ji}$. In the shuffle realization of Theorem~\ref{th:full}, commutation contradicts Lemma~\ref{lem:vertexmodes}, with~$\epsilon=1$ for~$*$ and~$\epsilon=(-1)^{\ell(\mathbf d)h(e_i)-\ell(e_i)h(\mathbf d)}$ for~$\circ$. This proves all three equalities.

By~\eqref{eq:curvature} the displayed map preserves brackets. If~$\delta_b=\ad_\circ u$ for~$u\in\sph^\circ$, then~$X_b-u$ centralizes~$\sph^\circ$. Applying~$\Pi$ shows that~$b$ is scalar in~$U(\wl(\AS))$, hence zero by positive length.

Suppose the outer action admits a Lie lift and write the lift as~$b\mapsto\delta_b+\ad_\circ u_b$. The elements~$u_b\in\sph^\circ$ can be chosen linearly with zero component in dimension zero, since the kernel of~$\ad_\circ$ on~$\sph^\circ$ is exactly~$\Q 1$. Put~$V_b=X_b+u_b$. For all~$b,c\in\wl(\AS)$ the difference~$[V_b,V_c]_\circ-V_{[b,c]}$ centralizes~$\sph^\circ$ by the Lie property. It has zero scalar component, so it vanishes. Since~$\Pi(V_b)=b$, this gives a Lie section into~$\HH^\circ$.

The fixed-dimension argument of Theorem~\ref{th:nosplit} applies to~$\circ$ as well. For each decomposition of the output roots the twist multiplies the kernel by a sign independent of the two mode indices. Thus the same external products satisfy Lemma~\ref{lem:hankel}, and the projected derived image in dimension~$2\rr$ is finite-dimensional. Its image under~$\Pi$ would contain all the independent~$E_{2,n}(1)$ for~$n\ge0$, which is impossible.
\end{proof}

In particular, since all~$r_j>0$, Lemma~\ref{lem:vertexmodes} gives the following test for every~$0\ne Y\in\HH_\rr$ and every~$i\in Q_0$. Among any~$r_i+1$ consecutive nonnegative modes there is a~$k$ with
\begin{equation}\label{eq:nonzeromixed}
 e_{i,k}*Y-(-1)^{h(e_i)}Y*e_{i,k}\ne0\,.
\end{equation}
\section{The relations among vertex classes}\label{sec:vertexrel}

The normal form of Theorem~\ref{th:normal} uses lifts in every length and computes the corrections one at a time. We now seek a presentation on the minimal generators of Theorem~\ref{th:gen}. We begin with the vertex letters. A single polynomial multiplier in each dimension recovers all their relations from the quadratic ones, and directed cycles determine where the quadratics alone fail. In the next section we bound the number of additional letters in the remaining relations and compute their corrections recursively.

Throughout this section let $Q$ be any finite quiver, now allowing loops. We work in the ordinary shuffle algebra~\eqref{eq:ordinary}. Its spherical subalgebra and its components are
\[
 \sph=\langle x_i^n\in R_{e_i}:i\in Q_0,\ n\ge0\rangle_{\star_Q},
 \qquad \sph_{\mathbf d}=\sph\cap R_{\mathbf d}.
\]
In the free algebra $\mathcal T$ the symbol $e_{i,n}$ denotes a formal letter, corresponding to $u_{i,n}$ in the introduction. Its evaluation is the vertex power $x_i^n$. Define the evaluation map and the ideal generated by its quadratic relations by
\[
 \begin{gathered}
 \mathcal T=\Q\langle e_{i,n}:i\in Q_0,\ n\ge0\rangle,\qquad
 \rho_{\rm vert}:\mathcal T\twoheadrightarrow\sph,\quad e_{i,n}\longmapsto x_i^n\in R_{e_i},\\
 \deg_{\rm dim} e_{i,n}=e_i,\qquad
 \mathcal T=\bigoplus_{\mathbf d\in\mathbb N^{Q_0}}\mathcal T_{\mathbf d},\\
 \mathcal K=\left\langle \ker\rho_{\rm vert}\cap\bigoplus_{|\mathbf d|=2}\mathcal T_{\mathbf d}\right\rangle_{\rm two\text{-}sided},
 \qquad \mathcal K_{\mathbf d}=\mathcal K\cap\mathcal T_{\mathbf d}.
 \end{gathered}
\]
The quadratic relations are written out in~\eqref{eq:pairprimitive}. For each fixed $\mathbf d$ we use the following labels, polynomial ring and permutation group throughout this section.
\[
 \Lambda=\{(i,u):i\in Q_0,\ 1\le u\le d_i\},\quad
 P=\Q[x_{iu}:(i,u)\in\Lambda],\quad G=\prod_i\mathfrak S_{d_i},\quad R=P^G=R_{\mathbf d}.
\]
Here $\sigma=(\sigma_i)_i\in G$ acts by $(i,u)\mapsto(i,\sigma_i(u))$ on labels and variable indices. Thus a complex point of $\operatorname{Spec}R$ is a tuple of root multisets, one per vertex. Explicitly,
\[
 (\operatorname{Spec}R)(\C)=\C^\Lambda/G
 =\prod_{i\in Q_0}\bigl(\C^{d_i}/\mathfrak S_{d_i}\bigr),
 \qquad \xi=[(\xi_{iu})_{(i,u)\in\Lambda}].
\]
Put $N=|\mathbf d|$, take all sequences $\mathbf i=(i_1,\ldots,i_N)$ with $\sum_s e_{i_s}=\mathbf d$ and put $u_s=\#\{t\le s:i_t=i_s\}$. As vector spaces we have
\[
 \mathcal T_{\mathbf d}\simeq\bigoplus_{\mathbf i}P\,[\mathbf i],
 \quad e_{i_1,k_1}\cdots e_{i_N,k_N}\longmapsto
 \left(\prod_{s=1}^N x_{i_s,u_s}^{k_s}\right)[\mathbf i].
\]
Here $[\mathbf i]$ is the word with every exponent zero. The ring $R_{\mathbf d}$ acts by multiplication on each summand. Put $a_{ij}=\#\{a:i\to j\}$ and write $\Gamma_Q$ for the directed graph on $Q_0$ with $i\to j$ exactly when $a_{ij}>a_{ji}$.

Give a vertex word its formal shuffle degree
\[
 \deg_{\rm pol}(e_{i_1,k_1}\cdots e_{i_N,k_N})
 =\sum_{s=1}^N k_s+\sum_{s<t} a_{i_si_t}
 -\#\{(s,t):s<t,\ i_s=i_t\}.
\]
By~\eqref{eq:ordinary} evaluation preserves this degree and is $R_{\mathbf d}$-linear in dimension $\mathbf d$. The ideal of quadratic relations is stable under this action. Indeed each coefficient restricts to a sum of products of polynomials in the outside variables and separately symmetric polynomials on the adjacent pair. The latter preserve the two-letter kernel by linearity over its coefficient ring. Define
\begin{equation}\label{eq:vertexdefect}
 N_{\mathbf d}=\frac{\ker(\rho_{\rm vert}|_{\mathcal T_{\mathbf d}})}{\mathcal K_{\mathbf d}},
 \qquad
 \operatorname{Supp}_{R_{\mathbf d}}N_{\mathbf d}
 =V\bigl(\operatorname{Ann}_{R_{\mathbf d}}N_{\mathbf d}\bigr)
 \subseteq\operatorname{Spec} R_{\mathbf d}.
\end{equation}
Here $V(I)=\{\mathfrak p\in\operatorname{Spec}R_{\mathbf d}: I\subseteq\mathfrak p\}$ for an ideal $I$. The support formula applies because each word summand is finite over $R_{\mathbf d}$ and this ring is Noetherian. For an $R$-module $M$, a submodule $L$ and $f\in R$, write
\[
 M_{\rm tors}=\{w\in M:gw=0\text{ for some }0\ne g\in R\},
 \qquad (L:f)=\{w\in M:fw\in L\}.
\]

\begin{main}[Spherical relations]\label{th:colon}
Choose any total order $\prec$ of the vertices. In every dimension vector put
\[
 f_\prec=\prod_{i\prec j}\prod_{u=1}^{d_i}\prod_{v=1}^{d_j}
 (x_{jv}-x_{iu})^{\max(a_{ij}-a_{ji},0)} .
\]
The full kernel of the map to the spherical algebra is given by
\begin{equation}\label{eq:colon}
 \ker(\mathcal T_{\mathbf d}\to\sph_{\mathbf d})
 =(\mathcal K_{\mathbf d}:f_\prec)
 =\{w\in\mathcal T_{\mathbf d}: f_\prec w\in\mathcal K_{\mathbf d}\}.
\end{equation}
We have $N_{\mathbf d}=(\mathcal T_{\mathbf d}/\mathcal K_{\mathbf d})_{\rm tors}$. The complex points of its support are the root multisets $\xi=[(\xi_{iu})]$ satisfying
\[
 \bigcap_{i\in C}\{\xi_{iu}:1\le u\le d_i\}\ne\varnothing
 \quad\text{for some directed cycle }C\text{ in }\Gamma_Q .
\]
The quadratic relations suffice in dimension $\mathbf d$ exactly when the induced graph $\Gamma_Q[\operatorname{supp}(\mathbf d)]$ is acyclic. They suffice in every dimension exactly when $\Gamma_Q$ is acyclic.
\end{main}

Loops affect the exchange of two letters at a vertex, but only the excess of arrows between distinct vertices enters the multiplier. We first prove~\eqref{eq:colon} and compute the image ideal in Corollary~\ref{cor:loopimage}. Section~\ref{sec:cycletorsion} proves the assertion about support.

\subsection{One multiplier in each dimension}

Let $g_i=a_{ii}$ be the number of loops at $i$. A loop contributes $y-x$ across two blocks of color $i$, so together with the denominator the net power is $g_i-1$. For distinct colors $i,j\in Q_0$ let $x,y$ follow their respective letters even after a swap. Thus for $m,n\ge0$,
\[
 x^my^n[ij]=e_{i,m}e_{j,n},\qquad
 x^my^n[ji]=e_{j,n}e_{i,m}.
\]
Put $a=a_{ij}$, $b=a_{ji}$, $h=y-x$ and $u_+=\max(u,0)$. The two-letter relations in $\mathcal T/\mathcal K$ are
\begin{equation}\label{eq:pairprimitive}
 e_{i,m}e_{i,n}=(-1)^{g_i+1}e_{i,n}e_{i,m},\qquad
 h^{(b-a)_+}[ij]=(-1)^b h^{(a-b)_+}[ji] .
\end{equation}
The second equality includes all its polynomial multiples in $x,y$. Indeed $[ij],[ji]$ evaluate by~\eqref{eq:ordinary} to $h^a,(-h)^b$ respectively. Cancelling their common factor $h^{\min(a,b)}$ gives the full relation module for these colors. For two occurrences of color $i$ the image of $p(x,y)$ is
\[
 (y-x)^{g_i-1}\bigl(p(x,y)+(-1)^{g_i+1}p(y,x)\bigr).
\]
The first equality in~\eqref{eq:pairprimitive} therefore generates the remaining length-two kernel.

\begin{proof}[Proof of the kernel formula in Theorem~\ref{th:colon}]
Take the free $P$-module on total orders $w$ of $\Lambda$, with comparison denoted by $<_w$. Impose the adjacent relations in~\eqref{eq:pairprimitive} for different colors, with variables attached to the labels. For adjacent labels of the same color identify the two orders. On the resulting module $M$ define
\[
 \epsilon:M\longrightarrow P,\qquad
 \epsilon(w)=\prod_{\substack{(i,u)<_w(j,v)\\ i\ne j}}(x_{jv}-x_{iu})^{a_{ij}} .
\]
This $P$-linear map respects the adjacent relations by the two-color calculation. To account for loops put
\[
 \Delta_i=\prod_{1\le u<v\le d_i}(x_{iv}-x_{iu}),\qquad
 D=\prod_{g_i\ \mathrm{even}}\Delta_i,\qquad
 \chi(\sigma)=\prod_i\sgn(\sigma_i)^{g_i+1}.
\]

For an $R$-module $N$ with an $R$-linear $G$-action, write $N_\chi$ for its $\chi$-coinvariants. Then
\[
 N_\chi=N/\langle\sigma v-\chi(\sigma)v:\sigma\in G,\ v\in N\rangle_R,\qquad
 M_\chi\simeq\mathcal T_{\mathbf d}/\mathcal K_{\mathbf d}.
\]
Before imposing the adjacent relations, labeling occurrences in order at each color gives one copy of $P$ per vertex sequence. Exchanging adjacent labels of the same color then acts on the variables by transposition with sign $(-1)^{g_i+1}$. For different colors the adjacent rule gives exactly the second relation of~\eqref{eq:pairprimitive}.

The unnormalized sum $A_\chi=\sum_{\sigma\in G}\chi(\sigma)\sigma$ identifies $P_\chi$ with $DR$ by alternation at the colors with even $g_i$. For $p\in P$ and $w$ labeled in order of occurrence, the shuffle image of the class of $pw$ in $M_\chi$ is
\[
 \left(\prod_i\Delta_i^{g_i-1}\right)A_\chi\bigl(p\,\epsilon(w)\bigr).
\]
Indeed the same-color factors in one assignment give these Vandermonde powers and permuting roots introduces $\chi$. The negative exponents cancel against $D$, giving the nonzero multiplier $\prod_i\Delta_i^{2\lfloor g_i/2\rfloor}$ on $R$. Since averaging over $\Q$ is exact, the kernel modulo quadratic relations identifies with $(\ker\epsilon)_\chi$.

For $i\ne j$ put $c_{ij}=\min(a_{ij},a_{ji})$ and $\bar a_{ij}=(a_{ij}-a_{ji})_+$. Fix a reference order $\prec$ of the colors. Factoring out the common powers gives
\[
 \begin{aligned}
 C_0&=\prod_{i\prec j}\prod_{u=1}^{d_i}\prod_{v=1}^{d_j}(x_{jv}-x_{iu})^{c_{ij}},&
 s(w)&=(-1)^{\sum_{i\prec j}c_{ij}\#\{(u,v):(j,v)<_w(i,u)\}},\\
 F_w&=\prod_{\substack{(i,u)<_w(j,v)\\ i\ne j}}(x_{jv}-x_{iu})^{\bar a_{ij}},&
 \epsilon(w)&=s(w)C_0F_w .
 \end{aligned}
\]
Replace each generator $w$ by $s(w)w$ and divide the evaluation by $C_0$. This preserves the kernel up to a $G$-equivariant isomorphism. Under an adjacent swap between colors $i,j$ the sign changes by $(-1)^{c_{ij}}$, replacing $(-1)^b$ in~\eqref{eq:pairprimitive} by $(-1)^{b-c_{ij}}$. The rescaled module thus uses the reduced multiplicities $\bar a_{ij}$ and sends $w$ to $F_w$.

For any target order $\tau$ we have in the rescaled module
\begin{equation}\label{eq:sort}
 F_\tau w=F_w\tau .
\end{equation}
Sort $w$ to $\tau$ by swapping adjacent inverted pairs. Each inverted pair crosses exactly once. When a swap creates a forward factor, the adjacent rule uses the corresponding factor of $F_\tau$ on the left. When a swap removes a forward factor, the rule produces the corresponding factor of $F_w$. The unchanged pairs contribute identical factors. This proves~\eqref{eq:sort} by polynomial operations.

Thus every $F_\tau$ annihilates the labeled kernel. For a block order of colors this polynomial is the invariant $f_\prec$. It annihilates the kernel on $\chi$-coinvariants, proving one inclusion of~\eqref{eq:colon}. The other follows since the spherical image is a submodule of the domain $R$, and $f_\prec\ne0$. The same argument identifies the kernel modulo quadratics with all the $R$-torsion.
\end{proof}

The same proof computes the spherical image, including its vanishing orders along the same-color diagonals.

\begin{cor}\label{cor:loopimage}
Let $J=(F_w\mid w\text{ a labeled order})\subset P$ for the reduced quiver with loops omitted, and let
\[
 C_0=\prod_{i\prec j}\prod_{u=1}^{d_i}\prod_{v=1}^{d_j}
       (x_{jv}-x_{iu})^{\min(a_{ij},a_{ji})}.
\]
With $D$ as above, the ideal in the full symmetric coefficient ring is
\[
 \sph_{\mathbf d}
 =C_0\left(\prod_i\Delta_i^{2\lfloor g_i/2\rfloor}\right)
        \big((J:D)\cap R\big),\qquad
 (J:D)=\{p\in P:Dp\in J\}.
\]
\end{cor}
\begin{proof}
The labeled evaluation has image $C_0J$ before averaging. As $J$ is $G$-stable and $C_0$ invariant, the character sum has image $C_0(J\cap DR)$. Dividing the latter intersection by $D$ and restoring the same-color powers gives the formula. The same-color exponents are exact on labeled roots since $f_\prec\in J\cap R$ and neither $C_0$ nor $f_\prec$ vanishes generically on a same-color diagonal.
\end{proof}

At a single vertex with $g$ loops this gives the principal ideal generated by $\Delta_1^{2\lfloor g/2\rfloor}$. For zero and one loop the images coincide as vector spaces, while the first relation in~\eqref{eq:pairprimitive} changes from anticommutation to commutation.

\subsection{Where the extra relations occur}\label{sec:cycletorsion}

\begin{proof}[Completion of the proof of Theorem~\ref{th:colon}]
After extension of scalars to $\C$, we determine the set-theoretic support. Choose a labeled representative $(\xi_{iu})\in\C^\Lambda$ of $\xi$. Consider the graph on $\Lambda$ defined by
\[
 (i,u)\longrightarrow(j,v)\quad\Longleftrightarrow\quad
 i\ne j,\quad \bar a_{ij}>0,\quad \xi_{iu}=\xi_{jv}.
\]
A product $F_\tau$ is nonzero there exactly when every kept edge points backwards in $\tau$. Such an order exists exactly when the kept graph is acyclic. Consequently the labeled kernel is supported on the union of the loci where one can choose equal roots on a directed cycle. Since $P$ is finite over $R$ and the $\chi$-part is a direct summand, the image of this closed union contains the support downstairs.

For the reverse inclusion it suffices to use induced directed cycles. Indeed a shortest directed cycle among vertices sharing a root has no chord, since either direction of a chord gives a shorter cycle. Fix the labels on such a cycle and take the generic point of their equality locus, so all other roots are distinct and avoid the common value. Localize the labeled calculation there. Every factor involving any outside label is a unit. Dividing basis elements by the outside forward products identifies the module and its evaluation with the cycle calculation extended to this local ring. In fact outside labels now move freely by the adjacent rules and can be placed last in a fixed order. Deleting and appending these labels give inverse maps.

Index the cycle labels by $(i_j,v_j)$ for $1\le j\le l$, with $j$ read modulo $l$ in traversal order. Put
\[
 u_j=x_{i_{j+1},v_{j+1}}-x_{i_j,v_j},\qquad
 m_j=\bar a_{i_j i_{j+1}}>0,\qquad f_j=u_j^{m_j}.
\]
We record the order calculation for use again on induced cycles. A total order determines the set $A$ of edges whose source precedes their target. This set is nonempty and proper. Conversely, direct the comparisons along the cycle on $A$ and backwards on its complement. Since the cycle has no chord and both directions occur, the comparisons are acyclic. Orders with forward set $A$ are exactly the linear extensions of this partial order. They are connected by adjacent swaps of incomparable labels. Indeed, the first label in a desired extension is minimal, so we can move it to the front past incomparable labels and proceed by induction. Each such swap has factor one.

If $j\in A$ and $|A|\ge2$, reversing comparison $j$ still gives an acyclic orientation. Hence there is no other directed comparison path from its first endpoint to its second. Contracting that edge therefore gives an acyclic graph. Order the contracted graph and expand the two endpoints consecutively. The adjacent relation now removes $j$ from $A$ at the cost of a factor $f_j$. Thus one has generators $w_j$ for single forward edges, with relations $f_iw_j=f_jw_i$. These suffice since the class of any set $A$ can be sent back to $(\prod_{i\in A\setminus\{j\}} f_i)w_j$ independently of $j\in A$. Evaluation sends $w_j$ to $f_j$.

Its kernel is nonzero at the indicated prime. In the quotient by $f_1,\ldots,f_{l-1}$ the element $\prod_{j<l} u_j^{m_j-1}$ is nonzero, since $u_1,\ldots,u_{l-1}$ are independent transverse coordinates. It kills $f_l$ since $u_l=-\sum_{j<l}u_j$. Lifting this equality gives a syzygy whose last coefficient is nonzero in the quotient, whereas all pair relations have last coefficient zero there.

At this generic point no two roots of the same color coincide. On that open set the map from labeled roots to multisets is a finite \'etale $G$-torsor. Thus a nonzero equivariant kernel remains nonzero upon descent with character $\chi$. Explicitly, after base change back to ordered roots the covering is a disjoint union indexed by $G$. A $\chi$-equivariant tuple is specified freely on the identity copy, and averaging commutes with this flat base change. Taking closures gives the reverse inclusion. This proves the support assertion and the criterion for sufficiency of the quadratic relations.
\end{proof}

For instance, in the plane model any one of the three polynomials
$\prod_{u=1}^{d_i}\prod_{v=1}^{d_{i+1}}(x_{i+1,v}-x_{i,u})^3$
suffices as the multiplier in~\eqref{eq:colon}, with $i\in\{1,2,3\}$ read modulo three. The extra relations occur precisely over triples of multisets with a common root. This concerns the module of relations modulo quadratic ones.

The same cycle calculation determines the length of the module of relations modulo quadratics at the generic point of each component. Fix an induced directed cycle in~$\Gamma_Q$ with one label~$(i_j,v_j)$ at each vertex, and use the differences~$u_j$, multiplicities~$m_j$ and powers~$f_j$ above. In~$P$ the prime of this equality locus is~$\mathfrak p=(u_1,\ldots,u_{l-1})$. Set
\begin{equation*}
 K=\operatorname{Frac}(P/\mathfrak p),\qquad
 B=K[u_1,\ldots,u_{l-1}]/(f_1,\ldots,f_{l-1}),\qquad
 u_l=-\sum_{j=1}^{l-1}u_j\,.
\end{equation*}
Using the first cycle root and all outside roots as independent parameters identifies~$P_{\mathfrak p}$ with~$K[u_1,\ldots,u_{l-1}]_{(u_1,\ldots,u_{l-1})}$.

\begin{cor}\label{cor:cyclelength}
For $N_{\mathbf d}$ as in~\eqref{eq:vertexdefect}, the localization~$(N_{\mathbf d})_{\mathfrak p\cap R}$ has length~$\dim_K B/(f_l)$ over~$R_{\mathfrak p\cap R}$. On the labeled cover one has
\begin{equation*}
 \operatorname{Ann}_{P_{\mathfrak p}}\bigl(N_{\mathbf d}\otimes_R P_{\mathfrak p}\bigr)
 =(f_1,\ldots,f_l)P_{\mathfrak p}\,.
\end{equation*}
\end{cor}
\begin{proof}
The descent calculation above identifies the base change with the relations~$\sum_{j=1}^l h_j f_j=0$ over~$P_{\mathfrak p}$ modulo the pair relations. Sending such a tuple to~$h_l$ in~$B$ gives an isomorphism onto~$\operatorname{Ann}_B(f_l)$. Indeed, every annihilator element lifts to a tuple by definition. If~$h_l$ vanishes in~$B$, subtract pair relations to remove it. The remaining powers form a regular sequence since they are powers of distinct variables, so their relations are generated by the pair relations.

Let~$\tau:B\to K$ extract the coefficient of~$\prod_{j=1}^{l-1}u_j^{m_j-1}$ in the monomial basis. Complementary monomials pair perfectly under~$(a,b)\mapsto\tau(ab)$. The orthogonal complement of~$f_l B$ is therefore~$\operatorname{Ann}_B(f_l)$, identified as a~$B$-module with~$\operatorname{Hom}_K(B/(f_l),K)$. Its annihilator in~$B$ is exactly~$(f_l)$, since a linear operator on a finite-dimensional space vanishes precisely when its dual does. Its length equals its dimension over the residue field~$K$. The local map from $R_{\mathfrak p\cap R}$ to $P_{\mathfrak p}$ is faithfully flat with closed fiber $K$ by the preceding \'etale calculation. Every strict chain of submodules remains strict after base change, so the localized module downstairs has finite length. Each factor of a composition series becomes a copy of $K$, proving equality of the two lengths.
\end{proof}

For the plane the generic length is seven. Indeed, modulo~$u_1^3,u_2^3$ the ideal generated by~$(u_1+u_2)^3$ has basis~$u_1^2u_2+u_1u_2^2,\ u_1^2u_2^2$, leaving~$9-2=7$ dimensions. Intersections of components require a separate local calculation.

\section{Relations on the minimal generators}\label{sec:relations}

Having determined the relations among vertex letters, we turn to the quotient by the vertex ideal. We lift the symbol relations of Section~\ref{sec:abstractsymbols} to the full Hall algebra and compute the spherical corrections from finitely many initial values. Finally, we determine which cubic relations remain independent modulo consequences of shorter relations.

\subsection{Lifting the relations}

Return to the hypotheses of Theorem~\ref{th:rank} and fix its presentation with stable point modules. We write $\rho_{\rm vert}:\mathcal T\twoheadrightarrow\lambda(\sph)$ for the vertex-word evaluation of Section~\ref{sec:vertexrel}. To specify the additional generators as polynomials, use the basis $[E_i]$ of $K_0(S)$ and write $[\mathcal O_S]=\sum_i a_i[E_i]$. For a basis of the divisor summand of $\AS$ choose representatives $D\in H^2(S,\Q)$ and rational coefficients $b_i(D)$ satisfying
\[
 \sum_i b_i(D)r_i=0,\qquad \sum_i b_i(D)c_1(E_i)=D .
\]
For each dimension vector $\mathbf d$ put $P_D(\mathbf d)=\sum_i b_i(D)\sum_{u=1}^{d_i}x_{iu}$. Set $\bar D=D+I$ for $I=c_1(K_S)H^*(S,\Q)$. Define $q_\alpha$ linearly on $\AS$ by $q_1=q_T$ and $q_{\bar D}=P_D(\rr)q_T$ on the chosen basis. Using the integers $a_i$ of~\eqref{eq:primitive}, extend the notation of Section~\ref{sec:degree} to all components and choose the following length-one lifts.
\begin{equation}\label{eq:chosenY}
 P_k(\mathbf d)=\sum_i a_i\sum_{u=1}^{d_i}x_{iu}^k\quad(k\ge1),
 \qquad Y_n(\alpha)=P_1(\rr)^n q_\alpha .
\end{equation}
These products are ordinary polynomial products within each component. We identify the corresponding Hall classes by Theorem~\ref{th:full} and suppress $\mathbf d$ when the dimension is clear. By~\eqref{eq:high} and~\eqref{eq:scalar}, $Y_n(\alpha)$ lifts $p_n(\alpha)$ and $P_k$ acts by $t^k$ on $\PPi_\rr$. Thus $Z_k(\alpha)=(P_k-P_1^k)q_\alpha$ belongs to $\sph_\rr$. We need only $Z_2(\alpha)$ and $Z_3(\alpha)$.

\paragraph{Word degrees.}\label{def:worddegrees}
Embed $\mathcal T$ in the free algebra $\mathcal F$ of Section~\ref{sec:intro} by $e_{i,k}\mapsto u_{i,k}$, so $\lambda\circ\varepsilon|_{\mathcal T}=\rho_{\rm vert}$. For homogeneous basis elements $\alpha\in\AS$ define the dimension vector $\mathbf d$ and formal shuffle degree $p$ on letters and products of words by
\[
 \begin{aligned}
 \mathbf d(u_{i,k})&=e_i,&p(u_{i,k})&=k,\\
 \mathbf d(y_{n,\alpha})&=\rr,&p(y_{n,\alpha})&=c_\rr-1+n+\deg_{\rm coh}(\alpha)/2,\\
 \mathbf d(uv)&=\mathbf d(u)+\mathbf d(v),&
 p(uv)&=p(u)+p(v)-\chi_Q(\mathbf d(u),\mathbf d(v)).
 \end{aligned}
\]
The empty word has degrees $(\mathbf0,0)$. Bilinearity of $\chi_Q$ makes the rule independent of parentheses. Evaluation with~\eqref{eq:chosenY} preserves both degrees by~\eqref{eq:ordinary} and Theorem~\ref{th:full}. Arbitrary lifts in $\HH_\rr$ preserve the dimension vector but can mix shuffle degrees. Interpret~\eqref{eq:positive} first in $\mathcal F$ with $A=\AS$ and formal letters $y_{n,\alpha}$ extended linearly in $\alpha$, then in $\HH$ by evaluation at~\eqref{eq:chosenY}.

\begin{main}[Relations with at most three additional letters]\label{th:finite}
Under the hypotheses of Theorem~\ref{th:rank}, a presentation of $\HH$ on the vertex powers and the $Y_n(\alpha)$ for a homogeneous basis of $\AS$ is given by~\eqref{eq:colon} and the following rules. Equate each expression in~\eqref{eq:positive} and each mixed difference
\begin{equation}\label{eq:seedmixed}
 e_{i,k}*Y_n(\alpha)-(-1)^{h(e_i)}Y_n(\alpha)*e_{i,k}
\end{equation}
to its spherical value. For each corresponding formal expression $\mathcal E\in\mathcal F$ impose
\[
 \mathcal E=w_{\mathcal E},\qquad w_{\mathcal E}\in\mathcal T,\qquad
 \rho_{\rm vert}(w_{\mathcal E})=\lambda\bigl(\varepsilon(\mathcal E)\bigr).
\] For homogeneous basis decorations choose $w_{\mathcal E}$ in the dimension vector and shuffle degree of $\mathcal E$. Extend these choices multilinearly in the decorations. The choice of $w_{\mathcal E}$ is immaterial modulo~\eqref{eq:colon}. These values are determined by finitely many initial calculations for fixed input data. In~\eqref{eq:seedmixed} it suffices to compute $n=0$, $0\le k\le r_i$. In~\eqref{eq:positive} it suffices to take the $l!$ tuples of mode indices $(n_1,\ldots,n_l)$ with $0\le n_j\le l-j$, where $l=2$ for $B,C$ and $l=3$ for $G$. For $B,C$ the pair $(n_1,n_2)$ means $(i,j)$. The bound applies for each fixed ordered list of basis decorations. The only further initial values are $Z_2(\alpha),Z_3(\alpha)$.
\end{main}

The presentation is infinite. The bound of three applies to the number of additional letters, with no bound asserted on the length of the spherical relations. We prove the presentation first. Sections~\ref{sec:allmixed} and~\ref{sec:propagate} show how polynomial operations and commutators determine all the corrections from the initial values. Corollary~\ref{cor:direct} gives a direct formula, particularly short when some $r_i=1$.

\begin{proof}[Proof of the presentation in Theorem~\ref{th:finite}]
Every expression in~\eqref{eq:positive} evaluates to a linear combination of Lie words whose image in the top layer vanishes by Lemma~\ref{lem:pospres}. Its value is spherical by Lemma~\ref{lem:oneside}. The mixed values are spherical by Theorem~\ref{th:normal}. Take any expression in vertex words for each value. Since $\rho_{\rm vert}$ preserves dimension vectors and the shuffle degree given by the product rule, projecting to the required component gives a homogeneous representative. All other components lie in $\ker\rho_{\rm vert}$ and hence vanish modulo~\eqref{eq:colon}. By Theorem~\ref{th:colon} any two such representatives are equivalent modulo the spherical relations.

Let $\mathfrak E_{\rm rel}$ be the set of formal expressions in~\eqref{eq:positive} and~\eqref{eq:seedmixed}. With parentheses denoting two-sided ideal generation in $\mathcal F$, put
\[
 \mathcal A_{\rm rel}=\mathcal F\big/\big(\ker\rho_{\rm vert}\cup
 \{\mathcal E-w_{\mathcal E}:\mathcal E\in\mathfrak E_{\rm rel}\}\big).
\]
Use the filtration induced by the count $\ell_y$ of additional letters in free words,
\[
 F_m\mathcal A_{\rm rel}
 =\operatorname{im}\bigl(F_m\mathcal F\longrightarrow\mathcal A_{\rm rel}\bigr)
 \qquad(m\ge0),
\]
with $F_{-1}\mathcal A_{\rm rel}=0$. The natural surjection $\mathcal A_{\rm rel}\to\HH$ preserves the filtrations and is onto each filtered piece by the definition of $F$. In the associated graded, move all vertex letters to the right using the mixed signs. The remaining relations on $Y$ include the homogeneous relations in Lemma~\ref{lem:pospres}. Grade $U(\wl(\AS))$ by total length, so a PBW monomial with factors $D_{a_j,n_j}(\alpha_j)$ for $1\le j\le b$ belongs to $U(\wl(\AS))_m$ for $m=\sum_{j=1}^b a_j$. Its PBW filtration degree is $b$. Hence in each component we have surjections
\[
 U(\wl(\AS))_m\otimes\sph_{\mathbf a}
 \longrightarrow(\grF_m\mathcal A_{\rm rel})_{m\rr+\mathbf a}
 \longrightarrow(\grF_m\HH)_{m\rr+\mathbf a}.
\]
The composite is the isomorphism of Theorems~\ref{th:powers} and~\ref{th:lie}. All other components in filtration degree $m$ vanish. The filtration is finite in each dimension, so the original surjection is an isomorphism.
\end{proof}

\subsection{A formula for every mixed value}\label{sec:allmixed}

For $i\in Q_0$, $k,n\ge0$ and $\alpha\in\AS$ write
\[
 M_i(k,n;\alpha)=e_{i,k}*Y_n(\alpha)-(-1)^{h(e_i)}Y_n(\alpha)*e_{i,k}
 \in\sph_{\rr+e_i}.
\]
In $R_{\rr+e_i}[t]$ use $t$ as a polynomial indeterminate. Put $p=P_1(\rr+e_i)$ and $H_i^{\rm mix}(t)=\prod_{v=1}^{r_i+1}(t-x_{iv})$. Take the unique remainder
\begin{equation}\label{eq:remainder}
 t^k(p-a_i t)^n\equiv\sum_{j=0}^{r_i}b_j t^j\pmod {H_i^{\rm mix}(t)}.
\end{equation}
Then
\begin{equation}\label{eq:allmixed}
 M_i(k,n;\alpha)=\sum_{j=0}^{r_i} b_j\,M_i(j,0;\alpha).
\end{equation}
Indeed in every shuffle term let $t$ be the root assigned to the vertex letter. Its complement carries the coefficient $p-a_it$. In both orders the additional factor is the left side of~\eqref{eq:remainder}, so substitution proves~\eqref{eq:allmixed}. All $b_j$ are in $R_{\rr+e_i}$. Their action on a vertex word is ordinary multiplication on the labeled occurrences, as in Theorem~\ref{th:colon}. This requires only polynomial division by a monic polynomial.

For the lifts fixed in~\eqref{eq:chosenY}, this formula determines every mixed value of Theorem~\ref{th:normal}. First move a single $Y$ through a vertex word using~\eqref{eq:allmixed}. For higher Lie lifts, expand the mixed relation for a bracket as in the proof of Theorem~\ref{th:normal}. The two resulting differences involve shorter Lie words.

\subsection{Propagating the bracket corrections}\label{sec:propagate}

Splitting the roots into blocks $X,Y$ of sizes $\mathbf a,\mathbf b$ gives
\[
 P_k(\mathbf a+\mathbf b)(X\sqcup Y)=P_k(\mathbf a)(X)+P_k(\mathbf b)(Y).
\]
Consequently $P_k$ acts by derivations, $P_k(u*v)=(P_ku)*v+u*(P_kv)$, where each coefficient acts in the dimension of its operand. On the chosen letters we have
\begin{equation}\label{eq:shiftdefect}
 P_k Y_n(\alpha)=Y_{n+k}(\alpha)+P_1^n Z_k(\alpha),\qquad
 Z_k(\alpha)=(P_k-P_1^k)q_\alpha\in\sph_\rr,\quad 1\le k\le3 .
\end{equation}
Indeed on $\PPi_\rr$ the virtual bundle in~\eqref{eq:primitive} becomes the scalar line by~\eqref{eq:high}. Its $k$th power sum is $t^k$. In particular $Z_1(\alpha)=0$.

For this subsection and the next, fix the decorations of a family $A=B,C$ or $G$ in~\eqref{eq:positive}. Set $l=2$ for $B,C$ and $l=3$ for $G$. Write $A_{\mathbf n}$ for its value at the lifts~\eqref{eq:chosenY} with mode tuple $\mathbf n$, using $(i,j)$ for the two indices of $B,C$. These values form an array $A=(A_{\mathbf n})_{\mathbf n\in\mathbb N^l}$ in $\sph_{l\rr}$. For the $j$th unit vector $\mathbf e_j$ of $\mathbb N^l$ define the shift
\[
 (z_j A)_{\mathbf n}=A_{\mathbf n+\mathbf e_j}\qquad(1\le j\le l).
\]
We abbreviate $(z_j^k A)_{\mathbf n}$ to $z_j^k A_{\mathbf n}$.

\begin{proof}[Completion of the proof of Theorem~\ref{th:finite}]
Each index occurs in precisely one letter of each term, including terms where that index already carries a fixed shift. By the derivation rule,
\begin{equation}\label{eq:propagate}
 \left(\sum_{j=1}^l z_j^k\right)A_{\mathbf n}
 =P_k A_{\mathbf n}-B_{k,\mathbf n}^{\rm err},\qquad 1\le k\le l .
\end{equation}
To compute the error $B_{k,\mathbf n}^{\rm err}$, in each term replace one letter $Y_v(\beta)$ at a time by $P_1(\rr)^v Z_k(\beta)$ and sum with the original coefficients. Write $s=P_1(\rr)^v Z_k(\beta)\in\sph_\rr$ for this replacement. When $s$ occupies the outer slot of a cubic term with remaining letters $U,V$, use the Jacobi identity
\[
 [s,[U,V]]=[[s,U],V]+[U,[s,V]] .
\]
In every term we can now bracket $s$ first with one letter and then, in the cubic case, with the other. The preceding mixed induction using~\eqref{eq:allmixed} gives a vertex expression first in $\sph_{2\rr}$ and then in $\sph_{3\rr}$, since $h(j\rr)=2jc_\rr$ is even. The initial values $Z_k(\alpha)$ and the mixed values therefore determine every error before we compute the array $A$.

By Newton's identities the power sums up to $l$ generate the symmetric polynomials in $z_1,\ldots,z_l$. In fact only $l!$ shift monomials are needed over the symmetric ring. Put
\[
 L_j(t)=\prod_{i=j}^l(t-z_i)\quad(1\le j\le l),\qquad
 L_{l+1}(t)=1.
\]
The coefficients of $L_1$ are symmetric, and monic division of $L_j$ by $t-z_j$ gives $L_{j+1}$. Thus the coefficients of $L_j$ belong to the symmetric ring with $z_1,\ldots,z_{j-1}$ adjoined. Reduce successively at $j=l,l-1,\ldots,1$ using $L_j(z_j)=0$. No later reduction changes the bounds already obtained. This writes any shift monomial as a sum of
\[
 z_1^{v_1}\cdots z_l^{v_l},\qquad 0\le v_j\le l-j,
\]
times polynomials in the power sums. The shifts commute with multiplication by $P_k$, since all entries of the array lie in the same component. Evaluate the shift identity at the zero tuple. Apply~\eqref{eq:propagate} to the last power sum of each product, expanding the remaining shifts on the error array explicitly. Induction on the number of power sums reduces the calculation to the asserted initial entries. Each initial entry has a vertex expansion by Section~\ref{sec:normal}, and only finitely many occur for a fixed basis. This proves the assertion.
\end{proof}

For example, the two-index calculation uses $(0,0),(1,0)$, and the three-index calculation uses $(i,j,0)$ with $0\le i\le2$ and $0\le j\le1$. For unit decorations alone, $B$ vanishes and the arrays $C$ and $G$ are symmetric in their indices. For $C$ reverse the four terms and use antisymmetry of the bracket. For $G$ use the permutation sum. Averaging a shift monomial over the slots when evaluating at the zero tuple therefore reduces the required initial entries to $C_{0,0}$ and $G_{(0,0,0)}$. This applies to all the pure additional-letter relations on the plane. Section~\ref{sec:planecompare} evaluates both corrections for two choices of lifts.

\subsection{Direct formulas using subsets of roots}\label{sec:direct}

A direct formula trades the recursion for a larger finite set of initial values. For $l=2,3$ define
\[
 \mathcal D_l=\left\{(U_i)_{i\in Q_0}: U_i\subseteq\{x_{i1},\ldots,x_{i,lr_i}\},\;
 |U_i|=r_i\right\},\qquad
 p(U)=\sum_{i\in Q_0}a_i\sum_{x\in U_i}x.
\]
Take one factor for each distinct linear form in $\{p(U):U\in\mathcal D_l\}$, treating roots as indeterminates. With $t$ a polynomial variable and $n\ge0$, write
\[
 \begin{gathered}
 H_l^{\rm sub}(t)=\prod_{\text{distinct }p(U)}(t-p(U)),\qquad N_l=\deg H_l^{\rm sub},\\
 t^n\bmod H_l^{\rm sub}(t)=\sum_{j=0}^{N_l-1} b^{(l)}_{n,j}t^j.
 \end{gathered}
\]
The coefficients belong to $R_{l\rr}$ by symmetry. In particular $N_l\le\prod_i\binom{lr_i}{r_i}$.

\begin{cor}\label{cor:direct}
For any of the three arrays $A_{\mathbf n}$ in~\eqref{eq:positive} with fixed decorations,
\begin{equation}\label{eq:subset}
 A_{\mathbf n}=\sum_{0\le j_1,\ldots,j_l<N_l}
 \left(\prod_{v=1}^l b^{(l)}_{n_v,j_v}\right)A_{(j_1,\ldots,j_l)} .
\end{equation}
If $r_o=1$ at some vertex $o$, one can normalize the scalar coordinate so that $N_l=l$. In this normalization, for unit decorations and $A=C,G$ the formula simplifies to
\begin{equation}\label{eq:rankoneclosed}
 A_{\mathbf n}
 =\left(\frac1{l!}\sum_{\sigma\in\mathfrak S_l}
       \prod_{v=1}^l x_{o,\sigma(v)}^{n_v}\right) A_{\mathbf 0}.
\end{equation}
\end{cor}
\begin{proof}
In the iterated shuffle expand the brackets and fix the assignments of roots to the $l$ slots. Each slot $v$ receives a tuple $U^{(v)}\in\mathcal D_l$ and has factor $p(U^{(v)})^{n_v}$, independently of the remaining shifts in the relation. Replace this power by its remainder. The coefficients are independent of the assignment and the order of the slots. Summing proves~\eqref{eq:subset}.

For $r_o=1$, tensor all $T_i$ with $T_o^\vee$. This preserves the endomorphism algebra, the presentation and point modules up to a common line, and makes $E_o=\mathcal O_S$. Take $a_o=1$ and every other $a_i=0$. Each slot now uses one root at $o$, giving $H_l^{\rm sub}(t)=\prod_{v=1}^l(t-x_{ov})$, $N_l=l$ and $Z_k(\alpha)=0$. For the symmetric arrays average over the permutations of the indices before summing over assignments. Each assignment then has the same extra factor, the symmetric polynomial in~\eqref{eq:rankoneclosed}.
\end{proof}

All five initial models admit this choice at vertex one. For example on the plane take $Y_n=x_1^n q$. The two initial polynomials in~\eqref{eq:rankoneclosed} are the evaluations of $C_{0,0}$ and $G_{(0,0,0)}$ on these lifts. Alternatively take $P_k(\mathbf d)=\tfrac13\sum_i\sum_{u=1}^{d_i}x_{iu}^k$. In the plane model $\AS=\Q$, so each $x_{i1}$ acts on $\PPi_\delta$ as $t$ by~\eqref{eq:high}. These power sums therefore act as $t^k$ there. The mean gives cyclically invariant lifts, to which~\eqref{eq:propagate} applies with the corresponding errors $Z_2(1),Z_3(1)$. Formula~\eqref{eq:rankoneclosed} requires the single-root choice. Section~\ref{sec:planecompare} compares the two evaluations.
\subsection{Minimal relations with three additional letters}\label{sec:cubic}

\paragraph{Why two additional letters do not suffice.}
We prove the lower bound in Theorem~\ref{th:optimal} independently of the classification of minimal relations. Recall the notation of the introduction. Use the free algebra $\mathcal F$ on $u_{i,k}$ and $y_{n,\alpha}$, with $\alpha$ in a homogeneous basis containing $1$. Allow any evaluation $\varepsilon$ with
\[
 \varepsilon(u_{i,k})=e_{i,k},\qquad
 \varepsilon(y_{n,\alpha})+\sph_\rr=p_n(\alpha)\in\PPi_\rr,\qquad
 \mathcal I=\ker\varepsilon .
\] Let $\epsilon_S:\AS\to\Q$ be projection to degree zero. Write $y_i$ for the formal generator $Y_i(1)$ of the scalar free algebra $T_\Q(L(\Q))$ of Section~\ref{sec:abstractsymbols}. Define
\[
 \pi_0:\mathcal F\longrightarrow T_\Q(L(\Q)),\qquad
 u_{i,k}\longmapsto0,\qquad y_{n,\alpha}\longmapsto\epsilon_S(\alpha)y_n .
\]
The Lie algebra map induced by $\epsilon_S$ and the inverse $\psi$ of the isomorphism in Theorem~\ref{th:quotient} are given by
\[
 \wl(\epsilon_S):D_{a,n}(\alpha)\longmapsto D_{a,n}(\epsilon_S(\alpha)),\qquad
 \psi:\HH/\mathfrak v\xrightarrow{\sim}U(\wl(\AS)),\quad
 p_n(\alpha)\longmapsto D_{1,n}(\alpha).
\]
Since $\Pi$ kills $\sph_\rr$, the two composites agree on each generator for every choice of lifts. Thus
\[
 \eta_\Q\pi_0=U(\wl(\epsilon_S))\circ\psi\circ\Pi\circ\varepsilon .
\]
In particular $\pi_0(\mathcal I)\subseteq J(\Q)$.

Give $D_{a,n}(1)$ bidegree $(a,n+a-1)$ and $y_i$ bidegree $(1,i)$. The bracket~\eqref{eq:liebracket} respects this bidegree, so the relation ideal $J(\Q)$ is bigraded. For words in the $y_i$ the second degree is the sum of their modes. Write $x=y_0$, $y=y_1$. In the scalar presentation there are no nonzero relations of length at most two and mode sum at most one. Indeed the length-zero and length-one maps are injective. For length two use the PBW filtration on $U(\wl(\Q))$ by the number of Lie factors. Put $d_i=D_{1,i}(1)$ and write $\sigma_2$ for passage from filtration degree at most two to its quotient by degree at most one. In $\operatorname{Sym}^2(\wl(\Q))$ we have
\[
 \sigma_2(d_0^2)=d_0^2\ne0,\qquad
 \sigma_2(d_0d_1)=\sigma_2(d_1d_0)=d_0d_1\ne0.
\]
The only possible linear dependence in mode sum one would therefore be a multiple of the commutator, but $[d_1,d_0]=D_{2,0}(1)\ne0$. The projection $\pi_0$ takes $F_2\mathcal F$ to words of length at most two. Each bidegree component of a projected relation lies in $J(\Q)$, so every nonzero component has mode sum at least two. As mode sums are nonnegative and additive under concatenation, the same bound holds throughout the ideal generated by $\pi_0(\mathcal I\cap F_2\mathcal F)$.

On the other hand,
\[
 [x,[x,y]]=x^2y-2xyx+yx^2
\]
is a nonzero free polynomial of mode sum one. It belongs to $\pi_0(\mathcal I)$. Indeed the Lie polynomial $[y_{0,1},[y_{0,1},y_{1,1}]]$ vanishes in the vertex quotient because $[D_{1,0}(1),D_{2,0}(1)]=0$. Its evaluation in $\HH$ is therefore a sum of products containing a vertex letter. Subtracting any such expression in the free algebra gives a relation with the required projection. This proves $\mathcal I\ne(\mathcal I\cap F_2\mathcal F)$ for every choice of lifts.

\paragraph{The full space of minimal cubic relations.}
In dimension~$3\rr$, three additional letters exhaust the dimension vector. In the free algebra, setting the vertex letters equal to zero leaves precisely the words with three additional letters. We use this observation to identify the third layer of the minimal relations with the space of minimal cubic relations among symbols.

Return to the polynomial lifts~\eqref{eq:chosenY}. We identify the formal letters of the introduction with their images in the linear span $\mathcal G$ of these generators, using their independence modulo products. Thus $u_{i,k}$ and $y_{n,\alpha}$ are written as $e_{i,k}$ and $Y_n(\alpha)$ in words. With $\varepsilon$ denoting evaluation by Hall multiplication, we have
\begin{equation*}
 \mathcal F=T_{\Q}(\mathcal G),\qquad
 \mathcal F_+=\bigoplus_{l\ge1}\mathcal G^{\otimes l},\qquad
 \mathcal I=\ker(\varepsilon:\mathcal F\to\HH)\,.
\end{equation*}
The space of minimal relations and its filtration by the number of additional letters are
\begin{equation}\label{eq:minrelation}
 \mathcal N=\frac{\mathcal I}{\mathcal F_+\mathcal I+\mathcal I\mathcal F_+},
 \qquad
 F_j\mathcal N=\operatorname{im}\bigl(\mathcal I\cap F_j\mathcal F\to\mathcal N\bigr)\,,
\end{equation}
where~$F_j\mathcal F$ is spanned by words with at most~$j$ letters of type~$Y$. Put $F_{-1}\mathcal N=0$ and $\grF_j\mathcal N=F_j\mathcal N/F_{j-1}\mathcal N$ for $j\ge0$. Thus~$\mathcal N$ discards consequences of relations in strictly smaller dimensions. Both $\mathcal N$ and its filtered pieces inherit the \hyperref[def:worddegrees]{word degrees} because evaluation at~\eqref{eq:chosenY} is homogeneous. Write~$\widetilde G=G-w_G$ for a cubic relation corrected as in Theorem~\ref{th:finite}. For homogeneous decorations choose~$w_G$ homogeneous in dimension and degree, then extend multilinearly. Two choices differ by a vertex relation, which lies in~$F_0\mathcal F$.

\begin{main}[Minimal cubic relations]\label{th:cubic}
Under the hypotheses of Theorem~\ref{th:rank}, let~$\alpha$ range over a homogeneous basis of~$\AS$ containing~$1$. The classes of
\begin{equation}\label{eq:twocubics}
 \widetilde G_{(s,0,0)}(\alpha,1,1)\quad(s\ge0),\qquad
 \widetilde G_{(s-1,1,0)}(\alpha,1,1)\quad(s\ge3)
\end{equation}
form a basis of~$\grF_3\mathcal N$. This space is concentrated in dimension~$3\rr$ and has Hilbert series
\begin{equation*}
 \operatorname{Hilb}_z\grF_3\mathcal N
 =z^{9c_\rr-2}\frac{\bigl(1+(b_2(S)-1)z\bigr)(1+z^3)}{1-z}\,.
\end{equation*}
In Theorem~\ref{th:finite} one may retain just~\eqref{eq:twocubics} among the cubic relations. Three is the least possible bound on the number of additional letters per word in any presentation by two-sided ideal generators on these letters. This bound persists for arbitrary lifts of the same classes in~$\HH_\rr$.
\end{main}

\begin{proof}[Proof of Theorem~\ref{th:cubic}]
Specialize Theorem~\ref{th:abstractsymbols} to~$A=\AS$. Identify~$L=L(\AS)$ with~$\PPi_\rr$ by~$Y_n(\alpha)\mapsto p_n(\alpha)$, and put~$J=J(\AS)$,~$J_m=J_m(\AS)$. By Theorems~\ref{th:lie} and~\ref{th:normal}, the projection
\begin{equation*}
 \mathcal F\longrightarrow T_{\Q}(L),\qquad
 e_{i,k}\longmapsto0,\qquad Y_n(\alpha)\longmapsto p_n(\alpha)
\end{equation*}
sends~$\mathcal I$ onto~$J$. Indeed a word combination projecting into~$J$ evaluates in the two-sided vertex ideal, so one can subtract an expression containing a vertex letter in every word to obtain a relation with the same projection.

Give~$L$ dimension vector~$\rr$. By Theorem~\ref{th:finite}, the classes of the corrected cubics span~$\grF_3\mathcal N$, so only dimension~$3\rr$ can contribute. In that dimension every word lies in~$F_3\mathcal F$, and the kernel of the projection on~$\mathcal I$ is~$\mathcal I\cap F_2\mathcal F$. The denominator in~\eqref{eq:minrelation} maps onto~$LJ_2+J_2L$ since~$J_0=J_1=0$. Thus
\begin{equation}\label{eq:cubicquotient}
 \grF_3\mathcal N\simeq J_3/(LJ_2+J_2L)\,.
\end{equation}
Each spherical correction projects to zero. Hence~\eqref{eq:cubicquotient} takes~\eqref{eq:twocubics} to the basis~\eqref{eq:abstractcubics}, proving the basis assertion.

Each of these relations has degree~$9c_\rr+s-2+\deg_{\rm coh}(\alpha)/2$. The three inputs contribute~$3(c_\rr-1)+s+1+\deg_{\rm coh}(\alpha)/2$, and each of the three pairs contributes~$2c_\rr$ by~\eqref{eq:series}. Summing over the two ranges of~$s$ and the basis of~$\AS$ gives the claimed Hilbert series.

By Theorem~\ref{th:abstractsymbols}, the quadratics and the projected families~\eqref{eq:twocubics} generate~$J$. Repeating the filtered presentation proof of Theorem~\ref{th:finite} with just these cubics gives the same isomorphism on associated graded spaces and hence the same algebra.

Any set of two-sided ideal generators of~$\mathcal I$ spans~$\mathcal N$ after projection. Since the third layer is nonzero, some relation in every such generating set must contain a word with at least three additional letters. Changing a lift in dimension~$\rr$ adds an element of~$\sph_\rr$ by Theorem~\ref{th:mixed} at~$\mathbf a=0$. Substituting a vertex expression for this difference gives an automorphism of~$\mathcal F$ preserving the filtration in both directions, so the optimal bound is unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:optimal}]
For the lifts~\eqref{eq:chosenY}, Theorems~\ref{th:colon} and~\ref{th:finite} give $\mathcal I=(\mathcal I\cap F_3\mathcal F)$. The direct obstruction in Section~\ref{sec:cubic} gives $\mathcal I\ne(\mathcal I\cap F_2\mathcal F)$. Theorem~\ref{th:cubic} identifies the entire third layer of minimal relations.

Let $Y'_n(\alpha)$ be arbitrary lifts of the same classes and let $\varepsilon'$ denote the new evaluation. Choose a polynomial $w_{n,\alpha}\in\mathcal T_\rr$ in vertex letters with $\varepsilon(w_{n,\alpha})=Y'_n(\alpha)-Y_n(\alpha)$, as in the preceding proof. Define the substitution $\Phi_w:\mathcal F\to\mathcal F$ on generators. Then
\[
 \Phi_w(u_{i,k})=u_{i,k},\qquad
 \Phi_w(y_{n,\alpha})=y_{n,\alpha}+w_{n,\alpha},\qquad
 \varepsilon'=\varepsilon\circ\Phi_w .
\]
Subtracting the same vertex polynomials gives the inverse automorphism. Both maps preserve each $F_j\mathcal F$, so $\ker\varepsilon'=\Phi_w^{-1}(\mathcal I)$ satisfies both bounds.
\end{proof}
\subsection{The remaining positive layers and total word length}

The dimension vector separates the two remaining positive layers of~\eqref{eq:minrelation}. Mixed relations account for the first layer and corrected quadratics for the second. Keep~$L=\PPi_\rr$ and put~$H(z)=(1+(b_2(S)-1)z)/(1-z)$.

\begin{cor}\label{cor:positivelayers}
Under the hypotheses of Theorem~\ref{th:cubic} one has
\begin{equation*}
 \grF_1\mathcal N\simeq\bigoplus_{i\in Q_0} L\otimes\HH_{e_i},\qquad
 \grF_2\mathcal N\simeq J_2(\AS),\qquad
 \grF_j\mathcal N=0\quad(j>3)\,.
\end{equation*}
The summand indexed by~$i$ has dimension vector~$\rr+e_i$, and the second layer has dimension vector~$2\rr$. The isomorphisms above are of vector spaces. For the \hyperref[def:worddegrees]{formal shuffle degree} $p$, the first summand at $i$ has the tensor product degree plus $h(e_i)$. In the second layer we grade $J_2(\AS)\subset L^{\otimes 2}$ by assigning $p_n(\alpha)\otimes p_k(\beta)$ degree $4c_\rr-2+n+k+(\deg_{\rm coh}\alpha+\deg_{\rm coh}\beta)/2$ for homogeneous decorations. Thus
\begin{align*}
 \operatorname{Hilb}_z(\grF_1\mathcal N)_{\rr+e_i}
 &=z^{c_\rr-1+h(e_i)}\frac{H(z)}{1-z}\,,\\
 \operatorname{Hilb}_z\grF_2\mathcal N
 &=z^{4c_\rr-2}\left(\frac{H(z)^2-H(z^2)}2-zH(z)\right)\,.
\end{align*}
\end{cor}
\begin{proof}
By Theorems~\ref{th:finite} and~\ref{th:cubic}, the mixed relations, corrected quadratics and selected corrected cubics span~$\mathcal N/F_0\mathcal N$. Their respective dimension vectors are~$\rr+e_i$, $2\rr$ and~$3\rr$, all distinct since~$\rr$ has full support on at least three vertices. In dimension~$3\rr$ the selected classes are independent already in~$\grF_3\mathcal N$, so no combination contributes to a lower positive layer.

In dimension~$\rr+e_i$ the only words besides vertex words are~$Yw$ and~$wY$ with~$Y$ an additional letter and~$w\in\HH_{e_i}$. Project these to~$(\bar Y\otimes w,0)$ and~$(0,\bar Y\otimes w)$ respectively, where~$\bar Y=\Pi(Y)$, and kill vertex words. Every relation has zero constant and linear terms by Theorem~\ref{th:gen}, so the denominator of~\eqref{eq:minrelation} has no two-letter terms. By~\eqref{eq:mixed} a pair projects from a relation precisely when it is~$(v,-(-1)^{h(e_i)}v)$ for~$v\in L\otimes\HH_{e_i}$, since one can subtract vertex words for any spherical value. The kernel on~$\mathcal N_{\rr+e_i}$ is its zeroth layer.

In dimension~$2\rr$ the projection killing vertex letters sends~$\mathcal I$ onto~$J_2(\AS)$ and the denominator in~\eqref{eq:minrelation} to zero since~$J_0=J_1=0$. Its kernel on~$\mathcal N_{2\rr}$ is~$(F_1\mathcal N)_{2\rr}$. This equals~$(F_0\mathcal N)_{2\rr}$, since any combination of corrected quadratics projecting to zero has only vertex words left.

The mixed degree shift is~$h(e_i)$ by the product rule, giving the first series by~\eqref{eq:series}. For the second, count each~$p_n(\alpha)$ with weight~$n+\deg_{\rm coh}(\alpha)/2$, so~$L$ has series~$H(z)$. By the Poincar\'e--Birkhoff--Witt theorem, $J_2(\AS)$ is the kernel of the bracket from~$\Lambda^2 L$ onto the length-two symbols. These symbols have series~$zH(z)$ in input weights, since~\eqref{eq:liebracket} lowers the total mode by one and~$[D_{1,n+1}(\alpha),D_{1,0}(1)]=(n+1)D_{2,n}(\alpha)$. Subtract this series from the exterior square series and restore the shift~$2(c_\rr-1)+2c_\rr$.
\end{proof}

For a word $\omega$ in the free algebra $\mathcal F$, define its total length by
\[
 \ell(\omega)=\#\{\text{vertex letters in }\omega\}+\ell_y(\omega),
 \qquad
 \ell_y(\omega)=\#\{\text{additional letters in }\omega\}.
\]
The triangular change $\Phi_w$ preserves the filtration by $\ell_y$. It need not preserve total length, since a single additional letter can acquire a correction with $|\rr|$ vertex letters. For arbitrary lifts $Y'_n(\alpha)$ of the same prescribed classes, use the evaluation $\varepsilon'$ above and set
\[
 \mathcal I'=\ker(\varepsilon':\mathcal F\to\HH),\qquad
 \mathcal N'=\mathcal I'/(\mathcal F_+\mathcal I'+\mathcal I'\mathcal F_+).
\]
To bound total length for these lifts, we count the vertex letters needed to cancel a nonzero mixed commutator.

\begin{cor}\label{cor:totallength}
Under the hypotheses of Theorem~\ref{th:rank}, every set of two-sided ideal generators of~$\mathcal I'$ contains a relation with a word of total length at least~$|\rr|+1$. No constant bounds the total word length uniformly over any mutation class of Theorem~\ref{th:transport} on these generators.
\end{cor}
\begin{proof}
Fix~$i\in Q_0$. On~$\mathcal I'$ take the component of dimension~$\rr+e_i$, retain only the two-letter terms and evaluate them by $\varepsilon'$. This linear map kills~$\mathcal F_+\mathcal I'+\mathcal I'\mathcal F_+$ by independence of the generators modulo products. Indeed every such product has at least three letters in each word. Choose $Y=Y'_n(\alpha)$ with $\alpha$ a basis element. By~\eqref{eq:nonzeromixed} some $k$ gives
\[
 0\ne e_{i,k}*Y-(-1)^{h(e_i)}Y*e_{i,k}\in\sph_{\rr+e_i},
\]
where membership follows from~\eqref{eq:mixed}. Subtracting a vertex expression for this value gives a relation on which the linear map is nonzero.

The classes of any ideal generators span~$\mathcal N'$, even for inhomogeneous generators. Thus some generator has nonzero mixed value in the chosen component. Its other terms there must cancel this value, and every such term is a vertex word of length~$|\rr|+1$. Theorem~\ref{th:transport} gives unbounded~$|\rr|$ in each mutation class.
\end{proof}

For~$\PP^2,\FF_0,\FF_1,\dP_2,\dP_3$ in Figure~\ref{fig:cuts} the respective lower bounds are~$4,5,5,6,7$.
\section{The BPS Lie algebra at slope zero}\label{sec:bps}

We return to the semistable algebra of Theorem~\ref{th:rank} to determine which symbols come from ordinary BPS classes. A character calculation gives the graded dimensions of the first perverse step. To identify the classes themselves we push the complex from the quiver moduli space to the symmetric product of the surface. The first step then picks out the small diagonal summand, whose image in the vertex quotient consists of symbols of order zero.

The Lie algebra~$\raylie$ is generated in the vertex quotient. The ordinary BPS Lie algebra of Davison and Meinhardt lives in the semistable algebra~$\mathcal A=\bigoplus_{m\ge0}\mathcal A_m$ at slope zero. Fix the cut and weight $\theta$ of Theorem~\ref{th:rank}. Only multiples of $\rr$ have slope zero. To construct the quotients by geometric invariant theory through a fixed length $m\ge1$, choose
\[
 \theta^{[m]}\in\rr^\perp\cap\Q^{Q_0},\qquad
 \operatorname{sgn}\theta^{[m]}(\mathbf b)=\operatorname{sgn}\theta(\mathbf b)
 \quad(\mathbf b\in\mathbb N^{Q_0},\ \mathbf b\le m\rr).
\]
These finitely many sign conditions cut out a relatively open neighborhood of $\theta$ in the real subspace defined by the zero signs. This subspace is defined over $\Q$, so a rational choice exists. Clearing denominators by a positive integer gives an integral weight. For dimensions $l\rr$ with $1\le l\le m$, the semistability inequalities and the equalities defining slope-zero factors are unchanged. We use $\theta^{[m]}$ only for quotient charts and retain $\theta$ in the PBW theorem.

At slope zero, polystability means
\[
 M\simeq\bigoplus_{a=1}^k N_a,\qquad N_a\ \theta\text{-stable},\qquad
 \theta(\dim N_a)=0\quad(1\le a\le k).
\]
Let
\begin{equation*}
 c(m)=\dim F_{m\rr}=m^2c_\rr,\qquad
 \eta_m:\mathfrak U_m=[Y_{m\rr}^{\theta\text{-}\mathrm{ss}}/G_{m\rr}]
 \longrightarrow M_m=Y_{m\rr}^{\theta\text{-}\mathrm{ss}}/\!/G_{m\rr}
\end{equation*}
denote the cut dimension and the good moduli map to the space of polystable quiver representations. In particular $\mathcal O_{M_m}\simeq\eta_{m*}\mathcal O_{\mathfrak U_m}$ and $\eta_{m*}$ is exact on quasi-coherent sheaves. Write $\varphi_m$ for the restriction of $\varphi_{f_{m\rr}}$ to this stack, extended from the zero fiber.

\paragraph{Perverse and virtual degrees.}
On a variety $X$ we use the derived category $D_c^+(X,\Q)$ of bounded-below complexes with constructible cohomology sheaves, with shift $L[k]^j=L^{j+k}$. For bounded $L$ take a stratification adapted to $L$ and write $i_T:T\hookrightarrow X$ for each smooth locally closed stratum. Middle perversity is specified by
\[
 \begin{aligned}
 L\in{}^pD^{\le d}&\iff \mathcal H^j(i_T^*L)=0
     &&\text{for all }T\text{ and }j>d-\dim_\C T,\\
 L\in{}^pD^{\ge d}&\iff \mathcal H^j(i_T^!L)=0
     &&\text{for all }T\text{ and }j<d-\dim_\C T.
 \end{aligned}
\]
Write \({}^p\tau_{\le d},{}^p\tau_{\ge d}\) for the corresponding truncations and
\({}^pH^jL=({}^p\tau_{\ge j}{}^p\tau_{\le j}L)[j]\). For complexes unbounded above we work in bounded degree ranges. Indeed an ordinary tail in degrees $>N$ lies in \({}^pD^{\ge N+1}\), so ordinary truncation through $N$ suffices for \({}^p\tau_{\le d}\) when $N\ge d$.

Set $K_m=R\eta_{m*}(\varphi_m[2c(m)])$. With the duality shift checked below, the virtual grading and the perverse filtration for $m\ge1$ are
\[
 \begin{aligned}
 \mathcal A_m^j
   &:=H_c^{2c(m)-j}(\mathfrak U_m,\varphi_m)^\vee
   \simeq\mathbb H^j(M_m,K_m)
   \xrightarrow[\Psi_m]{\ \sim\ } H_{-j}^{\BM}(\Coh_m(S),\Q),\\
 \mathsf P_{\le d}\mathcal A_m
   &:=\operatorname{im}\big(\mathbb H^*(M_m,{}^p\tau_{\le d}K_m)
      \longrightarrow\mathbb H^*(M_m,K_m)\big).
 \end{aligned}
\]
Place $\mathcal A_0=\Q$ in virtual and filtration degree zero, so $\mathsf P_{\le d}\mathcal A_0$ is $\Q$ for $d\ge0$ and zero otherwise. Set
\[
 \mathsf P_{\le d}\mathcal A=\bigoplus_{m\ge0}\mathsf P_{\le d}\mathcal A_m,
 \qquad \mathfrak b_m=\mathsf P_{\le1}\mathcal A_m\quad(m\ge1).
\]
On the positive-length part of this first step use the commutator of the semistable product,
\[
 \mathfrak b=\bigoplus_{m\ge1}\mathfrak b_m,\qquad
 [v,w]_{\mathcal A}=v*w-w*v .
\]
Closure under this bracket and the shift of~\cite[Section 5.3 and Corollary 6.11]{PBW} are recalled below. Write $\mathfrak b_m^j=\mathfrak b_m\cap\mathcal A_m^j$. The signed reduction and the surface quotient of~\eqref{eq:exactideal} give
\[
 \begin{aligned}
 &\Theta_0=\mathrm{id},\qquad \Theta_m=(-1)^{c_\rr\binom m2}\Psi_m\quad(m\ge1),\qquad
 \Theta=\bigoplus_{m\ge0}\Theta_m,\\
 &q:\mathcal B(S)^{\rm op}\twoheadrightarrow C_S
   \xrightarrow[\eqref{eq:exactideal}]{\ \sim\ }\rayalg,\qquad
 \bar\Pi=q\circ\Theta:\mathcal A\xrightarrow{\ \Theta\ }\mathcal B(S)^{\rm op}
   \xrightarrow{\ q\ }\rayalg .
 \end{aligned}
\]
Here $q$ denotes the composite of the canonical projection and the indicated isomorphism. For $x,y\in\mathcal B(S)$ and $\gamma\in H^*(S,\Q)$ put
\[
 \ad_{\rm op}(x)y=y\star x-x\star y,\qquad
 I=c_1(K_S)H^*(S,\Q),\qquad
 \bar\gamma=\gamma+I\in\AS.
\]

\begin{main}[BPS classes at slope zero]\label{th:bps}
Under the hypotheses of Theorem~\ref{th:rank}, the ordinary BPS Lie algebra~$\bigoplus_{m\ge1}\mathfrak b_m$ is abelian. In each positive length there is a graded vector space isomorphism
\begin{equation}\label{eq:bpswords}
 \iota_m:H^*(S,\Q)[2]\xrightarrow{\sim}\mathfrak b_m,\qquad
 \iota_m(\gamma)=\Theta_m^{-1}\left(
 \frac{\ad_{\rm op}(\mathsf{T}_1(1))^{m-1}}{(m-1)!}\,\mathsf{T}_0(\gamma)\right).
\end{equation}
Moreover
\begin{equation}\label{eq:bpsimage}
 \bar\Pi\iota_m(\gamma)=E_{m,0}(\bar\gamma),\qquad
 \ker(\bar\Pi|_{\mathfrak b_m})=\iota_m(I),\qquad
 \bar\Pi(\mathfrak b_m)=E_{m,0}(\AS)\,.
\end{equation}
\end{main}

Thus exactly the order-zero symbols come from the ordinary BPS Lie algebra. Already in length two, $\iota_2(1)$ survives as~$[E_{1,1}(1),E_{1,0}(1)]$, although~$\PPi_{2\rr}=0$. Section~\ref{sec:bpssymprod} identifies the underlying summand on the symmetric product. We complete the proof in Section~\ref{sec:bpscomm}. Corollaries~\ref{cor:bpsfiltration} and~\ref{cor:poissonstep} compute the induced filtration on~$\rayalg$ and its Poisson bracket.

\subsection{The first perverse step}

For the Euler form~$\chi_Q(\mathbf d,\mathbf e)=\sum_i d_i e_i-\sum_{a:i\to j}d_i e_j$, formula~\eqref{eq:series} gives
\begin{equation*}
 \chi_Q(l\rr,m\rr)=-2c_\rr lm,\qquad
 \dim\mathfrak U_m=2c(m),\qquad
 (\mathbb D_{\mathfrak U_m}\varphi_m)[-2c(m)]\simeq\varphi_m[2c(m)]\,.
\end{equation*}
The last identity uses smoothness and duality for shifted vanishing cycles, forgetting Tate twists. Thus the virtual cohomological degree on~$\mathcal A_m$ is minus the surface stack homological degree under~$\Psi_m$, as in Lemma~\ref{lem:descent}. For example, in length one $\mathsf{T}_0(1)$ has virtual degree $-2$ and $\mathsf{T}_1(1)$ has degree zero.

We verify the shift directly on the framed approximations in~\cite[Lemma 4.1, (54), (56) and Section 5.3]{PBW}. Take stability parameters~$\zeta_i=-\theta_i+\sqrt{-1}$. The realization in (28)--(29) of that paper gives our shifted vanishing cycles. For $\mathbf f=(f_i)\in\mathbb N^{Q_0}$ a framing of a semistable representation $M$ of dimension $m\rr$ consists of maps
\[
 h_i:\C^{f_i}\to M_i,\qquad a=\sum_i f_i mr_i.
\]
Framed stability requires that any subrepresentation $N\subseteq M$ with $\theta(\dim N)=0$ and $\operatorname{im}h_i\subseteq N_i$ for every $i$ be all of $M$. In particular, the open of full-rank framings used below is given by $\rank h_i=mr_i$ for every $i$, with $f_i\ge mr_i$.

The smooth framed space has dimension~$2c(m)+a$ and the compactly supported expression uses shift~$[2c(m)+2a]$. Dualizing gives shift~$[2c(m)]$. In any fixed range the full-rank framing spaces compute the direct image with this shift. Indeed their fibers over the stack are products of complex Stiefel varieties with vanishing positive cohomology in that range for sufficiently large~$f_i$. The restriction from the projective framed approximations induces isomorphisms on these bounded perverse truncations by the cited comparison. This identifies the filtration defined by~$K_m$ with the framed one.

The Euler form is symmetric and even on this slope, so the genericity condition of~\cite[Definition 3.1]{PBW} holds there and the sign twist can be taken trivial. Use the whole semistable category at this slope. By~\cite[Theorem C, (18)--(21), Proposition 5.7 and Corollary 6.11]{PBW}, the perverse cohomology of~$K_m$ starts in degree at least one. The first step in hypercohomology is the ordinary BPS space including the half-Tate shift. It is closed under the commutator upon summing over positive lengths. In the associated perverse grading the symmetric algebra description has factors
\begin{equation}\label{eq:pervcount}
 u^n\mathfrak b_m\quad(m\ge1,\ n\ge0),\qquad
 \deg_{\rm coh}(u)=2,\qquad
 \deg_{\mathsf P}(u^n\mathfrak b_m)=2n+1\,.
\end{equation}
Here~$u$ records a classifying-space power. Indeed the relative formula uses total perverse cohomology, with the direct sum of polystable objects giving finite pushforward. This pushforward is perverse exact. Taking global cohomology gives the stated count by the K\"unneth formula and exactness of symmetric invariants in characteristic zero. Proposition 5.7 of~\cite{PBW} identifies it with the associated grading of the ambient filtration used here.

The surface formula~\cite[Section 9.1, Proposition 9.1]{DHS} identifies the underlying graded vector space of~$\mathcal B(S)$ with
\begin{equation*}
 \Sym\left(\bigoplus_{m\ge1}H^*(S,\Q)[2]\otimes\Q[u]\,w^m\right),
\end{equation*}
where~$w$ records length. In particular all degrees are even, also on~$\mathfrak b_m$ by Proposition~\ref{prop:product}. Compare the two symmetric algebra characters inductively in length. At length~$m$ the contributions involving only smaller lengths agree by induction. The remaining terms on both sides have a common factor~$(1-s^2)^{-1}$ in the cohomological variable~$s$. Cancelling gives
\begin{equation}\label{eq:bpscount}
 \sum_j\dim\mathfrak b_m^j\,s^j=s^{-2}+b_2(S)+s^2\,.
\end{equation}
The series are bounded below with finite coefficients at fixed length.

\subsection{Pushforward to the symmetric product}\label{sec:bpssymprod}

Write~$S^{(m)}=S^m/\mathfrak S_m$ and let~$p_m:\Coh_m(S)\to S^{(m)}$ send a sheaf~$N$ to~$\sum_{x\in\operatorname{Supp}N}\operatorname{length}(N_x)x$. It is the good moduli map~\cite[Section 9.1]{DHS}. Put
\begin{equation*}
 \mathcal L_m=Rp_{m*}\omega_{\Coh_m(S)},\qquad
 \Delta_m:S\to S^{(m)},\quad x\mapsto mx,\qquad
 \mathcal D_m=\Delta_{m*}\Q_S[2]\,.
\end{equation*}
Let~$\mathfrak J_m=[\operatorname{Jac}_{m\rr}(Q,W)^{\theta\text{-}\mathrm{ss}}/G_{m\rr}]$ and let~$C_m\subseteq M_m$ be its good moduli space. This is a closed subspace by exactness of reductive invariants on quotient charts. The trace vanishes on the critical locus by linearity in the cut variables. The complex~$K_m$ is supported on~$C_m$ since~$\varphi_m$ is supported on~$\mathfrak J_m$. We also write~$K_m$ for the corresponding complex on~$C_m$. Closed direct image is fully faithful and perverse exact. Thus we still truncate in the ambient perverse structure of~\cite[Warning 5.5]{PBW}.

\begin{lem}\label{lem:bpspush}
Forgetting cut arrows on~$\mathfrak J_m$ induces an affine map~$h_m:C_m\to S^{(m)}$. There are identifications
\begin{equation}\label{eq:bpspush}
 Rh_{m*}K_m\simeq\mathcal L_m,\qquad
 Rh_{m*}({}^p\tau_{\le1}K_m)\simeq\mathcal D_m\,.
\end{equation}
Under the first identification the map from the second complex is the inclusion of the small diagonal summand of~\({}^pH^0\mathcal L_m\) followed by the truncation map to~$\mathcal L_m$.
\end{lem}

The assertion about the small diagonal concerns the direct image along $h_m$. We make no assertion here about its support on $C_m$ before pushforward.

\begin{proof}
Proposition~\ref{prop:stable} gives the forgetful map to~$\Coh_m(S)$ and hence~$h_m$ by the universal property of the good moduli space. On the noncut relation locus take a standard affine chart of its semistable quotient. The inverse image before taking the quotient is affine. In its product with~$F_{m\rr}$ impose the remaining Jacobi equations. This gives a closed affine scheme and Proposition~\ref{prop:stable} leaves no further stability condition. The resulting open in the semistable Jacobi locus is saturated since it is the inverse image of the chart under the composite through~$h_m$. Its reductive quotient is affine. These charts cover~$S^{(m)}$.

On the critical stack the two maps to~$S^{(m)}$ agree. Recall the product open and projection of Lemma~\ref{lem:descent}, with $G=G_{m\rr}$,
\[
 \mathcal Y=[(U_m\times F_{m\rr})/G]\subseteq\mathfrak U_m,\qquad
 p_F:\mathcal Y\to [U_m/G],\qquad i:[Z_m/G]\hookrightarrow[U_m/G].
\]
The open $\mathcal Y$ contains the whole critical support by Section~\ref{sec:product}. Relative dimensional reduction there gives
\begin{equation*}
 Rp_{F*}\big((\varphi_m|_{\mathcal Y})[2c(m)]\big)\simeq i_*\omega_{[Z_m/G]}\,,
 \qquad [Z_m/G]\simeq\Coh_m(S)\,.
\end{equation*}
This is the dual form of~\cite[Theorem A.1, (88) and Section A.2]{D}. Both sides are supported on the closed relation stack in the noncut open. We can therefore identify them on that stack and compose with~$Rp_{m*}$. This proves the first identification, inducing the unsigned~$\Psi_m$ on hypercohomology.

To isolate the first perverse step after pushforward, we first split the complex in bounded perverse degrees. The smooth stack~$\mathfrak U_m$ is of finite type with affine diagonal. By~\cite[Theorem 5.1 and Corollary A.2]{Kinjo}, $R\eta_{m*}\Q_{\mathfrak U_m}[2c(m)]$ splits into its shifted perverse cohomology and~$R\eta_{m*}$ commutes with vanishing cycles for the descended trace. Apply perverse-exact shifted vanishing cycles to these splittings and extend from the zero fiber. It follows that each~\({}^p\tau_{\le N}K_m\) splits in the same sense. This argument requires no purity assumption on the vanishing cycles.

Put~$B_m'={}^p\tau_{\le1}K_m$. For~$N>1+\dim C_m$ the tail~\({}^p\tau_{>N}K_m\) has ordinary degrees at least~$N+1-\dim C_m$. Ordinary direct image preserves this lower bound, which also gives a perverse lower bound. The splitting through degree~$N$ therefore makes
\begin{equation*}
 {}^pH^j Rh_{m*}B_m'\longrightarrow{}^pH^j\mathcal L_m
 \quad\text{a split injection for }j\le1\,.
\end{equation*}
Affineness gives~$Rh_{m*}B_m'\in{}^pD^{\le1}$ by Artin vanishing~\cite[Theorem 4.1.1]{BBD}. By~\cite[Proposition A.4, (71)--(72)]{DavSurf}, $\mathcal L_m$ has only nonnegative even perverse degrees. Hence~$Rh_{m*}B_m'$ is perverse and is a summand of~\({}^pH^0\mathcal L_m\). Its map to~$\mathcal L_m$ factors uniquely through this zeroth truncation by perverse orthogonality.

To identify the summand write $\lambda\vdash m$ for a partition, so
\[
 \lambda=(\lambda_1,\ldots,\lambda_l),\qquad
 \lambda_1\ge\cdots\ge\lambda_l\ge1,\qquad
 \sum_{i=1}^l\lambda_i=m .
\]
Put $G_\lambda=\{\sigma\in\mathfrak S_l:\lambda_{\sigma(i)}=\lambda_i\ \forall i\}$ and let $a_\lambda:S^l\to S^{(m)}$ send $(x_i)$ to $\sum_i\lambda_i x_i$. The commutative algebra in~\cite[Proposition A.4, (72)]{DavSurf} uses convolution under addition of cycles. In length~$m$ its decomposition is
\begin{equation}\label{eq:partitionbps}
 {}^pH^0\mathcal L_m\simeq
 \bigoplus_{\lambda\vdash m}
 (a_{\lambda*}\Q_{S^l}[2l])^{G_\lambda}\,.
\end{equation}
Each summand is the simple intersection complex of the closure of its multiplicity stratum. Indeed~$a_\lambda$ is finite and its direct image has stalks only in degree~$-2l$. Duality gives the matching costalk bound, so the support and cosupport inequalities are strict on the boundary. The invariant local system on the open stratum has rank one and is constant, since~$G_\lambda$ acts transitively on the orderings there. The supports are pairwise distinct.

A summand with~$l>1$ contributes~$H^0(S^l,\Q)^{G_\lambda}=\Q$ in degree~$-2l<-2$. Such a summand is impossible by~\eqref{eq:bpscount}. Indeed~$\mathbb H^*(C_m,B_m')$ maps injectively to~$\mathbb H^*(C_m,K_m)$ by the bounded splittings above, taking~$N$ sufficiently large for each degree. Its image is~$\mathfrak b_m$. The coefficient of~$s^{-2}$ forces the sole remaining summand, for~$\lambda=(m)$, to occur once. This proves~\eqref{eq:bpspush}.
\end{proof}

\subsection{Commutators on the small diagonal}\label{sec:bpscomm}

\begin{proof}[Proof of Theorem~\ref{th:bps}]
By Lemma~\ref{lem:bpspush}, $\Theta_m(\mathfrak b_m)$ is the image of~$\mathbb H^*(S^{(m)},\mathcal D_m)$ in the surface algebra. The sign of~$\Theta_m$ leaves the subspace unchanged. All these subspaces commute by the commutative product on the zeroth perverse piece in~\cite[Section 9.1]{DHS}. Proposition~\ref{prop:product} gives the vanishing of the ordinary BPS bracket.

To construct representatives of these commuting classes, choose inclusions~$\mathcal D_m\to\mathcal L_m$ from the lemma, using~$\mathsf{T}_0$ at length one. They are unique up to scalar. We show that taking the opposite commutator with~$\mathsf{T}_1(1)$ sends one inclusion to a nonzero scalar multiple of the next, with the same scalar for every decoration.

For addition~$\mu:S^{(l)}\times S^{(m)}\to S^{(l+m)}$, $(A,B)\mapsto A+B$, the relative surface product is a morphism
\begin{equation*}
 R\mu_*(\mathcal L_l\boxtimes\mathcal L_m)\longrightarrow\mathcal L_{l+m}\,.
\end{equation*}
For~$0\to N\to E\to P\to0$ take inputs~$(P,N)$ as in~\cite[Section 1.3]{MMSV}, interchanging the factors of~\cite[Sections 5.2 and 7.1]{DHS}. Both operations take the virtual pullback for a three-term representative of~$R\operatorname{Hom}_S(P,N)[1]$ and then the proper pushforward forgetting the subobject. One can use the same representative in both constructions by the resolution property~\cite[Proposition B.14]{DHS}. The virtual rank is zero by the surface Euler pairing for sheaves of finite length. The choice of representative for the complex does not affect the operation~\cite[Proposition 4.9]{DHS}. On disjoint supports both orders identify with direct sum. The two derived Hom complexes vanish there, so the pullbacks have the canonical rank-zero orientation and the splittings of the extensions are unique.

At length one the scalar Chern class gives a morphism~$\mathcal D_1[-2]=\Q_S\to\mathcal L_1$ inducing~$\mathsf{T}_1$, using~$\Coh_1(S)=S\times B\C^*$. With~$a:S\times S\to S^{(m+1)}$, $a(p,q)=p+mq$, the difference of the two products on this morphism and the inclusion for~$m$ is a morphism
\begin{equation*}
 a_*\Q_{S\times S}[2]\longrightarrow\mathcal L_{m+1}\,.
\end{equation*}
Let~$j$ include the complement of the diagonal in~$S\times S$. This complement is the inverse image of the complement of the small diagonal under the finite map~$a$. The difference vanishes after precomposition with~$a_*j_!\Q[2]$ by the disjoint-support calculation and adjunction. The open-closed triangle therefore factors it through restriction to the diagonal
\begin{equation*}
 a_*\Q_{S\times S}[2]\longrightarrow
 \mathcal D_{m+1}\longrightarrow\mathcal L_{m+1}\,.
\end{equation*}
The space of choices for the second arrow before imposing the factorization is one-dimensional by~\eqref{eq:partitionbps} and perverse nonnegativity. The first arrow takes~$1\boxtimes\gamma$ to~$\gamma$.

At length one~$\bar\Pi\iota_1(\gamma)=E_{1,0}(\bar\gamma)$ by~\eqref{eq:exactideal}. If~\eqref{eq:bpswords} gives the diagonal inclusion in length~$m$ with the prescribed quotient image, then
\begin{equation*}
 [E_{1,1}(1),E_{m,0}(\bar\gamma)]=mE_{m+1,0}(\bar\gamma)
\end{equation*}
by~\eqref{eq:liebracket}. For~$\gamma=1$ this is nonzero, so the factor through~$\mathcal D_{m+1}$ is nonzero. Dividing the commutator by~$m$ normalizes the next inclusion for all~$\gamma$. Induction proves~\eqref{eq:bpswords} and~\eqref{eq:bpsimage}, including the kernel by injectivity in~\eqref{eq:lieiso}.
\end{proof}

\subsection{The induced perverse filtration}

For either algebra below write $\operatorname{sym}(v_1,\ldots,v_k)=\frac{1}{k!}\sum_{\sigma\in\mathfrak S_k}v_{\sigma(1)}\cdots v_{\sigma(k)}$ using its own multiplication, with empty product~$1$. On the quotient put~$\mathsf P_{\le d}\rayalg=\bar\Pi(\mathsf P_{\le d}\mathcal A)$. For~$m\ge1$ write~$P_1(m\rr)$ for the first power sum of~\eqref{eq:chosenY} with the coefficients of~\eqref{eq:primitive}.

\begin{cor}\label{cor:bpsfiltration}
For the fixed slope of Theorem~\ref{th:bps}, the two spaces~$\mathsf P_{\le d}\mathcal A$ and~$\mathsf P_{\le d}\rayalg$ are spanned by symmetrized products of the respective factors
\begin{equation}\label{eq:bpsfiltration}
 P_1(m\rr)^n\iota_m(\gamma),\qquad E_{m,n}(\bar\gamma)
 \qquad (m\ge1,\ n\ge0,\ \gamma\in H^*(S,\Q))
\end{equation}
of total weight at most~$d$, assigning weight~$2n+1$ to either factor. In each case the unordered monomials with coefficients in a basis of the respective decoration space give a basis after symmetrization.
\end{cor}
\begin{proof}
For the universal sheaf~$\mathcal E$ on~$S\times\Coh_m(S)$ let~$p$ and~$p_S$ project to the stack and the surface, respectively. The vertex bundles under Proposition~\ref{prop:stable} are~$p_*(\mathcal E\otimes p_S^*E_i)$. There are no higher direct images. Thus~\eqref{eq:primitive} and the projection formula identify the power sum under~$\Theta_m$ with
\begin{equation*}
 \sum_i a_i c_1\big(p_*(\mathcal E\otimes p_S^*E_i)\big)
 =c_1(\det p_*\mathcal E)\,.
\end{equation*}
Here relative reduction commutes with the vertex coefficients. The untwisted determinant is allowed in~\cite[Section B.8]{DHS} since the Hilbert polynomial is the positive constant~$m$. By Proposition 9.1 of that paper, symmetrized products of the determinant powers on the small diagonal summands form a basis after choosing homogeneous decoration bases. Reversal of the product preserves symmetrization, and the normalizations in~\eqref{eq:bpswords} rescale each diagonal inclusion by a nonzero scalar.

Multiplication respects~$\mathsf P$ and first Chern classes of the vertex determinants raise its index by at most two~\cite[Proposition 5.7 and Lemma 5.8]{PBW}. The members of this basis of weight at most~$d$ therefore belong to~$\mathsf P_{\le d}\mathcal A$. In each length and cohomological degree, their count equals the dimension of this step by~\eqref{eq:pervcount}. This proves equality. Changing decoration bases preserves these spans by linearity.

The additive power sum acts by a derivation on~$\HH$, preserving the vertex ideal since it sends vertex letters to vertex letters. Semistable restriction~\eqref{eq:restriction} commutes with this action. By Theorems~\ref{th:rank}, \ref{th:lie} and~\ref{th:normal},
\[
 \bar\Pi\circ\operatorname{res}=\Pi_{\rm top}|_{\HH^{(\rr)}},
 \qquad
 \ker\bar\Pi=\operatorname{res}(\mathfrak v\cap\HH^{(\rr)}).
\]
Here the second identity uses surjectivity of restriction. Thus the action descends through $\bar\Pi$. On the quotient it satisfies
\begin{equation*}
 P_1(m\rr) E_{m,n}(\alpha)=m E_{m,n+1}(\alpha)\,.
\end{equation*}
Indeed the formula holds in length one, and the right side defines a derivation of~\eqref{eq:liebracket} since the two extra terms~$ab$ and~$-ab$ cancel. Length one generates by~\eqref{eq:lierec}. Thus the first factor in~\eqref{eq:bpsfiltration} maps to~$m^n$ times the second. The ordinary PBW basis for~$U(\raylie)$ proves the last assertion.
\end{proof}

The filtration here concerns the semistable algebra at slope zero and its quotient. It differs from the filtration~$F$ by additional letters. For instance, all symbols~$E_{m,n}(1)$ lie in~$\rayalg_m$, whereas their perverse indices~$2n+1$ are unbounded with~$m$ fixed.

\begin{cor}\label{cor:poissonstep}
Write~$\mathsf P_d=\mathsf P_{\le d}\rayalg$, with~$\mathsf P_d=0$ for~$d<0$. For all nonnegative~$d,e$,
\begin{equation}\label{eq:poissonstep}
 [\mathsf P_d,\mathsf P_e]\subseteq \mathsf P_{d+e-3}\,.
\end{equation}
The uniform drop of three is sharp. The induced bracket on~$\operatorname{gr}^{\mathsf P}\rayalg=\bigoplus_d \mathsf P_d/\mathsf P_{d-1}$, defined by
\begin{equation*}
 \{x+\mathsf P_{d-1},y+\mathsf P_{e-1}\}=[x,y]+\mathsf P_{d+e-4}\qquad (x\in \mathsf P_d,\ y\in \mathsf P_e),
\end{equation*}
identifies this algebra with~$\Sym(\raylie)$ carrying the linear Poisson bracket. Here the symmetric algebra is ordinary and the bracket has filtration degree~$-3$.
\end{cor}
\begin{proof}
By Corollary~\ref{cor:bpsfiltration} a basis symbol~$E_{a,n}(\alpha)$ has weight~$2n+1$. Every nonzero bracket with~$E_{b,l}(\beta)$ has weight
\begin{equation*}
 2(n+l-1)+1=(2n+1)+(2l+1)-3\,.
\end{equation*}
Consequently reordering two adjacent symbols changes a word by a word of weight three less, or by zero. Induction on the number of factors shows that each word agrees with its symmetrization modulo terms of weight at most its weight minus three. This proves~\eqref{eq:poissonstep} and gives the symmetric algebra by the basis assertion. The commutator identity gives the Leibniz rule, so the bracket is determined by~\eqref{eq:liebracket} on the linear generators. Finally
\begin{equation*}
 [E_{1,1}(1),E_{1,0}(1)]=E_{2,0}(1)\in \mathsf P_1\setminus \mathsf P_0
\end{equation*}
has inputs of weights three and one. This rules out a larger uniform drop.
\end{proof}

In Section~\ref{sec:plane} the plane example illustrates how this filtration separates two classes of the same length and polynomial degree.

\subsection{Comparing the quotients}

Suppose the hypotheses of Theorem~\ref{th:rank} hold. In each nonzero dimension $\mathbf d$ the three quotients of $\HH_{\mathbf d}$ under consideration are
\[
 \PPi_{\mathbf d}=\frac{\HH_{\mathbf d}}{(\HH_+^2)_{\mathbf d}},\qquad
 (\HH/\sph)_{\mathbf d}=\frac{\HH_{\mathbf d}}{\sph_{\mathbf d}},\qquad
 (\HH/\mathfrak v)_{\mathbf d}=\frac{\HH_{\mathbf d}}{\mathfrak v_{\mathbf d}} .
\]
The first removes all products of positive dimensions. The second removes the span of words made entirely of vertex letters. The third removes the span of words containing at least one vertex letter. Only the third is used here as a quotient algebra. In particular, the map
\[
 \HH_{\mathbf d}/\sph_{\mathbf d}\longrightarrow
 \HH_{\mathbf d}/\mathfrak v_{\mathbf d},\qquad
 v+\sph_{\mathbf d}\longmapsto v+\mathfrak v_{\mathbf d}
\]
is a map of vector spaces.

In dimension $\rr$, a word containing an additional letter consists of that letter alone. Thus
\[
 (\HH_+^2)_\rr=\sph_\rr=\mathfrak v_\rr,\qquad
 \PPi_\rr=(\HH/\sph)_\rr=(\HH/\mathfrak v)_\rr=\rayalg_1 .
\]
In dimension $2\rr$ every word is a product, so $\PPi_{2\rr}=0$. The other two quotients differ. In fact, $\mathfrak v_{2\rr}=(F_1\HH)_{2\rr}$, and Theorem~\ref{th:powers} gives an exact sequence of vector spaces
\[
 0\longrightarrow\PPi_\rr\otimes\sph_\rr
 \xrightarrow{\ \bar v\otimes w\mapsto [v*w]\ }
 (\HH/\sph)_{2\rr}\longrightarrow\rayalg_2\longrightarrow0 .
\]
Indeed, the kernel of the last surjection is $(\grF_1\HH)_{2\rr}$ by $F_0\HH=\sph$. Formula~\eqref{eq:rayfactor} identifies it with the indicated tensor product. For example, a product of two lifts of the same nonzero $\bar v$ survives in $\rayalg_2$ by~\eqref{eq:powerinj}, whereas for $0\ne w\in\sph_\rr$ the class $[v*w]$ is nonzero in the middle term and maps to zero in $\rayalg_2$.

\paragraph{The surface quotient.}
The geometric argument uses a fourth quotient, defined on the rank ray alone. Recall the composite $q$ through $C_S$ defined at the beginning of this section. Using $\Pi_{\rm top}=\overline\Pi_{\rm top}\circ\Pi$ from Theorem~\ref{th:normal}, the maps of Theorems~\ref{th:rank} and~\ref{th:lie} give the factorization
\[
 \HH^{(\rr)}\xrightarrow{\ \mathcal R\ }\mathcal B(S)^{\rm op}
 \xrightarrow{\ q\ }\rayalg,\qquad
 q\circ\mathcal R=\Pi_{\rm top}|_{\HH^{(\rr)}} .
\]
The kernel of the second algebra map is generated by $\mathsf{T}_n(\gamma)$ for $n\ge0$ and $\gamma\in I=c_1(K_S)H^*(S,\Q)$. At length one the second map is simply
\[
 H^*(S,\Q)\otimes\Q[t]\longrightarrow\AS\otimes\Q[t],\qquad
 \gamma t^n\longmapsto(\gamma+I)t^n .
\]
Here $m$ records sheaf length on the surface and filtration degree in $\rayalg_m=(\grF_m\HH)_{m\rr}$. The cut algebra $B=\operatorname{End}_S(T)^{\rm op}$ enters through the geometry of $\mathcal R$.

\paragraph{The nonsplit quotient and its Lie subspaces.}
With~$\mathfrak D^+=\bigoplus_{a\ge1}z^a\Q[z\,d/dz]$ denoting the span of~$z^a(z\,d/dz)^n$ for~$a\ge1$, $n\ge0$, let~$O_n$ mean differential order at most~$n$, with~$O_{-1}=0$. Combining Theorems~\ref{th:lie}, \ref{th:normal} and~\ref{th:nosplit} with Section~\ref{sec:intrinsic} gives a nonsplit algebra quotient
\begin{equation*}
 \HH\ \xrightarrow{\ \Pi\ }\ 
 \HH/\mathfrak v
 \ \simeq\ U\!\left(\operatorname{gr}^{O}\mathfrak D^+\otimes\AS\right)\,.
\end{equation*}
Inside~$\raylie\simeq\operatorname{gr}^O\mathfrak D^+\otimes\AS$, length one and order zero pick out different subspaces. In symbol coordinates they give
\begin{equation*}
 \PPi_\rr=z\Q[\xi]\otimes\AS,\qquad
 \bar\Pi\left(\bigoplus_{m\ge1}\mathfrak b_m\right)=z\Q[z]\otimes\AS,\qquad
 \PPi_\rr\cap\bar\Pi\left(\bigoplus_{m\ge1}\mathfrak b_m\right)=z\AS\,.
\end{equation*}
The first subspace generates the Lie algebra under brackets. The second is abelian.
\clearpage
\part{Explicit shuffle algebras for toric models}\label{part:toric}
\section{The five toric presentations}\label{sec:apps}

We first realize each solid arrow in Figure~\ref{fig:cuts} as a map of line bundles. Composing these maps recovers the relations of the cut algebra, while evaluating them at a point gives the corresponding quiver representation. This construction lets us apply Theorems~\ref{th:rank} and~\ref{th:transport} and compute the point classes in Section~\ref{sec:flags} using the same cuts.

For each quiver let~$Q_0=\{1,\ldots,n\}$ and~$\cut_0=\{\alpha\in Q_1\mid s(\alpha)>t(\alpha)\}$. Each term of~$W$ contains precisely one such arrow. Put
\begin{equation}\label{eq:cutalg}
 Q'=Q\setminus\cut_0\,,\qquad
 R_c=\partial_c W\quad(c\in\cut_0)\,,\qquad
 B=\C Q'/(R_c\mid c\in\cut_0)\,.
\end{equation}
In this section~$B$ denotes the cut algebra. We return to its use as an arrow weight in the polynomial calculations. The two paths in each relation run from the head of~$c$ to its tail. We follow the description by cuts and completions in~\cite[Section 2]{X}. We verify the presentations explicitly because the Hall product depends on the bimodule resolution and its differential.

For example, in the $\FF_1$ quiver of Figure~\ref{fig:cuts} the cut arrow $h$ goes from $4$ to $1$. The terms containing $h$ are $hfda$ and $-hgb$. Reading paths from right to left gives
\[
 \partial_h W=fda-gb,\qquad
 1\xrightarrow{a}2\xrightarrow{d}3\xrightarrow{f}4,\qquad
 1\xrightarrow{b}3\xrightarrow{g}4.
\]
Thus the equation for $h$ identifies the two paths from $1$ to $4$ shown here.

Let $\Delta_1,\ldots,\Delta_n$ be the distinct torus-invariant prime divisors in cyclic order, with $\Delta_{n+1}=\Delta_1$. Take the coordinate triangle on the plane, its boundary transforms and exceptional curves on the blow-ups at corners, and the four coordinate fibers on the square. Table~\ref{tab:bundles} lists the classes $[\Delta_i]\in\operatorname{Pic}(S)$, which may repeat. Write $H$ for the pullback of the line class, $\mathsf E_i$ for exceptional divisors, $E=\mathsf E_1$ on $\FF_1$, and $F,G$ for the ruling classes on $\FF_0$. Put
\[
 D_i=\sum_{a=1}^{i-1}\Delta_a,\qquad D_1=0,\qquad
 s_a\in H^0(S,\mathcal O_S(\Delta_a)),\quad \operatorname{div}(s_a)=\Delta_a .
\]
Use fixed line bundles for a Picard basis to identify tensor products of the same class. The last column lists digit strings for the solid arrows of Figure~\ref{fig:cuts} in alphabetical order. A string $a_1\cdots a_l$ at $\alpha:i\to j$ specifies the monomial and the corresponding map
\[
 m_\alpha=\prod_{b=1}^l s_{a_b}\in H^0(S,\mathcal O_S(D_j-D_i)),\qquad
 \mathcal O_S(-D_j)\xrightarrow{\ \cdot m_\alpha\ }\mathcal O_S(-D_i).
\]
\begin{center}
\begin{minipage}{\linewidth}\centering
\refstepcounter{table}\label{tab:bundles}%
\begin{tabular}{@{}lll@{}}
\toprule
$S$ & $[\Delta_1],\ldots,[\Delta_n]$ & Sections for $Q'$\\
\midrule
$\PP^2$ & $H,H,H$ & $1,\ 2,\ 3,\ 1,\ 2,\ 3$\\
$\FF_0$ & $F,G,F,G$ & $1,\ 3,\ 2,\ 4,\ 1,\ 3$\\
$\FF_1$ & $E,H-E,H,H-E$ & $1,\ 3,\ 2,\ 4,\ 12,\ 3,\ 14$\\
$\dP_2$ & $H-\mathsf E_1,H-\mathsf E_2,\mathsf E_2,H-\mathsf E_1-\mathsf E_2,\mathsf E_1$ & $1,\ 34,\ 2,\ 45,\ 3,\ 1,\ 4,\ 15$\\
$\dP_3$ & $\mathsf E_1,H-\mathsf E_1-\mathsf E_2,\mathsf E_2,H-\mathsf E_2-\mathsf E_3,$ & $1,\ 2,\ 3,\ 4,\ 5,\ 45,\ 56,\ 16,\ 12$\\
& $\mathsf E_3,H-\mathsf E_1-\mathsf E_3$ & \\
\bottomrule
\end{tabular}
\par\smallskip
\small Table \thetable. Boundary classes and sections after deletion of the descending arrows.
\end{minipage}
\end{center}

For $X=S$ or a chain $X=D$ of boundary curves we use
\[
 h^q(X,\mathcal F)=\dim_\C H^q(X,\mathcal F),\qquad
 \chi(X,\mathcal F)=\sum_{q\ge0}(-1)^q h^q(X,\mathcal F).
\]
We omit $X$ when it is clear from the sheaf.

\begin{prop}\label{prop:tilt}
For each row, $T=\bigoplus_{i=1}^n\mathcal O_S(-D_i)$ is a tilting bundle with~$\operatorname{End}(T)^{\rm op}=B$ via Table~\ref{tab:bundles}. In particular
the functor~$\Phi$ of~\eqref{eq:equiv}
takes a point sheaf~$k(p)$ to the representation~$P_p$ obtained by evaluating these sections at~$p$.
\end{prop}

\begin{proof}
\textit{Vanishing.} For~$i<j$, the divisor~$D=D_j-D_i$ is a chain of smooth rational curves. The restriction sequence for~$\mathcal O_S\to\mathcal O_D$ gives~$H^*(S,\mathcal O_S(-D))=0$, since~$S$ is rational and the structure sheaf of the chain has only constant global sections and no higher cohomology. In the sequence for~$\mathcal O_S\to\mathcal O_S(D)$ the last term is~$\mathcal O_D(D)$. On a single component its degree is at least~$-1$. For a chain of length at least two its degrees on all components are nonnegative, since each self-intersection is at least~$-1$. Normalizing the chain and matching values at the nodes gives~$H^1(\mathcal O_D(D))=0$ in either case. Since $\chi(\mathcal O_D)=1$ and $\deg\mathcal O_D(D)=D^2$, Riemann--Roch on the chain gives $\chi(\mathcal O_D(D))=1+D^2$. Thus $T$ has no higher self-extensions and
\begin{equation*}
 h^0(\mathcal O_S(D))=2+D^2\,.
\end{equation*}

\textit{The endomorphism algebra.} Sending $\alpha$ to multiplication by $m_\alpha$ defines a homomorphism $\C Q'\to\operatorname{End}(T)^{\rm op}$. The relations equate paths with the same product of sections. For~$i<j$ the numbers~$C_{ij}$ of distinct products are as follows, with vertical bars separating the rows of the strictly upper triangular part. In each case paths with equal products are connected by the relations.
\begin{equation}\label{eq:paths}
\begin{array}{c|l}
\PP^2 & 3,6\mid 3\\
\FF_0 & 2,4,6\mid 2,4\mid 2\\
\FF_1 & 1,3,6\mid 2,5\mid 3\\
\dP_2 & 2,4,5,6\mid 2,3,4\mid 1,2\mid 1\\
\dP_3 & 1,2,3,4,5\mid 1,2,3,4\mid 1,2,3\mid 1,2\mid 1
\end{array}
\end{equation}
Both assertions can be checked by enumerating paths in the acyclic quiver. For each~$i$ start with the empty path at~$i$ and append every outgoing arrow in~$Q'$ recursively, retaining each prefix. At each endpoint join two paths whenever replacing one contiguous side of~$R_c$ by the other gives the second path. For each connected component record the sorted string of all digits on one path, with repetitions. The strings for each endpoint have no duplicates and their counts are~\eqref{eq:paths}. For instance, from~$1$ to~$5$ on~$\dP_2$ the eight paths through~$3$ and the two through~$k$ reduce to six. In traversal order the replacements are~$ade\leftrightarrow bk$, $bcf\leftrightarrow aceh$ and~$kh\leftrightarrow df$. Distinct digit multisets give sections with distinct torus characters, since their zero divisors differ and each is a torus eigenvector. The counts equal~$2+D^2$ entrywise. This proves the asserted presentation.

\textit{Generation.} We show that every point sheaf belongs to the triangulated subcategory generated by the dual collection~$\mathcal O_S(D_i)$. On the plane the three consecutive twists generate all point sheaves by the Koszul complex of two lines. On the square the pencil of~$F$ recovers~$\mathcal O(G)$ from~$\mathcal O(F+G),\mathcal O(2F+G)$. The four bundles of classes~$0,F,G,F+G$ give all point sheaves by the two ruling equations.

On the blow-ups it suffices to obtain the bundles of classes~$0,H,2H$ and, for each~$i$, either~$\mathcal O_{\mathsf E_i}$ or~$\mathcal O_{\mathsf E_i}(-1)$. Indeed the derived pullback of the point blown up has cohomology~$\mathcal O_{\mathsf E_i}$ and~$\mathcal O_{\mathsf E_i}(-1)$ in degrees zero and~$-1$. In the pulled-back Koszul complex the two generators factor through~$\mathcal O(-\mathsf E_i)$ locally over that point. The kernel line is~$\mathcal O(\mathsf E_i)$ and the preceding differential has image that line times the ideal of~$\mathsf E_i$. This gives the stated cohomology. The truncation triangle then recovers either sheaf from the other and the derived pullback. The two sheaves on~$\mathsf E_i$ then give every point there, and off the exceptional curves ordinary pullback suffices.

For~$\FF_1$ the classes are~$0,E,H,2H$ and the first pair gives~$\mathcal O_E(-1)$. For~$\dP_2$ put~$L=H-\mathsf E_1$. The list is
\[
 0,\ L,\ H+L-\mathsf E_2,\ H+L,\ H+2L-\mathsf E_2\,.
\]
The middle pair gives~$\mathcal O_{\mathsf E_2}$ and hence the class~$H+2L$ by the divisor sequence. The pencil of~$L$ now supplies all~$H+kL$, $k\in\mathbb Z$. The pair~$L,H$ gives~$\mathcal O_{\mathsf E_1}$ and~$H+L=2H-\mathsf E_1$ gives~$2H$ using that sheaf. For~$\dP_3$ the list is
\[
 0,\ \mathsf E_1,\ H-\mathsf E_2,\ H,\ 2H-\mathsf E_2-\mathsf E_3,\ 2H-\mathsf E_2\,.
\]
The three successive pairs give~$\mathcal O_{\mathsf E_1}(-1),\mathcal O_{\mathsf E_2},\mathcal O_{\mathsf E_3}$, and the last class then gives~$2H$.

Dualizing preserves generation of point sheaves up to shifts. The bundles in~$T$ in reverse order form an exceptional collection by the vanishings above. Successively taking cones of the evaluation maps from its members, starting with the last, leaves an object right orthogonal to them all. It is zero since all point sheaves lie in their span and detect nonzero objects by Serre duality and derived Nakayama. Finally, $\Phi$ identifies the summands with the projectives~$Be_i$ for the vertex idempotents~$e_i$. It is fully faithful on these generators in all shifts, hence on their triangulated span. The algebra is directed, so resolving the vertex simples in vertex order gives finite projective dimension. This verifies the equivalence for these models.
\end{proof}
\section{Classification and mutation of the toric generators}\label{sec:class}

Section~\ref{sec:apps} identifies the five initial presentations. We now transport the generating space along mutations. The potential remains part of the input throughout.

\begin{main}[Toric mutation classes]\label{th:toric}
Start from any quiver with potential in Figure~\ref{fig:cuts} with~$\rr=\delta=(1,\ldots,1)$. Consider any finite sequence of reduced mutations, possibly empty, and update $\rr$ by~\eqref{eq:rankchange} at each step. The full critical CoHA satisfies~\eqref{eq:answer}. We have~$\PPi_{e_i}=\Q[x_i]$. The only other nonzero piece of~$\PPi$ is~$\PPi_\rr$ in~\eqref{eq:high} with series~\eqref{eq:series}. The five models have $1,2,2,3,4$ additional polynomial families, respectively. The first total dimension at which spherical generation fails is~$|\rr|=\sum_i r_i$, uniquely at~$\rr$. These first dimensions are unbounded in each of the five mutation classes.
\end{main}

\begin{proof}[Proof of Theorem~\ref{th:toric} except for unboundedness]
Proposition~\ref{prop:tilt} identifies the tilting bundle for each model. To apply the mutation theorem it remains to verify the matrix identity~\eqref{eq:matrix}. For~$i<j$ put~$U_{ij}=\#\{\alpha:i\to j\}$ and~$V_{ij}=\#\{\alpha:j\to i\}$ in the full quiver, and set both entries to zero for~$i\ge j$. Thus~$V_{ij}$ counts the cut relations from~$i$ to~$j$. Set~$C_{ii}=1$ for all~$i$ and~$C_{ji}=0$ for~$i<j$. Direct multiplication using the path counts~\eqref{eq:paths} gives~$C(1-U+V)=1$, as required by Theorem~\ref{th:transport}. We can also read off the angular order in~\eqref{eq:angular}. To do so, take~$u_1=(1,0)$ and~$u_2=(0,b)$ with the following remaining vectors. In each row~$b=(B_Q)_{12}$ and~$u_i=(-(B_Q)_{2i}/b,(B_Q)_{1i})$ since~$B_Q$ has rank two by the proof of Corollary~\ref{cor:highann}. The vectors occur in the prescribed cyclic order.
\[
\begin{array}{c|c|l}
 S&b&u_3,\ldots,u_n\\ \hline
 \PP^2&3&(-1,-3)\\
 \FF_0&2&(-1,0),(0,-2)\\
 \FF_1&1&(-2,1),(1,-2)\\
 \dP_2&2&(-1,0),(-1/2,-1),(1/2,-1)\\
 \dP_3&1&(-1,1),(-1,0),(0,-1),(1,-1)
\end{array}
\]

Theorem~\ref{th:transport} gives the classification. In particular the geometric proof of~\eqref{eq:empty} applies to all five models, including nonprimitive dimension vectors. For the original potentials compare the model-specific perturbations in~\cite[Sections 3--7 and Section 8, proof of Theorem 1.1]{X}. The number of additional families is~$n-2$. Every word using an additional generator has dimension at least~$\rr$ coordinatewise. At~$\rr$ the nonzero quotient~\eqref{eq:high} forces a failure of spherical generation, proving the first-dimension assertion.
\end{proof}

\subsection{The first non-spherical components}

For the original cuts we have~$c_\delta=\#\cut_0$ and the omitted slope increment is~$(-K_S)\cdot\Delta_n>0$. Proposition~\ref{prop:width} applies without rotation.

\paragraph{The plane.}
For $\PP^2$ take $\mathbf d=\delta=(1,1,1)$. Each arrow in Figure~\ref{fig:cuts} acts by a scalar. The cut $\cut_0=\{g,h,i\}$ gives
\[
 Y_\delta=\C^9,\qquad X_\delta=\C^6\ \text{with coordinates }a,b,c,d,e,f,
 \qquad F_\delta=\C^3\ \text{with coordinates }g,h,i.
\]
The coefficients of the cut variables in the trace are the signed minors of the matrix of noncut variables. Explicitly,
\[
 f_\delta=g(bf-ce)+h(cd-af)+i(ae-bd),\qquad
 Z_\delta=\left\{x\in X_\delta:\rank\begin{pmatrix}a&b&c\\d&e&f\end{pmatrix}\le1\right\}.
\]
Since $c_\delta=3$ and $n=3$, Theorems~\ref{th:rank} and~\ref{th:gen} give
\[
 \operatorname{Supp}\PPi=\{e_1,e_2,e_3,\delta\},\qquad
 \operatorname{Hilb}_z\PPi_\delta=\frac{z^2}{1-z}.
\]
Thus $\PPi_\delta$ has dimension one in each polynomial degree at least two and vanishes in lower degrees. Every ordering of the three vertices has at least one forward triple of parallel arrows, so every vertex word has degree at least three. The rank condition has codimension two. Its equivariant class gives the quadratic of the opening example, as we verify in Section~\ref{sec:finish}.

\paragraph{The five models.}
Use~$q$ from~\eqref{eq:q} and put~$y_i=x_i-x_1$ for~$2\le i\le n$. On~$\FF_0$, the factor~$C=w_c=x_3-x_2$ is the weight of arrow~$c$. Table~\ref{tab:initial} records the total dimension at which spherical generation first fails, the lowest degree of a new generator and the number of polynomial families in that component. The last column anticipates the polynomial representatives of Theorem~\ref{th:ind}. We construct them in Section~\ref{sec:flags}.

\begin{center}
\begin{minipage}{\linewidth}\centering
\refstepcounter{table}\label{tab:initial}%
\begin{tabular}{@{}lcccl@{}}
\toprule
$S$ & $|\delta|$ & $c_\delta-1$ & $b_2(S)$ & Representatives over~$\Q[x_1]$\\
\midrule
$\PP^2$ & $3$ & $2$ & $1$ & $q$\\
$\FF_0$ & $4$ & $1$ & $2$ & $q,Cq$\\
$\FF_1$ & $4$ & $2$ & $2$ & $q,y_4q$\\
$\dP_2$ & $5$ & $2$ & $3$ & $q,y_4q,y_5q$\\
$\dP_3$ & $6$ & $2$ & $4$ & $q,y_4q,y_5q,y_6q$\\
\bottomrule
\end{tabular}
\par\smallskip
\small Table \thetable. Additional generators in the five initial presentations.
\end{minipage}
\end{center}

With the divisor notation of Table~\ref{tab:bundles}, the integral form in~\eqref{eq:lat} distinguishes the two four-vertex models even though the lattices have the same rank. On~$\FF_0$ a generator is~$F-G$ of norm squared~$2$, while on~$\FF_1$ it is~$H-3E$ of norm squared~$8$. Indeed the canonical classes are~$-2F-2G$ and~$-3H+E$, respectively. In the vertex coordinates of Table~\ref{tab:bundles}, the two generators can be represented by~$(0,1,0,1)$ and~$(0,-3,-1,-2)$ modulo~$\mathbb Z\delta$, via~$D\mapsto(-D\cdot D_i)_{i=1}^n$.

\subsection{Unboundedness and the plane example}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:toric}]
Corollary~\ref{cor:growth} applies to all five classes. For each class we exhibit a sequence of mutations leading to an edge of multiplicity $m\ge3$. For~$\PP^2$ and~$\FF_1$ this already holds. For~$\FF_0$ and~$\dP_2$ mutation at~$2$ produces four arrows~$1\to3$. For~$\dP_3$ mutate successively at~$1,3,6$ to obtain three arrows~$3\to2$ by~\eqref{eq:cong}. Alternate mutations at these two endpoints, starting with an endpoint of minimal rank and breaking ties arbitrarily. The multiplicity stays~$m$. If the ranks are~$x\le y$, the new rank replacing~$x$ is at least~$my-x\ge2y$ by~\eqref{eq:rankchange}. This proves unboundedness.
\end{proof}

Thus for any fixed finite box of dimension vectors, each class contains a model in which every component in the box is generated by vertex classes. The first failure of spherical generation then occurs outside that box.

For the plane the rank vectors can be described in terms of Markov triples, the positive integer solutions of the equation below.

\begin{cor}\label{cor:markov}
For the plane the rank vectors, up to permutation, are all positive integer solutions of
\[
 x^2+y^2+z^2=3xyz\,.
\]
The extra family is free of rank one over~$\Q[t]$ with generator in degree~$3xyz-1$.
\end{cor}
\begin{proof}
The triangle stays cyclic with multiplicity~$3z$ on the side opposite rank~$z$, and similarly for the other two sides. Indeed mutation replaces~$z$ by~$z'=3xy-z>0$ and the opposite multiplicity by~$9xy-3z=3z'$. This exchanges the two roots of~$f(u)=u^2-3xyu+x^2+y^2$. The equation holds initially. Conversely, order a solution by~$x\le y\le z$. Then~$f(y)=x^2+(2-3x)y^2<0$ unless~$x=y=1$. Hence the other positive root is smaller than~$y$. In the exceptional case~$z=1$ or~$2$. This is the classical descent, cf.~\cite[Proposition 5.3]{Br}. Each side contributes~$3xyz$ to the weighted arrow sum, giving the stated degree by~\eqref{eq:series}. For instance~$(2,1,1)$ and~$(5,2,1)$ give degrees~$5$ and~$29$.
\end{proof}
\section{Five polynomial generators}\label{sec:flags}

By Theorem~\ref{th:full}, the class of the point locus in dimension~$\delta$ determines the full shuffle image of each initial model. We first show that its degree is strictly smaller than that of any vertex word in this dimension. We then compute the class directly from the cut equations.

For $U\subseteq Q_0$ define $\mathbf 1_U=\sum_{i\in U}e_i$ and abbreviate $\HH_U=\HH_{\mathbf 1_U}$, with the same convention for $R,G,\lambda$ and $\sph$. In particular $\delta=\mathbf 1_{Q_0}$. Since dimension vectors add, we have the squarefree quotient
\[
 \HH^\sq=\HH\Big/\bigoplus_{\mathbf d:\,\exists i,\ d_i\ge2}\HH_{\mathbf d}
 \ \simeq\ \bigoplus_{U\subseteq Q_0}\HH_U
\]
as vector spaces, with multiplication described in Theorem~\ref{th:main}.

The ring~$R_U=H^*(BG_U;\Q)=\Q[x_i\mid i\in U]$ acts on~$\HH_U$ by equivariant cap product. This action is separate from Hall multiplication. Each~$x_i$ has polynomial degree one. An arrow~$\alpha:i\to j$ has weight~$w_\alpha=x_j-x_i$. We again denote these weights by the corresponding capital letters as in~\eqref{eq:q}, so that $B$ denotes the linear form $w_b$ in the polynomial calculations. For a linear order~$\pi$ on~$U$ let
\begin{equation}\label{eq:word}
p_\pi=\prod_{\substack{\alpha:i\to j\\ i,j\in U,\ i<_\pi j}}w_\alpha\,,\qquad
I_U=(p_\pi\mid \pi\text{ a linear order on }U)\subset R_U\,.
\end{equation}
Parallel arrows contribute separately and an empty product is~$1$. In particular~$R_\varnothing=I_\varnothing=\Q$.

\begin{main}[The five shuffle images]\label{th:main}
For each initial model in Figure~\ref{fig:cuts}, the full critical algebra is identified by~\eqref{eq:ambient} with
\begin{equation}\label{eq:five}
 \lambda(\HH)=\big\langle\,\Q[x_i]\text{ at }e_i\ (i\in Q_0),\ R_{Q_0} q\text{ at }\delta\,\big\rangle_{\star_Q}\,,
\end{equation}
where $q_T=q$ for the indicated cuts, with $q$ as in~\eqref{eq:q}. The algebra~$\HH^\sq$ is isomorphic, by maps linear over~$R_U$ on each component, to~$\bigoplus_{U\subseteq Q_0}J_U$, where
\begin{equation}\label{eq:J}
J_U=I_U\quad(U\subsetneq Q_0)\,,\qquad J_{Q_0}=I_{Q_0}+(q)\,.
\end{equation}
The isomorphism sends~$\sph_U$ onto~$I_U$ for every~$U$, including~$Q_0$. For~$P\in J_U$ and~$P'\in J_{U'}$, their product is zero if~$U\cap U'\ne\varnothing$. Otherwise it is
\begin{equation}\label{eq:shuffle}
P*P'=PP'\prod_{\alpha:i\to j,\ i\in U,\ j\in U'} w_\alpha\ \in J_{U\cup U'}\,.
\end{equation}
\end{main}

Polynomial degree measures codimension in the ambient arrow space. The product in~\eqref{eq:shuffle} adds the number of arrows from the first support to the second to the sum of the input degrees. We use this grading on each individual component.

For~$2\le i\le n$ put~$y_i=x_i-x_1$. In the square model $C=w_c=x_3-x_2$.

\begin{main}[Bases at the diagonal]\label{th:ind}
For each model in Figure~\ref{fig:cuts}, the component~$(\HH_+/\HH_+^2)_\delta$ identifies with~$J_{Q_0}/I_{Q_0}$ under Theorem~\ref{th:main}. It is cyclic over~$R_{Q_0}$, generated by~$\bar q=q+I_{Q_0}$. A free basis over~$\Q[x_1]$ is given by
\begin{equation}\label{eq:bases}
\begin{array}{c|l}
\PP^2 & \bar q\\
\FF_0 & \bar q,\ C\bar q\\
\FF_1,\ \dP_2,\ \dP_3 & \bar q,\ y_4\bar q,\ldots,y_n\bar q
\end{array}\,.
\end{equation}
In particular, none of the five critical CoHAs is spherically generated.
\end{main}

We prove both theorems in Section~\ref{sec:finish}, where Corollary~\ref{cor:algorithm} also gives finite sets of ideal generators in every dimension.

For each row take~$\widetilde q=\lambda_{Q_0}^{-1}(q)$ using the map in~\eqref{eq:ambient}. Replacing~$\bar q$ by~$\widetilde q$ in~\eqref{eq:bases} and applying all powers of~$x_1$ gives explicit additional generators for the initial models in Theorem~\ref{th:toric}. Recall the divisors $D_i=\sum_{1\le a<i}\Delta_a$ from Table~\ref{tab:bundles}, with $D_1=0$. Here write $\pi_K:K_S^\times\to S$ for the projection and identify $D_i$ with $c_1(\mathcal O_S(D_i))$. Using vertex one to split the scalar line, we can normalize the identification~\eqref{eq:high} as follows.
\begin{equation}\label{eq:geo}
 \bar q\longmapsto 1\,,\qquad x_i\ \text{acts by}\ t+\pi_K^*D_i\,,\qquad
 \deg_{\rm pol}\bar q=c_\delta-1\,.
\end{equation}
We check this in Section~\ref{sec:ann}.

\subsection{Degree of a vertex word}

Given an order~$\pi=(i_1,\ldots,i_l)$ of~$U$ and exponents~$m_i\ge0$, formula~\eqref{eq:ordinary} gives
\begin{equation*}
 \lambda_U(x_{i_1}^{m_{i_1}}*\cdots*x_{i_l}^{m_{i_l}})
 =p_\pi\prod_{i\in U}x_i^{m_i}\,.
\end{equation*}
No denominator occurs because each vertex appears only once. Thus~$\lambda_U(\sph_U)=I_U$ in the notation of~\eqref{eq:word}. If~$U\subsetneq Q_0$, Theorem~\ref{th:gen} gives~$\HH_U=\sph_U$, even when the induced quiver contains cycles.

Set $k=\deg q$ in each column of~\eqref{eq:q}, so the values are $2,1,2,2,2$. The positive monomials in each potential of Figure~\ref{fig:cuts} are $k+1$ pairwise arrow-disjoint directed cycles. Each cycle has at least one forward arrow in any linear order. Hence
\begin{equation}\label{eq:forwardbound}
 (I_{Q_0})_j=0\qquad (j\le k).
\end{equation}
By~\eqref{eq:series} we have $k=c_\delta-1$, since $|Q_1|-n=2c_\delta$ with $n=|Q_0|$. It follows that every nonzero polynomial of degree $k$ in the critical image spans the lowest graded piece of the quotient by vertex products. By Corollary~\ref{cor:highann}, its polynomial multiples span the entire quotient.

\subsection{A divisor and four residual intersections}

Use each arrow label also for its scalar coordinate at $\delta$. We measure weights on the values of the coordinates under change of basis. For a nonzero polynomial $P$ write
\[
 \wt\Bigl(\prod_\alpha\alpha^{b_\alpha}\Bigr)=\sum_\alpha b_\alpha w_\alpha,
 \qquad
 \wt(P)=\eta\quad\text{if every monomial of $P$ has weight $\eta$.}
\]
For~$\FF_0$ we have~$f_\delta=(af-be)(hc-gd)$. Cutting~$g,h$ gives~$Z_\delta=\{d(af-be)=c(af-be)=0\}$, which contains the divisor~$af-be=0$. Since $\wt(af-be)=A+F=B+E=A+E$, its fundamental class pushes to $q=A+E$. This irreducible divisor is exactly the point closure. Indeed the dense torus of the surface gives point modules with every noncut coordinate nonzero, forcing $af-be=0$. The closure has codimension $c_\delta-1=1$ by Section~\ref{sec:global}.

For the other four surfaces the original cuts lead to a common residual intersection calculation. Two minors cut out the point closure together with a coordinate plane. Subtracting the class of that plane gives the required polynomial.
Write each matrix in Table~\ref{tab:matrix} as~$M=(M_1,M_2,M_3)$ with columns~$M_r$. Write $z$ for the factor in the fourth column. Set~$M_1=(u,v)^{\mathsf T}$ and~$\Delta_{rs}=\det(M_r,M_s)$ for~$1\le r<s\le3$. Differentiating the potentials of Figure~\ref{fig:cuts} in the indicated cut arrows gives, up to signs and ordering, the equations
\begin{equation}\label{eq:minor}
\Delta_{12}=\Delta_{13}=0\,,\qquad z\Delta_{23}=0\,.
\end{equation}
The last column gives~$(\mu,\nu)=(\wt(\Delta_{12}),\wt(\Delta_{13}))$.
\begin{center}
\begin{minipage}{\linewidth}\centering
\renewcommand{\arraystretch}{1.5}
\refstepcounter{table}\label{tab:matrix}%
\begin{tabular}{@{}ccccc@{}}
\toprule
Model & Cut & Matrix & $z$ & $(\mu,\nu)$\\
\midrule
$\PP^2$ & $g,h,i$ & $\begin{pmatrix} a&b&c\\ d&e&f \end{pmatrix}$ & $1$ & $(A+D,A+D)$\\[4pt]
$\FF_1$ & $h,i,j$ & $\begin{pmatrix} c&b&d\\ e&af&g \end{pmatrix}$ & $1$ & $(-I,-J)$\\[4pt]
$\dP_2$ & $g,i,j$ & $\begin{pmatrix} k&ea&f\\ d&b&h \end{pmatrix}$ & $c$ & $(-G,-J)$\\[4pt]
$\dP_3$ & $f,k,l$ & $\begin{pmatrix} h&g&be\\ i&ad&j \end{pmatrix}$ & $c$ & $(-K,-L)$\\[2pt]
\bottomrule
\end{tabular}
\par\smallskip
\small Table \thetable. The cut locus at~$\delta$. The cuts are those of Figure~\ref{fig:cuts}.
\end{minipage}
\end{center}

\begin{lem}\label{lem:q}
In each row the reduced closure of the point locus is the inverse image of the rank-at-most-one locus of the displayed matrix. Its class in the ambient space is
\[
 q_T=\mu\nu-\wt(u)\wt(v)=q .
\]
\end{lem}
\begin{proof}
Let~$D_M=\{x\in X_\delta\mid \Delta_{12}(x)=\Delta_{13}(x)=\Delta_{23}(x)=0\}$. We first show that $D_M$ is integral of codimension two. For a matrix of six independent variables, the locus of rank at most one is the affine cone over $\PP^1\times\PP^2$, with prime ideal of minors. To verify the description of the ideal, send each entry to the product of the corresponding row and column variables. Two monomials with the same image have the same row and column totals, and exchanges given by the minors move one into the other. The dimension is four, as is seen on the chart of a nonzero entry.

In each row of Table~\ref{tab:matrix} the entries are variables or products of two variables, with disjoint sets of variables. Replacing a nonzero entry $t$ in the coordinate domain $A_0$ by $xy$ gives another domain $A_0[x,y]/(xy-t)$. Indeed, after reducing all mixed monomials by $xy=t$, the positive powers of $x$ and of $y$ map to distinct Laurent powers under $y=t/x$. Their coefficients are multiplied by nonzero powers of $t$ or left unchanged. This proves injectivity into $A_0[x,x^{-1}]$. Each replacement adds one dimension and one ambient variable. Unused variables are free. This proves the assertion about $D_M$.

On the dense torus of $S$ every section listed in Table~\ref{tab:bundles} is nonzero, so $z\ne0$ there. By~\eqref{eq:minor} the point closure lies in $D_M$, even when the full cut locus has other components on $z=0$. Its codimension is $c_\delta-1=2$, hence it equals $D_M$. In particular, for the plane $z=1$ and $L_T=D_M=Z_\delta\subset X_\delta$ as in the opening example.

The first two minors alone cut out the union of $D_M$ and $P=\{u=v=0\}$, since a nonzero first column forces the other columns to lie in its span. These equations form a regular sequence by codimension. At the generic point of $P$ the coefficient matrix in $u,v$ has determinant $\pm\Delta_{23}\ne0$. Off $P$ the equations define $D_M$ scheme-theoretically. Both multiplicities are therefore one. The equivariant complete intersection has class $\mu\nu$, and $P$ has class $\wt(u)\wt(v)$. Subtracting the second class from the first gives the formula. For example, on $\FF_1$ the three derivatives in order $h,i,j$ are $-\Delta_{23},-\Delta_{12},\Delta_{13}$. Here $IJ-CE=E^2-BJ$ by the arrow weights.
\end{proof}
\subsection{The full images and a finite calculation in each dimension}\label{sec:finish}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:ind}]
The divisor calculation and Lemma~\ref{lem:q} identify the five polynomials in~\eqref{eq:q} with the images of the corresponding point classes. To check that each is nonzero, evaluate at~$x_i=(\mathbf 1_U)_i$ for~$i\in Q_0$, choosing the subsets in the order of~\eqref{eq:q} as follows.
\begin{equation}\label{eq:subsets}
 U=\{2\},\ \{2\},\ \{3\},\ \{2\},\ \{2,3\}\,.
\end{equation}
The values of $q$ are $1,1,1,-1,-1$. By~\eqref{eq:forwardbound} the class~$\bar q=q+I_{Q_0}$ generates~$\lambda_\delta(\HH_\delta)/I_{Q_0}$ over~$R_{Q_0}$. Indeed $(\HH_+^2)_\delta=\sph_\delta$, since every proper summand has only vertex generators and every vertex word at $\delta$ is a product. Thus $J_{Q_0}=I_{Q_0}+(q)$. By Theorems~\ref{th:gen} and~\ref{th:full}, this gives the asserted shuffle image in all dimensions. The squarefree multiplication follows from~\eqref{eq:ordinary} by taking disjoint supports and killing repeated vertices in the quotient.

To find the bases, put $x=(x_1,\ldots,x_n)^{\mathsf T}$ and apply Corollary~\ref{cor:highann} with all ranks equal to one. Products of two differences annihilate $\bar q$, and the entries of $B_Qx$ generate all linear relations among the differences acting on $\bar q$. For the plane these span both differences. For the square they span $A-E$ and $A+C$, so $C$ is a basis of the linear quotient. For the last three models the first two rows in columns two and three have determinants $2,4,1$, respectively, and $B_Q$ has rank two by~\eqref{eq:detweight} and independence of rank and degree. Thus one can eliminate $y_2,y_3$ and the remaining differences are free in the linear quotient. Restoring $x_1$ gives~\eqref{eq:bases}.
\end{proof}

We next give a finite set of ideal generators in each dimension. The point is to bound the exponents needed in the coefficients of the shuffle factors. Fix a dimension vector~$\mathbf d$. For a word~$w=(w_1,\ldots,w_l)$ in~$\{e_i\mid i\in Q_0\}\cup\{\delta\}$ with~$\sum_p w_p=\mathbf d$, put~$U_p=\operatorname{supp}(w_p)$. Assign to position~$p$ the roots~$X_p=(X_{ip})_{i\in U_p}$ with~$X_{ip}=x_{i,u}$ for~$u=\sum_{r\le p}(w_r)_i$. The numerator before alternation is
\begin{equation*}
 p_w=\prod_{p:\,w_p=\delta}q(X_p)
      \prod_{1\le p<r\le l}\ \prod_{\substack{\alpha:i\to j\\i\in U_p,\ j\in U_r}}
      (X_{jr}-X_{ip})\,.
\end{equation*}
For~$\sigma=(\sigma_i)_i\in\prod_i\mathfrak S_{d_i}$ let~$\sigma x_{iu}=x_{i,\sigma_i(u)}$ and~$\sgn(\sigma)=\prod_i\sgn(\sigma_i)$. Put
\[
 V_{\mathbf d}=\prod_i\prod_{1\le u<v\le d_i}(x_{iv}-x_{iu}),\qquad
 \operatorname{Alt}(p)=\sum_{\sigma\in\prod_i\mathfrak S_{d_i}}
                           \operatorname{sgn}(\sigma)\,\sigma p\,.
\]

\begin{cor}\label{cor:algorithm}
The polynomial image in dimension $\mathbf d$ is the ideal of $R_{\mathbf d}$ generated by
\begin{equation}\label{eq:algorithm}
 \frac{\operatorname{Alt}(p_w\prod_{i,u}x_{iu}^{b_{iu}})}{V_{\mathbf d}}\,,
 \qquad 0\le b_{iu}<d_i\,,
\end{equation}
over all these words. Restricting to words without $\delta$ gives the ideal $S_{\mathbf d}=\lambda_{\mathbf d}(\sph_{\mathbf d})$ of $R_{\mathbf d}$ under ordinary polynomial multiplication.
\end{cor}
\begin{proof}
In~\eqref{eq:ordinary} each pair of roots at a vertex belongs to different letters. The iterated shuffle therefore gives the displayed alternation with arbitrary nonnegative exponents. Every monomial in the ordered roots occurs as an input coefficient, since we allow all of $R_\delta q$. The span is an ideal by the projection formula. Each root satisfies the monic polynomial $\prod_{v=1}^{d_i}(t-x_{iv})$ over $R_{\mathbf d}$. Reducing one exponent at a time and taking symmetric coefficients outside the alternation gives the finite bound.
\end{proof}
\subsection{The action of the vertex variables}\label{sec:ann}

Although the bases in Theorem~\ref{th:ind} depend on the numbering of the vertices, the skew adjacency matrix alone determines the annihilator of the point class modulo vertex products. Put~$x=(x_1,\ldots,x_n)^{\mathsf T}$, $y_i=x_i-x_1$ and~$a_{ij}=\#\{\alpha:i\to j\}$. Then define
\begin{equation*}
B_Q=(a_{ij}-a_{ji})_{i,j\in Q_0}\,,\qquad
\ell_i=(B_Q x)_i\,,\qquad \mathfrak m=(y_2,\ldots,y_n)\subset R_{Q_0}\,.
\end{equation*}
Each vertex has equal in-degree and out-degree, so~$\ell_i$ depends only on differences.

\begin{cor}\label{cor:ann}
For the five models of Figure~\ref{fig:cuts},
\begin{equation*}
\operatorname{Ann}_{R_{Q_0}}(\bar q)=(\ell_1,\ldots,\ell_n)+\mathfrak m^2\,.
\end{equation*}
As a graded~$R_{Q_0}$-module, the indecomposable component at~$\delta$ is isomorphic to the coordinate ring of the first infinitesimal neighborhood of the diagonal line in~$\ker B_Q$, with~$1$ placed in degree~$\deg q$.
\end{cor}
\begin{proof}
This is Corollary~\ref{cor:highann} with all ranks one. The description uses the square of the ideal of the diagonal inside the linear space $\ker B_Q$.
\end{proof}

\paragraph{Explicit linear relations.}
For the three blow-ups the coefficient matrix of~$\ell_1,\ell_2$ has a nonzero minor in the columns indexed by~$y_2,y_3$. For~$3\le j\le n$ write~$\ell_j=a_j\ell_1+b_j\ell_2$. In increasing order of~$j$, the pairs~$(a_j,b_j)$ are
\begin{equation*}
\begin{array}{c|l}
\FF_1 & (-2,1),\ (1,-2)\\
\dP_2 & (-1,0),\ (-1/2,-1/2),\ (1/2,-1/2)\\
\dP_3 & (-1,1),\ (-1,0),\ (0,-1),\ (1,-1)
\end{array}\,.
\end{equation*}
To check that the first two forms annihilate~$\bar q$, take the descending cyclic orders $\pi_i$ and their vertex products from~\eqref{eq:word},
\[
 \pi_i(j)=1+((i-j)\bmod n)\quad(1\le i,j\le n),\qquad
 v_i=p_{\pi_i},\qquad v=(v_1,\ldots,v_n)^{\mathsf T}.
\]
Here $\pi_i(j)$ is the vertex in position $j$. Write $[\alpha\beta\gamma]=w_\alpha w_\beta w_\gamma$ for any three arrows. For the matrix $M\in\operatorname{Mat}_{2\times n}(\Q)$ listed below, substituting $w_\alpha=x_j-x_i$ for $\alpha:i\to j$ gives
\begin{equation}\label{eq:linear}
\begin{pmatrix}\ell_1q\\ \ell_2q\end{pmatrix}=M\,v\,.
\end{equation}
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
& $v^{\mathsf T}$ &  $M$\\
\midrule
$\FF_1$ & $([abj],[bcd],[efg],[hij])$ &
$\begin{pmatrix}-1&0&-1&1\\-1&1&-1&0\end{pmatrix}$\\[13pt]
$\dP_2$ & $([abj],[cdk],[efk],[fgh],[gij])$ &
$\begin{pmatrix}-1&1&-1&0&1\\-1&-1&-1&2&-1\end{pmatrix}$\\[13pt]
$\dP_3$ & $([agl],[bgh],[chi],[dij],[ejk],[fkl])$ &
$\begin{pmatrix}-1&0&1&-1&0&1\\-1&1&0&-1&1&0\end{pmatrix}$\\[6pt]
\bottomrule
\end{tabular}
\end{center}
Thus~\eqref{eq:linear} writes both products as linear combinations of vertex words.

\begin{proof}[Verification of~\eqref{eq:geo}]
The original order omits the slope increment~$(-K_S)\cdot\Delta_n>0$, so Proposition~\ref{prop:width} applies without rotation. For the five models, $\rr=\delta$, $E_i=\mathcal O(D_i)$ and~$t=x_1$. Counting the cut arrows gives~$c_{\rr}-1=\deg q$ in each row. By Theorem~\ref{th:ind}, $\bar q$ spans the lowest graded piece of~$\PPi_\delta$. The divisor calculation and Lemma~\ref{lem:q} identify $q$ with $q_T$ itself. The fundamental class therefore maps to $1\otimes 1$ under~\eqref{eq:high}. By the coefficient action of Theorem~\ref{th:rank} we have
\[
 x_i\cdot\bar q\longmapsto
 c_1(\pi_K^*\mathcal O_S(D_i)\otimes\mathcal L_{\rm sc})=t+\pi_K^*D_i .
\] In particular~\eqref{eq:gysin} gives exactly~$b_2(S)$ families.
\end{proof}
\subsection{A Cauchy determinant for all powers}\label{sec:cauchy}

The evaluations in~\eqref{eq:subsets} extend to every shuffle power of the point class. The specialization below leaves just two independent permutations in the shuffle sum, which we evaluate by a Cauchy determinant. Fix~$m\ge1$ and take~$U$ from~\eqref{eq:subsets}. In this subsection~$x=(x_1,\ldots,x_m)$ and~$y=(y_1,\ldots,y_m)$ are independent lists of roots. For~$f\in R_{m\delta}$ define~$f|_{x,y}$ by the substitutions
\begin{equation*}
 x_{ij}\longmapsto
 \begin{cases}
 x_j & i\in U,\\
 y_j & i\in Q_0\setminus U
 \end{cases}
 \quad(1\le j\le m)\,.
\end{equation*}
For a list~$T=(T_1,\ldots,T_m)$ put~$\Delta(T)=\prod_{1\le i<j\le m}(T_j-T_i)$ and set~$P(x,y)=\prod_{i,j=1}^m(x_i-y_j)$. The sign~$\epsilon=q(\mathbf 1_U)$ takes the values~$1,1,1,-1,-1$ in the order of~\eqref{eq:q}.

\begin{prop}\label{prop:cauchy}
For every $m\ge1$, the specialization just described satisfies
\begin{equation}\label{eq:cauchy}
 q^{\star_Q m}\big|_{x,y}
   =\epsilon^m(-1)^{k\binom m2}m!\,\Delta(y)^2 P(x,y)^k\,,
 \qquad k=\deg q\,.
\end{equation}
\end{prop}
\begin{proof}
In each term of the shuffle, a vertex assigns its roots bijectively to the $m$ letters. For an arrow with both ends on the same side of the partition, the summand vanishes if a root at the source precedes the identical root at the target. The sums of the positions agree at the two vertices. Thus in a nonzero summand the two permutations coincide. Both induced subgraphs are connected after forgetting orientations, by Figure~\ref{fig:cuts}. Thus the surviving assignments are indexed by~$\sigma,\tau\in\mathfrak S_m$, with~$X_p=x_{\sigma(p)}$ and~$Y_p=y_{\tau(p)}$ at letter~$p$.

The two sides have $|U|-1$ and $|Q_0\setminus U|+1$ internal arrows, respectively, and $k+1$ arrows cross in each direction. Here we count each parallel arrow separately. The internal arrows and the vertex denominators thus give $\Delta(Y)/\Delta(X)$. The $p$th input is $\epsilon(X_p-Y_p)^k$ by translation invariance, homogeneity and~\eqref{eq:subsets}. Each pair $p<l$ gives the cross factor $(Y_l-X_p)^{k+1}(X_l-Y_p)^{k+1}$. Writing $b=\binom m2$, the summand becomes
\[
 \epsilon^m(-1)^{(k+1)b}P(x,y)^{k+1}
       \frac{\Delta(Y)}{\Delta(X)}\prod_{p=1}^m\frac{1}{X_p-Y_p}\,.
\]
Summing the last two factors over $\sigma,\tau$ gives
\[
 m!\frac{\Delta(y)}{\Delta(x)}
 \det\left(\frac{1}{x_i-y_j}\right)_{i,j=1}^m
 =m!(-1)^b\frac{\Delta(y)^2}{P(x,y)}\,.
\]
Indeed, clearing the denominators gives a polynomial of total degree $2b$ that alternates in each list. It is therefore a constant multiple of $\Delta(x)\Delta(y)$. Setting $x_i=y_i$ after clearing denominators gives the constant $(-1)^b$. This gives~\eqref{eq:cauchy}.
\end{proof}

For $m=2$, $x=(2,-2)$ and $y=(1,-1)$ the five values in Proposition~\ref{prop:cauchy} are $648,-72,648,648,648$. On the plane, for instance, this evaluates $q\star_Q q$ at $(2,-2)$ at vertex two and $(1,-1)$ at each other vertex. Formula~\eqref{eq:cauchy} detects nonvanishing directly. Theorem~\ref{th:powers} also separates these powers from all words with fewer additional letters.
\subsection{Recursion by the last letter}

Corollary~\ref{cor:algorithm} requires a separate alternation for each word. Grouping words by their last letter gives a recursion that uses only generators of the image ideals in smaller dimensions. Both the recursion and the cyclicity criterion below apply to arbitrary rank vectors under the hypotheses of Theorem~\ref{th:rank}.

Write~$P_{\mathbf d}=\Q[x_{iu}\mid i\in Q_0,\ 1\le u\le d_i]$ for the labeled root ring. Use~$V_{\mathbf d}$ and the unnormalized alternation of Section~\ref{sec:finish}. For an ordered block~$A$ of roots let~$V(A)$ be the product of the Vandermondes within its colors. For two blocks~$A,B$ use the numerator~$N(A,B)$ of~\eqref{eq:crossN}. As in Section~\ref{sec:powers}, denote the spherical ideal by~$S_{\mathbf d}=\lambda_{\mathbf d}(\sph_{\mathbf d})$.

\begin{cor}[Coordinates of the last product]\label{cor:coord}
Under the hypotheses of Theorem~\ref{th:rank}, start with~$\mathcal J_0=\Q$. For~$\mathbf d\ne0$ take each~$\mathbf b\le\mathbf d$ in~$\{e_i\mid i\in Q_0\}\cup\{\rr\}$ and put~$\mathbf a=\mathbf d-\mathbf b$. At each vertex split the ordered roots into the first~$a_i$ and the last~$b_i$, giving blocks~$A,B$. Put~$q_B=1$ for a vertex letter and~$q_B=q_T(B)$ for the rank letter. For each~$\mathbf b$ let~$u$ run through a set of ideal generators of~$\mathcal J_{\mathbf a}$ in~$R_{\mathbf a}$. In any~$R_{\mathbf d}$-basis of~$P_{\mathbf d}$, the ideal~$\mathcal J_{\mathbf d}$ is generated by all the coordinates of the polynomials
\begin{equation*}
 N(A,B)V(A)V(B)\,u(A)q_B\,.
\end{equation*}
Using only vertex letters throughout gives~$S_{\mathbf d}$.
\end{cor}
\begin{proof}
We use a perfect pairing to recover the coordinates in the statement from shuffle products. The map~$\partial\colon P_{\mathbf d}\to R_{\mathbf d}$ given by~$\partial(f)=\operatorname{Alt}(f)/V_{\mathbf d}$ induces a perfect pairing~$(f,g)\mapsto\partial(fg)$. To see this, adjoin the roots of each color successively, retaining the elementary symmetric functions of the remaining roots. With~$s$ roots of that color left, the next root satisfies their monic polynomial of degree~$s$. This is the only relation, since division by the corresponding linear factor recovers the new elementary symmetric functions and the remainder is exactly the stated relation. The extension is free on powers from~$0$ to~$s-1$. Taking the coefficient of the last power gives a perfect multiplication pairing, with ones on the antidiagonal and zeros for exponent sums below~$s-1$.

The composite of these coefficient maps still gives a perfect pairing, by multiplying the successive dual bases. On the product basis the composite selects the unique monomial of degree~$\sum_i\binom{d_i}{2}$. Alternation kills all lower degrees by divisibility by~$V_{\mathbf d}$ and takes that monomial to~$\pm V_{\mathbf d}$ by the determinant formula. Thus the composite is~$\pm\partial$. In particular~$\partial(fP_{\mathbf d})$ is exactly the ideal of the coordinates of~$f$, since the dual basis extracts those coordinates.

Take~$f=N(A,B)V(A)V(B)u(A)q_B$. As~$f$ is alternating within both blocks, averaging a multiplier over permutations within each color of each block preserves its pairing with~$f$. The averaged multipliers are sums of products~$v(A)w(B)$ with~$v\in R_{\mathbf a}$ and~$w\in R_{\mathbf b}$. Grouping permutations by the two resulting blocks in~\eqref{eq:ordinary} gives
\begin{equation*}
 \partial\bigl(fv(A)w(B)\bigr)
 =\Bigl(\prod_i a_i!\,b_i!\Bigr)\,(uv)\star_Q(wq_B)\,.
\end{equation*}
Indeed the two internal Vandermondes cancel, leaving one factor~$y-x$ in the denominator for each pair~$(x,y)\in A_i\times B_i$ at every vertex~$i$. The factorials are invertible. By~\eqref{eq:realization} the products so obtained span the full image as we vary the last letter and the generators of the preceding ideal. The same proof with vertex letters alone gives the spherical assertion.
\end{proof}

There is also a recursion on subsets of labeled roots. For~$L\subseteq\Omega_{\mathbf d}$ put~$P_L=\Q[x\mid x\in L]$ and use the induced order on each color. Define ideals~$D_L\subseteq P_L$ by
\begin{equation*}
 D_\varnothing=\Q\,,\qquad
 D_L=\sum_B N(L\setminus B,B)V(B)q_B\,D_{L\setminus B}P_L
 \qquad(L\ne\varnothing)\,,
\end{equation*}
where~$B\subseteq L$ runs through all blocks of dimension~$e_i$ or~$\rr$, including~$L$ itself when allowed. Then
\begin{equation*}
 \mathcal J_{\mathbf d}=(D_{\Omega_{\mathbf d}}:V_{\mathbf d})\cap R_{\mathbf d}\,.
\end{equation*}
Indeed multiplying a shuffle word by~$V_{\mathbf d}$ gives a signed sum of the ordered block products in this recursion. Conversely, if~$g\in R_{\mathbf d}$ and~$V_{\mathbf d}g\in D_{\Omega_{\mathbf d}}$, apply~$\partial$ to an expression for~$V_{\mathbf d}g$ in those products. The left side gives~$(\prod_i d_i!)g$. On the right, order the roots by consecutive blocks up to a permutation sign and average each multiplier inside every block. As in the proof above, each term gives a linear combination of shuffle words. This proves the formula with a single ideal quotient.

\subsection{Cyclicity of the first layer}

The module~$\PPi_\rr$ is cyclic over the rank-block coefficients. Passing to the first layer in a larger dimension changes the coefficient ring, and the resulting module may require several generators. For~$\mathbf a\ge0$ put~$U=\operatorname{supp}(\mathbf a)$ and let~$B_{*,U}$ be the submatrix of~$B_Q$ with columns indexed by~$U$. Set
\begin{equation*}
 \mathcal M_{\mathbf a}=(\grF_1\HH)_{\rr+\mathbf a}\,,\qquad
 \mu_{\mathbf a}=\dim_\Q\bigl(\mathcal M_{\mathbf a}/(R_{\rr+\mathbf a})_{>0}\mathcal M_{\mathbf a}\bigr)\,.
\end{equation*}
By Lemma~\ref{lem:layerideal} the module~$\mathcal M_{\mathbf a}$ is a quotient of two homogeneous ideals, so graded Nakayama identifies~$\mu_{\mathbf a}$ with its minimal number of homogeneous generators.

\begin{cor}\label{cor:cycliclayer}
Under the hypotheses of Theorem~\ref{th:rank}, for every~$\mathbf a\ge0$ one has
\begin{equation*}
 \mu_{\mathbf a}=1\quad\Longleftrightarrow\quad \rank B_{*,U}=|U|\,.
\end{equation*}
If the induced quiver on~$U$ is acyclic, then~$\mu_{\mathbf a}=1+|U|-\rank B_{*,U}$. If~$a_i<r_i$ for some~$i$, these assertions apply to the whole quotient~$\mathcal J_{\rr+\mathbf a}/S_{\rr+\mathbf a}$.
\end{cor}
\begin{proof}
Use~$A_{Q,\rr}=R_\rr/\operatorname{Ann}_{R_\rr}(\PPi_\rr)$ from Section~\ref{sec:coeff}. By~\eqref{eq:rayfactor} and Corollary~\ref{cor:highann} the module~$\mathcal M_{\mathbf a}$ is~$A_{Q,\rr}\otimes_\Q S_{\mathbf a}$ with degrees increased by~$c_\rr-1+h(\mathbf a)$. The total coefficients act by evaluating on the union of the two blocks, since in~\eqref{eq:ordinary} each such coefficient can be moved inside the sum. If~$a_i<r_i$, two rank letters cannot occur and the first layer exhausts the quotient.

Write $x_{iu}$ for the roots of the rank block and $z_{iu}$ for those of the block of dimension $\mathbf a$. Before taking the fiber, the coefficient action uses the two sets of symmetric functions
\[
 x_i=\sum_{u=1}^{r_i}x_{iu},\qquad
 C_i(s)=\prod_{u=1}^{a_i}(1+z_{iu}s),\qquad C_i(s)=1\quad(i\notin U).
\]
Suppose first that $U\subsetneq Q_0$. By~\eqref{eq:highann} the rank block has Chern polynomial $(1+x_i s/r_i)^{r_i}$ at vertex $i$. Setting the total positive-degree coefficients to zero in $A_{Q,\rr}\otimes_\Q R_{\mathbf a}$ therefore imposes
\begin{equation*}
 (1+x_i s/r_i)^{r_i} C_i(s)=1\qquad(i\in Q_0)\,.
\end{equation*}
Thus~$x_j=0$ for~$j\notin U$. Using any such~$j$ as the reference vertex in~$\mathfrak a_\rr^2$ gives~$x_i x_k=0$ for all~$i,k$. Consequently~$C_i(s)=1-x_i s$ for~$i\in U$. These substitutions satisfy all the displayed equations, leaving only the linear relations from~$B_Q$ and the square-zero relations. Define the resulting algebra and the coefficient map by
\begin{equation*}
 \begin{gathered}
 D_U=\Q[x_i\mid i\in U]\big/\bigl(B_{*,U}(x_i)_{i\in U},\ (x_i\mid i\in U)^2\bigr),\\
 R_{\mathbf a}\longrightarrow D_U,\qquad C_i(s)\longmapsto1-x_i s\quad(i\in U).
 \end{gathered}
\end{equation*}
The second line specifies the images of the coefficients of $C_i(s)$. Tensoring over $R_{\mathbf a}$ gives the fiber, up to the degree shift,
\[
 \mathcal M_{\mathbf a}/(R_{\rr+\mathbf a})_{>0}\mathcal M_{\mathbf a}
 \simeq S_{\mathbf a}\otimes_{R_{\mathbf a}}D_U .
\]

The full quiver contains a directed cycle. Indeed~$B_Q$ has rank two and~$B_Q\rr=0$ with~$\rr>0$, so the head of every arrow has an outgoing arrow. Thus acyclic~$U$ is proper. In this case~$S_{\mathbf a}=R_{\mathbf a}$, since multiplying the constant vertex blocks of~\eqref{eq:alternant} in successive sink order gives~$1$. Counting the constant and linear classes in~$D_U$ gives the asserted formula.

If~$U$ contains a directed cycle, setting every rank coefficient of positive degree to zero gives a surjection from the fiber onto~$S_{\mathbf a}/(R_{\mathbf a})_{>0}S_{\mathbf a}$ even for~$U=Q_0$. Indeed each total Chern polynomial then reduces to the one in the second block. Corollary~\ref{cor:odd} gives~$S_{\mathbf a}\subseteq\mathcal J_{\mathbf a}\ne R_{\mathbf a}$. Choose any order of the constant vertex blocks and form the products in that order and its reverse. By Proposition~\ref{prop:directions}, no pair of colors contributes a linear factor to both products. They are therefore coprime even in the labeled root ring. Thus~$S_{\mathbf a}$ is nonprincipal and~$\mu_{\mathbf a}\ge2$. Every directed cycle uses at least three vertices, so the chosen columns are dependent as well.
\end{proof}

By~\eqref{eq:angular} the columns of~$B_Q$ have the same dependencies as the nonzero planar vectors~$u_i$, since these vectors span the plane. Hence a single vertex always gives cyclicity, and two vertices give cyclicity exactly when they are joined by an arrow.
\section{Vertex relations and mixed products}\label{sec:acyclic}

The squarefree quotient discards all products in which a vertex occurs twice. To study the relations supported on an induced directed cycle, we need to know which relations already hold on its proper subsets. We therefore retain every acyclic support with arbitrary vertex multiplicities and derive a presentation of the resulting quotient from the shuffle formula.

\subsection{Arbitrary multiplicities on acyclic supports}

Let~$Q[U]$ denote the full subquiver on~$U\subseteq Q_0$. Define
\begin{equation*}
 \mathcal D=\bigoplus_{\mathbf d:\,Q[\operatorname{supp}(\mathbf d)]\ \text{contains a directed cycle}}\HH_{\mathbf d}\,.
\end{equation*}
This is a two-sided ideal since~$\operatorname{supp}(\mathbf d+\mathbf e)=\operatorname{supp}(\mathbf d)\cup \operatorname{supp}(\mathbf e)$. Write~$e_{i,r}=x_i^r\in\HH_{e_i}$ for~$r\ge0$. In this subsection juxtaposition of Hall classes denotes their product, $uv=u*v$, in $\HH$ or its indicated quotient. A word has support~$\operatorname{supp}(\mathbf d)$ if its total dimension is~$\mathbf d$.

\begin{prop}\label{prop:acyclic}
For any of the loopless quivers without two-cycles considered here, $\HH/\mathcal D$ has generators~$e_{i,r}$ and the following relations. A word is zero if its support contains a directed cycle. Generators at nonadjacent distinct vertices commute. At one vertex, and for each bundle of~$m$ arrows~$i\to j$, respectively, the other relations are
\begin{align}
e_{i,r}e_{i,s}&=-e_{i,s}e_{i,r}\,,\label{eq:ext}\\
e_{i,r}e_{j,s}&=\sum_{k=0}^m(-1)^k\binom{m}{k} e_{j,s+m-k}e_{i,r+k}\,.\label{eq:straight}
\end{align}
Here~$r,s$ range independently over nonnegative integers.
\end{prop}
\begin{proof}
Fix an acyclic support. All potentials and all trace functions on its flag correspondences vanish. Thus the product is the zero-potential product~\cite[Section 2.4, Theorem 2]{KS}. In particular the component is a polynomial space symmetric separately in the Chern roots at each vertex. Two distinct vertices with arrows~$i\to j$ contribute~$(x_j-x_i)^m$ in that order and~$1$ in reverse order. Expanding gives~\eqref{eq:straight}. At a single vertex the denominator in the shuffle formula antisymmetrizes the two exponents, giving~\eqref{eq:ext}.

Order the vertices by removing sinks successively. Use~\eqref{eq:straight} and commutation to put the vertex blocks in that order. Every swap decreases the inversion count of the vertex sequence, regardless of the new exponents. Within a block, arrange the exponents in strictly increasing order, since repetitions vanish over~$\Q$. There are no forward arrows across the ordered blocks, hence no mixed shuffle factors. The block with increasing exponents gives the alternant~\eqref{eq:alternant}. The basis property proved there gives spanning and independence of the sorted words on each acyclic support.
\end{proof}

For example, on the first two vertices of the plane model,
\begin{equation*}
e_{1,0}e_{2,0}=e_{2,3}e_{1,0}-3e_{2,2}e_{1,1}+3e_{2,1}e_{1,2}-e_{2,0}e_{1,3}\,.
\end{equation*}
This identity holds in~$\HH$ because the entire component survives in the quotient. At~$\delta$ the quotient by~$\mathcal D$ is zero. Theorem~\ref{th:main} describes the full component there and the products landing in it.
\subsection{The first relations on a directed cycle}

For an induced directed cycle, each proper subset of the vertices is acyclic. We use the preceding presentation to eliminate the relations on those subsets. The remaining relations are measured by the first Koszul homology of the powers of the edge differences. Throughout this subsection we work with the five initial models in Figure~\ref{fig:cuts}.

Use the row of~\eqref{eq:bases} for the chosen model. For each basis element $f\bar q$ in that row and $j\ge0$, define the $\Q[x_1]$-linear section of the projection to indecomposables by
\[
 L:\PPi_\delta\longrightarrow\HH_\delta,\qquad
 L(x_1^j f\bar q)=\lambda_\delta^{-1}(x_1^j f q).
\]
Then $\mathcal G=(\bigoplus_i\HH_{e_i})\oplus L(\PPi_\delta)$ is the span of the minimal generators. In $\mathcal F=T_\Q(\mathcal G)$ juxtaposition now denotes tensor concatenation. We use~\eqref{eq:minrelation} with
\[
 \varepsilon_L:\mathcal F\longrightarrow\HH,\qquad
 g_1\otimes\cdots\otimes g_s\longmapsto g_1*\cdots*g_s,\qquad
 \mathcal I=\ker\varepsilon_L .
\]
In dimension~$\mathbf d$, the space~$\mathcal N_{\mathbf d}$ records relations modulo those generated in strictly smaller dimensions. Evaluation takes place before the squarefree truncation.

Let~$U=\{i_1,\ldots,i_l\}$, $l\ge3$, induce just the arrows
\[
 i_j\longrightarrow i_{j+1}\quad\text{with multiplicity }m_j\ge1
 \quad(1\le j\le l),\qquad i_{l+1}=i_1\,.
\]
Use~$U$ also for its indicator vector $\mathbf 1_U$, so $\mathcal N_U=\mathcal N_{\mathbf 1_U}$. In~$R_U$ set~$u_j=x_{i_{j+1}}-x_{i_j}$, $f_j=u_j^{m_j}$. On vertex words of dimension~$U$, let~$x_i$ replace the unique letter~$e_{i,r}$ by~$e_{i,r+1}$, leaving all other letters fixed. These actions commute and give an~$R_U$-module for each order. By~\eqref{eq:ordinary}, $\lambda_U\circ\varepsilon_L$ is $R_U$-linear on this space.

For the polynomial grading use the shift $M(-a)_d=M_{d-a}$. Write $K=K_{R_U}(f_1,\ldots,f_l)$ for the Koszul complex. With $\eta_j$ of homological degree one and polynomial degree $m_j$, put
\[
 K_p=\bigwedge\nolimits^p_{R_U}\!\left(\bigoplus_{j=1}^l R_U(-m_j)\eta_j\right),
 \qquad \partial\eta_j=f_j .
\]
Here $\partial$ is the $R_U$-linear graded derivation for the homological grading. In particular
\[
 \partial(\eta_j\wedge\eta_k)=f_j\eta_k-f_k\eta_j,\qquad
 H_1(K)=\frac{\ker(\partial\colon K_1\to R_U)}{\partial K_2}.
\]

\begin{prop}\label{prop:cycle}
The relations in dimension~$U$ involve only vertex words. With the above action, their minimal relation space is
\begin{equation}\label{eq:koszul}
 \mathcal N_U\simeq H_1(K_{R_U}(f_1,\ldots,f_l))
 \simeq \operatorname{Ann}_{R_U/(f_1,\ldots,f_{l-1})}(f_l)(-m_l)\,.
\end{equation}
The module is free over~$\Q[x_{i_1}]$.
\end{prop}
\begin{proof}
In dimension~$U$, an additional generator is possible only if~$U=Q_0$, and then it can occur only as a single letter. Projecting any relation to~$\PPi_U$ kills all products and forces the coefficients of those single letters to vanish. Every proper subset of~$U$ is acyclic. Hence Proposition~\ref{prop:acyclic} gives all the lower relations that can contribute in this dimension. There are no repeated vertices. We may therefore work with one copy of~$R_U$ for each order of the vertices, modulo adjacent commutations and~\eqref{eq:straight}. In particular the coefficient action descends.

For a vertex order~$\pi$ let~$A=\{j\in\{1,\ldots,l\}\mid i_j<_\pi i_{j+1}\}$. The possible~$A$ are exactly the nonempty proper subsets. Indeed, the prescribed comparisons along the edges admit a linear extension precisely when the comparisons do not themselves form a directed cycle. Two linear extensions of those constraints differ by swaps of adjacent incomparable elements. To see this, move the desired first element to the front, then repeat on the remaining list. Each swap exchanges two nonadjacent vertices, whose letters commute by Proposition~\ref{prop:acyclic}. Thus we have one word~$w_A$ for each such set, with all exponents zero.

For~$j\in A$ and~$|A|\ge2$ the adjacent exchange gives
\[
 w_A=f_j w_{A\setminus\{j\}}\,.
\]
Indeed reversing this comparison still gives an acyclic constraint, so there is no other directed path imposing the comparison. Contracting the pair and taking a linear extension places its two members adjacently. The scalar is exactly~$f_j$ by~\eqref{eq:straight}. These exchanges exhaust the remaining adjacent swaps.

Write~$w_j=w_{\{j\}}$. Eliminating all larger sets leaves the relations~$f_k w_j=f_j w_k$ for distinct~$j,k$. They already occur for the two-element sets. To see that elimination gives no others, send~$w_A$ to~$(\prod_{k\in A\setminus\{j\}}f_k)w_j$ for any~$j\in A$. Modulo the displayed pair relations this is independent of~$j$ and respects every exchange. By Theorem~\ref{th:main} the map to the algebra sends~$w_j$ to~$f_j$ in the polynomial image. Thus $w_j\leftrightarrow\eta_j$ identifies the source with $K_1/\partial K_2$ and the map with the one induced by $\partial$. Its kernel is $H_1(K)$, proving the first isomorphism.

The variables~$x_{i_1},u_1,\ldots,u_{l-1}$ are independent coordinates. Hence the first~$l-1$ powers form a regular sequence. In a relation~$\sum_j h_j f_j=0$ send the tuple to~$h_l$ modulo these powers. Its image is the indicated annihilator, since any element of the annihilator lifts to such a tuple. If its image is zero, the pair relations eliminate~$h_l$, and the first~$l-1$ powers have only Koszul syzygies by regularity. This proves the second isomorphism, including the degree shift. All~$f_j$ involve only differences, which gives freeness over~$\Q[x_{i_1}]$.
\end{proof}

\subsection{Minimal relations in the five models}

For an induced directed cycle $U=\{i_1,\ldots,i_l\}$ ordered as above, put
\[
 h_U(z)=(1-z)\operatorname{Hilb}_z\mathcal N_U\,.
\]
Thus the coefficient of~$z^d$ counts free generators of component degree~$d$ over the polynomial ring in~$x_{i_1}$. Here $w_j$ is the word in the proof of Proposition~\ref{prop:cycle} with the $j$th edge as its only forward edge, taken modulo the relations on proper subsets. The degree of a vertex word with all exponents zero is the sum of the multiplicities on its forward edges, by~\eqref{eq:shuffle}. Thus~$w_j$ has degree~$m_j$ as in the Koszul complex. The word length is~$l$ in every degree.

To compute~$h_U$, put~$A=\Q[u_1,\ldots,u_{l-1}]/(u_1^{m_1},\ldots,u_{l-1}^{m_{l-1}})$, graded by~$\deg u_j=1$, and~$u_l=-\sum_{j<l}u_j$. Proposition~\ref{prop:cycle} gives
\[
 h_U(z)=z^{m_l}\sum_{d\ge0}z^d
 \dim\ker\bigl(u_l^{m_l}\colon A_d\longrightarrow A_{d+m_l}\bigr)\,.
\]
The last column of Table~\ref{tab:cycles} gives
\[
 \rank_{\Q[x_{i_1}]}\mathcal N_U=h_U(1)=\dim_\Q A/(u_l^{m_l}),
\]
since multiplication by $u_l^{m_l}$ on $A$ has kernel and cokernel of equal dimension.

\begin{center}
\begin{minipage}{\linewidth}\centering
\refstepcounter{table}\label{tab:cycles}%
\begin{tabular}{@{}llclc@{}}
\toprule
Model & Cycles & Multiplicities & $h_U(z)$ & Rank\\
\midrule
$\PP^2$ & $123$ & $(3,3,3)$ & $z^4+3z^5+2z^6+z^7$ & $7$\\
$\FF_0$ & $1234$ & $(2,2,2,2)$ & $2z^3+3z^4+z^5$ & $6$\\
$\FF_1$ & $134,\ 234$ & $(1,3,2),\ (2,3,1)$ & $z^3+z^4$ & $2$\\
$\dP_2$ & $124,\ 235$ & $(2,1,1)$ & $z^2$ & $1$\\
$\dP_2$ & $245$ & $(1,1,1)$ & $z$ & $1$\\
$\dP_3$ & $135,\ 246$ & $(1,1,1)$ & $z$ & $1$\\
$\dP_3$ & $1245,\ 1346,\ 2356$ & $(1,1,1,1)$ & $z$ & $1$\\
\bottomrule
\end{tabular}
\par\smallskip
\small Table \thetable. Minimal relations per induced directed cycle in traversal order.
\end{minipage}
\end{center}

Evaluating the series in Table~\ref{tab:cycles} at $1$ gives the generic lengths in Corollary~\ref{cor:cyclelength}, since the degree shift does not change length. These are $7$ for $\PP^2$, $6$ for $\FF_0$, $2$ for either cycle of $\FF_1$ and $1$ for each listed cycle of $\dP_2$ and $\dP_3$. The supplementary script \texttt{relations\_check.py} enumerates the cycles from Figure~\ref{fig:cuts} and recomputes the graded dimensions.

To obtain Table~\ref{tab:cycles}, identify parallel arrows in each quiver of Figure~\ref{fig:cuts}. Retain the vertex subsets that induce a connected graph with one incoming and one outgoing arrow at each vertex. A cyclic change of the first vertex leaves the Hilbert series unchanged. If a multiplicity is one, start on that edge. For~$\FF_1$ the remaining multiplicities are two and three in either order. Writing them as~$p,q$, the kernel of multiplication by~$(-u)^q$ on~$\Q[u]/(u^p)$ has basis the monomials of degrees~$\max(0,p-q)$ through~$p-1$. Shifting by~$q$ gives degrees three and four. The same calculation gives degree two for~$(2,1,1)$. When every multiplicity is one, $A=\Q$ and the last difference acts by zero, giving degree one.

For the square, the quotient by three squares has graded dimensions~$1,3,3,1$. Multiplication by the fourth square has image spanned by~$u_1u_2+u_1u_3+u_2u_3$ and~$u_1u_2u_3$. Thus the kernel has dimensions~$0,2,3,1$ before the shift by two.

\paragraph{A cubic relation for the plane.}
For the cycle~$123$ write~$a=u_1$, $b=u_2$ and~$c=u_3=-a-b$ for the differences. Modulo~$a^3,b^3$ the image of multiplication by~$c^3$ is spanned by~$a^2b+ab^2$ and~$a^2b^2$. Thus the kernel has dimension~$9-2=7$ in the difference coordinates. Its graded dimensions in degrees one through four are~$1,3,2,1$, giving
\[
 \operatorname{Hilb}_z\mathcal N_\delta
 =\frac{z^4+3z^5+2z^6+z^7}{1-z}\,.
\]
For a permutation $(i,j,k)$ of $(1,2,3)$ put $W_{ijk}=e_{i,0}\otimes e_{j,0}\otimes e_{k,0}\in\mathcal F_\delta$. By~\eqref{eq:ordinary},
\[
 \bigl(\lambda_\delta\varepsilon_L(W_{132}),\lambda_\delta\varepsilon_L(W_{213}),
       \lambda_\delta\varepsilon_L(W_{321})\bigr)=(a^3,b^3,c^3).
\]
Substituting $c=-a-b$ gives the relation
\[
 \omega=(a+2b)W_{132}-(2a+b)W_{213}+(a-b)W_{321}
 \in\ker\varepsilon_L .
\]
Under~\eqref{eq:koszul} its class maps to $a-b$ modulo $(a^3,b^3)$. Thus $[\omega]\ne0$ in $\mathcal N_\delta$. It has word length three and component degree four.

\subsection{The mixed part of the first relations}

For each initial model, the first words containing both an additional letter and a vertex letter occur at~$\delta+e_i$. Project~$\mathcal F_{\delta+e_i}$ to two copies of~$\PPi_\delta\otimes\HH_{e_i}$ by killing vertex words and setting, for~$v\in\PPi_\delta$ and~$w\in\HH_{e_i}$,
\begin{equation*}
 L(v)\otimes w\longmapsto(v\otimes w,0)\,,\qquad w\otimes L(v)\longmapsto(0,v\otimes w)\,.
\end{equation*}
Restrict to~$\mathcal I_{\delta+e_i}$. The sign below uses~$h(e_i)=\#\{\alpha\in Q_1\mid t(\alpha)=i\}-1$.

\begin{cor}\label{cor:projection}
The projection descends to~$\mathcal N_{\delta+e_i}$. Its image is exactly
\[
 \{(z,-(-1)^{h(e_i)}z)\mid z\in\PPi_\delta\otimes\HH_{e_i}\}\,.
\]
\end{cor}
\begin{proof}
A consequence of a smaller relation can contain a mixed word of length two only if the smaller relation contains a single letter. This is excluded by independence modulo products. A pair of mixed terms extends to a relation precisely when its value is spherical, since one can then subtract a sum of vertex words. Apply Theorem~\ref{th:mixed}.
\end{proof}

The projection determines the mixed terms. To write the full relation we must also choose a correction by vertex words. We compute one explicitly for the plane in Section~\ref{sec:comm}.
\section{One repeated vertex in the five models}\label{sec:strip}

For the initial models, Theorem~\ref{th:mixed} determines the quotient by vertex words at every $\delta+\mathbf a$ for which $\mathbf a$ has proper support. At $\delta+e_i$ the exchange sign is $(-1)^{m_i-1}$ with $m_i=\sum_j a_{ji}$. Corollary~\ref{cor:projection} describes the possible mixed terms in a minimal relation. We now compute the two polynomial ideals when at most one vertex is repeated (Proposition~\ref{prop:repeat}). For the plane and square, Proposition~\ref{prop:strip} simplifies these ideals and Corollary~\ref{cor:family} computes the homology of the cut loci. We close with an explicit mixed commutator for the plane in~\eqref{eq:comm}.

Suppose that only one vertex may occur more than once. In each of the five initial quivers, the shuffle formula then requires alternation in just one list of roots. We express the spherical ideal by maximal minors. When every vertex occurs, a single additional determinant represents the point class multiplied by the remaining vertex block and generates the quotient by the spherical ideal.

\subsection{Maximal minors and the point class}

Fix a model in Figure~\ref{fig:cuts}, a vertex~$i$, a subset~$T\subseteq Q_0\setminus\{i\}$ and an integer~$m\ge1$. Put~$\mathbf d=me_i+\mathbf 1_T$. Write~$t_1,\ldots,t_m$ for the roots at~$i$ and~$x_j$ for the root at~$j\in T$. Set
\begin{equation*}
 R=R_{\mathbf d}=\Q[x_j\mid j\in T][t_1,\ldots,t_m]^{\mathfrak S_m}\,,\qquad
 p(z)=\prod_{\nu=1}^m(z-t_\nu)\,.
\end{equation*}
For~$f\in R[z]$ let~$[f]$ denote the column of its residue in~$R[z]/(p)$ in the basis~$1,z,\ldots,z^{m-1}$. For each order~$\pi=(\pi_1,\ldots,\pi_l)$ of~$T$, use the forward product~$p_\pi$ of~\eqref{eq:word}. An occurrence of~$i$ after the first~$r$ entries of~$\pi$ contributes the factor
\begin{equation*}
 F_{\pi,r}(z)=\prod_{s=1}^r(z-x_{\pi_s})^{a_{\pi_s i}}
              \prod_{s=r+1}^l(x_{\pi_s}-z)^{a_{i\pi_s}}
 \qquad(0\le r\le l)\,.
\end{equation*}
Let~$M_\pi$ have columns~$[z^b F_{\pi,r}]$ for~$0\le r\le l$ and~$0\le b<m$, in lexicographic order of~$(r,b)$. Write~$\operatorname{Min}_m(M_\pi)$ for the ideal generated by its~$m\times m$ minors.

When~$T=Q_0\setminus\{i\}$, write~$q(z),\ell_j(z),\mathfrak m(z)$ for the substitutions~$x_i=z$ in~\eqref{eq:q} and Section~\ref{sec:ann}, with the arrow weights first expressed in the vertex roots. For the ideal we substitute in its generators. Put
\begin{equation*}
 F(z)=\prod_{j\ne i}(z-x_j)^{a_{ji}}\,,\qquad
 H_m=\det\bigl([q],\,([z^b F])_{0\le b\le m-2}\bigr)\,.
\end{equation*}
For~$m=1$ only the first column occurs. Choose~$k$ with~$(B_Q)_{ki}\ne0$, which exists by~\eqref{eq:angular} and the rank of~$B_Q$. The root of~$\ell_k(z)$ is
\begin{equation*}
 L_i=-\frac{\sum_{j\ne i}(B_Q)_{kj}x_j}{(B_Q)_{ki}}\,.
\end{equation*}

For an ideal $I\subseteq R$ and $g\in R$ we use $(I:g)=\{a\in R:ag\in I\}$.

\begin{prop}\label{prop:repeat}
For each of the five initial models and every~$\mathbf d=me_i+\mathbf 1_T$ as above,
\begin{equation*}
 S_{\mathbf d}=\sum_{\pi}p_\pi\operatorname{Min}_m(M_\pi)\,.
\end{equation*}
On proper support~$\mathcal J_{\mathbf d}=S_{\mathbf d}$. On full support put~$c=c_\delta$. Then~$H_m$ is homogeneous of degree~$c-1+(m-1)h(e_i)$, and the full image and the annihilator of the class of~$H_m$ modulo~$S_{\mathbf d}$ are
\begin{align*}
 \mathcal J_{\mathbf d}&=S_{\mathbf d}+(H_m)\,,\\
 (S_{\mathbf d}:H_m)&=\bigl(p(L_i),\ell_1(L_i),\ldots,\ell_n(L_i)\bigr)+\mathfrak m(L_i)^2\,.
\end{align*}
The corresponding Hilbert series is
\begin{equation*}
 \hilb_s(\mathcal J_{\mathbf d}/S_{\mathbf d})
 =\frac{s^{c-1+(m-1)h(e_i)}(1+(n-3)s)}
 {(1-s)\prod_{j=1}^{m-1}(1-s^j)}\,.
\end{equation*}
\end{prop}
\begin{proof}
\textit{The maximal minors.} Fix a vertex word and read off the order~$\pi$ in which the vertices of~$T$ occur. For the~$\nu$th occurrence of~$i$ let~$r_\nu$ count the preceding entries of~$\pi$ and let~$b_\nu$ be its exponent. Set~$f_\nu(z)=z^{b_\nu}F_{\pi,r_\nu}(z)$. Apart from the monomial in the~$x_j$, formula~\eqref{eq:ordinary} gives the image
\begin{equation*}
 p_\pi\,\frac{\det(f_\nu(t_\mu))_{\mu,\nu=1}^m}{\prod_{\mu<\nu}(t_\nu-t_\mu)}
 =p_\pi\det\bigl([f_1],\ldots,[f_m]\bigr)\,.
\end{equation*}
Indeed the evaluation matrix is the product of~$(t_\mu^{\nu-1})_{\mu,\nu=1}^m$ and the coordinate matrix. Reducing~$z^{b_\nu}$ modulo~$p$ expresses each column in the span of those of~$M_\pi$. Conversely, order any selection of~$m$ columns by increasing~$r$, allowing ties. Inserting the corresponding letters after~$r$ entries gives the minor times~$p_\pi$ up to sign. Since~$S_{\mathbf d}$ is an ideal, this proves the spherical formula. On proper support no rank letter occurs by~\eqref{eq:five}.

\textit{The additional determinant.} At full support let~$1_{(m-1)e_i}$ be the constant polynomial in that dimension, the unit for~$m=1$. Applying the same evaluation matrix to~$H_m$ and expanding along the first column gives
\begin{equation*}
 H_m=\sum_{\nu=1}^m q(t_\nu)
       \frac{\prod_{\mu\ne\nu}F(t_\mu)}{\prod_{\mu\ne\nu}(t_\mu-t_\nu)}
     =q\star_Q 1_{(m-1)e_i}\,.
\end{equation*}
The denominator has this sign because the root~$t_\nu$ belongs to the first input. Each summand has degree~$c-1+(m-1)(\deg F-1)$, with~$\deg F-1=h(e_i)$. The determinant defines the polynomial even at coincident roots.

\textit{The coefficient action.} By Theorem~\ref{th:mixed} with~$\mathbf a=(m-1)e_i$, the quotient is~$\PPi_\delta\otimes_\Q R_{\mathbf a}$ with the shuffle degree shift~$h(\mathbf a)$. As in Corollary~\ref{cor:cycliclayer}, the total coefficients act by union of roots. To describe this action, distinguish the root~$z$ at~$i$ in the first block. If~$\sigma_j$ and~$s_j$ are the elementary symmetric functions at~$i$ in the whole list and the second block respectively, then
\begin{equation*}
 \sigma_j=s_j+zs_{j-1}\quad(1\le j\le m)\,,\qquad s_0=1\,,\quad s_m=0\,.
\end{equation*}
The first~$m-1$ equations recover~$s_1,\ldots,s_{m-1}$ successively and the last is equivalent to~$p(z)=0$. Thus~$R_\delta\otimes_\Q R_{\mathbf a}\simeq R[z]/(p(z))$ over~$R$. Corollary~\ref{cor:ann} now identifies the quotient by spherical classes, up to grading, with
\begin{equation*}
 R[z]\big/\bigl(p(z),\ell_1(z),\ldots,\ell_n(z),\mathfrak m(z)^2\bigr)\,,
\end{equation*}
where~$1$ corresponds to~$\bar q\otimes 1_{(m-1)e_i}$ and hence to the class of~$H_m$. Eliminating~$z$ by~$\ell_k(z)=(B_Q)_{ki}(z-L_i)$ proves both ideal identities. Finally multiply the series of~$\PPi_\delta$ in~\eqref{eq:series} by the series of the polynomial ring on~$s_1,\ldots,s_{m-1}$ and shift by~$h(\mathbf a)=(m-1)h(e_i)$.
\end{proof}

On the blow-ups a proper support may contain a cycle. In that case the two images coincide but form a proper ideal by Corollary~\ref{cor:odd}. On the plane and square every proper support is acyclic, and the full-support ideals simplify as well.

\subsection{The plane and square}\label{sec:planesquare}

For~$\PP^2$ and~$\FF_0$ consider the quotient
\begin{equation*}
 \HH\Big/\bigoplus_{\mathbf d:\,\#\{i:d_i>1\}\ge2}\HH_{\mathbf d}\,.
\end{equation*}
The discarded sum is a two-sided ideal since dimension vectors add. Proposition~\ref{prop:acyclic} handles all proper supports. It therefore suffices to compute the images in dimensions~$\mathbf d=(m,1,\ldots,1)$ for~$m\ge1$ and their cyclic permutations. Read vertex indices modulo $n$ in $\{1,\ldots,n\}$. Rotate the vertices by one step, matching parallel arrows in alphabetical order, and relabel the roots by
\[
 \rho(i)=i+1,\qquad (\rho\mathbf d)_{\rho(i)}=d_i,\qquad
 \rho(x_{iu})=x_{\rho(i),u}.
\]
Reading Figure~\ref{fig:cuts} up to cyclic equivalence gives
\[
 \rho\colon (Q,W,\cut)\longmapsto (Q,\epsilon W,\rho\cut),
 \qquad
 \epsilon=\begin{cases}1& S=\PP^2,\\-1& S=\FF_0.\end{cases}
\]
The equations for $\rho\cut$ are unchanged by the common sign, and Theorem~\ref{th:full} makes the shuffle image independent of the cut. Thus $\rho$ transports the image in $R_{\mathbf d}$ to that in $R_{\rho\mathbf d}$. Through $\lambda$ this gives an algebra automorphism
\[
 \rho:\HH\longrightarrow\HH,\qquad \rho(\HH_{\mathbf d})=\HH_{\rho\mathbf d},
 \qquad \rho(e_{i,k})=e_{\rho(i),k}.
\]
We take cyclic invariants only on $\rho$-stable spaces $V$, writing
$V^{\langle\rho\rangle}=\ker(\rho|_V-\operatorname{id}_V)$. A single component is stable when $\rho\mathbf d=\mathbf d$, as for $\mathbf d=2\delta$.

Put~$t_j=x_{1j}$ for~$1\le j\le m$, $b=x_2$, $c=x_3$ and
\begin{equation*}
 R=R_{\mathbf d}=\Q[x_2,\ldots,x_n][t_1,\ldots,t_m]^{\mathfrak S_m}\,,
\end{equation*}
where~$\mathfrak S_m$ permutes the~$t_j$. Set~$D=c-b$ for the plane and~$P=c-b$, $R_0=x_4-c$ for the square. With~$t$ an indeterminate, define~$q_0(t)$, $\beta$, $\gamma$ and the ideal~$J_0\subset R$ by
\[
\begin{array}{c|c|c|c|c}
 & q_0(t)&\beta&J_0&\gamma\\ \hline
 \PP^2 &(b-t)^2+(b-t)D+D^2& b &(D^3)& D\\
 \FF_0 &t-b-R_0& b-R_0 &(P^2,R_0^2)& P+R_0
\end{array}
\]
Thus~$q_0(x_1)=q$ on the plane and~$q_0(x_1)=-q$ on the square by~\eqref{eq:q}. In~$R$ put
\begin{equation*}
 \mathfrak q_m=\prod_{j=1}^m q_0(t_j)\,,\qquad p_\beta^{(m)}=\prod_{j=1}^m(t_j-\beta)\,.
\end{equation*}

\begin{prop}\label{prop:strip}
In the retained quotient the critical groups embed into the ordinary shuffle algebra truncated to the same dimensions. The product is ordinary shuffle multiplication. On proper supports the image is the full polynomial space. In dimension~$(m,1,\ldots,1)$ the full and spherical images are respectively
\begin{equation}\label{eq:twoideals}
 J_0+(\mathfrak q_m)\,,\qquad J_0+\mathfrak q_m(\gamma,p_\beta^{(m)})\,.
\end{equation}
\end{prop}

\begin{proof}
\textit{The spherical image.} Vertex words span an~$R$-submodule, since a symmetric coefficient can be pulled back to all the ordered roots before the flag pushforward. They contain~$J_0$. For the plane use the order~$2,1^m,3$. For the square use~$2,1^m,4,3$ and~$3,2,1^m,4$. Here a block~$1^m$ with increasing exponents from zero to~$m-1$ gives~$1$ by~\eqref{eq:alternant}.

Work modulo~$J_0$. Any order that places two consecutive vertices from~$2$ through~$n$ in increasing order contributes a factor in~$J_0$. Thus these vertices must occur in decreasing order in every surviving term. Each occurrence of vertex one therefore contributes a forward factor for the first or the last edge of the cycle, possibly both. For the plane put~$a=b-t$, $g=t-c$. The identities
\[
 a^3=(a-D)q_0(t)+D^3\,,\qquad g^3=(g-D)q_0(t)+D^3
\]
give the two possible single-edge factors. For the square the corresponding identities modulo~$J_0$ are
\[
 (t-b)^2=q_0(t)(t-b+R_0)\,,\qquad
 (t-x_4)^2=q_0(t)(t-x_4-P)\,.
\]
A row with both forward factors is a polynomial multiple of either single-edge row. All Vandermonde cancellations remain valid modulo $J_0$, since the leading monomial of the Vandermonde has unit coefficient. After extracting~$\mathfrak q_m$ the two row factors generate~$(t-\beta,\gamma)$. Indeed~$(a-D)+(g-D)=-3D$ on the plane and~$(t-b+R_0)-(t-x_4-P)=2(P+R_0)$ on the square. More precisely, set~$A_0=\Q[x_2,\ldots,x_n]/(J_0\cap\Q[x_2,\ldots,x_n])$. The resulting terms modulo~$J_0$ have the form
\begin{equation*}
 \mathfrak q_m\frac{\det(f_i(t_j))_{1\le i,j\le m}}{\prod_{1\le i<j\le m}(t_j-t_i)}\,,
 \qquad f_i\in(t-\beta,\gamma)A_0[t]\,.
\end{equation*}
Conversely, expand each row using the two generators given by the single-edge factors. Put the rows of the first type before the descending block $n,\ldots,2$ and the other rows after it. The row permutation only changes a sign. Expanding their polynomial coefficients gives the required vertex words.

Expand the rows in powers of~$t-\beta$. A constant term is divisible by~$\gamma$. If all chosen exponents are positive, we can factor~$t_j-\beta$ from column~$j$. The remaining determinant is still alternating, so the quotient by the Vandermonde is divisible by~$p_\beta^{(m)}$. The exponents~$1,\ldots,m$ give~$p_\beta^{(m)}$ itself, and the rows~$\gamma,t-\beta,\ldots,(t-\beta)^{m-1}$ give~$\gamma$ (only the constant row for~$m=1$). This proves the spherical assertion.

\textit{The full image.} By~\eqref{eq:five} the only further words have one $\delta$ letter and $m-1$ letters at vertex one. The $\delta$ letter supplies the row $q_0(t)$ times an arbitrary polynomial, allowing the sign change on the square. The other rows have precisely the two single-edge factors above, according as they precede or follow the $\delta$ letter. Thus every such alternant is divisible by $\mathfrak q_m$ modulo $J_0$. To obtain $\mathfrak q_m$ itself modulo $J_0$, take the constant row from the $\delta$ letter after extraction, and use the remaining rows $(t-\beta)^j$ for $1\le j<m$. Each of these rows is a linear combination of the two allowed factors after extraction. In each term put rows of the first type before the $\delta$ letter and the others after it, correcting the alternating sign of the permutation. The resulting determinant is the Vandermonde. Since $J_0$ already belongs to the spherical image, this proves the full formula.
\end{proof}

\subsection{Homology of the two families}\label{sec:families}

For~$\mathbf d=(m,1,\ldots,1)$ the full image~$\mathcal J_{\mathbf d}=J_0+(\mathfrak q_m)$ is a complete intersection in~$R$. The cut equations themselves need not be complete intersections. We use the Betti polynomial~$\beta_{\mathbf d}(z)=\sum_{a\ge0}\dim_{\Q}\operatorname{Tor}^{R}_a(\mathcal J_{\mathbf d},\Q)z^a$ of Section~\ref{sec:weights}.

\begin{cor}
In dimension $(m,1,\ldots,1)$ for $m\ge1$,\label{cor:family} form a list of degrees $w_1,\ldots,w_l$ and let $N$ be the dimension of the noncut arrow space as follows, using the cuts of Figure~\ref{fig:cuts}. For any other cut replace $N$ by its noncut dimension.
\[
\begin{array}{c|c|c|c}
 S &(w_1,\ldots,w_l)&N&\beta_{(m,1,\ldots,1)}(z)\\ \hline
 \PP^2 &(3,2m)&3m+3&2+z\\
 \FF_0 &(2,2,m)&2m+4&3+3z+z^2
\end{array}
\]
For each nonempty subset $I\subseteq\{1,\ldots,l\}$ put $q_I=N-\sum_{i\in I}w_i$. The weight-graded Borel--Moore homology of the cut locus has one copy of $\Q(q_I)$ in degree $2q_I+|I|-1$ for each such subset, and no other summands. Multiplicities add when indices coincide.
\end{cor}
\begin{proof}
In~\eqref{eq:twoideals} the generators of $J_0$ form a regular sequence because they are powers of independent coordinates. Define~$\sigma_j$ by~$\prod_{i=1}^m(1+t_i s)=\sum_{j=0}^m\sigma_j s^j$. Then~$R=\Q[x_2,\ldots,x_n,\sigma_1,\ldots,\sigma_m]$ with~$\deg\sigma_j=j$. The last generator $\mathfrak q_m$ is monic in $\sigma_m$, of degree two on the plane and one on the square. Indeed its total weighted degree bounds this exponent, and setting the other vertex roots to zero gives $\sigma_m^2$ and $\sigma_m$, respectively. It remains a nonzero divisor modulo $J_0$. Thus the truncated Koszul resolution of the ideal has one basis vector in homological degree $|I|-1$ and internal degree $\sum_{i\in I}w_i$ per nonempty subset. All its differentials vanish at the origin. Apply Proposition~\ref{prop:weights}.
\end{proof}

At $m=1$ on the plane the three groups are $H^{\BM}_8=\Q(4)$, $H^{\BM}_6=\Q(3)$ and $H^{\BM}_3=\Q(1)$. On the square at $m=2$ the three degree-two generators give multiplicities $3,3,1$ in degrees $12,9,6$. For repeated copies of the whole dimension vector, Corollary~\ref{cor:bettiineq} now gives
\[
 \beta_{m\delta}(z)\ \ge\
 \begin{cases}
 (2+z)^m & \text{on the plane},\\
 (3+3z+z^2)^m & \text{on the square}.
 \end{cases}
\]
In particular the sums of ordinary Borel--Moore Betti numbers grow at least as $3^m$ and $7^m$, respectively, for every cut.

\paragraph{Two families with bounded test order.}
For the plane and square, apply Theorem~\ref{th:jets} to $f\in R_{\mathbf d}$ with
\[
 \mathbf d=(m,1,\ldots,1),\qquad m\ge1,\qquad h=|\mathbf d|=m+n-1 .
\]
Recall the cutoff $M_{\mathbf b}=\lfloor(\dim Y_{\mathbf b}-\dim G_{\mathbf b})/2\rfloor$ for a block of dimension $\mathbf b$. Only the block with one root per vertex needs testing, up to permutations. Indeed smaller supports are acyclic. For~$m>1$ the Betti polynomial of Corollary~\ref{cor:family} has degree~$1$ on the plane and~$2$ on the square, strictly below~$h-2$ in each case. Apply~\eqref{eq:jetopt} also to every smaller block of full support with at least two roots at vertex one.

Choose~$x_{11}=t_1$ at vertex one and keep $x_i=x_{i1}$ at every other vertex. On the plane put $A=b-t_1$ and recall that $b=x_2$, $D=x_3-b$. Define the coefficients~$c_{ij}$ by
\begin{equation*}
 f\big|_{(x_{11},x_2,x_3)=(b-A,b,b+D)}
 =\sum_{i,j\ge0}c_{ij}(b,x_{12},\ldots,x_{1m})A^iD^j\,.
\end{equation*}
The test is exactly
\begin{equation*}
 c_{00}=c_{10}=c_{01}=0,\qquad c_{20}=c_{11}=c_{02},\qquad c_{12}=c_{21}\,.
\end{equation*}
Indeed the block ideal is~$(A^2+AD+D^2,D^3)$ by~\eqref{eq:twoideals} at~$m=1$. The quotient in~$A,D$ has basis~$1,D,D^2,A,AD,AD^2$ by monic division. In it~$A^3=0$ and~$A^2D=-AD^2$. The surviving class~$AD^2$ shows that order~$M_{(1,1,1)}=3$ is necessary already for~$m=1$.

For the square put $u=P=x_3-x_2$ and $v=R_0=x_4-x_3$. Formula~\eqref{eq:twoideals} at~$m=1$ eliminates~$x_{11}$ and gives the single condition
\begin{equation*}
 f\big|_{(x_{11},x_2,x_3,x_4)=(b+v,b,b+u,b+u+v)}
 \equiv0\pmod{(u^2,v^2)}\,.
\end{equation*}
The surviving class~$uv$ gives the sharp order~$M_{(1,1,1,1)}=2$ for~$m=1$.

\subsection{An explicit mixed commutator for the plane}\label{sec:comm}

We now give the vertex correction promised after Corollary~\ref{cor:projection}. In this subsection~$m,n\ge0$ index modes. In dimension~$\delta$ put~$t=x_1$ and take~$v_m=\lambda_\delta^{-1}(t^m q_0(t))$, a lift of~$t^m\bar q$. In dimension~$\delta+e_1$ let~$x,y$ label the two occurrences of vertex one in order, with $b=x_2$, $c=x_3$ as before. For $\pi=1321,2113$ define the linear maps
\[
 W_\pi:\Q[x,y,b,c]\longrightarrow\sph_{\delta+e_1}\subseteq\HH_{\delta+e_1}
\]
on monomials by
\begin{align*}
 W_{1321}(x^r y^s b^j c^k)&=e_{1,r}*e_{3,k}*e_{2,j}*e_{1,s}\,,\\
 W_{2113}(x^r y^s b^j c^k)&=e_{2,j}*e_{1,r}*e_{1,s}*e_{3,k}\,.
\end{align*}
The transposition of $x,y$ generates the action of $\mathfrak S_2$ fixing $b,c$. Define
\[
 \Lambda:\Q[x,y,b,c]\longrightarrow\Q[x,y,b,c]^{\mathfrak S_2}=R_{\delta+e_1},\qquad
 \Lambda f=\frac{f(x,y,b,c)-f(y,x,b,c)}{y-x}.
\]
Put $A=x^m y^n$, $U=\Lambda A$, $a(t)=b-t$ and $g(t)=t-c$. Then in the full critical algebra,
\begin{equation}\label{eq:comm}
 v_m*e_{1,n}-e_{1,n}*v_m
 =W_{1321}(U)+W_{2113}\bigl(2Aq_0(x)-U(a(x)^3+g(y)^3)\bigr)\,.
\end{equation}
Indeed by Proposition~\ref{prop:strip} the left side maps to
\[
 \Lambda\bigl(Aq_0(x)(g(y)^3+a(y)^3)\bigr)
 =2D^3\Lambda(Aq_0(x))-3Dq_0(x)q_0(y)U\,.
\]
The images of~$W_{1321}(f)$ and~$W_{2113}(f)$ are~$\Lambda(fa(x)^3g(y)^3)$ and~$D^3\Lambda f$, respectively. The two cube identities above give
\[
 \Lambda(a(x)^3g(y)^3)=-3Dq_0(x)q_0(y)+D^3\Lambda(a(x)^3+g(y)^3)\,.
\]
Substitution proves~\eqref{eq:comm} by injectivity. The quotient retaining one repeated vertex preserves this component. For~$m=n=0$ the commutator is~$2W_{2113}(q_0(x))$ with nonzero image~$2D^3(b+c-x-y)$. Thus even when the two orders agree modulo spherical classes, a correction in the full algebra is essential.

In this case the polynomial~$q_0(x)=x^2-x(b+c)+b^2-bc+c^2$ gives the following vertex expression. Writing juxtaposition for Hall multiplication, we have
\[
\begin{aligned}
 \tfrac12(v_0*e_{1,0}-e_{1,0}*v_0)={}&
 e_{2,0}e_{1,2}e_{1,0}e_{3,0}
 -e_{2,1}e_{1,1}e_{1,0}e_{3,0}\\
 &-e_{2,0}e_{1,1}e_{1,0}e_{3,1}\,.
\end{aligned}
\]
The terms independent of~$x$ disappear because~$e_{1,0}^2=0$. This relation has a nonzero projection in Corollary~\ref{cor:projection}.
\section{Bracket corrections in the five models}\label{sec:plane}

The mixed commutator of Section~\ref{sec:comm} belongs to the spherical algebra. For two additional generators on the plane, the first nonzero bracket survives in the second graded piece. We compute it explicitly and then lift a quadratic relation from the vertex quotient to determine its spherical correction. We conclude by showing that the first cubic correction persists for every choice of lifts in all five models.

\subsection{A commutator in the second layer}

Return to the full algebra of the initial plane model. The quotient in Section~\ref{sec:strip} discards the dimension $2\delta$ needed here. Identify classes with their shuffle images and write~$[a,b]=a\star_Q b-b\star_Q a$. For~$a\in\HH_{m\delta}$ write~$[a]$ for its image in~$\rayalg_m=\HH_{m\delta}/(F_{m-1}\HH)_{m\delta}$.

In dimension $\delta=(1,1,1)$ put
\begin{equation}\label{eq:planeC}
 q=(x_2-x_1)^2+(x_2-x_1)(x_3-x_2)+(x_3-x_2)^2,\qquad
 v=(x_1+x_2+x_3)q .
\end{equation}
Write $\bar q$ and $\bar v$ for the images of these classes in $\PPi_\delta$ and put
\[
 u=\tfrac13(x_1+x_2+x_3),\qquad
 C_{\rm pl}=[v,q],\qquad C_d=[u^{d+1}q,q]\quad(d\ge0).
\]
Thus $v=3uq$ and $C_{\rm pl}=3C_0$. The powers of $u$ here act by polynomial multiplication.

\begin{main}[Strictness for the plane]\label{th:plane}
In the initial plane model the map~\eqref{eq:powerinj} is an isomorphism for $m=1$ and fails to be surjective for every $m\ge2$ and every $\mathbf a\ge0$. In dimension $2\delta$ and degree $11$ the successive layers of $\HH$ have dimensions $3,3,2$. The top layer $\rayalg_{2,11}$ has basis
\[
 [C_{\rm pl}],\qquad [v\star_Q q+q\star_Q v].
\]
In particular $\raylie_2$ is nonzero. It contains a nonzero class in every polynomial degree $11+d$ for $d\ge0$.
\end{main}

We give a direct shuffle computation to show that this commutator survives in the highest layer.

Read vertex indices modulo three in~$\{1,2,3\}$. There are three arrows~$i\to i+1$ at each vertex. Theorem~\ref{th:ind} and~\eqref{eq:geo} give
\[
 \PPi_\delta=\Q[t]\bar q,\qquad \deg q=2,\qquad \bar v=3t\bar q .
\]
Indeed $q_T=q$ here. The point pairs are the nonzero proportional rows in the two-by-three matrix, dense in its rank-at-most-one locus with class $q$. Every difference of two vertex variables annihilates $\bar q$. For two inputs of dimension $\delta$ the shuffle kernel has degree $6$. Thus the only possible pairs of input degrees for $\rayalg_{2,11}$ are $(2,3)$ and $(3,2)$. In particular this space has dimension at most two.

Recall the cyclic action of Section~\ref{sec:planesquare}. On the plane, $\rho(i)=i+1$, $\rho(x_{iu})=x_{i+1,u}$ and $\rho(e_{i,h})=e_{i+1,h}$. A cyclic triple has the form $(i,j,k)=(i,\rho(i),\rho^2(i))$. The invariant subspace of a $\rho$-stable space $L$ is $L^{\langle\rho\rangle}=\ker(\rho|_L-1)$.

\begin{lem}\label{lem:cyclicspan}
For cyclic triples $(i,j,k)$ let
\[
 W_i=e_{i,0}e_{k,0}e_{k,1}e_{j,0}e_{j,1}e_{i,0},\qquad
 W_{\rm cyc}=\sum_i W_i,\qquad
 V_{\rm cyc}=q\star_Q\sum_i(x_{i+1}-x_i)^3,
\]
where juxtaposition denotes Hall multiplication. The cyclic invariants in $(F_1\HH)_{2\delta,11}$ are spanned by $W_{\rm cyc}$ and $V_{\rm cyc}$.
\end{lem}
\begin{proof}
For a vertex word~$e_{w_1,v_1}\cdots e_{w_6,v_6}$ of dimension~$2\delta$ set
\begin{equation*}
 f=\#\{(a,b)\mid 1\le a<b\le6,\ w_b=w_a+1\bmod 3\}\,,\qquad n=\sum_{a=1}^6v_a\,.
\end{equation*}
The degree is $3f-3+n$ by~\eqref{eq:ordinary}. Each of the eight triples obtained by choosing one occurrence of each vertex contains at least one forward pair. Every such pair occurs twice. Thus $f\ge4$ and degree $11$ forces $f=4$, $n=2$.

Each triple now has exactly one forward pair. If the first vertex is $i$, all occurrences of $k$ precede all occurrences of $j$. The other occurrence of $i$ must occupy the second or the last position, since a subsequence $k,i,j$ has two forward pairs. Adjacent equal vertices require distinct exponents by alternation. The pattern $i,i,k,k,j,j$ would need $n\ge3$. In $i,k,k,j,j,i$ both adjacent pairs must have exponents $0,1$ up to order. Thus the spherical space is spanned by the $W_i$, and its cyclic invariants by their sum.

The least spherical degree at $\delta$ is three. Its degree-three part is spanned by the three forward cubes, one for each possible single forward edge. By~\eqref{eq:rayfactor} and the shift $h(\delta)=6$, the remaining classes modulo $\sph$ come from $q\star_Q\sph_{\delta,3}$. Cyclic permutation preserves $q$, the shuffle formula and the filtration. Averaging these representatives gives only multiples of $V_{\rm cyc}$.
\end{proof}

\begin{prop}\label{prop:planeC}
The commutator $C_{\rm pl}$ lies outside $F_1\HH$. The dimensions of the layers of $\HH_{2\delta,11}$ in filtration indices $0,1,2$ are $3,3,2$, respectively.
\end{prop}
\begin{proof}
Since $C_{\rm pl}$ is cyclically invariant, Lemma~\ref{lem:cyclicspan} reduces the first assertion to the linear independence of three polynomials. We evaluate them at three configurations of roots. Let~$Z_i$ be the pair of roots at vertex~$i$. Choose~$X_i\in Z_i$ and let~$Y_i$ be the other root. Write~$X=(X_1,X_2,X_3)$ and~$Y=(Y_1,Y_2,Y_3)$. Put $s(X)=\sum_i X_i$ and $p(X)=\sum_i(X_{i+1}-X_i)^3$. For each of the eight choices the contributions to $V_{\rm cyc}$ and $C_{\rm pl}$ are respectively
\[
 q(X)p(Y)K(X,Y),\qquad q(X)q(Y)(s(X)-s(Y))K(X,Y),\qquad
 K(X,Y)=\frac{\prod_i(Y_{i+1}-X_i)^3}{\prod_i(Y_i-X_i)} .
\]
To evaluate $W_i$, use $e_{k,0}e_{k,1}=1$ in $R_{2e_k}$ and the same identity at $j$. For~$Z_i=\{a,b\}$ this gives
\[
 W_i=\frac{P_i(a,b)-P_i(b,a)}{b-a},\qquad
 P_i(a,b)=\prod_{u\in Z_j}(u-a)^3\prod_{w\in Z_k}(b-w)^3 .
\]
With the roots listed in vertex order these formulas give
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Root pairs at vertices $1,2,3$ & $W_{\rm cyc}$ & $V_{\rm cyc}$ & $C_{\rm pl}$\\
\midrule
$(0,1),(1,2),(2,3)$ & 192 & 0 & 384\\
$(0,1),(1,2),(2,4)$ & 1296 & 648 & 3888\\
$(0,1),(1,2),(3,4)$ & 36288 & 25920 & 114048\\
\bottomrule
\end{tabular}
\end{center}
In the first row each $W_i$ equals $64$. Label the two roots at each vertex by $0$ and $1$ in the displayed order. The shuffle kernel is nonzero precisely for the choices $000,001,010,100,101$. The corresponding kernel values are $-64,64,1,64,-27$. Their contributions sum to
\[
 V_{\rm cyc}=1152-1152=0,\qquad
 C_{\rm pl}=1728-448-16-448-432=384 .
\]
Dividing the three rows of the table by $192,648,5184$, respectively, gives
\[
 \det\begin{pmatrix}1&0&2\\2&1&6\\7&5&22\end{pmatrix}=-2 .
\]
Thus $C_{\rm pl}$ lies outside the span in Lemma~\ref{lem:cyclicspan}, so $[C_{\rm pl}]\ne0$ in $\rayalg_2$.

Common translation of all roots by $z$ preserves $F_1\HH$ by Lemma~\ref{lem:layerideal}. It fixes $C_{\rm pl}$ and adds $6z(q\star_Q q)$ to the symmetric sum $v\star_Q q+q\star_Q v$. By~\eqref{eq:powerinj}, $[q\star_Q q]\ne0$ in $\rayalg_2$. The two classes are therefore independent, attaining the upper bound of two.

The second row and its cyclic rotations give the three cyclic permutations of $(216,216,864)$ for $(W_1,W_2,W_3)$. These vectors are independent. The three forward cubes are also independent, since they are $A^3,D^3,-(A+D)^3$ with $A=x_2-x_1$, $D=x_3-x_2$. This gives dimensions three and three for the first two layers by the proof of Lemma~\ref{lem:cyclicspan} and~\eqref{eq:rayfactor}. The dimension vector excludes a third additional letter, so $\dim\HH_{2\delta,11}=8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:plane}]
Proposition~\ref{prop:planeC} gives $0\ne[C_{\rm pl}]\in\raylie_2$. For $m\ge2$ the summand of~\eqref{eq:raypbw} with $k_2=1$, $k_1=m-2$ therefore contributes beyond~\eqref{eq:powerinj} whenever $\sph_{\mathbf a}\ne0$. At each vertex the product with successive exponents $0,\ldots,a_i-1$ equals $1$ in $R_{a_i e_i}$ by the Vandermonde determinant, with the empty word for $a_i=0$. Multiplying these words in vertex order gives a nonzero product of arrow differences, since the supports are disjoint. Thus every $\mathbf a$ occurs. For $m=1$ use~\eqref{eq:rayfactor}.

For $m\ge2$, the two classes in $\rayalg_m$ given by
\[
 [C_{\rm pl}*q^{*(m-2)}],\qquad
 \left[\frac1m\sum_{j=0}^{m-1}q^{*j}*v*q^{*(m-1-j)}\right]
\]
are independent. Here $*$ denotes the Hall product under the shuffle identification. Their leading symmetric tensors are $[C_{\rm pl}]\bar q^{m-2}$ and $\bar v\bar q^{m-1}$. Their PBW degrees, counting Lie factors, are $m-1$ and $m$, respectively. Both have total length $m$, since $[C_{\rm pl}]$ has length two and $\bar q,\bar v$ have length one. Both have polynomial degree $2m+1+6\binom m2=3m^2-m+1$.

Finally, $[C_d]$ is the bracket of two length-one classes, so $[C_d]\in\raylie_2$ for every $d\ge0$. Translation by $z$ replaces $u$ by $u+z$. The $z^{d+1}$ terms cancel and the coefficient of $z^d$ is $(d+1)C_{\rm pl}/3$. Its class is nonzero, so $[C_d]\ne0$. The degrees $11+d$ are distinct.
\end{proof}

By Corollary~\ref{cor:bpsfiltration} the perverse filtration separates the two basis classes in Theorem~\ref{th:plane} despite their equal length and polynomial degree. Indeed~\eqref{eq:geo} gives~$\bar q=p_0(1)$ and~$\bar v=3p_1(1)$, so
\begin{equation*}
 [C_{\rm pl}]=3\bar\Pi\iota_2(1)\in\mathsf P_1\setminus\mathsf P_0,\qquad
 [v\star_Q q+q\star_Q v]=6\operatorname{sym}(p_1(1),p_0(1))
 \in\mathsf P_4\setminus\mathsf P_3\,.
\end{equation*}

\subsection{Defining relations}\label{sec:defrel}

Theorem~\ref{th:lie} gives all the proportionality constants between brackets of length two. In the normalization~\eqref{eq:geo}, $u^i\bar q=t^i\bar q=p_i(1)$ since the plane has no surviving divisor classes. Thus $[C_{\rm pl}]=3[C_0]$ and
\[
 [C_d]=(d+1)E_{2,d}(1),\qquad
 [p_i(1),p_j(1)]=\frac{i-j}{i+j}[C_{i+j-1}]\quad(i+j>0).
\]
In particular $\raylie_2$ is exactly one-dimensional in each degree $11+d$ for $d\ge0$ and zero elsewhere. Corollary~\ref{cor:rayseries} shows that the two independent classes displayed in the proof above exhaust $\rayalg_{m,3m^2-m+1}$ for every $m\ge2$.

For the plane $h(\mathbf a)=2|\mathbf a|$, so $\sph$ and $\rayalg$ commute in $\grF\HH$. The nonzero correction in~\eqref{eq:comm} shows why the analogous exchange law can fail in the full algebra. The bracket $[C_{\rm pl}]$ survives in $\grF\HH$ and detects noncommutativity inside $\rayalg$ itself.

Put $\widehat q_i=u^i q\in\HH_\delta$ for $i\ge0$. These classes lift $p_i(1)$. We take brackets in the full shuffle algebra. The recursion~\eqref{eq:liftrec} lifts $D_{2,2}(1)$ to $[\widehat q_3,\widehat q_0]/3$. By Theorem~\ref{th:normal},
\[
 R=[\widehat q_1,\widehat q_2]+\tfrac13[\widehat q_3,\widehat q_0]\in\sph_{2\delta,13}.
\]
This correction is nonzero. Using $s(X)=\sum_i X_i$ and the factor $K(X,Y)$ from the proof of Proposition~\ref{prop:planeC}, the contribution for a choice of roots is
\[
 \tfrac1{81}\big(s(X)-s(Y)\big)^3 q(X)q(Y)K(X,Y),
\]
since $xy^2-x^2y+(x^3-y^3)/3=(x-y)^3/3$. At the first row of the table the sum is
\[
 R=(15552-448-16-448-432)/81=4736/27 .
\]
Thus for these lifts the quadratic relation between brackets already requires a nonzero spherical correction.

\subsection{A spherical expansion in degree thirteen}\label{sec:expansion}

We now write~$R$ explicitly as a sum of vertex words. In this expansion $v$ denotes an exponent list. Cyclic symmetry lets us group the terms in orbits of size three. Let~$w=(w_1,\ldots,w_6)$ be a word in which each vertex occurs twice and take~$v=(v_1,\ldots,v_6)\in\mathbb N^6$. For~$j=0,1,2$ set~$w+j=(w_1+j,\ldots,w_6+j)$ and define
\[
 A(w,v)=\sum_{j=0}^2 e_{w_1+j,v_1}*\cdots*e_{w_6+j,v_6},
\]
where vertex labels are read modulo three in~$\{1,2,3\}$. Only the vertex labels rotate. We write both lists as strings of digits in the table.

\begin{prop}\label{prop:expansion}
For the lifts $\widehat q_i=u^i q$ the spherical correction is
\[
 81R=\sum_{w,v} c(w,v) A(w,v)
\]
with the following nonzero coefficients.
\begin{center}
\begin{tabular}{@{}ccr@{\qquad\qquad}ccr@{}}
\toprule
$w$ & $v$ & $c(w,v)$ & $w$ & $v$ & $c(w,v)$\\
\midrule
$113322$ & $010201$ & $-50$ & $133221$ & $003010$ & $32$ \\
$113322$ & $010102$ & $-2$  & $133221$ & $012010$ & $-184$ \\
$113322$ & $020101$ & $52$  & $133221$ & $101011$ & $-32$ \\
$133221$ & $001012$ & $-50$ & $133221$ & $101020$ & $-28$ \\
$133221$ & $001021$ & $-30$ & $133221$ & $102010$ & $44$ \\
$133221$ & $001030$ & $-40$ & $132132$ & $000001$ & $-14$ \\
$133221$ & $001120$ & $230$ & $132132$ & $000010$ & $-44$ \\
$133221$ & $002011$ & $96$  & $132132$ & $000100$ & $58$ \\
$133221$ & $002020$ & $-26$ & & & \\
\bottomrule
\end{tabular}
\end{center}
\end{prop}

\begin{proof}
Denote the two roots at $i$ by $X_i,Y_i$ and put $\operatorname{Alt}=\prod_i(1-(X_i\,Y_i))$, using transpositions of variables. For a vertex sequence $w$, let $z_p$ be $X_{w_p}$ at the first occurrence and $Y_{w_p}$ at the second. Multiplication by $\prod_i(Y_i-X_i)$ changes the polynomial of an individual word to $\operatorname{Alt} B(w,v)$ where
\[
 B(w,v)=\prod_p z_p^{v_p}\prod_{\substack{p<q\\ w_q=w_p+1\bmod 3}}(z_q-z_p)^3.
\]
This is~\eqref{eq:ordinary} with the eight assignments of the two roots. The same multiplication changes $81R$ to $\operatorname{Alt} P$ for
\[
 P=(s(X)-s(Y))^3 q(X)q(Y)\prod_i(Y_{i+1}-X_i)^3 .
\]

To verify the coefficients, for an exponent list~$\nu=(r_1,s_1,r_2,s_2,r_3,s_3)$ with~$0\le r_i<s_i$ put
\begin{equation*}
 a(F)_\nu=\left[\prod_{i=1}^3 X_i^{r_i}Y_i^{s_i}\right]\operatorname{Alt}F\,,
\end{equation*}
where brackets extract a monomial coefficient. To compute~$a(F)$, sort the exponent pair at each vertex in every term of~$F$. Discard terms with an equal pair. Add each other coefficient times~$(-1)^{\#\text{ swaps}}$ at the resulting index. Antisymmetry determines all remaining coefficients. Write~$\operatorname{supp}T=\{\nu\mid T_\nu\ne0\}$ for the support of a coefficient array. Expanding each cubic with coefficients~$1,-3,3,-1$ in descending powers of its first argument gives
\[
 \begin{array}{ll}
 T\gets a(P) & |\operatorname{supp} T|=732,\\
 T\gets T-c(w,v)\,a(B(w+j,v)) &
 \text{for each table entry and }j=0,1,2,\\
 &|\operatorname{supp} T|=0\ \text{at the end}.
 \end{array}
\]
Thus the cleared polynomials agree. Cancellation and Theorem~\ref{th:full} prove the equality.
\end{proof}

\subsection{The two initial bracket corrections for the plane}\label{sec:planeseeds}

Take~$Y_n(1)=\widehat q_n=u^nq$ and write~$D(P)=[[P,q],q]$ for~$P\in\HH_\delta$. For these lifts take $a_i=1/3$ in~\eqref{eq:chosenY}. Although this choice need not represent $[\mathcal O_S]$, each $x_i$ acts by $t$ on $\PPi_\delta$ by~\eqref{eq:geo}, so~\eqref{eq:shiftdefect} still holds. The mixed initial values are given by~\eqref{eq:comm} with $m=0$, $n=0,1$, reversing the sign for~\eqref{eq:seedmixed} and rotating the vertices. Symmetry in~\eqref{eq:propagate} reduces the pure bracket calculations to two initial values, with errors~$Z_k(1)=((x_1^k+x_2^k+x_3^k)/3-u^k)q$ for~$k=2,3$. In fact
\[
 C_{0,0}(1,1)=-6R,\qquad
 G_{(0,0,0)}(1,1,1)=6[[\widehat q_1,q],q].
\]
Proposition~\ref{prop:expansion} gives the vertex expansion of the first correction. The linear independence of the ordered products in Theorem~\ref{th:nosplit} rules out its vanishing for any rank-vector lifts of the same modes. We now show that the first cubic correction persists in all five models.

\subsection{Point classes, diagonal tests and cubic corrections}\label{sec:fiveexact}

For the five initial models the lowest spherical degree at~$\delta$ controls three calculations. It gives linear equations for the missing generator, the sharp order in the diagonal test and the freedom to change a lift in the first cubic relation.

Throughout this subsection $n=\#Q_0$. Use~$\delta=(1,\ldots,1)$ and set~$c=c_\delta=(|Q_1|-n)/2$ by~\eqref{eq:series}. In the ring of translation invariants put
\begin{equation*}
 R^0_\delta=\Q[y_2,\ldots,y_n]\,,\qquad y_i=x_i-x_1\,,\qquad
 I^0=I_{Q_0}\cap R^0_\delta\,,\qquad \mathcal J^0_\delta=I^0+(q)\,.
\end{equation*}
Indeed the differences generate the same ring as the centered roots in Theorem~\ref{th:jets}, and all generators in~\eqref{eq:J} are translation invariant. Write~$\ell_i=\sum_{j=1}^n(a_{ij}-a_{ji})x_j$. These forms belong to~$R^0_\delta$ since~$B_Q\delta=0$. Define
\begin{equation}\label{eq:pointtest}
 \mathsf L_Q\colon (R^0_\delta)_{c-1}\longrightarrow
 \bigoplus_{i=1}^n(R^0_\delta/I^0)_c\,,\qquad f\longmapsto(\ell_i f\bmod I^0)_{i=1}^n\,.
\end{equation}

After mutation the spherical subspace can already meet the degree of the point class. For the general rank vector in Theorem~\ref{th:rank} use $c=c_\rr$ and the centered ring $R^0_\rr$ of Theorem~\ref{th:jets}. Set
\[
 x_i=\sum_{u=1}^{r_i}x_{iu},\qquad x=(x_i)_{i\in Q_0},\qquad \ell_i=(B_Qx)_i .
\]
Put
\[
 I^0_\rr=R^0_\rr\cap\lambda_\rr(\sph_\rr),\qquad
 \beta_j=\dim (I^0_\rr)_j,\qquad A^0_\rr=R^0_\rr/I^0_\rr .
\]
Thus $\beta_j$ is the dimension of the space of centered spherical polynomials of degree $j$. By Lemma~\ref{lem:layerideal}, $I^0_\rr$ is an ideal of $R^0_\rr$. Since $B_Q\rr=0$, the $\ell_i$ are translation invariant. Writing $[f]=f+I^0_\rr$ for $f\in R^0_\rr$, define
\begin{equation}\label{eq:muttest}
 \Theta_Q:(A^0_\rr)_{c-1}\longrightarrow\bigoplus_{i\in Q_0}(A^0_\rr)_c,
 \qquad [f]\longmapsto ([\ell_i f])_{i\in Q_0}.
\end{equation}
For nonzero $P$ in a fixed component let $\operatorname{ord}_{\mathrm{pol}}(P)=\min\{j:P_j\ne0\}$, with $P_j$ the polynomial degree-$j$ part under~\eqref{eq:ambient}.

\begin{main}[The five models and their first mutations]\label{th:fiveexact}
For each quiver with potential in Figure~\ref{fig:cuts} the following assertions hold.
\begin{enumerate}
\item For the map in~\eqref{eq:pointtest}, the point polynomial of~\eqref{eq:q} satisfies~$\ker\mathsf L_Q=\Q q$.
\item Once all proper blocks pass~\eqref{eq:jettest} in dimension~$\delta$, the least sufficient order for the full block is~$c$. In the order of Figure~\ref{fig:cuts} these orders are~$3,2,3,3,3$.
\item For any lifts~$U,V\in\HH_\delta$ of~$p_0(1),p_1(1)$, respectively, in the normalization~\eqref{eq:geo}, the bracket~$[[V,U],U]$ belongs to~$\sph_{3\delta}$ and its lowest nonzero polynomial degree is~$9c-2$. The lifts need not be homogeneous.
\end{enumerate}
Now perform one reduced mutation at any vertex of any of these five models. Use the resulting data $Q,\rr,c$ throughout. Then
\[
 \ker\Theta_Q=\Q\cdot[q_T],\qquad
 \beta_{c-1}=\begin{cases}0&\rr=\delta,\\1&\rr\ne\delta.\end{cases}
\]
The diagonal scalar acts trivially on the point locus and its ambient arrow space, so $q_T$ belongs to $R^0_\rr$ and defines the displayed residue class.
The least sufficient order after all proper tests in dimension $\rr$ is $c$. For any lifts $U,V\in\HH_\rr$ of $p_0(1),p_1(1)$ the bracket $[[V,U],U]$ is a nonzero element of $\sph_{3\rr}$ and
\begin{equation}\label{eq:mutdegree}
 \operatorname{ord}_{\mathrm{pol}}([[V,U],U])=
 \begin{cases}
 9c-3& V_{c-1}\ne0,\\
 9c-2& V_{c-1}=0.
 \end{cases}
\end{equation}
Both values occur whenever $\rr\ne\delta$.
\end{main}

With $Y_0(1)=U$ and $Y_1(1)=V$, the polynomial $G_{(0,0,0)}(1,1,1)$ of~\eqref{eq:positive} evaluates to $6[[V,U],U]$. This is the spherical term to subtract in the first relation of~\eqref{eq:twocubics} at $s=0$, $\alpha=1$, for these lifts. We treat the initial models here. Appendix~\ref{sec:firstchanges} proves the assertions for the $22$ choices of a mutation vertex. The arrow multiplicities and ranks suffice to recover the full image in each case, since any homogeneous representative of a nonzero point-line class differs from a nonzero multiple of $q_T$ by a spherical polynomial.

Return to the initial models of Figure~\ref{fig:cuts} and put~$c=c_\delta$. We first compute the two kernels that determine the line spanned by the point class and the optimal order of the diagonal test. The same forward products describe the possible changes of lift in the cubic calculation. For the three blow-ups, identifying certain triples of roots reduces the cubic calculation to the plane. The supplementary script~\texttt{verify\_models.py} reproduces the tables in this subsection using exact rational arithmetic.

\begin{proof}[Proof of the first two assertions of Theorem~\ref{th:fiveexact}]
Set~$x_1=0$ to calculate in~$R^0_\delta$. The ideal~$I^0$ is generated there by the products~$p_\pi$ of~\eqref{eq:word}. The smallest degree of these products is~$c$. In the table, the middle column lists all products of that degree in the order~$\pi_1,\ldots,\pi_n$ of Section~\ref{sec:ann}. The last column lists the products of degree~$c+1$ left after discarding those containing one of the indicated degree-$c$ products as a factor. Capital letters denote arrow weights as in~\eqref{eq:q}.
\begin{equation}\label{eq:fivewords}
\begin{array}{c|l|l}
 S & c & c+1\\ \hline
 \PP^2 & ABC,\ DEF,\ GHI & \varnothing\\
 \FF_0 & AB,\ CD,\ EF,\ GH & \varnothing\\
 \FF_1 & ABJ,\ BCD,\ EFG,\ HIJ & CDHI\\
 \dP_2 & ABJ,\ CDK,\ EFK,\ FGH,\ GIJ & ABFH,\ CDGH,\ EIJK\\
 \dP_3 & AGL,\ BGH,\ CHI,\ DIJ,\ EJK,\ FKL
 & ACIL,\ AEGJ,\ BDGJ,\\
 & & BFHK,\ CEHK,\ DFIL
\end{array}
\end{equation}
To obtain the lists, start with the empty order and product~$1$. Append each unused vertex~$j$ in turn, multiplying by all weights of arrows from earlier vertices to~$j$. Stop a branch when the degree exceeds~$c+1$. Keep each completed product once, recording arrow labels before substituting their weights.

Put~$\bar R=R^0_\delta/\mathcal J^0_\delta$. For~$0\le t\le c$ the degree-$t$ socle is the kernel of
\begin{equation*}
 \mathsf M_t\colon\bar R_t\longrightarrow\bigoplus_{i=2}^n\bar R_{t+1}\,,\qquad
 f\longmapsto(y_i f)_{i=2}^n\,.
\end{equation*}
Write~$h_t=\dim\bar R_t$ and~$\rho_t=\rank\mathsf M_t$. The last column below gives a representative~$b$ of a nonzero element of~$\ker\mathsf M_c$.
\begin{equation}\label{eq:fiveranks}
\begin{array}{c|cc|cc|c}
 S & \dim (R^0_\delta)_{c-1}&\rank\mathsf L_Q &(h_0,\ldots,h_{c+1})&(\rho_0,\ldots,\rho_c)&b\\ \hline
 \PP^2&3&2&(1,2,2,1,0)&(1,2,2,0)&A^2G\\
 \FF_0&3&2&(1,2,1,0)&(1,2,0)&AG\\
 \FF_1&6&5&(1,3,5,5,4)&(1,3,5,4)&B^2J\\
 \dP_2&10&9&(1,4,9,13,15)&(1,4,9,12)&ACK\\
 \dP_3&15&14&(1,5,14,26,38)&(1,5,14,25)&GKL
\end{array}
\end{equation}

We detail the row reductions giving~\eqref{eq:fiveranks}. In each degree~$d\le c+1$ index coordinates by weakly increasing lists of~$d$ indices from~$2,\ldots,n$ in lexicographic order, representing monomials in the~$y_i$. For either ideal use the rows of~\eqref{eq:fivewords} for the given surface, adjoining~$q$ from~\eqref{eq:q} only for~$\mathcal J^0_\delta$. For each generator~$g$ take coefficient vectors of~$mg$ for all monomials~$m$ of degree~$d-\deg g$, omitting negative degrees. Reduce the matrix over~$\Q$ and represent cosets modulo its row space by their nonpivot coordinates. Their number for~$\mathcal J^0_\delta$ is~$h_d$.

For each source monomial~$m$ of~$\mathsf L_Q$ or~$\mathsf M_t$, form a single column by concatenating the reduced vectors of~$\ell_i m$ modulo~$I^0$ or~$y_i m$ modulo~$\mathcal J^0_\delta$, respectively, in increasing order of~$i$. Count independent columns. All monomials may be used for~$\mathsf M_t$ since the map kills the ideal. For the last column of~\eqref{eq:fiveranks}, reduction of~$b$ leaves a nonzero vector and reduction of each~$y_i b$ gives zero.

For example, on the square take variables~$A,C,E$, so~$G=-A-C-E$. Modulo the four squares the only relation among the mixed quadratics is~$AC+AE+CE=0$. The first two forms are~$-2(C+E),2(A+C)$ and the other two are their negatives. For~$f=aA+dC+eE$ their products vanish modulo~$I^0$ exactly when~$a=d+e$ and~$a+d=e$. This gives the line~$\Q(A+E)$. Imposing~$A+E=0$ leaves~$\Q[A,C]/(A^2,C^2)$ with socle generated by~$AG=-AC$.

Corollary~\ref{cor:ann} puts~$q$ in~$\ker\mathsf L_Q$, which has dimension one by~\eqref{eq:fiveranks}. The socle has dimension one in degree~$c$ and vanishes in smaller degrees. By Section~\ref{sec:jets} its highest degree is at most~$M_\delta=(|Q_1|-n)/2=c$. In particular the class of~$b$ passes all proper tests by Lemma~\ref{lem:jetsaturation}. Since~$b$ is homogeneous of degree~$c$ in the differences, it passes every full-block test of lower order. Theorem~\ref{th:jets} gives sufficiency at order~$c$.
\end{proof}

In each model use~$D(P)=[[P,q],q]$ for~$P\in\HH_\delta$, identifying classes with their shuffle images. We first separate~$D(x_1q)$ from the changes obtainable with the products in~\eqref{eq:fivewords}.

\begin{prop}\label{prop:planeobstruction}
In the initial plane and square models, for every~$s\in(I^0)_c$ we have~$D(x_1q+s)\ne0$.
\end{prop}
\begin{proof}
Read indices cyclically in~$\{1,\ldots,n\}$ and let~$\rho$ send~$x_i$ to~$x_{i+1}$, permuting entire root sets in higher dimensions. Put~$\epsilon=1$ on the plane and~$\epsilon=-1$ on the square. Then~$\rho q=\epsilon q$ by~\eqref{eq:q}. Since~$\rho$ preserves~\eqref{eq:ordinary} and~$q$ occurs twice in~$D$, we have~$\rho D(P)=D(\rho P)$. Put
\begin{equation*}
 u=\frac1n\sum_{i=1}^n x_i\,,\qquad p=\sum_{i=1}^n\epsilon^{i-1}(x_{i+1}-x_i)^c\,.
\end{equation*}
The operator~$\frac1n\sum_{j=0}^{n-1}\epsilon^j\rho^j$ sends~$x_1q$ to~$uq$ and the span of the forward powers in~\eqref{eq:fivewords} to~$\Q p$. If $D(x_1q+s)=0$, projection of this polynomial identity \emph{before evaluation} gives
\[
 0=\frac1n\sum_{j=0}^{n-1}\epsilon^j\rho^j D(x_1q+s)
   = D(uq)+aD(p)\qquad\text{for some }a\in\Q.
\]
This step matters on the square, where $uq$ and $x_1q$ represent different classes since~$(u-x_1)\bar q=-C\bar q/2\ne0$ by Corollary~\ref{cor:ann} and~\eqref{eq:bases}.

At each vertex~$i$ choose a triple~$\mathcal X_i$ of distinct roots. Write~$013$ for~$(0,1,3)$ and likewise for other triples. For each ordering~$(X_i,Y_i,Z_i)$ of each~$\mathcal X_i$, form~$X=(X_i)_i$, $Y=(Y_i)_i$ and~$Z=(Z_i)_i$. Define
\begin{equation*}
 K_Q(X,Y)=\frac{\prod_{\alpha:i\to j}(Y_j-X_i)}{\prod_{i=1}^n(Y_i-X_i)}\,.
\end{equation*}
By two applications of~\eqref{eq:ordinary}, the value of~$D(P)$ is the sum over the~$6^n$ choices of
\begin{equation}\label{eq:fivecube}
 K_Q(X,Y)K_Q(X,Z)K_Q(Y,Z)
 \bigl(P(X)q(Y)q(Z)-2q(X)P(Y)q(Z)+q(X)q(Y)P(Z)\bigr)\,.
\end{equation}
Take~$(\mathcal X_1,\ldots,\mathcal X_n)=(013,023,124)$ on the plane and~$(013,013,023,124)$ on the square. The columns group terms by~$(X_1,Y_1,Z_1)$. For a fixed ordering $\tau$ at the first vertex, the row marked $\#$ gives the same count in both models,
\[
 \#\{(X,Y,Z):(X_1,Y_1,Z_1)=\tau,\ K_Q(X,Y)K_Q(X,Z)K_Q(Y,Z)\ne0\}.
\]
These assignments count even when the expression in parentheses in~\eqref{eq:fivecube} vanishes.
\begin{equation*}
\begin{array}{c|r|rrrrrr|r}
 S & &013&031&103&130&301&310&\text{Sum}\\ \hline
 &\#&7&2&18&18&2&7&54\\ \hline
 \PP^2&D(uq)&387072&-331776&-303104&159744&221184&-92160&40960\\
 &D(p)&460800&0&-167936&-606208&0&313344&0\\
 &D(x_1q)&64512&-414720&-69632&250880&331776&-64512&98304\\ \hline
 \FF_0&D(uq)&2448&-7344&5184&-7056&5184&2736&1152\\
 &D(p)&0&0&0&0&0&0&0\\
 &D(x_1q)&1728&-8640&6912&-8640&6912&1728&0
\end{array}
\end{equation*}
For an arrow~$i\to j$ each shared value must occur at~$i$ in a position at least as late as at~$j$, since an earlier occurrence makes a numerator zero. In particular equal triples across an arrow must have the same ordering, as the sums of their positions agree. On the square the first two triples therefore have the same ordering. This leaves just the~$36$ pairs of orderings of~$023,124$ to test per column in both cases. For~$031$ the two surviving pairs are~$(032,241)$ and~$(032,421)$. On the square their contributions to~$D(uq)$ sum to~$-5472-1872=-7344$. In both models the vanishing sum for $D(p)$ and the nonzero sum for $D(uq)$ contradict the projected identity. The last row shows why projection precedes evaluation on the square. At these triples $D(x_1q)$ itself evaluates to zero.
\end{proof}

\begin{proof}[Proof of assertion (3) of Theorem~\ref{th:fiveexact}]
By~\eqref{eq:liebracket} the top class~$[[p_1(1),p_0(1)],p_0(1)]$ vanishes. Lemma~\ref{lem:oneside} therefore puts~$[[V,U],U]$ in~$\sph_{3\delta}$. By~\eqref{eq:geo}, $U-q$ and~$V-x_1q$ lie in~$I_{Q_0}$, which starts in degree~$c$ by~\eqref{eq:fivewords}. Its degree-$c$ part is precisely~$(I^0)_c$. Write~$s$ for the degree-$c$ part of~$V-x_1q$. Each pair of inputs contributes~$2c$ to the degree by~\eqref{eq:ordinary}. Hence the first possible degree and its component are
\begin{equation*}
 c+2(c-1)+3\cdot 2c=9c-2\,,\qquad D(x_1q+s)\,.
\end{equation*}
For the plane and square, Proposition~\ref{prop:planeobstruction} shows that this component is nonzero for every choice of~$s$.

For the other three, give all vertices in a group the same triple of roots. Use the three groups in the displayed order, so that the first always contains vertex one. Denote their variables by~$z_1,z_2,z_3$ and set~$a=z_2-z_1$, $d=z_3-z_2$, $g=z_1-z_3$, $q_{\rm pl}=a^2+ad+d^2$. Substitution in~\eqref{eq:q} and in the middle column of~\eqref{eq:fivewords} gives
\begin{equation*}
\begin{array}{c|c|c|c}
 S & \text{Groups} & q & (p_{\pi_i})_{i=1}^n\\ \hline
 \FF_1 &(12,3,4)&d^2-ag=q_{\rm pl}&(0,a^3,d^3,g^3)\\
 \dP_2 &(51,2,34)&ga-d^2=-q_{\rm pl}&(a^3,d^3,0,g^3,0)\\
 \dP_3 &(12,34,56)&g^2-ad=q_{\rm pl}&(0,a^3,0,d^3,0,g^3)
\end{array}
\end{equation*}
Here~$51$ denotes the pair~$\{5,1\}$, and so forth. Each pair has one internal arrow and the arrows between groups consist of three along each edge of the oriented triangle. In~\eqref{eq:fivecube} a nonzero term requires the same ordering within each pair. Its internal arrow contributes~$(Y_i-X_i)(Z_i-X_i)(Z_i-Y_i)$ for their common ordering, cancelling one of the two identical denominator factors. The remaining terms thus give exactly the plane sum, once per triple of orderings of the three groups.

If~$q$ specializes to~$\eta q_{\rm pl}$, with~$\eta=\pm1$, the two copies in the bracket contribute~$\eta^2=1$. The first input specializes to~$\eta z_1q_{\rm pl}$ plus a linear combination of~$a^3,d^3,g^3$. By Proposition~\ref{prop:planeobstruction} the resulting plane polynomial is nonzero. Since the three root triples were arbitrary with distinct entries in each, the original polynomial is nonzero as well.
\end{proof}

\subsection{Comparison with the vertex coordinate on the plane}\label{sec:planecompare}
Return to the plane, put $u=(x_1+x_2+x_3)/3$ and take the lifts~$Y_n(1)=w^n q$ for~$w=u$ or~$x_1$ and modes $n\ge0$. The latter satisfy~\eqref{eq:rankoneclosed}. For~$C_{0,0}$ use the first row of root pairs in Proposition~\ref{prop:planeC}. Each assignment contributes
\begin{equation*}
 -2\big(w(X)-w(Y)\big)^3 q(X)q(Y)K(X,Y)\,.
\end{equation*}
For the cubic use the plane triples in Proposition~\ref{prop:planeobstruction}. Since~$G_{(0,0,0)}=6D(wq)$, the unit decorations give
\begin{equation*}
\begin{array}{c|r|r|r}
 w&C_{0,0}& D(wq)&G_{(0,0,0)}\\ \hline
 u&-9472/9&40960&245760\\
 x_1&-256&98304&589824
\end{array}\,.
\end{equation*}
For~$w=x_1$ the quadratic sum is~$-1152+896+32-896+864=-256$. The values depend on the lifts, while the nonvanishing statements of Theorems~\ref{th:nosplit} and~\ref{th:fiveexact} hold for all lifts in dimension~$\delta$.

\subsection{Further questions}\label{sec:questions}

\paragraph{The point class after mutation.}
For the five initial models and their first mutations, Theorem~\ref{th:fiveexact} determines the line spanned by the point class modulo vertex products. Does the kernel in~\eqref{eq:muttest} remain one-dimensional after every finite sequence of reduced mutations? A positive answer would give the full shuffle image from the arrows and ranks by the recursion of Corollary~\ref{cor:coord}.

\paragraph{Local equations for the image.}
Theorem~\ref{th:jets} determines how many derivatives to test along a diagonal once the tests on all proper blocks have passed. Can one describe the spaces of allowed transverse Taylor coefficients directly by local conditions on the arrows?

\paragraph{Lengths and corrections.}
Corollary~\ref{cor:totallength} rules out a uniform bound on total word length across a mutation class for the presentations considered here. For a fixed quiver, can one generate the ideal of relations among the vertex classes by relations of bounded word length? Can one give formulas for the initial corrections of Theorem~\ref{th:finite} that work uniformly across presentations?
\bookmarksetup{startatroot}
\appendix
\section{The first mutations}\label{sec:firstchanges}

We prove the mutation assertions of Theorem~\ref{th:fiveexact}. When a vertex acquires rank two, a spherical term can have the same degree as the point class. This gives a new choice of lift and can change the lowest degree of the cubic correction. We determine the possible lifts in one rank block and distinguish the leading terms of the cubic by evaluating on three blocks. The calculations require only the arrows of Figure~\ref{fig:cuts} and the choice of mutation vertex. The potential enters through Theorems~\ref{th:transport} and~\ref{th:full}.

\subsection{Finding the point class modulo vertex products}

Let $n=\#Q_0$. For the initial skew adjacency matrix $B=B_Q$ and a vertex $k$ put $[a]_+=\max(a,0)$. Use~\eqref{eq:rankchange} for the ranks and set
\[
 B'_{ij}=
 \begin{cases}
 -B_{ij}& k\in\{i,j\},\\
 B_{ij}+[B_{ik}]_+[B_{kj}]_+-[-B_{ik}]_+[-B_{kj}]_+& k\notin\{i,j\}.
 \end{cases}
\]
We henceforth write $Q$ for the mutated quiver, $B_Q=B'$ for its skew adjacency matrix, $\rr$ for its rank vector and $c=c_\rr$ as in~\eqref{eq:series}. Thus $a_{ij}=[B'_{ij}]_+$, $r_i=1$ for $i\ne k$ and $r_k\in\{1,2\}$. Put $o=\min\{i:r_i=1\}$ and $b=x_{o1}$. Set $R^0=R^0_\rr$, $I^0=I^0_\rr$ and $J^0=\mathcal J^0_\rr$. Center the roots at $b$ by writing $\widetilde x_{iu}=x_{iu}-b$. Let $\mathcal Z$ consist of the single roots $\widetilde x_{i1}$ for $i\ne o$ with $r_i=1$ and, when $r_k=2$, the two polynomials
\[
 \widetilde x_{k1}+\widetilde x_{k2},\qquad
 \widetilde x_{k1}\widetilde x_{k2}.
\]
Then $R^0=\Q[\mathcal Z]$. Setting $b=0$ identifies this ring with $R_\rr/(b)$, with inverse given by substituting the centered roots. With the notation of Section~\ref{sec:fiveexact} we have
\[
 R_\rr=R^0[b],\qquad
 \lambda_\rr(\sph_\rr)=I^0[b],\qquad
 \lambda_\rr(\HH_\rr)=J^0[b].
\]
Indeed both ideals are stable under translation by Lemma~\ref{lem:layerideal}. In the centered coordinates a common shift by $z$ replaces $b$ by $b+z$. For either ideal $L$, interpolation over $\Q$ gives $f(b+z)\in L[z]$ for $f(b)\in L$. Substituting $z-b$ for $z$ gives $f(z)\in L[z]$, as required.

The class $q_T$ is invariant under simultaneous translation, since the diagonal scalar acts trivially on the arrow space and on the point locus. By Theorem~\ref{th:rank} and the proof of~\eqref{eq:high}, its class modulo $I^0$ is nonzero. Indeed every product of two positive dimensions adding to $\rr$ is spherical by Theorem~\ref{th:gen}, since neither factor can contain a rank letter. Conversely every vertex word at $\rr$ is decomposable. Thus $\HH_\rr/\sph_\rr=\PPi_\rr$. Corollary~\ref{cor:highann} puts that class in $\ker\Theta_Q$. If the kernel is a line, choose any homogeneous representative $q$ of a nonzero vector on it. Then
\begin{equation}\label{eq:recoveredline}
 J^0=I^0+(q),\qquad
 \lambda(\HH)=\langle R_{e_i}\ (i\in Q_0),\ R_\rr q\rangle_{\star_Q}.
\end{equation}
Indeed $q$ differs from a nonzero multiple of $q_T$ by a spherical polynomial. The spherical image is an ideal in the symmetric polynomial ring, so every symmetric multiple of this difference is again spherical.

Let $\Delta$ be the product of $x_{iv}-x_{iu}$ over $i$ and $u<v$, and set $m=\deg\Delta=r_k-1$. Write $\operatorname{Alt}$ for the signed sum over permutations within each color. To compute in degree $d$ we use alternating polynomials of degree $d+m$. For a linear order $\pi$ of the labeled roots put
\[
 P_\pi=\prod_{\alpha:i\to j}\ \prod_{x_{iu}<_\pi x_{jv}}(x_{jv}-x_{iu}).
\]
The following lists span the indicated spaces, with $M$ running over monomials in the roots other than $b$ and all expressions evaluated at $b=0$.
\begin{align*}
 \Delta(R^0)_d&:\quad \operatorname{Alt}(M), &&\deg M=d+m,\\
 \Delta(I^0)_d&:\quad \operatorname{Alt}(MP_\pi), &&\deg M=d+m-\deg P_\pi .
\end{align*}
A negative degree gives an empty list. The first spanning assertion follows by alternating and dividing by $\Delta$. The second follows from the numerator of a vertex word in~\eqref{eq:ordinary}. A prescribed ordering of the two labels at the repeated vertex suffices, since the opposite ordering just permutes $M$ and changes the sign.

To distinguish the two kernels in the computation, let
\[
 \widetilde\Theta_Q:(R^0)_{c-1}\longrightarrow\bigoplus_{i\in Q_0}(R^0/I^0)_c,
 \qquad f\longmapsto([\ell_i f])_{i\in Q_0}.
\]
This is the quotient map followed by $\Theta_Q$ of~\eqref{eq:muttest}. Hence
\[
 \ker\Theta_Q=\ker\widetilde\Theta_Q/(I^0)_{c-1},\qquad
 r_\Theta:=\rank\widetilde\Theta_Q=\rank\Theta_Q .
\]
Take the nonzero $\operatorname{Alt}(M)$ of degree $c-1+m$ with exponents strictly increasing within each color. They form a basis because their monomial orbits are disjoint and every nonzero alternant of a monomial agrees up to sign with one of them. Each basis vector determines one matrix column. Multiply the vector by each $\ell_i$, reduce modulo $\Delta(I^0)_c$ and concatenate the remainders. The resulting matrix represents $\widetilde\Theta_Q$ after multiplication by $\Delta$ on source and target. It has $D=\dim (R^0)_{c-1}$ columns and rank $r_\Theta$. Apply the same column operations to the input vectors. Among the vectors corresponding to zero columns, choose one outside $\Delta(I^0)_{c-1}$ and write it as $\Delta q$.

The point-class columns of Table~\ref{tab:changes} give $\dim\ker\Theta_Q=D-\beta_{c-1}-r_\Theta=1$. Thus $[q_T]$ spans $\ker\Theta_Q$. In the six cases with $r_k=2$ we have $\dim\ker\widetilde\Theta_Q=D-r_\Theta=2$. For the jet assertion form the spaces
\[
 \Delta(J^0)_d=\Delta(I^0)_d+(\Delta q)(R^0)_{d-c+1}
 \qquad(c\le d\le c+2)
\]
using~\eqref{eq:recoveredline}. Using the generators $z\in\mathcal Z$ above and reducing modulo these spaces gives
\[
 \dim\ker\left((R^0/J^0)_c
       \xrightarrow{\,(\cdot z)_z\,}\bigoplus_z(R^0/J^0)_{c+\deg z}\right)=1
\]
in every case. This is the socle in degree $c$. By~\eqref{eq:series}, the upper bound of Theorem~\ref{th:jets} is $M_\rr=c$. Equation~\eqref{eq:jetsocle} now gives equality.

\paragraph{The plane after mutation at vertex one.}
The arrows have multiplicities $a_{21}=a_{13}=3$ and $a_{32}=6$. Here $\rr=(2,1,1)$ and $c=(18-6)/2=6$. After setting $b=0$, write the roots as $(u,v),0,w$. The degree-five monomials in $u+v,w,uv$ number $6+4+2=12$. The order $u,0,w,v$ contributes the spherical class
\[
 s=\frac{(w-u)^3v^3-(w-v)^3u^3}{v-u}.
\]
The first row of Table~\ref{tab:changes} gives $\dim(I^0)_5=1$. A representative of the point line modulo this spherical subspace is
\[
 q=w^3(2u-w)(2v-w).
\]
The forms $\ell_i$ span the same space as $w,u+v$. To check directly that $wq$ and $(u+v)q$ are spherical, put $A=(w-u)^3v^3$, $B=(w-v)^3u^3$, $C=(uv)^3$ and $E=((w-u)(w-v))^3$. Expansion gives
\begin{align*}
 3wq&=-6ws+2(A+B)+2C+2E+w^6,\\
 3(u+v)q&=-3(w+u+v)s+2(A+B)+5C-E+w^6.
\end{align*}
For $A+B$ multiply the forward product in order $(u,0,w,v)$ by $v-u$ before alternating and dividing by $v-u$. For $C,E,w^6$ use the orders $(0,w,u,v)$, $(u,v,0,w)$ and $(w,u,v,0)$, respectively, with multiplier $v$. The coefficient of $w$ in $s$ is $3u^2v^2$, whereas $w^3$ divides $q$. Thus the two classes are independent. The two possible degrees in~\eqref{eq:mutdegree} are $51$ and $52$.

\subsection{Separating the cubic from changes of lift}

Return to an arbitrary first mutation. Interpret polynomials computed at $b=0$ as translation-invariant polynomials by replacing each root by $x_{iu}-b$. Scale $q$ to lift $p_0(1)$. If $\beta_{c-1}=1$, let $s$ span $(I^0)_{c-1}$. If $\beta_{c-1}=0$, put $s=0$ and omit its zero columns from the calculation. There are no spherical classes below degree $c-1$. Indeed, multiplying any nonzero centered class of lower degree by suitable powers of two independent linear forms would give at least two independent classes in $(I^0)_{c-1}$. Now use the splitting by $b$ and~\eqref{eq:recoveredline}.

For lifts as in Theorem~\ref{th:fiveexact} there are scalars $\alpha,\gamma$ such that
\begin{equation}\label{eq:changedlifts}
 U_{c-1}=q+\alpha s,\quad V_{c-1}=\gamma s,\quad
 V_c\in bq+\Q bs+(I^0)_c+q(R^0)_1.
\end{equation}
When $\beta_{c-1}=0$, take $\alpha=\gamma=0$. To see the coefficient of $bq$, write $\bar f$ for the action of a coefficient $f$ on $\PPi_\rr$ under~\eqref{eq:high}. As in Corollary~\ref{cor:highann}, let $\bar D_i$ be the image of $c_1(E_i)$ modulo $\Q c_1(K_S)$. Since $r_o=1$ and $x_i=\sum_{u=1}^{r_i}x_{iu}$, we have
\[
 \bar b=t+\bar D_o,\qquad
 \overline{x_i-r_i b}=\bar D_i-r_i\bar D_o .
\]
These differences span the divisor quotient by the surjectivity of the degree-one coefficient map in the proof of Corollary~\ref{cor:highann}. Choose $L\in(R^0)_1$ with $\bar L=-\bar D_o$. Then $(b+L)q$ lifts $t\,p_0(1)=p_1(1)$, so
\[
 V_c-(b+L)q\in (I^0[b])_c=(I^0)_c+b(I^0)_{c-1}.
\]
This proves~\eqref{eq:changedlifts} with coefficient one on $bq$. We may use a basis of $(R^0)_1$ modulo the span of the $\ell_i$ for the last summand, since $\ell_iq\in I^0$. Indeed $\dim(R^0)_1=n-1$ and $\dim\operatorname{span}\{\ell_i\}=\rank B_Q=2$ by the proof of Corollary~\ref{cor:highann}. The basis thus has $n-3$ elements.

Let $\mathcal L$ be the list starting with $bq$, followed by $bs$ if present, a basis of $(I^0)_c$ and the indicated $n-3$ multiples of $q$. For an indeterminate $a$ set
\[
 D_a(P)=[[P,q+a s],q+a s],\qquad
 \mathcal E=\left([a^j]D_a(P):0\le j\le 2\beta_{c-1},\ P\in\mathcal L\right).
\]
Here $[a^j]$ extracts the indicated coefficient. Order the list first by $j$, then by $P$. Its size is
\[
 n_{\rm col}=\#\mathcal E=(1+2\beta_{c-1})(1+\beta_{c-1}+\beta_c+n-3).
\]
The first column is $D_0(bq)$. We show it is outside the span of the others by evaluating all columns at the same root configurations.

\paragraph{Independence of the choices.}
The two column spans, with and without the first column, are independent of the bases and of the representative of the point line. Indeed any other choices have $q'=\lambda q+\tau s$ and $s'=\mu s$, with $\lambda,\mu\in\Q^\times$ and $\tau\in\Q$. The terms of $\mathcal L$ following $bq$ span
\[
 \Q bs+(I^0)_c+q(R^0)_1,
\]
which is unchanged because $\ell_i q\in(I^0)_c$ and $s(R^0)_1\subseteq(I^0)_c$. The first input changes to $bq'=\lambda bq+\tau bs$. For each input $P$ the new polynomial is
\[
 D'_a(P)=[[P,q'+a s'],q'+a s']
   =\lambda^2D_{(\tau+\mu a)/\lambda}(P).
\]
This affine substitution acts on coefficient lists by an invertible triangular matrix. A coefficient of positive degree involves only old coefficients of positive degree. Consequently the span after deleting the first column is preserved, using the inverse substitution for the reverse inclusion. Modulo this span the first column is multiplied by $\lambda^3$. The same argument applies after common linear evaluation. Thus the computation may use any nonzero rational normalization of the point line, even though~\eqref{eq:changedlifts} uses the lift of $p_0(1)$.

At each color partition the $3r_i$ labeled roots into three ordered blocks $X_i,Y_i,Z_i$ of size $r_i$, keeping the label order within each block. Put $Q_a=q+a s$, $\widehat f=\Delta f$ on one rank block and let $\epsilon$ be the product over colors of the signs of the concatenated orders. Write $N(X,Y)$ for the arrow numerator in~\eqref{eq:crossN}. With $V_{3\rr}=\prod_i\prod_{1\le u<v\le 3r_i}(x_{iv}-x_{iu})$, the evaluation of $V_{3\rr}D_a(P)$ is the sum over these partitions of
\begin{align*}
 &\epsilon N(X,Y)N(X,Z)N(Y,Z)\\
 &\quad{}\cdot\big(\widehat P(X)\widehat Q_a(Y)\widehat Q_a(Z)
 -2\widehat Q_a(X)\widehat P(Y)\widehat Q_a(Z)
 +\widehat Q_a(X)\widehat Q_a(Y)\widehat P(Z)\big).
\end{align*}
This is~\eqref{eq:ordinary} applied twice. Within-block Vandermondes produce the hats, and the three cross denominators produce the sign.

For each mutation vertex $k$, take $h=\lfloor n_{\rm col}/2\rfloor+7$ successive samples $\mathbf x^{(1)},\ldots,\mathbf x^{(h)}$. Each sample consists of $3|\rr|$ distinct integers from $-16$ through $16$, assigned in vertex and label order. Initialize Python's \texttt{Random} once with $13016+k$ and use \texttt{sample} without replacement for each row. Writing $\mathcal E_j$ for the $j$th entry of the ordered list, define
\[
 \mathsf M_{\rm ev}=\big((V_{3\rr}\mathcal E_j)(\mathbf x^{(i)})\big)_{
  1\le i\le h,\,1\le j\le n_{\rm col}}.
\]
Let $\mathsf M_{\rm ev}^-$ denote the matrix obtained by deleting its first column. The two ranks in Table~\ref{tab:changes} are
\[
 \rho=\operatorname{rank}_{\Q}\mathsf M_{\rm ev},\qquad
 \rho^-=\operatorname{rank}_{\Q}\mathsf M_{\rm ev}^- .
\]

\par\medskip\noindent
\begin{minipage}{\linewidth}
\centering\small
\refstepcounter{table}\label{tab:changes}%
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Surface & $k$ & $c$ & $D$ & $(\beta_{c-1},\beta_c)$ & $r_\Theta$ & $n_{\rm col}$ & $(\rho,\rho^-)$\\
\midrule
$\PP^2$ & $1,2,3$ &6&12&$(1,6)$&10&24&$(13,12)$\\
$\FF_0$ & $1,2,3,4$ &4&10&$(0,5)$&9&7&$(5,4)$\\
$\FF_1$ & $1,2$ &3&6&$(0,4)$&5&6&$(4,3)$\\
 & $3,4$ &6&34&$(1,9)$&32&36&$(18,17)$\\
$\dP_2$ & $1,3$ &4&20&$(0,6)$&19&9&$(6,5)$\\
 & $2$ &6&80&$(1,12)$&78&48&$(23,22)$\\
 & $4,5$ &3&10&$(0,5)$&9&8&$(5,4)$\\
$\dP_3$ & $1,\ldots,6$ &4&35&$(0,7)$&34&11&$(7,6)$\\
\bottomrule
\end{tabular}
\par\smallskip
Table \thetable. Single mutations at the vertices $k$ in Figure~\ref{fig:cuts}. The columns through $r_\Theta$ give the point-class calculation. The last two columns give the size and ranks of the cubic evaluation matrix.
\end{minipage}
\par\medskip

Each row gives $\rho=\rho^-+1$. A polynomial relation expressing the first column in terms of the others over $\Q$ would persist after multiplication by the common Vandermonde and evaluation at the same samples. Hence the first polynomial lies outside their span. For each of the six cases with $s$ present we also evaluate the three coefficients of $D_a(s)$ alone. The ranks before and after deleting the constant column are $1$ and $0$. By~\eqref{eq:changedlifts}, for every scalar $\alpha$ the expansion of $D_\alpha(V_c)$ in the listed columns uses the first column with coefficient one. The rank drop therefore proves nonvanishing independently of the other coefficients. The same argument applies to $D_\alpha(s)$ whenever $s$ is present. This test requires no upper bound on the rank of the unevaluated columns.

In the vertex quotient the bracket in the theorem is zero by~\eqref{eq:liebracket}. Lemma~\ref{lem:oneside} puts it in $\sph_{3\rr}$. If $\gamma\ne0$, its lowest term is $\gamma D_\alpha(s)$. Otherwise its lowest term is $D_\alpha(V_c)$, since $V$ then starts in degree $c$. The total product shift is $3\cdot 2c=6c$ by~\eqref{eq:ordinary} and~\eqref{eq:series}. This proves~\eqref{eq:mutdegree}. Adding $s$ to a homogeneous lift of $p_1(1)$ realizes the lower degree whenever $s$ is present.

\paragraph{Reproducing the ranks.}
The supplementary script \texttt{verify\_mutations.py} checks Table~\ref{tab:changes} and the plane example directly from the arrow data. The source files \texttt{arrowtest.py} and \texttt{exactcube.py} implement the two calculations. The first uses rational row reduction. The second clears the denominators of each input polynomial separately and uses integer elimination. Scaling $q$ or $s$ scales each coefficient column by a nonzero constant. To choose the linear complement, append coordinate rows in vertex order whenever the rank increases modulo $65521$, omitting the vertex of $b$. The resulting full rank minor is nonzero over $\Q$ and the starting row space has rank two. All evaluation ranks are computed over $\Q$.
\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, prepare the figures, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\clearpage
\begingroup\normalsize
\pdfbookmark[1]{References}{refs}

\endgroup
\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\begin{thebibliography}{99}\setlength{\itemsep}{2pt plus .25pt minus .5pt}\setlength{\parskip}{0pt}
\bibitem{BF} M. Ballard and D. Favero.
\emph{Hochschild dimensions of tilting objects}.
\href{https://doi.org/10.1093/imrn/rnr124}{Int. Math. Res. Not. IMRN \textbf{2012}, no.~11, 2607--2645}.
We use the numbering of~\arxiv{0905.1444v2}.

\bibitem{BMP} G. Beaujard, J. Manschot and B. Pioline.
\emph{Vafa--Witten invariants from exceptional collections}.
\href{https://doi.org/10.1007/s00220-021-04074-2}{Commun. Math. Phys. \textbf{385} (2021), 101--226}.
Equation and section numbers follow~\arxiv{2004.14466v5}.

\bibitem{BBD} A. A. Beilinson, J. Bernstein and P. Deligne.
\emph{Faisceaux pervers}.
\href{https://www.numdam.org/item/AST_1982__100__1_0/}{Ast\'erisque \textbf{100} (1982)}.

\bibitem{BD} T.~M. Botta and B. Davison.
\emph{Okounkov's conjecture via BPS Lie algebras}.
Preprint, 2025. \arxiv{2312.14008v4}.

\bibitem{BDLP} P. Bousseau, P. Descombes, B. Le Floch and B. Pioline.
\emph{BPS dendroscopy on local~$\PP^2$}.
\href{https://doi.org/10.1007/s00220-024-04938-3}{Commun. Math. Phys. \textbf{405} (2024), 108}. \arxiv{2210.10712v3}.

\bibitem{Br} T. Bridgeland.
\emph{T-structures on some local Calabi--Yau varieties}.
\arxiv{math/0502050v1}, 2005.

\bibitem{BS} T. Bridgeland and D. Stern.
\emph{Helices on del Pezzo surfaces and tilting Calabi--Yau algebras}.
\arxiv{0909.1732v1}, 2009.

\bibitem{CKM} J.-L. Colliot-Th\'el\`ene, N. A. Karpenko and A. S. Merkurjev.
\emph{Rational surfaces and canonical dimension of $\mathrm{PGL}_6$}.
\arxiv{math/0611777}.

\bibitem{D} B. Davison.
\emph{The critical CoHA of a quiver with potential}.
\href{https://doi.org/10.1093/qmath/haw053}{Quart. J. Math. \textbf{68} (2017), no.~2, 635--703}.
We use the numbering of~\arxiv{1311.7172v5}.

\bibitem{DavSurf} B. Davison.
\emph{Nonabelian Hodge theory for stacks and a stacky $P=W$ conjecture}.
\href{https://doi.org/10.1016/j.aim.2023.108889}{Adv. Math. \textbf{415} (2023), 108889}. \arxiv{2112.10830v5}.

\bibitem{DavAff} B. Davison.
\emph{Affine BPS algebras, $W$ algebras, and the cohomological Hall algebra of $\mathbb A^2$}.
\arxiv{2209.05971v6}, 2025.

\bibitem{DavSign} B. Davison.
\emph{Comparison of Schiffmann--Vasserot product with Kontsevich--Soibelman product}.
Appendix to J. Ren and Y. Soibelman, \emph{Cohomological Hall algebras, semicanonical bases and Donaldson--Thomas invariants for $2$-dimensional Calabi--Yau categories}.
\arxiv{1508.06068v4}, 2016.

\bibitem{DM} B. Davison.
\emph{The generic Markov CoHA is not spherically generated}.
\arxiv{2502.05009v1}, 2025.
Published as \emph{The generic Markov cohomological Hall algebra is not spherically generated},
\href{https://doi.org/10.1098/rsos.250282}{R. Soc. Open Sci. \textbf{12} (2025), 250282}.

\bibitem{DHS} B. Davison, L. Hennecart and S. Schlegel Mejia.
\emph{BPS Lie algebras for totally negative 2-Calabi--Yau categories and nonabelian Hodge theory for stacks}.
\arxiv{2212.07668v3}, 2025.

\bibitem{PBW} B. Davison and S. Meinhardt.
\emph{Cohomological Donaldson--Thomas theory of a quiver with potential and quantum enveloping algebras}.
\href{https://doi.org/10.1007/s00222-020-00961-y}{Invent. Math. \textbf{221} (2020), 777--871}.
\arxiv{1601.02479v5}.

\bibitem{Del} P. Deligne.
\emph{Th\'eorie de Hodge II}.
\href{https://doi.org/10.1007/BF02684692}{Publ. Math. IH\'ES \textbf{40} (1971), 5--57}.

\bibitem{VdB} L. de Thanhoffer de Völcsey and M. Van den Bergh.
\emph{Some new examples of non-degenerate quiver potentials}.
\arxiv{1005.0808v3}, 2012.

\bibitem{DWZ} H. Derksen, J. Weyman and A. Zelevinsky.
\emph{Quivers with potentials and their representations I: Mutations}.
\arxiv{0704.0649v4}, 2008.

\bibitem{DR} S. Di Rocco.
\emph{$k$-very ample line bundles on Del Pezzo surfaces}.
\arxiv{alg-geom/9502012v1}, 1995.

\bibitem{EXZ} A. Elagin, J. Xu and S. Zhang.
\emph{On exceptional collections of line bundles on weak del Pezzo surfaces}.
\arxiv{1710.03972v2}, 2017.

\bibitem{EtPBW} P. Etingof.
\emph{Lie Groups and Lie Algebras I}. MIT OpenCourseWare, 18.745, Fall 2020.
\href{https://ocw.mit.edu/courses/18-745-lie-groups-and-lie-algebras-i-fall-2020/mit18_745_f20_lec13.pdf}{Lecture 13, The Poincar\'e--Birkhoff--Witt theorem, pp.~74--77}.

\bibitem{FW} M. Franz and A. Weber.
\emph{Weights in cohomology and the Eilenberg--Moore spectral sequence}.
\href{https://doi.org/10.5802/aif.2109}{Ann. Inst. Fourier \textbf{55} (2005), 673--691}.

\bibitem{Fulton} W. Fulton.
\emph{Intersection Theory}. Second edition, Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~2, Springer, 1998.

\bibitem{GGL} D. Gaiotto, N. Grygoryev and W. Li.
\emph{Categories of line defects and cohomological Hall algebras}.
\arxiv{2406.07134v3}, 2026.

\bibitem{JKL} S. Jindal, S. Kaubrys and A. Latyntsev.
\emph{Critical CoHAs, vertex coalgebras and deformed Drinfeld coproducts}.
\arxiv{2603.21707v1}, 2026.

\bibitem{JN} S. Jindal and A. Negu\c{t}.
\emph{BPS Lie algebras, perverse filtrations and shuffle algebras}.
Preprint, 2026. \arxiv{2604.00124v2}.

\bibitem{JNNil} S. Jindal and A. Negu\c{t}.
\emph{The loop-nilpotent cohomological Hall algebra}.
\arxiv{2607.23544v1}, 2026.

\bibitem{KN} B. V. Karpov and D. Yu. Nogin.
\emph{Three-block exceptional collections over Del Pezzo surfaces}.
\arxiv{alg-geom/9703027v1}, 1997.

\bibitem{Kinjo} T. Kinjo.
\emph{Decomposition theorem for good moduli morphisms}.
\arxiv{2407.06160v2}, 2024.

\bibitem{KS} M. Kontsevich and Y. Soibelman.
\emph{Cohomological Hall algebra, exponential Hodge structures and motivic Donaldson--Thomas invariants}.
\href{https://doi.org/10.4310/CNTP.2011.v5.n2.a1}{Commun. Number Theory Phys. \textbf{5} (2011), no.~2, 231--352}.
\arxiv{1006.2706v2}.

\bibitem{LPR} B. Le Floch, B. Pioline and R. Raj.
\emph{BPS dendroscopy on local~$\PP^1\times\PP^1$}.
\arxiv{2412.07680v2}, 2026.

\bibitem{MMSV} A. Mellit, A. Minets, O. Schiffmann and E. Vasserot.
\emph{Coherent sheaves on surfaces, COHAs and deformed $W_{1+\infty}$-algebras}.
\href{https://doi.org/10.1017/S2949764726100277}{Moduli \textbf{3} (2026), e13}.
We use the numbering of~\arxiv{2311.13415v2}.

\bibitem{Milnor} J. Milnor.
\emph{Morse Theory}. Annals of Mathematics Studies, vol.~51, Princeton University Press, 1963.

\bibitem{Mou} L. Mou.
\emph{Scattering diagrams of quivers with potentials and mutations}.
\arxiv{1910.13714v1}, 2019.

\bibitem{MP} S. Mozgovoy and B. Pioline.
\emph{Attractor invariants, brane tilings and crystals}.\newline
\arxiv{2012.14358v2}, 2022.

\bibitem{Neg} A. Negu\c{t}.
\emph{Reduced quiver quantum toroidal algebras}.
\href{https://doi.org/10.1017/S1474748024000306}{J. Inst. Math. Jussieu \textbf{24} (2025), 341--369}. \arxiv{2301.00703v5}.

\bibitem{NegLoop} A. Negu\c{t}.
\emph{Quantum loop groups for arbitrary quivers}. \arxiv{2209.09089v3}.

\bibitem{Petersen} D. Petersen.
\emph{A spectral sequence for stratified spaces and configuration spaces of points}.
\href{https://doi.org/10.2140/gt.2017.21.2527}{Geom. Topol. \textbf{21} (2017), 2527--2555}. \arxiv{1603.01137v2}.

\bibitem{QZ} X. Qin and S. Zhang.
\emph{Moduli of quiver representations for exceptional collections on surfaces}.
\arxiv{1803.06533v2}, 2019.

\bibitem{Stacks} The Stacks Project Authors.
\emph{The Stacks Project}, Algebra, Criteria for flatness,
\href{https://stacks.math.columbia.edu/tag/00MI}{Tag 00MI}.

\bibitem{Tom} R. Tomonaga.
\emph{Weak del Pezzo surfaces are characterized by the existence of $2$-tilting bundles}.
\arxiv{2510.26199v4}, 2026.

\bibitem{X} Y. Xing.
\emph{Refined attractor Donaldson--Thomas invariants of quiver models for local toric del Pezzo surfaces and local~$\mathrm{PdP}_2$}.
Preprint, 2026. \arxiv{2612.05298v2}.

\bibitem{YZSign} Y. Yang and G. Zhao.
\emph{On two cohomological Hall algebras}.
\arxiv{1604.01477v2}, 2018.

\bibitem{YZ} Y. Yang and G. Zhao.
\emph{The cohomological Hall algebras of a preprojective algebra with symmetrizer}.
\href{https://doi.org/10.1007/s10468-022-10125-6}{Algebr. Represent. Theory \textbf{26} (2023), 1067--1085}.
\arxiv{1911.02689v2}.
\end{thebibliography}
\end{document}